\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Bin}{Bin}

\DeclareMathOperator{\Ent}{H}

\newcommand{\dd}{\mathbf{d}}          
\newcommand{\Nr}{\mathcal{N}}         
\newcommand{\Lm}{\mathsf{L}}          
\newcommand{\Wc}{\mathsf{W}}          
\newcommand{\Wh}{\mathcal{W}}         
\newcommand{\Bm}{\mathsf{B}}          
\newcommand{\Sp}{\mathsf{S}}          
\newcommand{\Dev}{\mathcal{D}}        
\newcommand{\Jf}{\mathcal{J}}         
\newcommand{\Bad}{\mathcal{B}}        

\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}

\newcommand{\OF}[1]{\cite[#1]{OF}}
\newcommand{\TF}[1]{\cite[#1]{TF}}

\pdftrailerid{}
\newcommand{\papertitle}{Factorizations of the complete graph\texorpdfstring{\\}{} with at most two factors of unbounded degree}
\hypersetup{pdftitle={\papertitle},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\begingroup\edef\x{\endgroup\noexpand\title[Factorizations into factors of bounded degree]{\unexpanded\expandafter{\papertitle}}}\x
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Let $d_1,\dots,d_r$ be positive integers with $d_1+\dots+d_r=N-1$ and every $Nd_i$ even, and fix $\Delta\ge1$. We prove that the number of partitions of the edges of $K_N$ into spanning regular subgraphs of degrees $d_1,\dots,d_r$, the subgraphs being numbered, is
\[
 \Phi(\mathbf d)\exp\Bigl(\frac1N\sum_{i=1}^r\Bigl(-\frac14+\frac1{12d_i}\Bigr)+o(1)\Bigr),
\]
where $\Phi(\mathbf d)$ is the explicit approximation of Hasheminezhad and McKay, uniformly over the lists in which at most two degrees exceed $\Delta$, whatever their values, and over the lists in which the degrees exceeding $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$. When all degrees are at most $\Delta$, the number of factors is linear in $N$ and the correction factor stays away from $1$; the cases of one-factorizations and of $2$-factorizations, proved earlier, are recovered with their constants. When the number of factors is $o(N)$, this proves the conjecture of Hasheminezhad and McKay for all the lists in which at most two degrees exceed a fixed bound. For sequences of $k$ edge-disjoint perfect matchings, it shows that the ratio they computed tends to $\e^{-x/6}$ when $k/(N-2)\to x$, the curve drawn with their numerical data. The proof extends the entropy method of our articles on these two cases. The factors of bounded degree are removed one at a time, which rests on an estimate, uniform in the degree $j$, of the number of $a$-factors of a random $j$-regular graph, with relative error $O(j^{-1-\omega})$ and exponential moments of order $j^{1+\epsilon}$, proved with an exact integral representation, a cluster expansion and switchings; the other factors are kept until the end, or counted together through a second-moment computation for regular graphs of small degree split into factors of prescribed degrees. The main theorem has been verified in Lean~4 with Mathlib, without any hypothesis.

\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The problem and the result}
Let $N\ge2$ and $D=N-1$. A \emph{$d$-factor} of a graph is a spanning subgraph in which every vertex has degree $d$. Given positive integers $d_1,\dots,d_r$ with
\begin{equation}\label{eq:admissible}
 d_1+\dots+d_r=D,\qquad Nd_i \text{ even for every } i,
\end{equation}
let $R(\dd)$, $\dd=(d_1,\dots,d_r)$, be the number of partitions of the edge set of the complete graph $K_N$ into $r$ spanning subgraphs $G_1,\dots,G_r$ such that $G_i$ is $d_i$-regular. The vertices are labelled and the factors are numbered: $(G_1,\dots,G_r)$ is an ordered list. A list satisfying \eqref{eq:admissible} is called \emph{admissible}; the parity condition is empty if $N$ is even and says that all degrees are even if $N$ is odd. If $n_s$ factors have degree $s$, the number of factorizations in which the factors are not numbered is $R(\dd)/\prod_sn_s!$.

Put
\begin{equation}\label{eq:Phi}
 W(s)=\Bigl(\frac{s!}{s^{s/2}}\Bigr)^{N},\qquad c=\sqrt2\,\e^{1/4},\qquad \Phi(\dd)=c^{\,r-1}\,\frac{W(D)}{\prod_{i=1}^rW(d_i)},\qquad u(s)=-\frac14+\frac1{12s}.
\end{equation}
The quantity $\Phi(\dd)$ is the approximation proposed by Hasheminezhad and McKay \cite{HM}; with $\lambda_i=d_i/D$ it equals $\bigl(\prod_i\lambda_i^{\lambda_i}\bigr)^{\binom N2}\binom{D}{d_1,\dots,d_r}^{N}\e^{(r-1)/4}2^{(r-1)/2}$.

\begin{maintheorem}\label{thm:main}
Fix $\Delta\ge1$. As $N\to\infty$,
\begin{equation}\label{eq:s1}
 R(\dd)=\Phi(\dd)\exp\Bigl(\frac1N\sum_{i=1}^r u(d_i)+o(1)\Bigr),
\end{equation}
uniformly over the admissible lists $\dd=(d_1,\dots,d_r)$ that satisfy one of the following conditions:
\begin{enumerate}
\item[(i)] at most two degrees are larger than $\Delta$, whatever their values;
\item[(ii)] the degrees larger than $\Delta$, the largest one excepted, add up to at most $2N^{1/150}$.
\end{enumerate}
The term $o(1)$ depends only on $\Delta$ and $N$.
\end{maintheorem}

For instance, condition~(i) allows one factor of degree about $N/2$ and one of degree about $\sqrt N$, the other factors having degree at most $\Delta$; condition~(ii) allows, besides one factor of any degree, up to $2N^{1/150}/(\Delta+1)$ factors of degree $\Delta+1$, or a bounded number of factors of degree about $N^{1/160}$. The factors of degree larger than $\Delta$ contribute $O(N^{1/150}/N)=o(1)$ to the correction $\frac1N\sum_iu(d_i)$, since $|u|\le\frac14$. Here $r$ may take any value between $1$ and about $N$. The exponent $1/150$ comes from the proof (Sections~\ref{sec:reduction} and~\ref{sec:blocks}) and has not been optimised. The case in which no degree exceeds $\Delta$ deserves a separate statement.

\begin{maincorollary}\label{cor:bounded}
Fix $\Delta\ge1$. As $N\to\infty$, \eqref{eq:s1} holds uniformly over all admissible lists with $\max_id_i\le\Delta$.
\end{maincorollary}

Since $u(s)\in[-\frac14,-\frac16]$ for every $s\ge1$, the correction satisfies
\[
 -\frac r{4N}\le\frac1N\sum_{i=1}^ru(d_i)\le-\frac r{6N},\qquad r\ge\frac{N-1}{\Delta}.
\]
In the range of Corollary~\ref{cor:bounded} the number of factors is linear in $N$, and the correction factor is bounded away from $1$. If, for each $s\le\Delta$, the number of factors of degree $s$ is $(\alpha_s+o(1))N$, then $R(\dd)/\Phi(\dd)\to\exp\bigl(\sum_s\alpha_su(s)\bigr)$.

The first version of this paper \cite{V1} proved Corollary~\ref{cor:bounded}, and the case of condition~(i) in which the degrees larger than $\Delta$ are at least $N^{1/200}$; it left open the lists with a degree $d$ such that $\Delta<d<N^{1/200}$. Theorem~\ref{thm:main} closes this gap, and adds condition~(ii). The new ingredient is a second-moment estimate for the number of ways to split a regular graph of small degree into factors of prescribed, possibly different, degrees (Section~\ref{sec:blocks}). It does not cover the lists with three or more degrees larger than $\Delta$ in which these degrees, the largest one excepted, add up to more than $2N^{1/150}$ (Section~\ref{ss:open}).

Both statements are asymptotic: no rate of convergence and no explicit range of $N$ is claimed.

\emph{Formal verification.} Theorem~\ref{thm:main} has been verified in Lean~4 with the library Mathlib, without any hypothesis: it is the statement \leanname{MixedDegree.TheoremMain}, proved as \leanname{MixedDegree.theoremMain}, which uses only the standard axioms of Lean (\leanname{propext}, \leanname{Classical.choice}, \leanname{Quot.sound}); there condition~(ii) is written with a set $L$ of at most one colour, outside which the degrees larger than $\Delta$ add up to at most $2N^{1/150}$, which is equivalent. Corollaries~\ref{cor:bounded}, \ref{cor:HM} and~\ref{cor:three} are verified as well; Corollary~\ref{cor:HM} and the sharpness of its hypothesis are \leanname{MixedDegree.corollaryC_main} and \leanname{MixedDegree.corollaryC_main_sharp}. The local estimate (Theorem~\ref{thm:local}) is proved in the formalisation, which however does not follow this text everywhere; the text has to be read on its own. The numerical tables of Section~\ref{sec:numerics} and the remarks of this introduction are not verified. The sources are at \leanrepository, in the folder \texttt{bounded-degree-factorizations/lean}. The formalisation has been checked by a separate AI agent, which did not write it and also prepared the public version of the code: fresh compilation, comparison of the formal statements with their informal versions, and all modules accepted one by one by \leanname{leanchecker}, an independent checker of Lean proofs. No human expert has checked it.

\subsection{The two cases proved before}
Two special cases were proved in our earlier articles, and Corollary~\ref{cor:bounded} recovers both, constants included.

\emph{Degree one.} Let $N=2n$ and $d_1=\dots=d_D=1$. Then $R(1,\dots,1)$ is the number of one-factorizations of $K_{2n}$ with numbered matchings. Since $W(1)=1$, $W(D)=(D!^2/D^D)^n$, $c^{D-1}=2^{n-1}\e^{(n-1)/2}$ and $\frac1N\sum_iu(1)=-\frac{2n-1}{12n}$, Corollary~\ref{cor:bounded} gives
\begin{equation}\label{eq:intro-of}
 R(1,\dots,1)=(1+o(1))\,2^{\,n-1}\e^{n/2-2/3}\Bigl(\frac{D!^2}{D^D}\Bigr)^{n},
\end{equation}
which is \OF{Theorem~A}. The two main terms differ exactly by the factor $\e^{1/(12n)}$.

\emph{Degree two.} Let $N=2n+1$ and $d_1=\dots=d_n=2$. Then $R(2,\dots,2)$ is the number of $2$-factorizations of $K_{2n+1}$ with numbered factors. Here $W(2)=1$, $\Phi=c^{\,n-1}\bigl((2n)!/(2n)^n\bigr)^N$ and $\frac1N\sum_iu(2)=-\frac{5}{48}+O(\frac1n)$. Stirling's formula $\log m!=m\log m-m+\frac12\log(2\pi m)+\frac1{12m}+O(m^{-3})$, applied to $(2n)!$ and $n!$, turns Corollary~\ref{cor:bounded} into
\begin{equation}\label{eq:intro-tf}
 R(2,\dots,2)=(1+o(1))\,\e^{-35/48}\,2^{n}\Bigl(\frac{N}{\pi}\Bigr)^{n/2}\e^{-3n/4}\,\bigl((2n)!\bigr)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{N},
\end{equation}
which is the second form of \TF{Theorem~A}. Indeed, writing $A=\log\Phi$ and $B$ for the logarithm of the right side of \eqref{eq:intro-tf} without the factor $\e^{-35/48}$, one finds $A-B=\frac n2\log\frac{2n}{2n+1}-\frac38+o(1)=-\frac58+o(1)$, and $-\frac58-\frac5{48}=-\frac{35}{48}$. (Numerically the difference of the two logarithms is about $\frac{7}{96n}$.)

Both earlier theorems have been verified in Lean~4 (\OF{Section~14}, \TF{Section~12}); they are not used in the proof of Theorem~\ref{thm:main}.

For $d\ge3$ fixed, $d\mid N-1$ and $Nd$ even, Corollary~\ref{cor:bounded} gives $R(d,\dots,d)=\Phi\,\exp\bigl(u(d)/d+o(1)\bigr)$; we know of no earlier result in this case.

\subsection{Relation with the conjecture of Hasheminezhad and McKay}\label{ss:HM}
In our notation, Conjecture~1.2 of \cite{HM} reads as follows: if $\dd$ is admissible and $r=o(N)$, then $R(\dd)\sim\Phi(\dd)$, with no condition on the degrees. (In \cite{HM} there are $k+1$ factors $d_0,\dots,d_k$ and the hypothesis is $k=o(n)$, $n$ being the number of vertices.)

Corollary~\ref{cor:bounded} proves no case of this conjecture: if all degrees are at most $\Delta$, then $r\ge(N-1)/\Delta$, and the two statements concern disjoint ranges. Theorem~\ref{thm:main} does, and so does the local estimate of Section~\ref{sec:reduction} (Corollary~\ref{cor:three} below). Since $u(s)\in[-\frac14,-\frac16]$ for every $s\ge1$, we have $-\frac r{4N}\le\frac1N\sum_iu(d_i)\le-\frac r{6N}$ for every list. Hence:

\begin{maincorollary}\label{cor:HM}
Fix $\Delta\ge1$ and a sequence $\varepsilon_N\to0$. Uniformly over the admissible lists with $r\le\varepsilon_NN$ that satisfy condition~(i) or~(ii) of Theorem~\ref{thm:main},
\[
 R(\dd)=(1+o(1))\,\Phi(\dd).
\]
In particular, Conjecture~1.2 of \cite{HM} holds for all the lists in which at most two degrees are larger than a fixed bound $\Delta$, whatever the values of these two degrees. Its hypothesis is sharp for these lists: along any sequence of lists covered by Theorem~\ref{thm:main}, $R(\dd)/\Phi(\dd)\to1$ if and only if $r/N\to0$.
\end{maincorollary}

When $r\le\varepsilon_NN$, the degrees at most $\Delta$ add up to at most $\Delta\varepsilon_NN$, so the largest degree is at least $N-1-\Delta\varepsilon_NN-2N^{1/150}$ under condition~(ii), and at least about $N/2$ under condition~(i).

\emph{Cases proved before.} To our knowledge, the conjecture was known in the following cases, the first four being due to, or collected in, \cite{HM} (we write the list as $d_0,d_1,\dots,d_k$ as in \cite{HM}, with $s=d_1+\dots+d_k$):
\begin{enumerate}
\item[(a)] two factors, that is, regular graphs, for all degrees \cite{MW,MWdense,LW};
\item[(b)] $s^3=o(N)$ and $\sum_{1\le i\le j<t\le k}d_id_jd_t^2=o(N)$ \cite[Theorem~3.6]{HM};
\item[(c)] $d_1=\dots=d_k=1$ and $k=o(N^{5/6})$, from a theorem of McLeod \cite{McLeod}, as explained in \cite[Section~3]{HM};
\item[(d)] $\min\{d_1,N-1-d_1\}\ge cN/\log N$ for a constant $c>\frac23$, and $d_2+\dots+d_k=O(N^{\varepsilon})$ for a sufficiently small $\varepsilon>0$ \cite[Theorem~3.7]{HM};
\item[(e)] three factors, two of them of degree $\omega(N/\log N)$, by Isaev, McKay, Southwell and Zhukovskii \cite[Theorem~1.7]{ISMZ};
\item[(f)] any fixed number of factors, of arbitrary degrees, in our article \cite{RF}, whose proof is conditional on a theorem of a preprint of Isaev and McKay \cite[Theorem~1.2]{IM}, which we have not checked.
\end{enumerate}
Let $\sigma$ be the total degree of the factors of degree at most $\Delta$ in a list of Corollary~\ref{cor:HM}. As far as we know, the following lists are new.
\begin{itemize}
\item \emph{One factor of degree larger than $\Delta$.} For a bounded number of factors these lists are contained in case~(b). When the number of factors tends to infinity they are new as soon as $\sigma$ is not $o(N^{1/3})$, except for perfect matchings with $k=o(N^{5/6})$ (case~(c)). For example: $k$ perfect matchings and one factor, with $N^{5/6}\le k=o(N)$; or $k$ factors of degree~$2$ and one factor, with $N^{1/3}\le k=o(N)$. Case~(b) needs $\sigma=o(N^{1/3})$ for factors of bounded degree, and cases~(d)--(f) need a second factor of large degree or a bounded number of factors.
\item \emph{Two factors of degrees $d\ge d'$ larger than $\Delta$, and at least two other factors.} These lists are new as soon as $\sigma+d'$ is not $o(N^{1/3})$, except possibly when $d'\ge N/\log^2N$ and $\sigma=O(N^{\varepsilon})$, where case~(d) may apply. Indeed, in case~(b) the total degree of all factors but one is at least $\sigma+d'$; case~(c) allows a single factor of degree larger than~$1$, so McLeod's theorem does not apply; case~(d) needs two factors of degree at least $(c-o(1))N/\log N$; case~(e) concerns three factors; and case~(f) is conditional. For example, with $N$ even and $d=N-1-\sigma-d'$: two perfect matchings and $d'\approx\sqrt N$, a bounded number of factors, where only the conditional case~(f) was available; $k\to\infty$ perfect matchings, however slowly, and $d'\approx\sqrt N$; or $k$ perfect matchings with $N^{1/3}\le k=o(N)$ and any $d'$ with $2\le d'\le N/\log^2N$ (here $\Delta=1$).
\item \emph{One factor of large degree and factors of intermediate degrees} (condition~(ii)). For example, $k$ perfect matchings with $N^{1/3}\le k=o(N)$, any number of factors of degrees between $2$ and $N^{1/150}$ with total degree at most $2N^{1/150}$, and one factor of the remaining degree (here $\Delta=1$). These lists are new for the same reasons: case~(b) needs $\sigma=o(N^{1/3})$, case~(c) allows no factor of degree larger than $1$ besides one, and cases~(d)--(f) need a second factor of large degree or a bounded number of factors.
\end{itemize}
Theorem~\ref{thm:main} also gives the correction factor when $r$ is linear in $N$.

\emph{Three factors.} An admissible list $(a,j-a,D-j)$ corresponds to the pairs $(G,F)$, where $G$ is a $j$-regular graph on $[N]$ (the union of the first two factors) and $F$ is an $a$-factor of $G$; hence $R(a,j-a,D-j)=\Nr_j\,\E_{\mu_j}Z_a$.

\begin{maincorollary}\label{cor:three}
Fix $\Delta\ge1$. Uniformly over $1\le a\le\Delta$ and $a<j\le D$ with $Na$ and $Nj$ even, $\E_{\mu_j}Z_a=(1+o(1))\,B(j,a)$. Consequently, uniformly over the admissible lists $(a,j-a,D-j)$ with $a\le\Delta$, $R(a,j-a,D-j)=(1+o(1))\,\Phi(a,j-a,D-j)$.
\end{maincorollary}

Indeed, for $j\ge b$ Theorem~\ref{thm:local} gives $\E_{\mu_j}Z_a=B(j,a)\e^{u(a)/N}(1+O(j^{-1-\omega}))$. For $j<b$, Proposition~\ref{prop:smalllists} applied to the list $(a,j-a)$ counts the pairs $(G,F)$, and with Proposition~\ref{prop:regular} it gives $\E_{\mu_j}Z_a=(1+o(1))B(j,a)$. Finally $\Nr_j=(1+o(1))B(D,j)$ for $j<D$ (Proposition~\ref{prop:regular}) and $B(D,j)B(j,a)=\Phi(a,j-a,D-j)$ (Lemma~\ref{lem:telescope}). The first statement is Conjecture~1.6 of \cite{ISMZ} for bounded $d_1$ (Section~\ref{ss:earlier}). The second is a case of Conjecture~1.2 with three factors, two of which may have large degree; it is also the case $r=3$ of condition~(i) of Theorem~\ref{thm:main}, but the argument above is direct. It is covered by case~(f), but only conditionally, and by cases~(b) and~(d) only in part: for instance $a=1$, $j=1+\lfloor N^{1/2}\rfloor$ is in neither. As the correction $\frac1N\sum_iu(d_i)$ is $O(1/N)$ here, \eqref{eq:s1} also holds for these lists.

\emph{Further consequences.}
\begin{itemize}
\item For bounded degrees, the approximation $\Phi$ is wrong by the factor $\exp(\frac1N\sum_iu(d_i)+o(1))\le\exp(-\frac1{6\Delta}+o(1))$; so the hypothesis $r=o(N)$ of the conjecture cannot be dropped. This consequence was already contained in the case of degree one \OF{Theorem~A}, where $R/\Phi\to\e^{-1/6}$, and in the case of degree two \TF{Theorem~A}. Corollary~\ref{cor:bounded} gives slightly more: if all degrees equal a fixed $d$, then $r=(N-1)/d$ and $R/\Phi\to\e^{u(d)/d}<1$; since $r\le\varepsilon N$ as soon as $d\ge1/\varepsilon$, the hypothesis cannot even be weakened to $r\le\varepsilon N$, for any fixed $\varepsilon>0$.
\item The correction has a simple form: a sum of one term $u(d_i)/N$ per factor. Since $\frac1N\sum_iu(d_i)=O(r/N)$, the formula~\eqref{eq:s1}, if it held for all admissible lists, would contain Conjecture~1.2. We do not know whether it does; when $r$ is not $o(N)$, it is open, as far as we know, for every family of lists outside the range of Theorem~\ref{thm:main}, for instance as soon as three factors have degree larger than $N^{1/150}$.
\item \emph{Partial one-factorizations.} Let $N$ be even and, for $1\le k\le N-2$, let $F(N,k)=R(N-1-k,1,\dots,1)$ be the number of sequences of $k$ edge-disjoint perfect matchings of $K_N$ (the complement of their union is the last factor). Hasheminezhad and McKay plot $F(N,k)/\Phi$ for $N=12$ and $N=14$ against $x=k/(N-2)$, together with the curve $\e^{-x/6}$, and write that experiment suggests that this ratio converges, for fixed $x$, to a continuous function $f(x)$, the value $f(0)=1$ corresponding to Conjecture~1.2 \cite[Section~3 and Figure~1]{HM}; at $x=1$ they quote the ratios $0.844$ and $0.845$ for $N=16,18$, while $\e^{-1/6}\approx0.846$. Theorem~\ref{thm:main} proves this, with $f(x)=\e^{-x/6}$ for every $x\in[0,1]$. Indeed, the list $(N-1-k,1,\dots,1)$ has at most one degree larger than $1$; as $u(1)=-\frac16$ and $|u|\le\frac14$, Theorem~\ref{thm:main} with $\Delta=1$ gives
\[
 \frac{F(N,k)}{\Phi}=\exp\Bigl(-\frac k{6N}+o(1)\Bigr)\qquad\text{uniformly for }1\le k\le N-2,
\]
which covers every $x\in[0,1]$; the case $x=1$ is that of one-factorizations (Corollary~\ref{cor:bounded}, or \OF{Theorem~A}).
\end{itemize}

\subsection{Earlier work}\label{ss:earlier}
For two factors, $R(d_0,d_1)$ is the number of $d_0$-regular graphs on $N$ vertices, whose asymptotic value is known for all degrees, by work of McKay and Wormald \cite{MW,MWdense} and of Liebenau and Wormald \cite{LW}. For more factors, the results we know of assume that all but a few factors are very small, or that there are few factors: Hasheminezhad and McKay \cite{HM} proved the formula $R\sim\Phi$ when the factors other than one are few and of small degree, and when two factors are large and the others small; for perfect matchings together with one large factor they quote an earlier result of McLeod \cite{McLeod}; Isaev, McKay, Southwell and Zhukovskii \cite{ISMZ} conjecture that the edge-disjoint union of two random regular graphs is asymptotically distributed as a random regular graph, a statement related to Remark~\ref{rem:entropy}, and prove it when the degrees are sufficiently dense or sparse; Portier \cite[Theorems~1.2 and~1.3]{Por} proved that, for $N$ even and $d\to\infty$ with $d\le N^{1/10}$, a uniform $d$-regular graph is close in total variation to the union of $d$ uniform edge-disjoint perfect matchings, and deduced their conjecture \cite[Conjecture~1.1]{ISMZ} for two degrees whose sum tends to infinity and is at most $N^{1/10}$. Isaev et al.\ also conjecture an asymptotic formula for the expected number of $d_1$-factors of a random $(d_1+d_2)$-regular graph \cite[Conjecture~1.6]{ISMZ}, which in our notation reads $\E_{\mu_j}Z_a\sim B(j,a)$ with $a=d_1$, $j=d_1+d_2$; they prove it when $d_1,d_2=\omega(N/\log N)$ \cite[Theorem~1.7]{ISMZ}, a range that excludes bounded $d_1$, and note that earlier results confirm it in the ranges of their Theorem~1.3(i) and~(iii). For bounded $d_1$ and all $d_2$, this conjecture follows from Theorem~\ref{thm:local} and Proposition~\ref{prop:smalllists} (Corollary~\ref{cor:three} and the paragraph after it); Theorem~\ref{thm:local} gives in addition the correction $\e^{u(a)/N}$, which is invisible at precision $o(1)$, a bound in $L^1$ and exponential moments, which the proof needs. The number of factors of a random regular graph of fixed degree was studied by Robalewska \cite{Rob} for $2$-factors and by Adler and Haber \cite{AH} for $k$-factors, the latter using the formula of Hasheminezhad and McKay for the mean. Cumulant expansions for counting factors of dense graphs are developed by Isaev and McKay \cite{IM}. They also give an expansion of the number of $d$-regular graphs in powers of $1/n$ \cite[Theorem~1.5]{IM}, proved for $\min\{d,n-1-d\}\ge n^\sigma$ and observed numerically for constant $d$; for constant $d$, the term of $p_2$ and the leading part of the term of $p_3$ give $u(d)/n=(-\frac14+\frac1{12d})/n$, and the next terms they list are $O(n^{-2})$. For $j=D$, Theorem~\ref{thm:local} states that the number of $a$-regular graphs on $[N]$ is $B(D,a)\e^{u(a)/N}(1+O(N^{-1-\omega}))$ for fixed $a$, where $B(D,a)$ is exactly their leading term; this is the same term of the expansion for constant degree. We claim no novelty for it: Isaev and McKay report that an expansion of a different form found by de~Panafieu \cite{dP} for constant degree agrees with theirs \cite[Section~5]{IM}. Their computation is an independent check of the function $u$. To our knowledge, for factors of bounded degree no asymptotic formula was known when their number is linear in $N$, apart from one-factorizations \cite{OF} and $2$-factorizations \cite{TF}, and no case of Conjecture~1.2 with a number of factors of order at least $N^{5/6}$ was known. This statement rests on a search of arXiv and of the works citing the main references, which cannot be exhaustive.

The bipartite analogue of one-factorizations is the enumeration of Latin rectangles and squares: Leckey, Liebenau and Wormald \cite{LLW} proved the asymptotic formula for Latin rectangles with $k=o(n/\log^2n)$ rows, and proofs for Latin squares were announced in December 2026 by Mineev \cite{Mineev} and by Mira \cite{Mira}.

\subsection{Method, and what comes from the earlier articles}
The proof follows the method of \cite{OF,TF}: the factors are removed one at a time, the number of choices at each step is compared with an explicit function through relative entropy, and the last steps are compensated by two small blocks of factors revealed at the start. Section~\ref{sec:idea} describes the argument in one page.

The structure of the proof, and several of its arguments, go back to Mira \cite{Mira}, who treats Latin squares, through \cite{OF}; see Section~2.6 of version~3 of \cite{OF} for the details. Here this concerns the comparison of the number of factorizations with a product of mean numbers of factors; the comparison of consecutive degrees, by which the graphs of the removal process are coupled with uniform regular graphs (proof of Proposition~\ref{st:XII.1}); the idea of paying for the last steps by early blocks (Proposition~\ref{st:XII.4}); and, in Section~\ref{sec:zerofree}, a part of the cluster expansion, as explained below. In \cite{Mira} special blocks of two and three rows are placed first to handle the last three rows; the use of two disjoint blocks in an entropy inequality comes from \cite{OF}. We have not checked the proofs of \cite{Mira}, and we do not use any of its statements.

Two things change when the degrees are mixed. First, the comparison of \TF{Section~9}, which goes back to \cite[Section~2.2 and Lemma~2.1]{Mira} and uses that all colours play the same role, is no longer available; we replace it by an estimate of the number $Z_a(G)$ of $a$-factors of a uniformly random $j$-regular graph~$G$, uniform in $b\le j\le D$ and $1\le a\le\Delta$, with relative error $O(j^{-1-\omega})$ in $L^1$ and with exponential moments of order $j^{1+\epsilon}$ (Theorem~\ref{thm:local}). Its proof occupies Sections~\ref{sec:local-setup}--\ref{sec:local-proof}: an exact contour-integral representation of $Z_a$, the removal of a small dense part of the graph, concentration of the counts of small patterns through switchings, a zero-free disc and a cluster expansion, and the explicit evaluation of the first coefficients, in which all terms of order $1/j$ cancel and the terms of order $1/N$ produce $u(a)$. Several tools come from \cite{OF}: the realisation of a complex covariance by a real Gaussian vector (Section~\ref{sec:zerofree}) is that of \cite[Appendix~A]{Mira} and \OF{Section~7}, where the Gaussian representation rests on an identity of Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}; the interpolation of Section~\ref{sec:zerofree}, which builds the clusters one site at a time, is a variant of the forest interpolation used there, which is due to Abdesselam and Rivasseau \cite{AR}; the replacement of an edge by a path of three edges (Section~\ref{sec:local-setup}) is the switching argument of \OF{Section~5}. What is specific to this paper is their use for $a$-factors under tilted laws on regular graphs: the contour integral, the cleaning, the switchings with prescribed edges and the computation of the coefficients that produce $u(a)$. Second, the final lists of factors are built from blocks of factors of a single degree, which always exist in sufficient number; the factors of intermediate degree are added to one of these lists, and Section~\ref{sec:blocks} computes the second moment for lists of prescribed, possibly different, degrees of total at most $N^{1/100}$. A large factor kept until the end takes the place of a final list: one large factor needs a single list, two need none.

The proof is self-contained apart from classical facts, which are stated exactly in Appendix~\ref{sec:classical}, with a proof when they are used in a less standard form (textbook facts, such as the inequalities of Hoeffding and Bernstein, the maximal coupling, the foundations of Lebesgue integration and Cauchy's integral formula, are used without proof; Stirling's formula is used only to compare Corollary~\ref{cor:bounded} with the earlier case of degree two, the proof itself needing only the weak form proved in Lemma~\ref{lem:cl-dfact}). One lemma of \cite{OF} is used, a Hadamard-type inequality for the permanent \OF{Lemma~4.3}; we rely on its proof on paper, which we reproduce (Lemma~\ref{st:XI.2}), and not on the formal verification of \cite{OF}, which concerns its main theorem. The results of the literature quoted above are not used. Section~\ref{sec:numerics} compares Theorem~\ref{thm:main} with exact counts for small $N$; these checks concern conventions and constants, not the rate of convergence.

\emph{Version~3.} The attribution to \cite{Mira} and \cite{DW} has been completed (this section and Sections~\ref{sec:reduction} and~\ref{sec:zerofree}). Version~2 (\href{https://doi.org/10.5281/zenodo.25636158}{doi:10.5281/zenodo.25636158}) understated it: it mentioned only the overall plan of the upper bound and part of the Gaussian tools of Section~\ref{sec:zerofree}, and it attributed the forest interpolation to \cite{Mira}. The mathematical statements and their proofs are unchanged.

\subsection{What remains open}\label{ss:open}
For the lists left out by Theorem~\ref{thm:main}, \eqref{eq:s1} is not proved, and, when $r=o(N)$, Conjecture~1.2 of \cite{HM} is known, as far as we know, only in the cases (b)--(f) above. Call a factor \emph{large} if its degree is at least $N^{1/200}$, and \emph{intermediate} if its degree lies between $\Delta$ and $N^{1/200}$. Each such list has (Remark~\ref{rem:open}): ($\alpha$) exactly two large factors and some intermediate ones; or ($\beta$) at most one large factor, and intermediate factors of total degree larger than $2N^{1/150}$, for instance, for $N$ even, one factor of degree $N-1-k\lfloor\log N\rfloor$ and $k=\lfloor\sqrt N\rfloor$ factors of degree $\lfloor\log N\rfloor$; or ($\gamma$) at least three large factors. In case ($\alpha$) the argument, which has two sides each ending with one group of factors kept until the end, would have to place three groups. In case ($\beta$) the intermediate factors can neither be kept together until the end (Section~\ref{sec:blocks} needs a total degree at most $N^{1/100}$) nor be removed one at a time (the local estimate is used for demands $a\le\Delta$). For ($\alpha$) and ($\beta$) the natural tool is an extension of the local estimate, Theorem~\ref{thm:local}, to unbounded demands. For ($\alpha$) with intermediate factors of total degree at most $2N^{1/150}$, we expect demands $a\le N^{1/150}$ in graphs of degree at least $N^{1/100}/2$ to be enough: the intermediate factors would then be removed one at a time; for ($\beta$) the errors would moreover have to be summed over many such removals. This raises a concrete question: how do the constants of Section~\ref{sec:zerofree} (zero-free disc and cluster expansion) depend on $a$? If they grow at most polynomially in $a$, we expect the local estimate to extend to $a\le N^{c}$ for some $c>0$; we have checked none of this. Case ($\gamma$) requires another tool: an estimate of the number of $d$-factors of a random regular graph when $d$ is large, uniform enough to be combined along the removal. The exponents $1/200$, $1/150$ and $1/100$ come from the proof and have not been optimised; raising them would not, by itself, cover these lists.

\subsection{Organisation}
Section~\ref{sec:idea} explains the idea. Section~\ref{sec:reduction} fixes the notation, states the four ingredients and deduces Theorem~\ref{thm:main} from them. Section~\ref{sec:small} counts lists of factors of small total degree and regular graphs; Section~\ref{sec:blocks} proves the second-moment estimate for lists of factors of small total degree. Sections~\ref{sec:local-setup}--\ref{sec:local-proof} prove the local estimate. Section~\ref{sec:numerics} contains the numerical checks, and Appendix~\ref{sec:classical} the classical facts.

\section{The idea of the proof}\label{sec:idea}

\emph{Removing factors one at a time.} Build a factorization by choosing the factors in turn. If the factors of degrees $d_{t+1},d_{t+2},\dots$ have been removed, the remaining edges form a $j$-regular graph $G$, and the next factor is one of the $Z_{d}(G)$ $d$-factors of $G$. If $G$ were a uniformly random $j$-regular graph and $Z_d(G)$ were close to the explicit quantity
\[
 B(j,d)\,\e^{u(d)/N},\qquad B(j,d)=c\,\frac{W(j)}{W(d)W(j-d)},
\]
the product of these quantities over all steps would telescope to $\Phi(\dd)\exp(\frac1N\sum_iu(d_i))$. This is the source of the formula. For $d\le\Delta$ and $b\le j\le D$, the expected number of $d$-factors of a uniformly random $j$-regular graph is $B(j,d)\e^{u(d)/N}(1+O(j^{-1-\omega}))$ (a consequence of Theorem~\ref{thm:local} below); the factor $\e^{u(d)/N}$ is a correction of relative order $1/N$, which matters because there are $r\asymp N$ steps.

\emph{Two difficulties.} Under the uniform measure $\U$ on factorizations, the union of the factors not yet removed is not a uniform regular graph; and when its degree $j$ is small, $Z_d(G)$ fluctuates. We stop the removal at degree $b=\lfloor N^{1/200}\rfloor$ and treat the last factors as a block.

\emph{The local estimate.} The main new ingredient is a quantitative estimate for $X_{j,a}=Z_a(G)/(B(j,a)\e^{u(a)/N})$, $G$ uniform $j$-regular, $1\le a\le\Delta$: for $b\le j\le D$,
\[
 \E|X_{j,a}-1|=O(j^{-1-\omega}),\qquad \E X_{j,a}^{\lambda}\le1+O(\lambda j^{-1-\omega}),\quad \lambda=j^{1+\epsilon}
\]
(Theorem~\ref{thm:local}). Both bounds are summable over the distinct degrees $j\ge b$ met along the removal, since $\sum_{j\ge b}j^{-1-\epsilon}=O(b^{-\epsilon})$.

\emph{Lower bound.} Remove the factors by a random greedy process, each new factor uniform among the factors of the current graph, and weight each trajectory by the product of the numbers of choices. The expected weight is exactly $R(\dd)$. The first bound of the local estimate allows us to couple the process with uniform regular graphs at every step, up to total variation $o(1)$, so that the weight is $(1+o(1))\Phi(\dd)\e^{\sum u(d_i)/N}$ with probability $1-o(1)$.

\emph{Upper bound.} Apply the chain rule for the entropy $\log R(\dd)$ of $\U$, revealing the factors one at a time. The conditional entropy of a step is at most $\E_\U\log Z_d(G)$, where $G$ has the law of the current union under $\U$. Jensen's inequality gives
\[
 \E_\U\log X\le\frac{1}{\lambda}\Bigl(\KL\bigl(\mathcal L_\U(G)\,\Vert\,\mu_j\bigr)+\log\E_{\mu_j}X^{\lambda}\Bigr),
\]
and the large exponent $\lambda=j^{1+\epsilon}$ makes the divergence term negligible after summation. The divergence $M$ of the union of a well-chosen set of factors from the uniform regular graph appears on both sides: once with a minus sign, from the entropy of that union; once with weight $\frac12$, through a second-moment estimate for the number of ways to split a regular graph of small degree into factors of prescribed degrees, applied to a third block. The result is $v+M\le\frac M2+o(1)(1+M)$ for $v=\log(R/R_0)$, hence $M=o(1)$ and $v=o(1)$.

\emph{Proof of the local estimate.} An exact contour-integral representation writes $cZ_a(G)/B(j,a)$ as the integral of $\prod_{uv\in G}(1+\xi_u\xi_v/j)$ against a product of explicit complex measures, one per vertex; the measures already account for the local corrections. A Gaussian integral separates the constant direction $\sum_v\xi_v$, and what remains is a weak interaction governed by the matrix $A/j-\ind\ind^\T/N$, small in norm once a small dense part of the graph has been removed. An interpolation of the covariance and a cluster expansion show that the integrand has no zero in a disc of radius a power of $j$ in the interaction parameter, and that its logarithm is a polynomial whose coefficients are weighted counts of small patterns in $G$. Switchings show that these counts are concentrated, with exponential moments of order $j^{1+\omega}$. The leading coefficients are computed explicitly: all terms of order $1/j$ cancel, and the terms of order $1/N$ give $u(a)=-\frac14+\frac1{12a}$. The final integral over the constant direction has two equal contributions, at $0$ and at the opposite point, which produce the factor $2$ contained in $c$.

\emph{Why bounded degrees.} All demands $a$ are then small compared with every degree $j\ge b$ that occurs, so that a single analytic regime suffices; and some degree $s^*$ is carried by at least $(N-1)/(2\Delta^2)$ factors, from which the three final blocks are built with factors of a single degree.

\emph{Factors of intermediate degree.} Factors of degree larger than $\Delta$ whose degrees add up to at most $3N^{1/150}$ are never removed one at a time. They are put together, with a block, into one final list, whose total degree is at most $N^{1/100}$; the second moment of the number of ways to split a regular graph of that degree into factors of prescribed degrees is computed exactly as for a block (Section~\ref{sec:blocks}), and the argument above is unchanged, provided the intermediate factors always stay on one side.

\emph{One or two large factors.} A factor of degree at least $b$ may also be kept until the end: it is the graph left over at the end of the removal on its side, and it costs nothing in the accounting. Its place in the argument is that of the final list on the same side. With one large factor a single final list, on the other side, suffices; with two large factors, one on each side, no block is needed (Section~\ref{ss:large}). Two large factors together with intermediate factors would require three sides; this and the other cases left open are discussed in Remark~\ref{rem:open}.

\section{The four ingredients and the proof of Theorem~\ref{thm:main}}\label{sec:reduction}

This section fixes the notation, states the four results on which the proof rests, and deduces Theorem~\ref{thm:main} from them. Sections~\ref{ss:choice}--\ref{ss:upper} treat the lists in which no colour is kept until the end, Section~\ref{ss:large} the lists with one or two such colours, and Section~\ref{ss:assembly} reduces Theorem~\ref{thm:main} to these cases. The four results are proved in Sections~\ref{sec:small}--\ref{sec:local-proof}.

\subsection{Notation}\label{ss:notation}
Throughout, $\Delta\ge1$ is fixed, $N\to\infty$, $D=N-1$ and $b=\lfloor N^{1/200}\rfloor$. A $j$-regular simple graph on $[N]$ exists if and only if $0\le j\le D$ and $Nj$ is even (circulant graphs, with the diameters added when $j$ is odd); for such $j$, $\mu_j$ is the uniform law on these graphs and $\Nr_j$ their number. For a graph $G$, $Z_a(G)$ is the number of $a$-factors of $G$; if $G$ is $j$-regular, then $Z_a(G)=Z_{j-a}(G)$. We put
\begin{equation}\label{eq:Bja}
 B(j,a)=c\,\frac{W(j)}{W(a)W(j-a)}=c\binom ja^{N}\Bigl[\Bigl(\frac aj\Bigr)^{a}\Bigl(1-\frac aj\Bigr)^{j-a}\Bigr]^{N/2},\qquad X_{j,a}(G)=\frac{Z_a(G)}{B(j,a)\,\e^{u(a)/N}},
\end{equation}
with $W$, $c$, $u$ as in~\eqref{eq:Phi}. Expectations under $\mu_j$ are written $\E_{\mu_j}$.

Fix an admissible list $\dd=(d_1,\dots,d_r)$, the \emph{colours} being the elements of $[r]$. For $S\subset[r]$ put $s_S=\sum_{i\in S}d_i$ and
\[
 \Phi_{s_S}(S)=c^{\,|S|-1}\,\frac{W(s_S)}{\prod_{i\in S}W(d_i)},
\]
so that $\Phi(\dd)=\Phi_D([r])$. For an $s_S$-regular graph $H$, let $T_S(H)$ be the number of lists $(H_i)_{i\in S}$ of edge-disjoint spanning subgraphs of $H$ with union $H$ and $H_i$ $d_i$-regular, and $f_S(H)=T_S(H)/\Phi_{s_S}(S)$. For a factorization $(G_1,\dots,G_r)$ and $J\subset[r]$ we write $G_J=\bigcup_{i\in J}G_i$; it is $s_J$-regular.

\begin{lemma}[telescoping]\label{lem:telescope}
Let $S\subset J\subset[r]$ and let $J\setminus S=\{i_1,\dots,i_m\}$. Put $j_0=s_J$ and $j_t=j_{t-1}-d_{i_t}$, so that $j_m=s_S$. Then
\[
 \prod_{t=1}^mB(j_{t-1},d_{i_t})\cdot\Phi_{s_S}(S)=\Phi_{s_J}(J),\qquad B(D,s_J)\,\Phi_{s_J}(J)\,\Phi_{D-s_J}([r]\setminus J)=\Phi(\dd).
\]
\end{lemma}

\begin{proof}
Since $B(j_{t-1},d_{i_t})=cW(j_{t-1})/(W(d_{i_t})W(j_t))$, the product telescopes to
\[
 \prod_{t=1}^mB(j_{t-1},d_{i_t})=\frac{c^mW(s_J)}{W(s_S)\prod_{t}W(d_{i_t})},
\]
and multiplying by $\Phi_{s_S}(S)$ gives $c^{m+|S|-1}W(s_J)/\prod_{i\in J}W(d_i)=\Phi_{s_J}(J)$. For the second identity the powers of $c$ add up to $1+(|J|-1)+(r-|J|-1)=r-1$, and the factors $W(s_J)$, $W(D-s_J)$ cancel.
\end{proof}

\subsection{The four ingredients}\label{ss:ingredients}
The constants $0<\epsilon<\omega<\frac14$ of the next theorem are absolute; they are fixed in Section~\ref{sec:local-setup}. Write $\lambda=\lambda(j)=j^{1+\epsilon}$.

\begin{theorem}[local estimate]\label{thm:local}
There are $C$ and $N_0$, depending only on $\Delta$, such that for $N\ge N_0$, all $b\le j\le D$ and all $1\le a\le\Delta$ with $Nj$ and $Na$ even, the variable $X=X_{j,a}$ satisfies
\begin{equation}\label{eq:s2}
 \E_{\mu_j}|X-1|\le C\,j^{-1-\omega},\qquad \E_{\mu_j}X^{\lambda}\le1+C\lambda\,j^{-1-\omega}.
\end{equation}
In particular $\frac1\lambda\log\E_{\mu_j}X^\lambda\le Cj^{-1-\omega}$.
\end{theorem}

For perfect matchings of bipartite regular graphs, the fact that the mean deviations of their number have a small sum over the degrees is \cite[Proposition~B.1]{Mira}, with a different proof.

For $N$ large, $a\le\Delta\le j/2$ in this range. Theorem~\ref{thm:local} is proved in Section~\ref{ss:proof-local}, after the preparations of Sections~\ref{sec:local-setup}--\ref{sec:coefficients}.

\begin{proposition}[number of regular graphs]\label{prop:regular}
Uniformly for $1\le s\le D-1$ with $Ns$ even, $\Nr_s=(1+o(1))\,B(D,s)$.
\end{proposition}

\begin{proposition}[lists of small total degree]\label{prop:smalllists}
Uniformly over $s\le N^{1/10}$ and lists $(a_1,\dots,a_m)$ of positive integers with $a_1+\dots+a_m=s$ and every $Na_i$ even, the number of lists of edge-disjoint spanning subgraphs of $K_N$ of degrees $a_1,\dots,a_m$ is
\[
 \sum_HT(H)=(1+o(1))\,B(D,s)\,c^{\,m-1}\frac{W(s)}{\prod_iW(a_i)},
\]
the sum being over the $s$-regular graphs $H$ on $[N]$ and $T(H)$ being the number of ordered partitions of $E(H)$ into factors of degrees $a_1,\dots,a_m$.
\end{proposition}

For a set $S$ of colours with $s_S\le N^{1/10}$ this says that the number of lists of edge-disjoint factors of the colours of $S$ is $(1+o(1))B(D,s_S)\Phi_{s_S}(S)$, and that $\E_{\mu_{s_S}}f_S=1+o(1)$ (by Proposition~\ref{prop:regular}).

\begin{proposition}[second moment for lists of small total degree]\label{prop:blocks}
The colours below may have any degrees; only their total is bounded.
\begin{enumerate}
\item Uniformly over the sets of colours $S$ with $b\le s_S\le N^{1/100}$: $\E_{\mu_{s_S}}f_S^2=1+o(1)$ and $\E_{\mu_{s_S}}|f_S-1|=o(1)$.
\item Let $S_1,S_2$ be disjoint sets of colours with $s_{S_1},s_{S_2}\ge b$ and $s_{S_1}+s_{S_2}\le N^{1/100}$, and let $\Qlaw$ be the uniform law on lists of edge-disjoint factors of the colours of $S_1\cup S_2$ in $K_N$. Then $\E_\Qlaw\bigl(f_{S_1}(G_{S_1})f_{S_2}(G_{S_2})\bigr)=1+o(1)$, uniformly.
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:smalllists} and Proposition~\ref{prop:regular} are proved in Section~\ref{sec:small} (the latter uses Theorem~\ref{thm:local} with $a=2$), and Proposition~\ref{prop:blocks} in Section~\ref{sec:blocks}, where more precise statements are given.

\subsection{Lists without a large colour: choice of the blocks}\label{ss:choice}
In Sections~\ref{ss:choice}--\ref{ss:upper} we assume that the list has a set $E$ of colours, called \emph{intermediate}, with
\[
 s_E\le3N^{1/150},
\]
such that every colour outside $E$ has degree at most $\Delta$; the colours outside $E$ are called \emph{small}. The set $E$ may be empty, and then all degrees are at most $\Delta$ (Corollary~\ref{cor:bounded}).

For $\sigma\le\Delta$ let $n_\sigma$ be the number of small colours of degree $\sigma$, and let $s^*$ maximise $\sigma n_\sigma$. Since $\sum_\sigma\sigma n_\sigma=D-s_E\ge D/2$ and at most $\Delta$ values of $\sigma$ occur, $s^*n_{s^*}\ge D/(2\Delta)$, so $n_{s^*}\ge D/(2\Delta^2)$. Put $k=\lceil b/s^*\rceil$ and $\beta=ks^*\in[b,b+\Delta)$. For $N$ large, $3k\le3b+3\le n_{s^*}$, $s_E+2\beta\le3N^{1/150}+2b+2\Delta\le N^{1/100}$ and $D-s_E-3\beta>b$. From now on a \emph{block} is a set of $k$ small colours of degree $s^*$; its total degree is $\beta$, and $N\beta$ is even. A \emph{mixed list} is the union of $E$ and a block; its total degree $s_E+\beta$ lies in $[b,N^{1/100}]$. Let
\[
 \mathcal I=\bigl\{I\subset[r]:\ I\text{ and }[r]\setminus I\text{ each contain a block, and }E\subset I\text{ or }E\subset[r]\setminus I\bigr\}.
\]
This family is stable under complementation, and for $I\in\mathcal I$ we have $b\le\beta\le s_I\le D-\beta$.

The following facts are used repeatedly. Below, a \emph{removal sequence} from $J$ to $E'$ ($E'\subset J$, where $E'$ and $J$ are both in $\mathcal I$, or $E'$ is a block or a mixed list) means that the colours of $J\setminus E'$ are removed one at a time from $G_J$, in a fixed order; the current unions are $G_{J'}$ with $E'\subset J'\subset J$, of degrees $j=s_{J'}$, and a step removes a colour of degree $d$ from a graph of degree $j$. In all the sequences used below the removed colours are small.
\begin{enumerate}
\item[(F1)] In a removal sequence the current degrees $j$ are pairwise distinct, and in all sequences used below they satisfy $j\ge b$ and $D-j\ge b$; hence
\begin{equation}\label{eq:s4}
 \sum_j j^{-1-\omega}+\sum_jj^{-1-\epsilon}\le 2\sum_{j\ge b}j^{-1-\epsilon}=O(b^{-\epsilon})=o(1),
\end{equation}
and the same holds for the degrees $D-j$. At each step $j-d\ge\beta>\Delta\ge d$, so the demand $a=\min(d,j-d)$ equals $d\le\Delta$, and Theorem~\ref{thm:local} applies to $X_{j,d}$ and to $X_{D-j+d,d}$.
\item[(F2)] The colours of $E$ and of at most three blocks carry $\frac1N\sum|u(d_i)|\le(s_E+3k)/(4N)=o(1)$, since $E$ has at most $s_E$ colours. Write $R_0=\Phi(\dd)\exp\bigl(\frac1N\sum_{i=1}^ru(d_i)\bigr)$.
\end{enumerate}

\subsection{The lower bound}\label{ss:lower}

\begin{proposition}\label{st:XII.1}
$R(\dd)\ge(1-o(1))R_0$.
\end{proposition}

\begin{proof}
Fix a mixed list $E_1$ and a block $E_2$ disjoint from it, and order the colours of $[r]\setminus(E_1\cup E_2)$, which are small, as $i_1,\dots,i_m$. Consider the following random process.
\begin{enumerate}
\item[(0)] Choose a uniformly random list of edge-disjoint factors of the colours of $E_1$ in $K_N$. By Proposition~\ref{prop:smalllists}, the number of such lists is $n_0=(1+o(1))B(D,s_{E_1})\Phi_{s_{E_1}}(E_1)$. Let $G_0=K_N\setminus G_{E_1}$; it is $j_0$-regular, $j_0=D-s_{E_1}$.
\item[(1)] For $t=1,\dots,m$, choose a uniformly random $d_{i_t}$-factor $F_t$ of $G_{t-1}$ and put $G_t=G_{t-1}\setminus F_t$, of degree $j_t=j_{t-1}-d_{i_t}$. If $Z_{d_{i_t}}(G_{t-1})=0$ the process fails.
\item[(2)] The final graph $G_m$ is $\beta$-regular.
\end{enumerate}
Let $Y=n_0\prod_{t=1}^mZ_{d_{i_t}}(G_{t-1})\cdot T_{E_2}(G_m)$, and $Y=0$ on failure. Each trajectory has probability $1/(n_0\prod_tZ_{d_{i_t}}(G_{t-1}))$, so $\E Y$ is the number of trajectories weighted by $T_{E_2}(G_m)$, that is, $\E Y=R(\dd)$.

\emph{Typical value of $Y$.} Write $X_t=X_{j_{t-1},d_{i_t}}(G_{t-1})$. By Lemma~\ref{lem:telescope} (with $J=[r]\setminus E_1$, $S=E_2$, then the second identity) and (F2),
\[
 \frac Y{R_0}=(1+o(1))\prod_{t=1}^mX_t\cdot f_{E_2}(G_m),
\]
the factor $1+o(1)$ being deterministic.

\emph{Coupling.} This comparison of consecutive degrees is the thinning of marked incidences of \cite[Appendix~B]{Mira}, written as a coupling as in \OF{Lemma~10.1}. Let $\nu^{(t)}$ be the uniform law on pairs $(G,F)$, $G$ a $j_{t-1}$-regular graph and $F$ a $d_{i_t}$-factor of $G$. Its marginal in $G$ has density $X/\E_{\mu_{j_{t-1}}}X$ with respect to $\mu_{j_{t-1}}$, where $X=X_{j_{t-1},d_{i_t}}$; since $\frac12\E|X/m-1|\le\E|X-1|/m$ and $m=\E X\ge1-\E|X-1|$, its total variation distance to $\mu_{j_{t-1}}$ is at most $\E|X-1|/(1-\E|X-1|)=O(j_{t-1}^{-1-\omega})$ by Theorem~\ref{thm:local}. The pairs $(G,F)$ are in bijection with the pairs $(G\setminus F,F)$ where $F$ is a $d_{i_t}$-factor of the complement of $G\setminus F$, which is $(D-j_t)$-regular. Hence the marginal of $G\setminus F$ has density proportional to $Z_{d_{i_t}}(K_N\setminus(G\setminus F))$ with respect to $\mu_{j_t}$; as the complement of a $\mu_{j_t}$-graph has law $\mu_{D-j_t}$, Theorem~\ref{thm:local} at degree $D-j_t\ge s_{E_1}\ge b$ with demand $d_{i_t}$ bounds its distance to $\mu_{j_t}$ by $O((D-j_t)^{-1-\omega})$. Finally the law of $G_{E_1}$ has density $f_{E_1}/\E_{\mu_{s_{E_1}}}f_{E_1}$ with respect to $\mu_{s_{E_1}}$; by Proposition~\ref{prop:blocks}(1), as $b\le s_{E_1}\le N^{1/100}$, the law of $G_0$ (its complement) is at distance $\frac12\E_{\mu_{s_{E_1}}}|f_{E_1}/\E f_{E_1}-1|=o(1)$ from $\mu_{j_0}$.

We now build, on one probability space, the process and reference graphs $R_t\sim\mu_{j_t}$, $0\le t\le m$. Couple $R_0$ maximally with $G_0$ (Lemma~\ref{st:XX.7}). For $t=1,\dots,m$: given everything so far, take $\hat G$ with the $G$-marginal of $\nu^{(t)}$, maximally coupled with $R_{t-1}$; take $F$ uniform among the $d_{i_t}$-factors of $\hat G$, with fresh randomness, so that $(\hat G,F)\sim\nu^{(t)}$; and take $R_t\sim\mu_{j_t}$ maximally coupled with $\hat G\setminus F$. If $G_{t-1}=R_{t-1}=\hat G$, the process uses $F_t=F$; this respects the law of the process, since conditionally on the past $F$ is uniform among the $d_{i_t}$-factors of $G_{t-1}$. After the first disagreement the process continues independently. By the distances above and (F1), the probability of a disagreement at some step is at most $o(1)+\sum_tO(j_{t-1}^{-1-\omega}+(D-j_t)^{-1-\omega})=o(1)$.

On the event of agreement, $G_{t-1}=R_{t-1}$ for all $t$ and $G_m=R_m\sim\mu_\beta$. Since $\E\sum_t|X_{j_{t-1},d_{i_t}}(R_{t-1})-1|=\sum_t\E_{\mu_{j_{t-1}}}|X-1|=o(1)$ by Theorem~\ref{thm:local} and (F1), and $\E_{\mu_\beta}|f_{E_2}-1|=o(1)$ by Proposition~\ref{prop:blocks}(1), we get $\sum_t|X_t-1|\to0$ and $f_{E_2}(G_m)\to1$ in probability. If $\sum_t|x_t-1|\le\delta\le\frac12$ then $|\log\prod_tx_t|\le2\delta$; hence $Y/R_0\to1$ in probability, and $R(\dd)/R_0=\E[Y/R_0]\ge\E\min(Y/R_0,1)\to1$.
\end{proof}

In particular $R(\dd)>0$. Let $\U$ be the uniform law on factorizations of type $\dd$, and put
\[
 v=\log\frac{R(\dd)}{R_0}\ \ (\ge-o(1)),\qquad D_I=\KL\bigl(\mathcal L_\U(G_I)\,\Vert\,\mu_{s_I}\bigr),\qquad M=\max_{I\in\mathcal I}D_I .
\]
Since complementation maps $\mu_{s}$ to $\mu_{D-s}$ and $G_I$ to $G_{[r]\setminus I}$, $D_I=D_{[r]\setminus I}$.

\subsection{The upper bound}\label{ss:upper}

\begin{lemma}\label{st:XII.2}
Let $P\ll Q$ be probability laws on a finite set and $g\ge0$ with $g>0$ $P$-almost surely. Then $\E_P\log g\le\KL(P\Vert Q)+\log\E_Qg$. Consequently, if $J\in\mathcal I$ has degree $j=s_J$ and $1\le d\le\Delta$ is the degree of a small colour of $J$, then
\begin{equation}\label{eq:s6}
 \E_\U\log X_{j,d}(G_J)\le\frac{D_J}{\lambda(j)}+Cj^{-1-\omega}\le\frac{M}{\lambda(j)}+Cj^{-1-\omega}.
\end{equation}
\end{lemma}

\begin{proof}
By Jensen's inequality under $P$, $\E_P\log(g\,\dif Q/\dif P)\le\log\E_P(g\,\dif Q/\dif P)\le\log\E_Qg$, which is the first claim. Apply it with $P=\mathcal L_\U(G_J)$, $Q=\mu_j$ and $g=X_{j,d}^\lambda$ (positive under $\U$, since $G_J$ contains a $d$-factor), and use Theorem~\ref{thm:local}: $\lambda\E_\U\log X\le D_J+\log(1+C\lambda j^{-1-\omega})$. Theorem~\ref{thm:local} applies because $b\le\beta\le j\le D$ and $d\le\Delta$ (for $N$ large, $d\le j/2$, so the demand is $d$).
\end{proof}

\begin{proposition}\label{st:XII.3}
For $I\in\mathcal I$ with $E\subset I$, a mixed list $E_1\subset I$ and a block $E_2\subset[r]\setminus I$,
\begin{equation}\label{eq:s7}
 v+D_I\le\E_\U\bigl(\log f_{E_1}(G_{E_1})+\log f_{E_2}(G_{E_2})\bigr)+o(1)(1+M),
\end{equation}
uniformly in the list, $I$, $E_1$ and $E_2$.
\end{proposition}

\begin{proof}
We use the chain rule for the entropy $\Ent(\U)=\log R(\dd)$, revealing in this order: $G_I$; the colours of $I\setminus E_1$ one at a time (current unions $G_J$ with $E_1\subset J\subset I$); the list of factors of $E_1$ inside $G_{E_1}$; then, inside $G_{[r]\setminus I}=K_N\setminus G_I$, the colours of $([r]\setminus I)\setminus E_2$ one at a time (current unions $G_{J'}$, $E_2\subset J'\subset[r]\setminus I$); and the list of factors of $E_2$ inside $G_{E_2}$. The removed colours are small, since $E\subset E_1$. All the current unions belong to $\mathcal I$: $J$ contains $E_1$, hence $E$ and a block, and $[r]\setminus J\supset E_2$; symmetrically $J'\supset E_2$, and $[r]\setminus J'\supset I\supset E_1$.

First, $\Ent(G_I)=\log\Nr_{s_I}-D_I$, since $\mu_{s_I}$ is uniform. Next, a conditional entropy is at most the expected logarithm of the number of possible values. Revealing a colour of degree $d$ inside a current union $G_J$ of degree $j$ has at most $Z_d(G_J)$ possible values, and $\log Z_d=\log B(j,d)+u(d)/N+\log X_{j,d}$. Revealing the list of $E_1$ inside $G_{E_1}$ has $T_{E_1}(G_{E_1})=\Phi_{s_{E_1}}(E_1)f_{E_1}(G_{E_1})$ possible values; similarly for $E_2$. Adding up, using Lemma~\ref{lem:telescope} on each side and then its second identity, Proposition~\ref{prop:regular} ($b\le s_I\le D-b$), (F2), and Lemma~\ref{st:XII.2} with (F1) for the terms $\E_\U\log X$ (whose sum is at most $M\sum_jj^{-1-\epsilon}+C\sum_jj^{-1-\omega}=o(1)M+o(1)$), we obtain
\[
 \log R(\dd)\le\log R_0-D_I+\E_\U\bigl(\log f_{E_1}+\log f_{E_2}\bigr)+o(1)(1+M). \qedhere
\]
\end{proof}

The next proposition pays for the final lists by means of early blocks. This idea, which uses that the factors can be revealed in any order, comes from \cite{Mira}, through \cite{OF}.

\begin{proposition}\label{st:XII.4}
For a mixed list $E_1$ and a block $E_2$ disjoint from it,
\begin{equation}\label{eq:s8}
 \E_\U\bigl(\log f_{E_1}(G_{E_1})+\log f_{E_2}(G_{E_2})\bigr)\le\frac M2+o(1)(1+M).
\end{equation}
\end{proposition}

\begin{proof}
Let $E_3$ be a block disjoint from $E_1\cup E_2$ (possible since $n_{s^*}\ge3k$). Let $\mathcal L$ be the list of factors of the colours of $E_1\cup E_2$ under $\U$, $\Qlaw$ the uniform law on all lists of edge-disjoint factors of these colours in $K_N$, and $K=\KL(\mathcal L_\U(\mathcal L)\,\Vert\,\Qlaw)$. Reveal $\mathcal L$, then the colours of $[r]\setminus(E_1\cup E_2\cup E_3)$, which are small, one at a time inside $K_N\setminus G_{E_1\cup E_2}$, and finally the list of $E_3$ inside $G_{E_3}$. The current unions $G_J$ satisfy $J\supset E_3$ and $[r]\setminus J\supset E_1\cup E_2\supset E$, so $J\in\mathcal I$, and their degrees go from $D-s_{E_1}-\beta$ down to $\beta$. The entropy of $\mathcal L$ is $\log(\#\text{lists})-K$, and $\#\text{lists}=(1+o(1))B(D,s_{E_1}+\beta)\Phi_{s_{E_1}+\beta}(E_1\cup E_2)$ by Proposition~\ref{prop:smalllists} ($s_{E_1}+\beta\le N^{1/10}$). As in the proof of Proposition~\ref{st:XII.3},
\[
 v+K\le\E_\U\log f_{E_3}(G_{E_3})+o(1)(1+M).
\]
Now $E_3\in\mathcal I$ (its complement contains $E_1$, hence $E$ and a block), and by Lemma~\ref{st:XII.2} with $g=f_{E_3}^2$ and Proposition~\ref{prop:blocks}(1),
\[
 \E_\U\log f_{E_3}=\tfrac12\E_\U\log f_{E_3}^2\le\tfrac12\bigl(D_{E_3}+\log\E_{\mu_\beta}f_{E_3}^2\bigr)\le\tfrac M2+o(1).
\]
Finally, by Lemma~\ref{st:XII.2} with $P=\mathcal L_\U(\mathcal L)$, $Q=\Qlaw$ and $g=f_{E_1}f_{E_2}$ (a function of $\mathcal L$), and Proposition~\ref{prop:blocks}(2) ($s_{E_1},\beta\ge b$ and $s_{E_1}+\beta\le N^{1/100}$),
\[
 \E_\U\bigl(\log f_{E_1}+\log f_{E_2}\bigr)\le K+\log\E_\Qlaw(f_{E_1}f_{E_2})=K+o(1)\le\frac M2-v+o(1)(1+M),
\]
and $-v\le o(1)$ by Proposition~\ref{st:XII.1}.
\end{proof}

\begin{proposition}\label{prop:nolarge}
Uniformly over the admissible lists that have a set $E$ of colours as in Section~\ref{ss:choice}, \eqref{eq:s1} holds, with a term $o(1)$ that depends only on $\Delta$ and $N$.
\end{proposition}

\begin{proof}
Let $I\in\mathcal I$ attain the maximum $M$ (the family $\mathcal I$ is finite and nonempty). Since $\mathcal I$ is stable under complementation and $D_I=D_{[r]\setminus I}$, we may assume $E\subset I$. Then $I$ contains a mixed list $E_1$ (the union of $E$ and a block of $I$), and $[r]\setminus I$ contains a block $E_2$. Propositions~\ref{st:XII.3} and~\ref{st:XII.4} give $v+M\le\frac M2+o(1)(1+M)$, that is, $\frac M2(1-o(1))\le-v+o(1)\le o(1)$. Hence $M=o(1)$, then $v\le o(1)$; with Proposition~\ref{st:XII.1}, $v=o(1)$, which is~\eqref{eq:s1}. All error terms depend only on $\Delta$ and $N$, not on the list, nor on $E$, $I$, $E_1$, $E_2$, $E_3$.
\end{proof}

\begin{remark}\label{rem:entropy}
The maximum is taken over $\mathcal I$ only, because the second-moment estimate is used for blocks and mixed lists, and an arbitrary set of colours need not contain a block on each side, nor have all the intermediate colours on one side; all the current unions used above stay in $\mathcal I$. The proof also shows that for every $I\in\mathcal I$ the law of $G_I$ under $\U$ is at relative entropy $o(1)$ from $\mu_{s_I}$.
\end{remark}

\subsection{One or two colours of large degree}\label{ss:large}
We now treat the lists in which one or two colours of degree at least $b$, called \emph{large}, are kept until the end and never counted inside a graph. There are two settings:
\begin{enumerate}
\item[(L1)] one large colour, and a set $E$ of other colours with $s_E\le3N^{1/150}$, called \emph{intermediate}, every colour outside $E$ other than the large one having degree at most $\Delta$;
\item[(L2)] two large colours, every other colour having degree at most $\Delta$.
\end{enumerate}
The colours of degree at most $\Delta$ that are neither large nor intermediate are called \emph{small}. As $|u|\le\frac14$, the large colours contribute $O(1/N)$ to the term $\frac1N\sum_iu(d_i)$ of \eqref{eq:s1}.

\emph{One large colour.} Since $R(\dd)$ and $\Phi(\dd)$ do not depend on the order of the list, we may assume that colour $r$ is the large colour, so that $d_r\ge b$. Put $s=D-d_r$, the total degree of the other colours. The proof is that of Sections~\ref{ss:choice}--\ref{ss:upper}, with the large colour in the place of one of the two final lists: it is kept until the end, its factor is the graph left over, and it costs nothing, because $T_{\{r\}}=1=\Phi_{d_r}(\{r\})$. For this reason a single mixed list suffices, and Proposition~\ref{prop:blocks}(2) is not used.

\emph{Few other colours.} Let $s\le N^{1/10}$. If $r=1$, then $R(\dd)=\Phi(\dd)=1$. Otherwise a factorization of type $\dd$ is the same as a list of edge-disjoint factors of degrees $d_1,\dots,d_{r-1}$ in $K_N$, the large factor being the complement of their union. By Proposition~\ref{prop:smalllists}, which allows any degrees, and since $B(D,s)=cW(D)/(W(s)W(d_r))$,
\[
 R(\dd)=(1+o(1))\,B(D,s)\,c^{\,r-2}\frac{W(s)}{\prod_{i<r}W(d_i)}=(1+o(1))\,c^{\,r-1}\frac{W(D)}{\prod_{i\le r}W(d_i)}=(1+o(1))\,\Phi(\dd).
\]
As $r-1\le s\le N^{1/10}$, $\frac1N\sum_i|u(d_i)|\le r/(4N)=o(1)$, and \eqref{eq:s1} holds.

\emph{Many small colours.} Let $s>N^{1/10}$. Define $n_\sigma$, $s^*$, $k$ and $\beta$ as in Section~\ref{ss:choice}, using the small colours only: their total degree is $s-s_E\ge s/2$, so that $s^*n_{s^*}\ge s/(2\Delta)$ and $n_{s^*}\ge N^{1/10}/(2\Delta^2)\ge k$ for $N$ large. A \emph{block} is again a set of $k$ small colours of degree $s^*$, of total degree $\beta\in[b,b+\Delta)$, and a \emph{mixed list} is the union of $E$ and a block, of total degree in $[b,N^{1/100}]$. Let
\[
 \mathcal I_\star=\bigl\{I\subset[r]:\ r\in I\text{ and }[r]\setminus I\text{ contains }E\text{ and a block}\bigr\},
\]
a finite nonempty family. For $I\in\mathcal I_\star$ we have $s_I\ge d_r\ge b$ and $D-s_I\ge\beta\ge b$. The removal sequences used below remove small colours only, and are of two kinds: from $G_J$ down to $G_{\{r\}}$, where $r\in J$ and $J\cap E=\varnothing$; or from $G_{J'}$ down to $G_{E'}$, where $E'\subset J'$ is a mixed list. In both, the current degrees are pairwise distinct; a colour of degree $d\le\Delta$ is removed from a graph of degree $j\ge\min(d_r,\beta)+d\ge b$, so Theorem~\ref{thm:local} applies to $X_{j,d}$, and \eqref{eq:s4} holds for these degrees $j$. Instead of (F2) we use: the colours of $E$, of one block and the large colour carry $\frac1N\sum|u(d_i)|\le(s_E+k+1)/(4N)=o(1)$. As before, $R_0=\Phi(\dd)\exp\bigl(\frac1N\sum_iu(d_i)\bigr)$.

\emph{Lower bound.} Fix a mixed list $E_1$ and run the process of the proof of Proposition~\ref{st:XII.1} with $\{r\}$ in the place of $E_2$: step~(0) chooses a uniform list of edge-disjoint factors of the colours of $E_1$ in $K_N$; step~(1) removes the small colours outside $E_1$ one at a time from $G_0=K_N\setminus G_{E_1}$; the final graph $G_m$ is $d_r$-regular and is taken as the large factor. Put $Y=n_0\prod_{t=1}^mZ_{d_{i_t}}(G_{t-1})$, and $Y=0$ on failure; as before, $\E Y=R(\dd)$. Lemma~\ref{lem:telescope}, with $J=[r]\setminus E_1$ and $S=\{r\}$ and then its second identity, gives $Y/R_0=(1+o(1))\prod_tX_t$, deterministically. The current degrees satisfy $j_{t-1}\ge d_r+d_{i_t}\ge b$, and $D-j_t\ge s_{E_1}\ge b$, since the complement of $G_t$ contains $G_{E_1}$. So the coupling of the proof of Proposition~\ref{st:XII.1} applies word for word, the factor $f_{E_2}(G_m)$ being absent; only Proposition~\ref{prop:blocks}(1) for $E_1$ is used. Hence $Y/R_0\to1$ in probability, and $R(\dd)\ge(1-o(1))R_0$.

\emph{Upper bound.} Define $\U$, $v$ and $D_I$ as before, and $M_\star=\max_{I\in\mathcal I_\star}D_I$. Since $D_J=D_{[r]\setminus J}$, we have $D_J\le M_\star$ whenever $J\in\mathcal I_\star$ or $[r]\setminus J\in\mathcal I_\star$; for such $J$, of degree $j=s_J$, and a small colour of $J$ of degree $d$, the bound~\eqref{eq:s6} holds with $M_\star$ in the place of $M$, with the same proof, because $j\ge\min(d_r,\beta)\ge b$.

Let $I\in\mathcal I_\star$ and let $E_2\subset[r]\setminus I$ be a mixed list. Apply the chain rule as in the proof of Proposition~\ref{st:XII.3}, with $\{r\}$ in the place of $E_1$: reveal $G_I$; then the colours of $I$ other than $r$ one at a time, which are small since $E\subset[r]\setminus I$, the current unions being $G_J$ with $\{r\}\subset J\subset I$, which are in $\mathcal I_\star$ since $[r]\setminus J\supset E_2$; the graph left over is $G_{\{r\}}$, which is then determined; then, inside $K_N\setminus G_I$, the colours of $([r]\setminus I)\setminus E_2$ one at a time, which are small, the current unions being $G_{J'}$ with $E_2\subset J'\subset[r]\setminus I$; here $[r]\setminus J'$ contains $r$ and its complement $J'$ contains $E_2$, so that $[r]\setminus J'\in\mathcal I_\star$; and finally the list of $E_2$ inside $G_{E_2}$. The accounting is that of Proposition~\ref{st:XII.3}: Lemma~\ref{lem:telescope} with $(J,S)=(I,\{r\})$ and $([r]\setminus I,E_2)$, its second identity, Proposition~\ref{prop:regular}, the bound on the terms $u$ above, and~\eqref{eq:s6} for the terms $\E_\U\log X$. It gives
\[
 v+D_I\le\E_\U\log f_{E_2}(G_{E_2})+o(1)(1+M_\star).
\]
By Lemma~\ref{st:XII.2} with $P=\mathcal L_\U(G_{E_2})$, $Q=\mu_{s_{E_2}}$ and $g=f_{E_2}^2$, and by Proposition~\ref{prop:blocks}(1) ($b\le s_{E_2}\le N^{1/100}$),
\[
 \E_\U\log f_{E_2}(G_{E_2})\le\tfrac12\bigl(D_{E_2}+\log\E_{\mu_{s_{E_2}}}f_{E_2}^2\bigr)\le\tfrac12M_\star+o(1),
\]
because $D_{E_2}=D_{[r]\setminus E_2}$ and $[r]\setminus E_2\in\mathcal I_\star$. Taking for $I$ a set that attains $M_\star$, we get $v+M_\star\le\frac12M_\star+o(1)(1+M_\star)$. Hence $M_\star=o(1)$ and $v\le o(1)$; with the lower bound, $v=o(1)$, which is~\eqref{eq:s1}. All error terms depend only on $\Delta$ and $N$.

\emph{Two large colours.} Let $L\ne P$ be the large colours, so that $d_L,d_P\ge b$. If $r=2$, then $R(\dd)=\Nr_{d_P}=(1+o(1))B(D,d_P)=(1+o(1))\Phi(\dd)$ by Proposition~\ref{prop:regular}, and \eqref{eq:s1} holds. Let $r\ge3$. Each large colour now takes the place of a final list, and no block is needed. Let
\[
 \mathcal I_2=\{I\subset[r]:\ L\in I,\ P\notin I\},
\]
a finite nonempty family; $J\in\mathcal I_2$ if and only if $[r]\setminus J$ contains $P$ and not $L$, and for $I\in\mathcal I_2$ we have $s_I\ge d_L\ge b$ and $D-s_I\ge d_P\ge b$. The removal sequences used below remove small colours only: from $G_J$ down to $G_{\{L\}}$, where $J\in\mathcal I_2$, or from $G_{J'}$ down to $G_{\{P\}}$, where $[r]\setminus J'\in\mathcal I_2$. In both, the current degrees are pairwise distinct, and a colour of degree $d\le\Delta$ is removed from a graph of degree $j$ with $j\ge\min(d_L,d_P)+d\ge b$ and $D-j\ge\min(d_L,d_P)\ge b$; so Theorem~\ref{thm:local} applies to $X_{j,d}$ and to $X_{D-j+d,d}$, and \eqref{eq:s4} holds for these degrees.

\emph{Lower bound.} Run the process of the proof of Proposition~\ref{st:XII.1} with $\{P\}$ in the place of $E_1$ and $\{L\}$ in the place of $E_2$: step~(0) chooses a uniform $d_P$-factor $F_P$ of $K_N$, among $n_0=\Nr_{d_P}=(1+o(1))B(D,D-d_P)$ (Proposition~\ref{prop:regular}, and $B(D,a)=B(D,D-a)$); step~(1) removes the small colours one at a time from $G_0=K_N\setminus F_P$; the final graph $G_m$ is $d_L$-regular and is taken as factor~$L$. Put $Y=n_0\prod_{t=1}^mZ_{d_{i_t}}(G_{t-1})$, and $Y=0$ on failure; as before, $\E Y=R(\dd)$. Lemma~\ref{lem:telescope}, with $J=[r]\setminus\{P\}$ and $S=\{L\}$ and then its second identity, gives $Y/R_0=(1+o(1))\prod_tX_t$, deterministically, since $\Phi_{d_L}(\{L\})=\Phi_{d_P}(\{P\})=1$. Now $G_0$ has exactly the law $\mu_{D-d_P}$, so the coupling of the proof of Proposition~\ref{st:XII.1} applies word for word, with no initial error and no factor $f_{E_2}(G_m)$; Propositions~\ref{prop:smalllists} and~\ref{prop:blocks} are not used. Hence $Y/R_0\to1$ in probability, and $R(\dd)\ge(1-o(1))R_0$.

\emph{Upper bound.} Let $M_2=\max_{I\in\mathcal I_2}D_I$. As before, $D_J\le M_2$ whenever $J\in\mathcal I_2$ or $[r]\setminus J\in\mathcal I_2$, and for such $J$ and a small colour of $J$ of degree $d$, \eqref{eq:s6} holds with $M_2$ in the place of $M$, because $s_J\ge b$. Let $I\in\mathcal I_2$. Apply the chain rule, revealing: $G_I$; then the small colours of $I$ one at a time, the current unions being $G_J$ with $L\in J\subset I$, hence $J\in\mathcal I_2$; the graph left over, $G_{\{L\}}$, is then determined; then, inside $K_N\setminus G_I$, the small colours of $[r]\setminus I$ one at a time, the current unions being $G_{J'}$ with $P\in J'\subset[r]\setminus I$, hence $[r]\setminus J'\in\mathcal I_2$; the graph left over, $G_{\{P\}}$, is then determined. The accounting is that of Proposition~\ref{st:XII.3}, with Lemma~\ref{lem:telescope} for $(J,S)=(I,\{L\})$ and $([r]\setminus I,\{P\})$, its second identity, Proposition~\ref{prop:regular} ($b\le s_I\le D-b$), and~\eqref{eq:s6} for the terms $\E_\U\log X$; there is no term of a final list. It gives
\[
 v+D_I\le o(1)(1+M_2).
\]
Taking for $I$ a set that attains $M_2$, we get $M_2(1-o(1))\le-v+o(1)\le o(1)$. Hence $M_2=o(1)$ and $v\le o(1)$; with the lower bound, $v=o(1)$. All error terms depend only on $\Delta$ and $N$.

\subsection{Proof of Theorem~\ref{thm:main}}\label{ss:assembly}
Let $\dd$ be an admissible list and $X$ the set of its colours of degree larger than $\Delta$.

\emph{Condition (i): $|X|\le2$.} If every colour of $X$ has degree at least $b$, then: for $X=\varnothing$, Proposition~\ref{prop:nolarge} applies with $E=\varnothing$; for $|X|=1$, the list is in setting (L1) with $E=\varnothing$; for $|X|=2$, it is in setting (L2). Otherwise some $i_0\in X$ has $d_{i_0}<b$, and the list satisfies condition (ii) with $L=X\setminus\{i_0\}$, since the colours of $X$ outside $L$ have total degree $d_{i_0}<b\le2N^{1/150}$.

\emph{Condition (ii).} Let $L$ be a set of at most one colour such that the colours of $X\setminus L$ have total degree at most $2N^{1/150}$. If $L=\{\ell\}$ with $\ell\in X$ and $d_\ell\ge b$, the list is in setting (L1), with $\ell$ as the large colour and $E=X\setminus\{\ell\}$, $s_E\le2N^{1/150}$. Otherwise every colour of $X\cap L$ has degree less than $b$, and $E=X$ satisfies $s_E\le2N^{1/150}+b\le3N^{1/150}$, so Proposition~\ref{prop:nolarge} applies.

In each case \eqref{eq:s1} holds with a term $o(1)$ that depends only on $\Delta$ and $N$. There are finitely many cases, so \eqref{eq:s1} holds uniformly over the lists of Theorem~\ref{thm:main}. \qed

\begin{remark}\label{rem:open}
Theorem~\ref{thm:main} leaves out the lists with at least three degrees larger than $\Delta$ in which these degrees, the largest one excepted, add up to more than $2N^{1/150}$. Let $E$ be the set of colours of degree in $(\Delta,b)$. In such a list, either ($\alpha$) exactly two colours have degree at least $b$ and $E\ne\varnothing$, or ($\beta$) at most one colour has degree at least $b$ and $s_E>2N^{1/150}$, or ($\gamma$) at least three colours have degree at least $b$. ($\alpha$) With two large colours $P$, $Q$, the upper bound has to place three groups, $P$, $Q$ and $E$, while the chain of revelations has two sides, each ending with one group kept until the end. The side that receives two groups ends either with the list $\{P\}\cup E\cup(\text{block})$, whose total degree may exceed $N^{1/100}$, so that Proposition~\ref{prop:blocks} does not apply, or with the removal of the colours of $E$ one at a time from a random regular graph, which needs Theorem~\ref{thm:local} for demands larger than $\Delta$ (see Section~\ref{ss:open}). ($\beta$) The set $E$ can neither be put in a final list, whose total degree must be at most $N^{1/100}$ for Proposition~\ref{prop:blocks}, nor be removed one colour at a time, since Theorem~\ref{thm:local} is used only for demands $a\le\Delta$. The bound $N^{1/100}$ comes from the probability that the multigraph of Section~\ref{sec:blocks} is simple, which is $\e^{-A_0}$ with $A_0$ of order $s^2$; raising it would only move the threshold. ($\gamma$) Several factors of large degree that are not kept until the end require another tool, an estimate of the number of $d$-factors of a random regular graph when $d$ is large.
\end{remark}

\section{Lists of factors of small total degree, and regular graphs}\label{sec:small}

This section proves Propositions~\ref{prop:smalllists} and~\ref{prop:regular}. The tool is an estimate for the probability that a union of independent uniform perfect matchings, each taken inside a prescribed set of half-edges (a \emph{cell}), is a simple graph (Proposition~\ref{st:V.3}). It is proved by switchings and uses no earlier result. Applied to one cell, and then to one cell per factor, it counts the $s$-regular graphs and the lists of factors of total degree $s$ for $s\le N^{1/10}$ (Corollary~\ref{st:V.4}); it is also the main input of Section~\ref{sec:blocks}. For $b\le s\le D-b$ the number of $s$-regular graphs is deduced from Theorem~\ref{thm:local} with $a=2$ by double counting (Proposition~\ref{st:VI.1}).

For an even integer $M\ge0$, $(M-1)!!=(M-1)(M-3)\cdots1$ is the number of perfect matchings of a set of $M$ elements, with $(-1)!!=1$; for odd $M$ we put $(M-1)!!=0$. We write $(x)_2=x(x-1)$. By Lemma~\ref{lem:cl-dfact},
\begin{equation}\label{eq:sm-dfact}
 (M-1)!!=\sqrt2\,\Bigl(\frac M\e\Bigr)^{M/2}\bigl(1+O(1/M)\bigr)\qquad(M\ge2\text{ even}).
\end{equation}

\subsection{Matchings in cells}\label{ss:sm-cells}

\emph{Setting.} Let $1\le s\le N^{1/10}$. Let $\Gamma$ be a finite set of \emph{cells} and let $n_{v\gamma}\ge0$ ($v\in[N]$, $\gamma\in\Gamma$) be integers such that
\[
 \sum_{\gamma\in\Gamma}n_{v\gamma}=s\quad(v\in[N]),\qquad M_\gamma:=\sum_{v\in[N]}n_{v\gamma}\ \text{is even},\qquad M_\gamma\ge M_*\ \text{whenever }M_\gamma>0,
\]
where $M_*\ge N/(2s)$. The vertex $v$ carries $n_{v\gamma}$ distinguishable \emph{half-edges} in the cell $\gamma$. In each cell we choose a uniformly random perfect matching of its $M_\gamma$ half-edges, independently for different cells, and each matched pair $\{h,h'\}$ gives an edge between the vertices of $h$ and $h'$. The result is a multigraph on $[N]$ which may have loops and multiple edges. All families of matchings have the same probability; $\PP$ refers to this random choice. We write $X(h)$ for the vertex of a half-edge $h$; for a pair $p$ of half-edges, $p$ also denotes the event that the two half-edges of $p$ are matched with each other. In this subsection $C$ denotes an absolute constant, not necessarily the same at each occurrence, and $N\ge N_0$ for an absolute $N_0$. Since $M_*\ge N/(2s)\ge N^{9/10}/2$ and $28s^2\le28N^{1/5}$, we may assume $M_*\ge28s^2$.

\emph{Bad events.} A \emph{precise loop} is a set $\{h,h'\}$ of two distinct half-edges of the same vertex in the same cell; its event is that $h$ and $h'$ are matched. A \emph{precise double edge} consists of two distinct vertices $X,Y$ and an unordered pair of disjoint pairs $\{h_1,h'_1\}$, $\{h_2,h'_2\}$ of half-edges, with $h_1,h_2$ at $X$, $h'_1,h'_2$ at $Y$, and $h_t,h'_t$ in a common cell ($t=1,2$); its event is that both pairs are matched. The multigraph is simple if and only if none of these events occurs. We list the precise loops first and then the precise double edges, each in an arbitrary order, and denote the corresponding events by $\mathcal B_1,\mathcal B_2,\dots$. Let $E_0$ be the sure event and $E_i=E_{i-1}\cap\mathcal B_i^c$. An event is \emph{admissible} if it is one of the $E_i$. As long as $\mathcal B_i$ is a precise loop (the \emph{loop phase}), $E_i$ forbids only precise loops; afterwards (the \emph{double phase}), $E_i$ forbids all precise loops and some precise double edges.

\begin{lemma}\label{st:V.1}
Let $E$ be admissible and let $p_1,\dots,p_\ell$, $\ell\le3$, be pairwise disjoint pairs of half-edges, $p_t$ consisting of two half-edges of the cell $\gamma_t$. Then
\[
 \PP(p_1\cap\dots\cap p_\ell\cap E)\le\prod_{t=1}^\ell\frac1{M_{\gamma_t}-14s^2}\;\PP(E).
\]
\end{lemma}

\begin{proof}
By induction on $\ell$ it suffices to show that $(M_\gamma-14s^2)\,\PP(p_1\cap\dots\cap p_\ell\cap E)\le\PP(p_1\cap\dots\cap p_{\ell-1}\cap E)$ for $\gamma=\gamma_\ell$. As all families of matchings are equally likely, we may compare numbers of families. Write $p_\ell=\{x,y\}$, $X=X(x)$, $Y=X(y)$. Take a family in $p_1\cap\dots\cap p_\ell\cap E$, and let $\mathcal N(Z)$ be the set of neighbours of a vertex $Z$ in its multigraph. Choose an oriented matched pair $(u,v)$ of the cell $\gamma$ such that $u,v$ belong to none of the $p_t$, and such that $U=X(u)$ and $V=X(v)$ lie outside $\{X,Y\}\cup\mathcal N(X)\cup\mathcal N(Y)$. Since the $p_t$ are matched, the matched pairs meeting them are the $p_t$ themselves, which excludes $2\ell$ oriented pairs. The set $\{X,Y\}\cup\mathcal N(X)\cup\mathcal N(Y)$ has at most $2+2s$ vertices, carrying at most $(2+2s)s$ half-edges, which excludes at most $2(2+2s)s$ oriented pairs. As $2\ell+2(2+2s)s\le14s^2$, at least $M_\gamma-14s^2$ of the $M_\gamma$ oriented matched pairs of $\gamma$ are allowed. Replace the pairs $xy$, $uv$ by $xu$, $yv$; all four half-edges lie in $\gamma$, so this is again a family of perfect matchings.

The new family contains $p_1,\dots,p_{\ell-1}$ and not $p_\ell$; we check that it lies in $E$. Its only new pairs are $xu$ and $yv$, and neither is a loop, as $U\ne X$ and $V\ne Y$. In the loop phase $E$ forbids only loops, so the new family is in $E$. In the double phase we may assume $X\ne Y$: otherwise $\{x,y\}$ is a precise loop, which $E$ forbids, and the left side of the inequality vanishes. A double edge of the new family containing $xu$ would need a second pair between $X$ and $U$: it cannot be an old pair, as $U\notin\mathcal N(X)$, and it cannot be $yv$, which would force $Y=X$ or $U=Y$. The same holds for $yv$. Hence every double edge of the new family consists of old pairs, which were present in the old family; so it is not forbidden by $E$. Conversely, in the new family $u$ and $v$ are the partners of $x$ and $y$; so the new family determines the old one and $(u,v)$. This proves the inequality.
\end{proof}

\begin{lemma}\label{st:V.2}
Let $i\ge1$, $E=E_{i-1}$, and let $\mathcal B_i$ consist of $\ell\in\{1,2\}$ pairs, lying in the cells $\gamma_1$ (and $\gamma_2$). Then
\[
 \PP(\mathcal B_i\cap E)\ge\Bigl(1-\frac{Cs^2}{M_*}\Bigr)\prod_{t=1}^\ell\frac1{M_{\gamma_t}}\;\PP(E).
\]
\end{lemma}

\begin{proof}
In both cases we define, on a subset of $E\cap\mathcal B_i^c$ called \emph{success}, a switching that produces a family in $\mathcal B_i\cap E$, such that the produced family together with $\ell$ oriented matched pairs, one in each cell $\gamma_t$, determines the original family. This gives $\PP(E\cap\mathcal B_i^c\cap\text{success})\le\prod_tM_{\gamma_t}\,\PP(\mathcal B_i\cap E)$. We then show $\PP(E\cap\text{failure})\le Cs^2M_*^{-1}\PP(E)$. Since $\PP(\mathcal B_i\cap E)\le 2M_*^{-1}\PP(E)$ by Lemma~\ref{st:V.1}, we get
\[
 \PP(E)=\PP(\mathcal B_i\cap E)+\PP(E\cap\mathcal B_i^c\cap\text{success})+\PP(E\cap\text{failure})\le\frac2{M_*}\PP(E)+\prod_tM_{\gamma_t}\,\PP(\mathcal B_i\cap E)+\frac{Cs^2}{M_*}\PP(E),
\]
which is the claim. Below, Lemma~\ref{st:V.1} is applied to $E$, with at most three pairs; failure probabilities are bounded through $\PP(\,\cdot\,\cap E\cap\mathcal B_i^c)\le\PP(\,\cdot\,\cap E)$, and $M_\gamma-14s^2\ge M_\gamma/2$.

\emph{Case $\ell=1$}: $\mathcal B_i$ is a precise loop $\{x,y\}$ at $X$, in the cell $\gamma$, and we are in the loop phase. For a family in $E\cap\mathcal B_i^c$, let $\tilde x,\tilde y$ be the partners of $x,y$ (so $\tilde x\ne y$). Replace $x\tilde x$, $y\tilde y$ by $xy$, $\tilde x\tilde y$. \emph{Failure} means that $\tilde x\tilde y$ is a loop. Otherwise the new family lies in $\mathcal B_i\cap E$: its new pairs are $xy$, whose event is $\mathcal B_i$ and is not forbidden by $E_{i-1}$, and $\tilde x\tilde y$, which is not a loop, while $E$ forbids only loops. The new family and the oriented pair $(\tilde x,\tilde y)$ of $\gamma$ determine the old family. Failure means that $\tilde x,\tilde y$ are two half-edges $h\ne h'$ of a common vertex $W$ in $\gamma$, different from $x,y$; by Lemma~\ref{st:V.1},
\[
 \PP(E\cap\text{failure})\le\sum_W\sum_{h\ne h'}\PP(xh\cap yh'\cap E)\le\sum_W\frac{4n_{W\gamma}^2}{M_\gamma^2}\PP(E)\le\frac{4s}{M_\gamma}\PP(E),
\]
since $\sum_Wn_{W\gamma}^2\le s\sum_Wn_{W\gamma}=sM_\gamma$.

\emph{Case $\ell=2$}: $\mathcal B_i$ is a precise double edge $x_1y_1$, $x_2y_2$ between $X\ne Y$ ($x_t$ at $X$, $y_t$ at $Y$), in the cells $\gamma_1,\gamma_2$, and we are in the double phase, so $E$ forbids all loops. For a family in $E\cap\mathcal B_i^c$ let $\tilde x_t,\tilde y_t$ be the partners of $x_t,y_t$, and write $\tilde X_t=X(\tilde x_t)$, $\tilde Y_t=X(\tilde y_t)$. Replace the four pairs $x_t\tilde x_t$, $y_t\tilde y_t$ ($t=1,2$) by $x_1y_1$, $x_2y_2$, $\tilde x_1\tilde y_1$, $\tilde x_2\tilde y_2$. \emph{Failure} is the union of the following cases:
\begin{enumerate}
\item[(a)] the eight half-edges $x_t,y_t,\tilde x_t,\tilde y_t$ are not distinct, that is, one of the pairs $x_1y_1$, $x_2y_2$, $x_1y_2$, $x_2y_1$ is matched ($x_1x_2$ and $y_1y_2$ are loops, which $E$ forbids);
\item[(b)] $\tilde x_t\tilde y_t$ is a loop for some $t$;
\item[(c)] $\tilde x_t\tilde y_t$ is parallel to an old pair other than the four removed ones, for some $t$;
\item[(d)] $\tilde x_1\tilde y_1$ and $\tilde x_2\tilde y_2$ are parallel;
\item[(e)] $\tilde X_t=Y$ or $\tilde Y_t=X$, for some $t$ (note that $\tilde X_t\ne X$ and $\tilde Y_t\ne Y$, since $E$ forbids the loops $x_t\tilde x_t$, $y_t\tilde y_t$);
\item[(f)] an old pair disjoint from $\{x_1,x_2,y_1,y_2\}$ joins $X$ and $Y$.
\end{enumerate}
Outside failure the new family lies in $\mathcal B_i\cap E$. It has no loop: $X\ne Y$, and (b). Outside (a), the old pairs still present are disjoint from $\{x_1,x_2,y_1,y_2\}$. So a double edge containing $x_1y_1$ (or $x_2y_2$) has as second pair either the other of these two pairs, which gives $\mathcal B_i$ itself, or an old pair joining $X$ and $Y$, excluded by (f), or some $\tilde x_t\tilde y_t$, excluded by (e). A double edge containing $\tilde x_t\tilde y_t$ and neither $x_1y_1$ nor $x_2y_2$ is excluded by (c) and (d). Hence every double edge of the new family other than $\mathcal B_i$ consists of old pairs and is not forbidden by $E$, while $\mathcal B_i$ is not forbidden by $E_{i-1}$. The new family and the oriented pairs $(\tilde x_1,\tilde y_1)$ in $\gamma_1$ and $(\tilde x_2,\tilde y_2)$ in $\gamma_2$ determine the old family.

Failure probabilities, each to be multiplied by $\PP(E)$: (a) at most $4\cdot2/M_*$, by Lemma~\ref{st:V.1} with one pair. (b) At most $8s/M_*$, as in the case $\ell=1$. (c) Sum over $\tilde x_1,\tilde y_1$ in $\gamma_1$ (at most $M_{\gamma_1}^2$ choices) and over a pair $hh'$ with $h$ at $\tilde X_1$, $h'$ at $\tilde Y_1$ (at most $s^2$ choices), disjoint from the removed pairs; Lemma~\ref{st:V.1} with three pairs gives $M_{\gamma_1}^2s^2\cdot8/(M_{\gamma_1}^2M_*)$; similarly for $t=2$. (d) Sum over $\tilde x_1,\tilde y_1$ and over $\tilde x_2$ among the at most $2s$ half-edges of $\tilde X_1$ and $\tilde Y_1$: at most $M_{\gamma_1}^2\cdot2s\cdot8/(M_{\gamma_1}^2M_{\gamma_2})\le16s/M_*$. (e) $\tilde X_1=Y$ means that $x_1$ is matched with one of the at most $s$ half-edges of $Y$ in $\gamma_1$: at most $2s/M_*$; the three other cases are the same. (f) At most $s^2\cdot2/M_*$. The total is at most $Cs^2/M_*$.
\end{proof}

\begin{proposition}\label{st:V.3}
In the setting above,
\begin{equation}\label{eq:s11}
 \PP(\text{simple})=\exp\Bigl(-\sum_\gamma\frac{\sum_v(n_{v\gamma})_2}{2M_\gamma}-\frac14\sum_{\gamma,\gamma'}\frac{\bigl(\sum_vn_{v\gamma}(n_{v\gamma'}-\ind_{\gamma=\gamma'})\bigr)^2}{M_\gamma M_{\gamma'}}+O\Bigl(\frac{s^9}N\Bigr)\Bigr),
\end{equation}
where the sums run over the nonempty cells and the constant in $O(\cdot)$ is absolute. Since $s\le N^{1/10}$, the error term is $O(N^{-1/10})$.
\end{proposition}

\begin{proof}
Let $S_1$ and $S_2$ be the two sums in \eqref{eq:s11}, with their signs removed. By Lemmas~\ref{st:V.1} and~\ref{st:V.2}, if $\PP(E_{i-1})>0$, then
\[
 q_i:=\PP(\mathcal B_i\mid E_{i-1})=\Bigl(1+O\Bigl(\frac{s^2}{M_*}\Bigr)\Bigr)\prod_{t}\frac1{M_{\gamma_t}},
\]
the product being over the cells of the pairs of $\mathcal B_i$. In particular $q_i\le2/M_*<1$, so $\PP(E_i)=(1-q_i)\PP(E_{i-1})>0$ by induction, and $\PP(\text{simple})=\prod_i(1-q_i)$.

The precise loops contribute $\sum_\gamma\sum_v\binom{n_{v\gamma}}2M_\gamma^{-1}=S_1$ to $\sum_i\prod_tM_{\gamma_t}^{-1}$, and
\[
 S_1\le\frac1{2M_*}\sum_v\Bigl(\sum_\gamma n_{v\gamma}\Bigr)^2=\frac{Ns^2}{2M_*}\le s^3.
\]
For the precise double edges, consider the ordered data consisting of two vertices $X\ne Y$ and two ordered pairs $(h_1,h'_1)$, $(h_2,h'_2)$ of half-edges, with $h_1\ne h_2$ at $X$, $h'_1\ne h'_2$ at $Y$, and $h_t,h'_t$ in a common cell. Each precise double edge corresponds to exactly four such data (exchange $X$ and $Y$, exchange the two pairs). With $\gamma,\gamma'$ the cells of the two pairs, there are $n_{X\gamma}(n_{X\gamma'}-\ind_{\gamma=\gamma'})\,n_{Y\gamma}(n_{Y\gamma'}-\ind_{\gamma=\gamma'})$ data for given $\gamma,\gamma',X,Y$. Hence the double edges contribute
\[
 \frac14\sum_{\gamma,\gamma'}\sum_{X\ne Y}\frac{n_{X\gamma}(n_{X\gamma'}-\ind_{\gamma=\gamma'})\,n_{Y\gamma}(n_{Y\gamma'}-\ind_{\gamma=\gamma'})}{M_\gamma M_{\gamma'}}=S_2+O\Bigl(\frac{s^6}N\Bigr),
\]
because restoring the diagonal $X=Y$ costs at most $\frac14\sum_v\bigl(\sum_\gamma n_{v\gamma}^2\bigr)^2/M_*^2\le Ns^4/M_*^2\le4s^6/N$. Moreover $S_2\le\frac14\bigl(\sum_{\gamma,\gamma'}\sum_vn_{v\gamma}n_{v\gamma'}\bigr)^2/M_*^2=(Ns^2)^2/(4M_*^2)\le s^6$. Therefore, using $-\log(1-q)=q+O(q^2)$ for $q\le\frac12$ and $\sum_iq_i^2\le(2/M_*)\sum_iq_i$,
\[
 -\log\PP(\text{simple})=\sum_iq_i+O\Bigl(\sum_iq_i^2\Bigr)=(S_1+S_2)\Bigl(1+O\Bigl(\frac{s^2}{M_*}\Bigr)\Bigr)+O\Bigl(\frac{s^6}N\Bigr).
\]
Finally $(S_1+S_2)s^2/M_*\le2s^6\cdot s^2\cdot2s/N=4s^9/N$.
\end{proof}

\subsection{Regular graphs and lists of factors of small total degree}\label{ss:sm-small}

\begin{corollary}\label{st:V.4}
Uniformly for $1\le s\le N^{1/10}$ with $Ns$ even, and for lists $(a_1,\dots,a_m)$ of positive integers with $a_1+\dots+a_m=s$ and every $Na_i$ even,
\begin{equation}\label{eq:s12}
 \Nr_s=(1+o(1))\frac{(Ns-1)!!}{(s!)^N}\,\e^{-(s^2-1)/4},\qquad\sum_HT(H)=(1+o(1))\frac{\prod_i(Na_i-1)!!}{(\prod_ia_i!)^N}\,\e^{-(s^2-m)/4},
\end{equation}
where $H$ runs over the $s$-regular graphs on $[N]$ and $T(H)$ is the number of ordered partitions of $E(H)$ into spanning subgraphs $H_1,\dots,H_m$ with $H_i$ $a_i$-regular. Moreover
\begin{equation}\label{eq:sm-12b}
 \Nr_s=(1+o(1))\,B(D,s),\qquad\sum_HT(H)=(1+o(1))\,\Nr_s\,T_0,\qquad T_0=c^{\,m-1}\frac{W(s)}{\prod_{i=1}^mW(a_i)}.
\end{equation}
\end{corollary}

\begin{proof}
\emph{Regular graphs.} Take one cell containing $s$ half-edges of each vertex: $n_v=s$, $M=Ns\ge N/(2s)$. Each simple $s$-regular graph arises from exactly $(s!)^N$ perfect matchings (one bijection, at each vertex, between its half-edges and its edges), so $\Nr_s(s!)^N=(Ns-1)!!\,\PP(\text{simple})$. In \eqref{eq:s11} the first sum is $N(s)_2/(2Ns)=\frac{s-1}2$ and the second is $\frac14(Ns(s-1))^2/(Ns)^2=\frac{(s-1)^2}4$; their sum is $\frac{s^2-1}4$, and the error term is $O(s^9/N)=o(1)$.

\emph{Lists.} Take $m$ cells, the vertex $v$ having $a_i$ half-edges in the cell $i$; so $M_i=Na_i\ge N/(2s)$. A family of matchings whose union is simple is the same as a list $(H_1,\dots,H_m)$ of pairwise edge-disjoint spanning subgraphs with $H_i$ $a_i$-regular ($H_i$ being given by the matching of the cell $i$), and each such list arises from exactly $(\prod_ia_i!)^N$ families. The number of these lists is $\sum_HT(H)$, grouping them by their union $H$. So $\sum_HT(H)\,(\prod_ia_i!)^N=\prod_i(Na_i-1)!!\,\PP(\text{simple})$. In \eqref{eq:s11} the first sum is $\sum_i\frac{a_i-1}2=\frac{s-m}2$, and the second is
\[
 \frac14\sum_{i,l}\frac{(Na_i(a_l-\ind_{i=l}))^2}{N^2a_ia_l}=\frac14\Bigl(\sum_{i\ne l}a_ia_l+\sum_i(a_i-1)^2\Bigr)=\frac{s^2-2s+m}4;
\]
the total is $\frac{s^2-m}4$. This proves \eqref{eq:s12}.

\emph{The quotient.} By \eqref{eq:sm-dfact}, since $\sum_iNa_i=Ns$ and $m\le s$,
\[
 \frac{\prod_i(Na_i-1)!!}{(Ns-1)!!}=2^{(m-1)/2}\,\frac{\prod_i(Na_i/\e)^{Na_i/2}}{(Ns/\e)^{Ns/2}}\bigl(1+O(s/N)\bigr)=2^{(m-1)/2}\,\frac{\prod_ia_i^{Na_i/2}}{s^{Ns/2}}\bigl(1+O(s/N)\bigr).
\]
Dividing the two formulas of \eqref{eq:s12} therefore gives
\[
 \frac{\sum_HT(H)}{\Nr_s}=(1+o(1))\bigl(\sqrt2\,\e^{1/4}\bigr)^{m-1}\Bigl(\frac{s!}{s^{s/2}}\Bigr)^N\prod_i\Bigl(\frac{a_i^{a_i/2}}{a_i!}\Bigr)^N=(1+o(1))\,T_0 .
\]

\emph{Comparison with $B(D,s)$.} By \eqref{eq:Bja}, $B(D,s)=c\binom Ds^N[(s/D)^s(1-s/D)^{D-s}]^{N/2}$, so
\[
 \log B(D,s)=\log c+N\log(D)_s-N\log s!+\frac N2\Bigl[s\log\frac sD+(D-s)\log\Bigl(1-\frac sD\Bigr)\Bigr],
\]
with $(D)_s=D(D-1)\cdots(D-s+1)$. Insert $\log(D)_s=s\log D-\frac{s(s-1)}{2D}+O(\frac{s^3}{D^2})$, $(D-s)\log(1-\frac sD)=-s+\frac{s^2}{2D}+O(\frac{s^3}{D^2})$, $\log D=\log N-\frac1N+O(N^{-2})$ and $N/D=1+O(1/N)$:
\[
 \log B(D,s)=\log c+\frac{Ns}2\log N-\frac s2-\frac{s(s-1)}2-N\log s!+\frac{Ns}2\log s-\frac{Ns}2+\frac{s^2}4+O\Bigl(\frac{s^3}N\Bigr).
\]
By \eqref{eq:sm-dfact}, the logarithm of the first right side of \eqref{eq:s12} is
\[
 \frac12\log2+\frac{Ns}2\log N+\frac{Ns}2\log s-\frac{Ns}2-\frac{s^2-1}4-N\log s!+O\Bigl(\frac1N\Bigr).
\]
As $\log c=\frac12\log2+\frac14$, the difference of the two expressions is $\frac14-\frac s2-\frac{s(s-1)}2+\frac{s^2}4+\frac{s^2-1}4+O(\frac{s^3}N)=O(\frac{s^3}N)=o(1)$.
\end{proof}

\subsection{Regular graphs of larger degree}\label{ss:sm-large}

\begin{proposition}\label{st:VI.1}
Uniformly for $b\le s\le D-b$ with $Ns$ even, $\Nr_s=(1+o(1))\,B(D,s)$.
\end{proposition}

\begin{proof}
\emph{Double counting.} Let $1\le a\le j\le D$ with $Nj$ and $Na$ even. The pairs $(G,F)$, where $G$ is $j$-regular and $F$ is an $a$-factor of $G$, are in bijection with the pairs $(G',F)$, where $G'=G\setminus F$ is $(j-a)$-regular and $F$ is an $a$-factor of the complement $K_N\setminus G'$ (the inverse map is $(G',F)\mapsto(G'\cup F,F)$). The complement of a $(j-a)$-regular graph is $(D-j+a)$-regular, and complementation maps $\mu_{j-a}$ to $\mu_{D-j+a}$. Counting the pairs in both ways,
\[
 \Nr_j\,\E_{\mu_j}Z_a=\Nr_{j-a}\,\E_{\mu_{D-j+a}}Z_a .
\]
Since $Z_a=B(\cdot,a)\,\e^{u(a)/N}X_{\cdot,a}$, whenever $\E_{\mu_j}X_{j,a}>0$ this gives
\begin{equation}\label{eq:sm-ratio}
 \frac{\Nr_j}{\Nr_{j-a}}=\frac{B(D-j+a,a)}{B(j,a)}\cdot\frac{\E_{\mu_{D-j+a}}X_{D-j+a,a}}{\E_{\mu_j}X_{j,a}} .
\end{equation}

\emph{Steps of two.} Take $a=2$; then $Na$ is even. The degrees $j$ used below have the parity of $s$, so $Nj$ is even, and so is $N(D-j+2)$, because $ND$ is even. Theorem~\ref{thm:local}, applied with $\Delta=2$ (the statement to be proved does not involve $\Delta$), gives $|\E_{\mu_j}X_{j,2}-1|\le\E_{\mu_j}|X_{j,2}-1|\le Cj^{-1-\omega}\le\frac12$ for $b\le j\le D$ with $Nj$ even and $N\ge N_0$, with an absolute $C$.

\emph{Telescoping.} Let $s_0\in\{b+2,b+3\}$ have the parity of $s$; then $Ns_0$ is even and $s_0\le4b$. If $s\le4b$, Corollary~\ref{st:V.4} gives the claim; otherwise $s>s_0$, and we apply \eqref{eq:sm-ratio} with $a=2$ for $j=s_0+2,s_0+4,\dots,s$. These $j$ satisfy $j\ge b$ and $D-j+2\ge b$ (as $s\le D-b$), so the bounds of the previous step apply at the degrees $j$ and $D-j+2$. As $B(j,2)=cW(j)/(W(2)W(j-2))$,
\[
 \prod_j\frac{B(D-j+2,2)}{B(j,2)}=\prod_j\frac{W(D-j+2)\,W(j-2)}{W(D-j)\,W(j)}=\frac{W(D-s_0)\,W(s_0)}{W(D-s)\,W(s)} .
\]
The degrees $j$ are distinct, and so are the degrees $D-j+2$; hence the product of the quotients of expectations is $\exp\bigl(O(\sum_{i\ge b}i^{-1-\omega})\bigr)=1+O(b^{-\omega})$. By Corollary~\ref{st:V.4}, $\Nr_{s_0}=(1+o(1))B(D,s_0)=(1+o(1))cW(D)/(W(s_0)W(D-s_0))$. Multiplying,
\[
 \Nr_s=\Nr_{s_0}\prod_j\frac{\Nr_j}{\Nr_{j-2}}=(1+o(1))\,\frac{c\,W(D)}{W(s)\,W(D-s)}=(1+o(1))\,B(D,s).\qedhere
\]
\end{proof}

There is no circularity: the proof of Theorem~\ref{thm:local} in Sections~\ref{sec:local-setup}--\ref{sec:local-proof} concerns the law $\mu_j$ and the numbers $Z_a(G)$ for a fixed host graph $G$, and does not use the numbers $\Nr_s$.

\subsection{Proofs of Propositions~\ref{prop:smalllists} and~\ref{prop:regular}}\label{ss:sm-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:smalllists}]
The number of lists of edge-disjoint spanning subgraphs of $K_N$ of degrees $a_1,\dots,a_m$ is $\sum_HT(H)$. Since every $Na_i$ is even, so is $Ns$, and \eqref{eq:sm-12b} gives $\sum_HT(H)=(1+o(1))\Nr_sT_0=(1+o(1))B(D,s)\,c^{m-1}W(s)/\prod_iW(a_i)$, uniformly.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:regular}]
For $1\le s\le4b$ this is Corollary~\ref{st:V.4}, and for $b\le s\le D-b$ it is Proposition~\ref{st:VI.1}. Let $D-4b\le s\le D-1$. Complementation is a bijection between the $s$-regular and the $(D-s)$-regular graphs on $[N]$, so $\Nr_s=\Nr_{D-s}$; moreover $B(D,s)=cW(D)/(W(s)W(D-s))=B(D,D-s)$, $1\le D-s\le4b$, and $N(D-s)$ is even because $ND$ and $Ns$ are. Corollary~\ref{st:V.4} at $D-s$ gives the claim. For $N$ large the three ranges cover $1\le s\le D-1$, and each estimate is uniform.
\end{proof}

\section{Lists of small total degree: the second moment}\label{sec:blocks}

This section proves Proposition~\ref{prop:blocks}. Throughout, $\mathbf a=(a_1,\dots,a_m)$ is a list of positive integers with every $Na_i$ even, of total $s=a_1+\dots+a_m$; no bound is assumed on $m$ or on the individual $a_i$, only on $s$. For an $s$-regular graph $H$ on $[N]$, $T(H)$ is the number of ordered partitions of $E(H)$ into spanning subgraphs $H_1,\dots,H_m$ with $H_i$ $a_i$-regular, $T_0=c^{\,m-1}W(s)/\prod_iW(a_i)$ and $f=T/T_0$; for a set $S$ of colours of an admissible list, with the list of their degrees, this is the function $f_S$ of Section~\ref{sec:reduction}. By Corollary~\ref{st:V.4}, $\E_{\mu_s}f=\sum_HT(H)/(\Nr_sT_0)=1+o(1)$ uniformly for $s\le N^{1/10}$. The point is the second moment.

The sum $\sum_HT(H)^2$ counts pairs of ordered partitions of one graph. Such a pair can be described at each vertex by a permutation, and, if the graph is not required to be simple, these data are counted by a Gaussian integral (Proposition~\ref{st:XI.1}). The integral is evaluated by Laplace's method (Proposition~\ref{st:XI.4}); far from the maximum the integrand is controlled by an inequality of Hadamard type for the permanent (Lemma~\ref{st:XI.2}). Under the weights of the integral the permutations have a concentrated profile (Proposition~\ref{st:XI.5}), and the probability that the graph is simple is then given by Proposition~\ref{st:V.3}. When all the $a_i$ are equal, this is the computation of the first version of this paper, for blocks of factors of one degree; the general case is the same computation, because the map $Y$ below is still a linear isometry onto the matrices that are constant by blocks. The case $a_1=\dots=a_m=1$ is treated in \OF{Section~4}.

In this section $\delta=N^{-2/5}$, $\|\cdot\|$ is the Frobenius norm of a matrix, $\langle\cdot,\cdot\rangle$ the corresponding inner product, $J_n$ the all-ones $n\times n$ matrix, and $\Sigma U$ the sum of the entries of a matrix $U$. The letter $C$ denotes absolute constants and $N\ge N_0$ with $N_0$ absolute; all estimates are uniform over the lists in the stated ranges of $s$, which are all contained in $s\le N^{1/100}$. We use repeatedly that $m\le s$, so that $m^2\le s^2\le N^{1/50}$.

\subsection{Pairs of partitions and a Gaussian integral}\label{ss:bl-gauss}

Fix a list with $s\ge3$. The \emph{places} of a vertex are the elements of $[s]$, split into $m$ classes, the class $i$ having $a_i$ elements; $\mathrm{cl}(p)\in[m]$ denotes the class of the place $p$. For $x\in\R^{m\times m}$ let $Y(x)\in\R^{s\times s}$ be given by
\[
 Y(x)_{pq}=\frac{x_{\mathrm{cl}(p)\mathrm{cl}(q)}}{\sqrt{a_{\mathrm{cl}(p)}a_{\mathrm{cl}(q)}}}.
\]
Since $\|Y(x)\|^2=\sum_{i,l}a_ia_l\,x_{il}^2/(a_ia_l)=\|x\|^2$, the map $x\mapsto Y(x)$ is a linear isometry from $\R^{m\times m}$ onto the space $V\subset\R^{s\times s}$ of matrices constant on each set $\{(p,q):\mathrm{cl}(p)=i,\ \mathrm{cl}(q)=l\}$. Let $x_0\in\R^{m\times m}$ be given by $(x_0)_{il}=\sqrt{a_ia_l}$; then $Y(x_0)=J_s$, $\|x_0\|=s$, and every entry of $x_0$ is at least $1$. Let $X$ be an $m\times m$ matrix of independent standard Gaussian variables, and put
\[
 I=\E\bigl(\per Y(X)\bigr)^N,\qquad A=\Bigl(\prod_{i=1}^ma_i^{a_i}\Bigr)^N.
\]

A \emph{cell} is a pair $\gamma=(i,l)\in[m]^2$. For a family $(\pi_v)_{v\in[N]}$ of permutations of $[s]$ put
\[
 n_{v\gamma}=\#\{p\in[s]:\mathrm{cl}(p)=i,\ \mathrm{cl}(\pi_v(p))=l\},\qquad M_\gamma=\sum_vn_{v\gamma}.
\]
The \emph{half-edges} of the cell $\gamma$ are the pairs $(v,p)$ with $\mathrm{cl}(p)=i$ and $\mathrm{cl}(\pi_v(p))=l$; thus $v$ has $n_{v\gamma}$ half-edges in $\gamma$, and $\sum_\gamma n_{v\gamma}=s$. Let $\PP_*$ be the probability under which $(\pi_v)$ is chosen with probability proportional to $\prod_\gamma(M_\gamma-1)!!$, and then, independently in each cell, a uniform perfect matching of its half-edges, a matched pair $\{(v,p),(w,p')\}$ giving the edge $vw$. The families with an odd $M_\gamma$ have weight $0$; given $(\pi_v)$, the multigraph is that of Section~\ref{ss:sm-cells}, except that no lower bound on the $M_\gamma$ is assumed.

\begin{proposition}\label{st:XI.1}
$\sum_{(\pi_v)}\prod_\gamma(M_\gamma-1)!!=A\,I$, and
\begin{equation}\label{eq:s13}
 \sum_HT(H)^2=\frac{A}{(\prod_ia_i!)^{2N}}\;I\;\PP_*(\text{the multigraph is simple}).
\end{equation}
\end{proposition}

\begin{proof}
For a permutation $\pi$ of $[s]$, $\prod_p\sqrt{a_{\mathrm{cl}(p)}a_{\mathrm{cl}(\pi(p))}}=\prod_pa_{\mathrm{cl}(p)}=\prod_ia_i^{a_i}$, because $\pi$ is a bijection. Hence
\[
 \per Y(X)=\sum_{\pi\in S_s}\prod_p\frac{X_{\mathrm{cl}(p)\mathrm{cl}(\pi(p))}}{\sqrt{a_{\mathrm{cl}(p)}a_{\mathrm{cl}(\pi(p))}}}=\Bigl(\prod_ia_i^{a_i}\Bigr)^{-1}\sum_\pi\prod_\gamma X_\gamma^{n_\gamma(\pi)},
\]
where $n_\gamma(\pi)$ is defined like $n_{v\gamma}$. Taking the $N$-th power, with one permutation $\pi_v$ for each $v$, and the expectation, the independence of the entries and $\E X_\gamma^M=(M-1)!!$ (Lemma~\ref{st:XX.5}(b); this is $0$ for odd $M$) give the first identity.

A family $(\pi_v)$ together with perfect matchings in the cells (a \emph{datum}) defines a multigraph. Suppose it is simple, with edge set $E(H)$. Give an edge $vw$, coming from a pair in the cell $(i,l)$, the \emph{first colour} $i$ and the \emph{second colour} $l$. At each vertex, the half-edges of first colour $i$ are the $(v,p)$ with $\mathrm{cl}(p)=i$, which are $a_i$ in number; and the half-edges of second colour $l$ are the $(v,p)$ with $\mathrm{cl}(\pi_v(p))=l$, which are $a_l$ in number. Hence $H$ is $s$-regular, and the first colours and the second colours define two ordered partitions of $E(H)$ into spanning subgraphs, the $i$-th one being $a_i$-regular.

Conversely, let $H$ be $s$-regular with two such ordered partitions. The data producing them are obtained as follows: at each vertex $v$ choose a bijection from the $a_i$ edges of first colour $i$ at $v$ to the places of class $i$, for each $i$ ($\prod_ia_i!$ choices), and a bijection from the $a_l$ edges of second colour $l$ at $v$ to the places of class $l$, for each $l$ ($\prod_la_l!$ choices); let $\pi_v$ send the first place of each edge at $v$ to its second place, and let each edge $vw$ match $(v,p)$ with $(w,p')$, where $p,p'$ are its first places at $v$ and $w$. Both half-edges lie in the cell given by the two colours of the edge. Conversely the datum determines the bijections (the first place of the edge $vw$ at $v$ is the $p$ such that $(v,p)$ is matched to a half-edge of $w$, and its second place is $\pi_v(p)$). So each pair of partitions has exactly $(\prod_ia_i!)^{2N}$ representations, and the number of simple data is $(\prod_ia_i!)^{2N}\sum_HT(H)^2$. On the other hand, given $(\pi_v)$ there are $\prod_\gamma(M_\gamma-1)!!$ data, so the number of simple data is $\sum_{(\pi_v)}\prod_\gamma(M_\gamma-1)!!\cdot\PP(\text{simple}\mid(\pi_v))=A\,I\,\PP_*(\text{simple})$.
\end{proof}

\subsection{An inequality of Hadamard type}\label{ss:bl-hadamard}
The following lemma, with its proof, is \OF{Lemma~4.3}; we reproduce both.

\begin{lemma}\label{st:XI.2}
Let $Y\in\R^{n\times n}$ have nonnegative entries and put $\bar y=\|Y\|/n$. Then $\per Y\le\per(\bar yJ_n)=n!\,\bar y^{\,n}$. More precisely, there is a continuous path of nonnegative matrices from $Y$ to $\bar yJ_n$ along which $\|\cdot\|$ is constant and $\per$ does not decrease.
\end{lemma}

\begin{proof}
\emph{Mixing two rows.} Fix two rows $i\ne i'$. For each column $l$ write $(Y_{il},Y_{i'l})=r_l(\cos(\frac\pi4+\varphi_l),\sin(\frac\pi4+\varphi_l))$ with $r_l\ge0$ and $\varphi_l\in[-\frac\pi4,\frac\pi4]$. For $\theta\in[0,\frac12]$ let $Y^\theta$ be obtained from $Y$ by replacing, in each column $l$, the entries $Y_{il},Y_{i'l}$ by the nonnegative square roots of $(1-\theta)Y_{il}^2+\theta Y_{i'l}^2$ and $\theta Y_{il}^2+(1-\theta)Y_{i'l}^2$, the other rows being unchanged. Then $\theta\mapsto Y^\theta$ is continuous, $\|Y^\theta\|=\|Y\|$, $Y^0=Y$, and in $Y^{1/2}$ the squares of the rows $i$ and $i'$ are both replaced by their average. Since $\cos^2(\frac\pi4+\varphi)=\frac12(1-\sin2\varphi)$, the column $l$ of $Y^\theta$, restricted to the rows $i,i'$, is $r_l(\cos(\frac\pi4+\varphi^\theta_l),\sin(\frac\pi4+\varphi^\theta_l))$ with $\varphi^\theta_l=g_\theta(\varphi_l)$, where $g_\theta:[-\frac\pi4,\frac\pi4]\to[-\frac\pi4,\frac\pi4]$ is defined by $\sin2g_\theta(\varphi)=(1-2\theta)\sin2\varphi$. The function $g_\theta$ is odd, and it is $1$-Lipschitz: $g_0$ is the identity and, for $\theta>0$,
\[
 g_\theta'(\varphi)^2=\frac{(1-2\theta)^2\cos^22\varphi}{1-(1-2\theta)^2\sin^22\varphi}\le1 .
\]
Expanding the permanent along the rows $i,i'$,
\[
 \per Y^\theta=\sum_{l<m}\bigl(Y^\theta_{il}Y^\theta_{i'm}+Y^\theta_{im}Y^\theta_{i'l}\bigr)P_{lm},
\]
where $P_{lm}\ge0$ is the permanent of the matrix obtained by deleting the rows $i,i'$ and the columns $l,m$, which does not depend on $\theta$. Now $Y_{il}Y_{i'm}+Y_{im}Y_{i'l}=r_lr_m\sin(\frac\pi2+\varphi_l+\varphi_m)=r_lr_m\cos(\varphi_l+\varphi_m)$, and $|g_\theta(\varphi_l)+g_\theta(\varphi_m)|=|g_\theta(\varphi_l)-g_\theta(-\varphi_m)|\le|\varphi_l+\varphi_m|\le\frac\pi2$. As $\cos$ decreases on $[0,\frac\pi2]$, no term decreases, and $\per Y^\theta\ge\per Y$. If $0\le\theta_1<\theta_2\le\frac12$, then $Y^{\theta_2}$ is obtained from $Y^{\theta_1}$ by the same operation with the parameter $\theta'$ given by $1-2\theta'=(1-2\theta_2)/(1-2\theta_1)\in[0,1]$, since the radii are unchanged and $\sin2\varphi^{\theta_2}_l=(1-2\theta')\sin2\varphi^{\theta_1}_l$. Hence $\per Y^\theta$ is nondecreasing in $\theta$.

\emph{Averaging the rows.} Let $w_i\in\R^n$ be the vector of the squares of the entries of the row $i$, and $\bar w=\frac1n\sum_iw_i$. Applying the operation above, with $\theta$ going from $0$ to $\frac12$, to two rows $i,i'$ for which $\|w_i-w_{i'}\|$ is maximal replaces $w_i$ and $w_{i'}$ by $\frac12(w_i+w_{i'})$; it does not change $\bar w$, and it decreases $\Psi=\sum_{i''}\|w_{i''}-\bar w\|^2$ by $\|w_i-\bar w\|^2+\|w_{i'}-\bar w\|^2-2\|\frac12(w_i+w_{i'})-\bar w\|^2=\frac12\|w_i-w_{i'}\|^2$. For every $i''$, $\|w_{i''}-\bar w\|\le\max_{i'''}\|w_{i''}-w_{i'''}\|\le\|w_i-w_{i'}\|$, so this decrease is at least $\Psi/(2n)$. Perform such steps for ever, the $m$-th one ($m\ge0$) on the time interval $[1-2^{-m},1-2^{-m-1}]$. After $m$ steps $\Psi\le(1-\frac1{2n})^m\Psi_0$, and during the next step each row of squares is a convex combination of current rows, hence at distance at most $\Psi^{1/2}$ from $\bar w$. Therefore the path, defined on $[0,1)$, extends continuously to $t=1$, the limit being the matrix all of whose rows are the entrywise square root of $\bar w$. On the time interval $[1,2]$ do the same with the columns. An operation on two columns acts in the same way on all rows, so the rows remain equal; the limit at $t=2$ has equal rows and equal columns, so it is a constant nonnegative matrix of norm $\|Y\|$, that is, $\bar yJ_n$. Along the whole path the norm is constant and, by the first part and the continuity of $\per$, the permanent does not decrease.
\end{proof}

\subsection{The exponent}\label{ss:bl-exponent}
For $n\ge3$ and $Z\in\R^{n\times n}$ put
\[
 F_n(Z)=\log\frac{|\per Z|}{n!}-\frac{\|Z\|^2-n^2}{2n}\qquad(F_n(Z)=-\infty\text{ if }\per Z=0),
\]
and, for the list, $F(x)=F_s(Y(x))$ on $\R^{m\times m}$, so that $F(x_0)=F_s(J_s)$. Let $\mathcal R\subset\R^{n\times n}$ be the space of matrices $(u_i+v_j)_{i,j}$, of dimension $2n-1$, and $\mathcal R^\perp$ its orthogonal complement, the matrices with all row and column sums zero.

\begin{lemma}\label{st:XI.3}
Let $3\le s\le N^{1/100}$.
\begin{enumerate}
\item[(a)] $F_n(J_n)=0$, the gradient of $F_n$ at $J_n$ vanishes, and $-\dif^2F_n(J_n)$ has the eigenvalue $\frac2n$ on $\mathcal R$ and $\frac{n-2}{n(n-1)}\ge\frac1{2n}$ on $\mathcal R^\perp$.
\item[(b)] $H:=-\dif^2F(x_0)$ has the eigenvalue $\frac2s$ with multiplicity $2m-1$ and the eigenvalue $\frac{s-2}{s(s-1)}$ with multiplicity $(m-1)^2$.
\item[(c)] For $U\in\R^{s\times s}$ with $\|U\|\le\delta$, $|F_s(J_s+U)-\frac12\dif^2F_s(J_s)[U]|\le Cs^{3/2}\|U\|^3$. In particular $|F(x)+\frac12(x-x_0)^\T H(x-x_0)|\le Cs^{3/2}\|x-x_0\|^3$ for $\|x-x_0\|\le\delta$.
\item[(d)] If $x\ge0$ (entrywise) and $t=\|x\|/s$, then $F(x)\le s(\log t-\frac{t^2-1}2)\le0$. If moreover $\|x-x_0\|>\delta$, then $F(x)\le-\delta^2/(8s)$.
\item[(e)] For every $x$, $F(x)\le F(|x|)$, where $|x|$ is the matrix of absolute values. If $|x|$ lies in the ball $B(x_0,\delta)$ and the matrix of signs of $x$ is not of the form $(\alpha_i\beta_l)_{i,l}$, then $F(x)\le-1/s^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $U\in\R^{n\times n}$, $\per(J_n+\tau U)/n!$ is the average over $\pi\in S_n$ of $\prod_i(1+\tau U_{i\pi(i)})$. Its coefficient of $\tau$ is $\Sigma U/n$. Its coefficient of $\tau^2$ is the average of $\sum_{i<i'}U_{i\pi(i)}U_{i'\pi(i')}$, that is, $\frac1{2n(n-1)}\sum_{i\ne i',\,j\ne j'}U_{ij}U_{i'j'}=\frac{(\Sigma U)^2-\|U\ind\|^2-\|U^\T\ind\|^2+\|U\|^2}{2n(n-1)}$. Since $\|J_n+\tau U\|^2=n^2+2\tau\Sigma U+\tau^2\|U\|^2$, the gradient of $\log\per$ at $J_n$, $U\mapsto\Sigma U/n$, cancels that of the quadratic term, and
\[
 \dif^2F_n(J_n)[U]=\frac{(\Sigma U)^2-\|U\ind\|^2-\|U^\T\ind\|^2+\|U\|^2}{n(n-1)}-\frac{(\Sigma U)^2}{n^2}-\frac{\|U\|^2}n .
\]
On $\mathcal R^\perp$ this equals $\frac{\|U\|^2}{n(n-1)}-\frac{\|U\|^2}n=-\frac{n-2}{n(n-1)}\|U\|^2$. For $U=(u_i+v_j)$ with $\alpha=\sum_iu_i$, $\beta=\sum_jv_j$: $\Sigma U=n(\alpha+\beta)$, $\|U\ind\|^2=n^2\|u\|^2+2n\alpha\beta+n\beta^2$, $\|U^\T\ind\|^2=n\alpha^2+2n\alpha\beta+n^2\|v\|^2$ and $\|U\|^2=n\|u\|^2+n\|v\|^2+2\alpha\beta$. The first two terms of $\dif^2F_n(J_n)[U]$ add up to $-\|u\|^2-\|v\|^2-2\alpha\beta/n=-\|U\|^2/n$, so $\dif^2F_n(J_n)[U]=-\frac2n\|U\|^2$. The bilinear form of $\dif^2F_n(J_n)$ vanishes between $\mathcal R$ and $\mathcal R^\perp$, because each of its terms contains, for $W\in\mathcal R^\perp$, one of $\Sigma W$, $W\ind$, $W^\T\ind$, $\langle U,W\rangle$, which vanish when $U\in\mathcal R$. Finally $\frac{n-2}{n(n-1)}\ge\frac1{2n}$ if and only if $n\ge3$.

(b) Since $F=F_s\circ Y$ with $Y$ a linear isometry onto $V$ and $Y(x_0)=J_s$, $\dif^2F(x_0)$ is the restriction of $\dif^2F_s(J_s)$ to $V$, transported by $Y$. The orthogonal projection onto $\mathcal R$ is $Z\mapsto(\text{row mean})+(\text{column mean})-(\text{total mean})$; if $Z\in V$, the mean of the row $p$ depends only on $\mathrm{cl}(p)$, and similarly for the columns, so this projection maps $V$ into $V$. Hence $V=(V\cap\mathcal R)\oplus(V\cap\mathcal R^\perp)$. A matrix $(u_p+v_q)$ of $V\cap\mathcal R$ has $u_p-u_{p'}=0$ when $\mathrm{cl}(p)=\mathrm{cl}(p')$ (compare two entries of one column), and similarly for $v$; so $V\cap\mathcal R$ is the set of matrices $(u_{\mathrm{cl}(p)}+v_{\mathrm{cl}(q)})_{p,q}$, with $u,v\in\R^m$, which has dimension $2m-1$, and $V\cap\mathcal R^\perp$ has dimension $m^2-(2m-1)=(m-1)^2$. Apply (a) with $n=s$.

(c) Let $\|U\|\le\delta$ and $h(\tau)=\per(J_s+\tau U)/s!$ for $\tau\in[0,1]$, the average over $\pi$ of $\prod_p(1+\tau U_{p\pi(p)})$. For each $\pi$, $\sum_p|U_{p\pi(p)}|\le\sqrt s\,\|U\|\le\sqrt s\,\delta\le N^{1/200-2/5}$. Hence each product lies in $[1-\sqrt s\delta,\e^{\sqrt s\delta}]$, and its $m'$-th derivative in $\tau$ is at most $\e^{\sqrt s\delta}(\sqrt s\,\|U\|)^{m'}$ in absolute value. So $h=1+o(1)$ and $|h^{(m')}|\le2(\sqrt s\,\|U\|)^{m'}$ for $m'\le3$, whence $|(\log h)'''|\le C(\sqrt s\,\|U\|)^3$ on $[0,1]$. The other term of $F_s(J_s+\tau U)$ is a polynomial of degree $2$ in $\tau$. Taylor's formula at order $2$ (Lemma~\ref{st:XX.11}(e)) and (a) give the first claim; the second follows with $U=Y(x)-J_s=Y(x-x_0)$, as $\|U\|=\|x-x_0\|$.

(d) Lemma~\ref{st:XI.2} applied to $Y(x)\ge0$, with $\|Y(x)\|=\|x\|=st$, gives $\per Y(x)\le s!\,t^s$, hence $F(x)\le s\log t-\frac{s^2t^2-s^2}{2s}=s(\log t-\frac{t^2-1}2)=F_s(tJ_s)\le0$, as $\log t\le t-1\le\frac{t^2-1}2$. Extend the path of Lemma~\ref{st:XI.2}, from $Y(x)$ to $tJ_s$, by the segment from $tJ_s$ to $J_s$, along which $F_s(\tau J_s)=s(\log\tau-\frac{\tau^2-1}2)$ increases to $0$. Along the whole path $F_s$ does not decrease (on the first part the norm is constant and the permanent, which is nonnegative, does not decrease); the path may leave $V$, which does not matter. If $\|x-x_0\|=\|Y(x)-J_s\|>\delta$, the path meets the sphere $\{\|Z-J_s\|=\delta\}$ at some $Z$, and by (a) and (c) in $\R^{s\times s}$,
\[
 F(x)\le F_s(Z)\le-\frac{\delta^2}{4s}+Cs^{3/2}\delta^3\le-\frac{\delta^2}{8s},
\]
since $s^{5/2}\delta\le N^{1/40-2/5}\to0$.

(e) Clearly $|\per Y(x)|\le\per Y(|x|)$ and $\|x\|=\||x|\|$. Let $|x|\in B(x_0,\delta)$. Then $\bigl||x_{il}|-\sqrt{a_ia_l}\bigr|\le\delta$ for all $i,l$, so all entries $|x_{il}|/\sqrt{a_ia_l}$ of $Y(|x|)$ lie in $[1-\delta,1+\delta]$, as $a_ia_l\ge1$, and all entries of $x$ are nonzero. If the signs $\epsilon_{il}$ of $x$ are not of the form $\alpha_i\beta_l$, there are $i\ne i'$ and $l\ne l'$ with $\epsilon_{il}\epsilon_{il'}\epsilon_{i'l}\epsilon_{i'l'}=-1$ (otherwise $\epsilon_{il}=\epsilon_{i1}\cdot\epsilon_{11}\epsilon_{1l}$ for all $i,l$). Choose places $p,p',q,q'$ of the classes $i,i',l,l'$. Pair each permutation $\pi$ with $\pi(p)=q$, $\pi(p')=q'$ with the permutation $\pi'$ that agrees with $\pi$ except that $\pi'(p)=q'$, $\pi'(p')=q$. The two products $A'=\prod_rY(x)_{r\pi(r)}$ and $B'=\prod_rY(x)_{r\pi'(r)}$ differ by the factors $Y_{pq}Y_{p'q'}$ and $Y_{pq'}Y_{p'q}$, whose signs have product $-1$; so $A'$ and $B'$ have opposite signs, and $|A'+B'|=|A'|+|B'|-2\min(|A'|,|B'|)$. There are $(s-2)!$ such pairs, and every product has modulus at least $(1-\delta)^s$, while $\per Y(|x|)\le s!(1+\delta)^s$. Hence
\[
 |\per Y(x)|\le\per Y(|x|)-2(s-2)!(1-\delta)^s\le\per Y(|x|)\Bigl(1-\frac2{s(s-1)}\Bigl(\frac{1-\delta}{1+\delta}\Bigr)^s\Bigr),
\]
and, as $s\delta\le N^{1/100-2/5}\to0$, $F(x)\le F(|x|)-\frac{2-o(1)}{s(s-1)}\le-\frac1{s^2}$ by (d).
\end{proof}

\subsection{The Gaussian integral}\label{ss:bl-integral}
For a standard Gaussian vector $G$ in $\R^n$ and $y\ge0$, Markov's inequality and Lemma~\ref{st:XX.5}(d) give
\begin{equation}\label{eq:bl-chi2}
 \PP(\|G\|^2>y)\le\e^{-y/4}\,\E\,\e^{\|G\|^2/4}=2^{n/2}\e^{-y/4}.
\end{equation}

\begin{proposition}\label{st:XI.4}
Uniformly over the lists with $3\le s\le N^{1/100}$,
\begin{equation}\label{eq:s14}
 I=(1+o(1))\,s!^N\Bigl(\frac N{\e s}\Bigr)^{Ns/2}2^{m-1/2}\Bigl(1-\frac1{s-1}\Bigr)^{-(m-1)^2/2}.
\end{equation}
Moreover, let $I_{\rm abs}=\E\bigl(\per Y(|X|)\bigr)^N$ and $\mathcal G=\{X:\ |X|\sqrt{s/N}\in B(x_0,\delta)\}$. Then $I_{\rm abs}\le2^{m^2}I$ and $\E\bigl[(\per Y(|X|))^N;\mathcal G^c\bigr]\le\e^{-N^{1/6}}I$.
\end{proposition}

\begin{proof}
The substitution $X=\sqrt{N/s}\,x$, the homogeneity of $\per$, and the identity $\e^{-N\|x\|^2/(2s)}=\e^{-Ns/2}\,\e^{-N(\|x\|^2-s^2)/(2s)}$ give
\[
 I=P_0\,\Bigl(\frac N{2\pi s}\Bigr)^{m^2/2}\int_{\R^{m\times m}}\Theta(x)\,\dif x,\qquad P_0=s!^N\Bigl(\frac N{\e s}\Bigr)^{Ns/2},
\]
where
\[
 \Theta(x)=\Bigl(\frac{\per Y(x)}{s!}\Bigr)^N\e^{-N(\|x\|^2-s^2)/(2s)},
\]
and $|\Theta|=\e^{NF}$. Call $x$ \emph{good} if $|x|\in B(x_0,\delta)$ and the signs of $x$ have the form $(\alpha_i\beta_l)$. A good $x$ satisfies $\|x\|\le s+\delta\le4s$.

\emph{The region $\|x\|>4s$.} By Lemma~\ref{st:XI.3}(d),(e), with $t=\|x\|/s\ge4$, $F(x)\le s(\log t-\frac{t^2-1}2)\le-\frac{st^2}4=-\frac{\|x\|^2}{4s}$, since $\log t+\frac12\le\frac{t^2}4$ for $t\ge4$. Substituting $x=\sqrt{2s/N}\,z$ and using \eqref{eq:bl-chi2}, the contribution of this region to $(N/(2\pi s))^{m^2/2}\int|\Theta|$ is at most $2^{m^2/2}\PP(\|G\|^2>8Ns)\le2^{m^2}\e^{-2Ns}\le\e^{-Ns}$, where $G$ is standard Gaussian in $\R^{m^2}$, because $m^2\le s^2\le Ns$.

\emph{Points that are not good, with $\|x\|\le4s$.} By Lemma~\ref{st:XI.3}(d),(e), $F(x)\le-\delta^2/(8s)$ there: if $|x|\notin B(x_0,\delta)$, then $F(x)\le F(|x|)\le-\delta^2/(8s)$; otherwise the signs are not of product form and $F(x)\le-1/s^2\le-\delta^2/(8s)$. The normalisation $(N/(2\pi s))^{m^2/2}$ is at most $N^{m^2}$, and so is the volume of the ball of radius $4s$ in $\R^{m^2}$, which is at most $(8s)^{m^2}$. As $N\delta^2=N^{1/5}$, $m^2\le N^{1/50}$ and $s\le N^{1/100}$, the contribution is at most
\[
 \exp\Bigl(2m^2\log N-\frac{N^{1/5}}{8s}\Bigr)\le\exp\Bigl(2N^{1/50}\log N-\frac{N^{19/100}}8\Bigr)\le\e^{-N^{9/50}}.
\]

\emph{The good regions.} There are $2^{2m-1}$ sign matrices $(\alpha_i\beta_l)$, since $(\alpha,\beta)$ and $(-\alpha,-\beta)$ give the same one. The change of variables $x_{il}\mapsto\alpha_i\beta_lx_{il}$ preserves $F$, and $\per Y(x)=\prod_i\alpha_i^{a_i}\prod_l\beta_l^{a_l}\per Y(|x|)$, so $\Theta(x)=\Theta(|x|)$ because every $Na_i$ is even. The ball $B(x_0,\delta)$ lies in the open positive orthant, as the entries of $x_0$ are at least $1>\delta$. Hence each good region contributes $\int_{B(x_0,\delta)}\e^{NF}$. By Lemma~\ref{st:XI.3}(c), on this ball $NF(x)=-\frac N2(x-x_0)^\T H(x-x_0)+O(Ns^{3/2}\delta^3)$, and $Ns^{3/2}\delta^3\le N^{-1/5+3/200}\to0$. The Gaussian law with covariance $(NH)^{-1}\le\frac{2s}N\,\mathrm{Id}$ (by Lemma~\ref{st:XI.3}(b), all eigenvalues of $H$ are at least $\frac1{2s}$) gives to the complement of the ball a mass at most $\PP(\|G\|^2>N\delta^2/(2s))\le2^{m^2/2}\e^{-N^{1/5}/(8s)}\le2^{N^{1/50}}\e^{-N^{19/100}/8}=o(1)$, by \eqref{eq:bl-chi2}. Therefore, by Lemma~\ref{st:XX.5}(c),
\[
 \int_{B(x_0,\delta)}\e^{NF}=(1+o(1))\int_{\R^{m\times m}}\e^{-\frac N2y^\T Hy}\dif y=(1+o(1))\Bigl(\frac{2\pi}N\Bigr)^{m^2/2}(\det H)^{-1/2}.
\]
By Lemma~\ref{st:XI.3}(b), $\det H=(\frac2s)^{2m-1}(\frac{s-2}{s(s-1)})^{(m-1)^2}$; since $-m^2+(2m-1)+(m-1)^2=0$, the powers of $s$ cancel in
\[
 \Bigl(\frac N{2\pi s}\Bigr)^{m^2/2}\Bigl(\frac{2\pi}N\Bigr)^{m^2/2}(\det H)^{-1/2}=2^{-(2m-1)/2}\Bigl(1-\frac1{s-1}\Bigr)^{-(m-1)^2/2},
\]
as $\frac{s-1}{s-2}=(1-\frac1{s-1})^{-1}$.
The $2^{2m-1}$ good regions together give $(1+o(1))\,2^{m-1/2}(1-\frac1{s-1})^{-(m-1)^2/2}\ge1$, which absorbs the contributions $\e^{-Ns}+\e^{-N^{9/50}}$ of the other regions. This proves \eqref{eq:s14}, and also $I\ge P_0$.

For $I_{\rm abs}$ the same substitution gives the integrand $\e^{NF(|x|)}$. The set $\{|x|\in B(x_0,\delta)\}$ is the union of the $2^{m^2}$ images of $B(x_0,\delta)$ under the changes of signs of the entries, each contributing $\int_{B(x_0,\delta)}\e^{NF}$; on the rest, the bounds above apply to $F(|x|)$ (by Lemma~\ref{st:XI.3}(d) and the radial bound), and this rest is exactly $\mathcal G^c$. Hence, with $A_1=(N/(2\pi s))^{m^2/2}\int_{B(x_0,\delta)}\e^{NF}\ge2^{-m}$ and $\eta=\e^{-Ns}+\e^{-N^{9/50}}\le\frac12\e^{-N^{1/6}}$,
\[
 \E\bigl[(\per Y(|X|))^N;\mathcal G^c\bigr]\le P_0\,\eta\le\e^{-N^{1/6}}I,\qquad I_{\rm abs}\le P_0(2^{m^2}A_1+\eta)\le2^{m^2}I,
\]
because $I\ge P_0(2^{2m-1}A_1-\eta)$ and $2^{2m-1}A_1-\eta\ge2A_1-\eta\ge A_1+\eta(1+2^{-m^2})$, as $A_1\ge2^{-m}\ge2^{-N^{1/100}}\ge3\eta$. The first bound also uses $I\ge P_0$.
\end{proof}

\subsection{Typical profiles}\label{ss:bl-profiles}
We now allow one list or two lists. In the second case the lists $\mathbf a^\iota=(a^\iota_1,\dots,a^\iota_{m_\iota})$, $\iota=1,2$, have every $Na^\iota_i$ even, totals $s_\iota\ge3$, and $s=s_1+s_2$; in the first case $s=s_1$. At each vertex $v$ we take a permutation $\pi_v^\iota$ of the places $[s_\iota]$ of each list. The cells are the pairs $\gamma=(i,l)\in[m_\iota]^2$ of each list (the cells of the two lists being distinct); $n_{v\gamma}$ and $M_\gamma$ are defined as before, inside the list of $\gamma$, so that $\sum_\gamma n_{v\gamma}=s$; and $\PP_*$ chooses the family $(\pi^\iota_v)$ with probability proportional to $\prod_\gamma(M_\gamma-1)!!$, then uniform perfect matchings in all cells. For a cell $\gamma=(i,l)$ of the list $\iota$ put $\ell_\gamma=a^\iota_ia^\iota_l/s_\iota$; for cells $\gamma=(i,l)$ and $\gamma'=(i',l')$ put, writing $a_i$ for $a^\iota_i$,
\[
 g_{\gamma\gamma'}=\frac{a_i(a_{i'}-\ind_{i=i'})\,a_l(a_{l'}-\ind_{l=l'})}{s_\iota(s_\iota-1)}\ \text{ if $\gamma,\gamma'$ are in the same list $\iota$},\qquad g_{\gamma\gamma'}=\ell_\gamma\ell_{\gamma'}\ \text{ otherwise.}
\]
These are the values of $\E n_{v\gamma}$ and $\E n_{v\gamma}(n_{v\gamma'}-\ind_{\gamma=\gamma'})$ for independent uniform permutations: each of the $a_i$ places of the class $i$ is sent into the class $l$ with probability $a_l/s_\iota$; the pairs of distinct places $p,p'$ of the classes $i,i'$ number $a_i(a_{i'}-\ind_{i=i'})$, and each is sent into the classes $l,l'$ with probability $a_l(a_{l'}-\ind_{l=l'})/(s_\iota(s_\iota-1))$ (for $\gamma\ne\gamma'$ the terms with $p=p'$ vanish). Note that $\ell_\gamma\ge1/s$, and that $g_{\gamma\gamma'}\ge1/s^2$ when $g_{\gamma\gamma'}\ne0$.

\begin{proposition}\label{st:XI.5}
Let $s\le N^{1/100}$. There is an event $\mathcal T$ of families with $\PP_*(\mathcal T^c)\le\exp(-N^{1/10})$ on which, for all cells $\gamma,\gamma'$,
\[
 M_\gamma=N\ell_\gamma\bigl(1+O(N^{-1/10})\bigr),\qquad\frac1N\sum_vn_{v\gamma}(n_{v\gamma'}-\ind_{\gamma=\gamma'})=g_{\gamma\gamma'}\bigl(1+O(N^{-1/10})\bigr),
\]
both sides of the second relation being $0$ when $g_{\gamma\gamma'}=0$.
\end{proposition}

\begin{proof}
\emph{Zeros.} $g_{\gamma\gamma'}=0$ exactly when $\gamma,\gamma'$ are in the same list and either $i=i'$ and $a_i=1$, or $l=l'$ and $a_l=1$. In the first case $n_{v\gamma}(n_{v\gamma'}-\ind_{\gamma=\gamma'})$ requires two distinct places of the class $i$, which has one element (for $\gamma\ne\gamma'$, the single place of the class $i$ cannot be sent into both classes $l\ne l'$). In the second case it requires two distinct preimages of the single place of the class $l$. So both sides vanish.

\emph{Reduction to absolute values.} Let $A_\iota=(\prod_i(a^\iota_i)^{a^\iota_i})^N$. For a set $\mathcal E$ of families,
\[
 \sum_{\mathcal E}\prod_\gamma(M_\gamma-1)!!=\sum_{\mathcal E}\E\prod_\gamma X_\gamma^{M_\gamma}\le\E\sum_{\mathcal E}\prod_\gamma|X_\gamma|^{M_\gamma}=\E\Bigl[\prod_\iota A_\iota\bigl(\per Y_\iota(|X^\iota|)\bigr)^N\,Q_{|X|}(\mathcal E)\Bigr],
\]
where the $X^\iota$ are independent $m_\iota\times m_\iota$ standard Gaussian matrices, $X_\gamma$ is the entry of $X^\iota$ indexed by $\gamma$, $Y_\iota$ is the map $Y$ of the list $\iota$, and $Q_{|X|}$ is the law under which the $\pi^\iota_v$ are independent, $\pi^\iota_v$ having probability proportional to $\prod_{p\in[s_\iota]}Y_\iota(|X^\iota|)_{p\pi(p)}$. Indeed $\prod_\gamma|X_\gamma|^{M_\gamma}=\prod_{\iota,v}\prod_p|X^\iota_{\mathrm{cl}(p)\mathrm{cl}(\pi^\iota_v(p))}|$, and, as in the proof of Proposition~\ref{st:XI.1}, $\prod_p|X_{\mathrm{cl}(p)\mathrm{cl}(\pi(p))}|$ is $\prod_ia_i^{a_i}$ times $\prod_pY(|X|)_{p\pi(p)}$; summing over the families gives $\prod_\iota A_\iota(\per Y_\iota(|X^\iota|))^N$. By Proposition~\ref{st:XI.1} for each list (the cells of different lists involve independent entries), the total weight is $\sum\prod_\gamma(M_\gamma-1)!!=\prod_\iota A_\iota I_\iota$, with $I_\iota$ the integral of the list $\iota$. Let $\mathcal G_\iota$ be the event $\mathcal G$ of Proposition~\ref{st:XI.4} for the list $\iota$, and $\mathcal G=\bigcap_\iota\mathcal G_\iota$. Bounding $Q_{|X|}(\mathcal E)$ by its supremum on $\mathcal G$ and by $1$ on $\mathcal G^c\subset\bigcup_\iota\mathcal G_\iota^c$, Proposition~\ref{st:XI.4} gives
\[
 \PP_*(\mathcal E)\le2^{\sum_\iota m_\iota^2}\Bigl(\sup_{\mathcal G}Q_{|X|}(\mathcal E)+2\e^{-N^{1/6}}\Bigr).
\]

\emph{On $\mathcal G$.} $Q_{|X|}$ does not change if $X^\iota$ is multiplied by $\sqrt{s_\iota/N}$; on $\mathcal G$ all entries of $Y_\iota(\sqrt{s_\iota/N}\,|X^\iota|)$ lie in $[1-\delta,1+\delta]$ (proof of Lemma~\ref{st:XI.3}(e)). So each permutation has its uniform probability up to a factor $((1+\delta)/(1-\delta))^{s}=1+O(s\delta)$, and the means of $n_{v\gamma}$ and of $n_{v\gamma}(n_{v\gamma'}-\ind_{\gamma=\gamma'})$ under $Q_{|X|}$ are $\ell_\gamma(1+O(s\delta))$ and $g_{\gamma\gamma'}(1+O(s\delta))$, the same for all $v$; for cells of different lists we use the independence of $\pi_v^1$ and $\pi_v^2$. Fix one of these quantities with a nonzero mean $m_Q$; then $m_Q\ge\frac1{2s^2}$. Under $Q_{|X|}$ it is a sum over $v$ of independent variables with values in $[0,s^2]$. By Lemma~\ref{st:XX.1} with the deviation $t=\frac12N^{9/10}m_Q$, it differs from $Nm_Q$ by more than $\frac12N^{-1/10}Nm_Q$ with probability at most $2\exp(-2t^2/(Ns^4))\le2\exp(-N^{4/5}/(8s^8))\le2\exp(-N^{18/25}/8)$, as $s^8\le N^{2/25}$. Since $s\delta\le N^{1/100-2/5}\le\frac12N^{-1/10}$, outside this event the quantity is $N\ell_\gamma(1+O(N^{-1/10}))$, resp.\ $Ng_{\gamma\gamma'}(1+O(N^{-1/10}))$. There are at most $s^2$ cells and $s^4$ pairs of cells.

\emph{Conclusion.} Let $\mathcal E=\mathcal T^c$ be the set of families violating one of the relations. Since $\sum_\iota m_\iota^2\le s^2\le N^{1/50}$,
\[
 \PP_*(\mathcal T^c)\le2^{s^2}\bigl(4s^4\e^{-N^{18/25}/8}+2\e^{-N^{1/6}}\bigr)\le\e^{-N^{1/10}}.\qedhere
\]
\end{proof}

\subsection{The second moment}\label{ss:bl-second}

\begin{proposition}\label{st:XI.6}
Uniformly over the lists with $3\le s\le N^{1/100}$, $\E_{\mu_s}f=1+o(1)$ and, with $q=s-1$,
\begin{equation}\label{eq:s9}
 \log\E_{\mu_s}f^2=-\frac{(m-1)^2}2\Bigl(\log\Bigl(1-\frac1q\Bigr)+\frac1q+\frac1{2q^2}\Bigr)+o(1)\in\Bigl[o(1),\frac1{3q}+o(1)\Bigr].
\end{equation}
In particular, if $s\to\infty$, then $\E_{\mu_s}f^2=1+o(1)$ and $\E_{\mu_s}|f-1|\le(\E_{\mu_s}f^2-2\E_{\mu_s}f+1)^{1/2}=o(1)$.
\end{proposition}

\begin{proof}
The first claim was noted at the beginning of the section.

\emph{Simplicity.} On the event $\mathcal T$ of Proposition~\ref{st:XI.5} (one list), every cell has $M_\gamma=Na_ia_ls^{-1}(1+O(N^{-1/10}))\ge N/(2s)$, and $M_\gamma$ is even $\PP_*$-almost surely. So, given $(\pi_v)\in\mathcal T$, we are in the setting of Section~\ref{ss:sm-cells} with $M_*=N/(2s)$ (note $s\le N^{1/100}\le N^{1/10}$), and Proposition~\ref{st:V.3} gives
\[
 \PP\bigl(\text{simple}\mid(\pi_v)\bigr)=\exp\bigl(-A_0+O(s^2N^{-1/10})+O(s^9/N)\bigr),\qquad A_0=\sum_\gamma\frac{g_{\gamma\gamma}}{2\ell_\gamma}+\frac14\sum_{\gamma,\gamma'}\frac{g_{\gamma\gamma'}^2}{\ell_\gamma\ell_{\gamma'}},
\]
since each term of \eqref{eq:s11} equals the corresponding term of $A_0$ up to a factor $1+O(N^{-1/10})$ (or both vanish), and $A_0\le s+s^2$ by the computation below; here $s^2N^{-1/10}\le N^{-2/25}$ and $s^9/N\le N^{-91/100}$. As $\PP_*(\mathcal T^c)\le\e^{-N^{1/10}}=o(\e^{-A_0})$, because $A_0\le2N^{1/50}$, we get $\PP_*(\text{simple})=\e^{-A_0+o(1)}$. Now, for $\gamma=(i,l)$, $g_{\gamma\gamma}/\ell_\gamma=(a_i-1)(a_l-1)/(s-1)$, so the first sum of $A_0$ is $(\sum_i(a_i-1))^2/(2(s-1))=\frac{(s-m)^2}{2(s-1)}$. Next
\[
 \frac{g_{\gamma\gamma'}^2}{\ell_\gamma\ell_{\gamma'}}=\frac1{(s-1)^2}\cdot\frac{a_i(a_{i'}-\ind_{i=i'})^2}{a_{i'}}\cdot\frac{a_l(a_{l'}-\ind_{l=l'})^2}{a_{l'}},
\]
and $\sum_{i,i'}a_i(a_{i'}-\ind_{i=i'})^2/a_{i'}=\sum_{i,i'}a_ia_{i'}-2\sum_ia_i+\sum_i1=s^2-2s+m$;
so
\[
 A_0=\frac{(s-m)^2}{2(s-1)}+\frac{(s^2-2s+m)^2}{4(s-1)^2}.
\]

\emph{Assembly.} Since $\E_{\mu_s}f=\sum_HT/(\Nr_sT_0)$ and $\E_{\mu_s}f^2=\sum_HT^2/(\Nr_sT_0^2)$,
\[
 \frac{\E_{\mu_s}f^2}{(\E_{\mu_s}f)^2}=\frac{\Nr_s\sum_HT(H)^2}{(\sum_HT(H))^2}.
\]
Insert \eqref{eq:s12} for $\Nr_s$ and for $\sum_HT$, \eqref{eq:s13} with $\PP_*(\text{simple})=\e^{-A_0+o(1)}$, and \eqref{eq:s14}. The factors $(\prod_ia_i!)^{2N}$ and $s!^N$ cancel. By \eqref{eq:sm-dfact} and $\sum_ia_i=s$, $(Ns-1)!!=\sqrt2\,(Ns/\e)^{Ns/2}(1+O(1/N))$ and $\prod_i((Na_i-1)!!)^2=2^m(N/\e)^{Ns}\prod_ia_i^{Na_i}(1+O(m/N))=2^m(N/\e)^{Ns}A\,(1+O(s/N))$; hence
\[
 \frac{(Ns-1)!!\;A\,(N/(\e s))^{Ns/2}\,2^{m-1/2}}{\prod_i((Na_i-1)!!)^2}=\frac{\sqrt2\cdot2^{m-1/2}}{2^m}\cdot\frac{(N/\e)^{Ns}}{(N/\e)^{Ns}}\,\bigl(1+O(s/N)\bigr)=1+O(s/N).
\]
What remains is
\[
 \frac{\E_{\mu_s}f^2}{(\E_{\mu_s}f)^2}=\exp\Bigl(-\frac{s^2-1}4-A_0+\frac{s^2-m}2+o(1)\Bigr)\Bigl(1-\frac1q\Bigr)^{-(m-1)^2/2}.
\]
Write $s=q+1$ and $m=n+1$. Then $s-m=q-n$ and $s^2-2s+m=q^2+n$, so
\[
 A_0=\frac q2-n+\frac{n^2}{2q}+\frac{q^2}4+\frac n2+\frac{n^2}{4q^2},\qquad -\frac{q^2+2q}4-A_0+\frac{q^2+2q-n}2=-\frac{n^2}{2q}-\frac{n^2}{4q^2}.
\]
With $\E_{\mu_s}f=1+o(1)$ this gives the formula in \eqref{eq:s9}. Finally $\log(1-\frac1q)+\frac1q+\frac1{2q^2}=-\sum_{j\ge3}\frac1{jq^j}\in[-\frac2{3q^3},0]$ for $q\ge2$, and $n\le q$ since $m\le s$, which gives the interval. The last assertion follows, since $\E_{\mu_s}(f-1)^2=\E_{\mu_s}f^2-2\E_{\mu_s}f+1$.
\end{proof}

\subsection{Two lists}\label{ss:bl-two}

\begin{proposition}\label{st:XI.7}
Let $E_1,E_2$ be two disjoint sets of colours, the colours of $E_\iota$ having degrees $a^\iota_1,\dots,a^\iota_{m_\iota}$, with every $Na^\iota_i$ even, total $s_\iota\ge3$, and $s=s_1+s_2\le N^{1/100}$. Let $\Qlaw$ be the uniform law on the lists of pairwise edge-disjoint spanning subgraphs of $K_N$, one for each colour of $E_1\cup E_2$, of the prescribed degrees, and let $f_\iota=f_{E_\iota}(G_{E_\iota})$. Then, uniformly,
\begin{equation}\label{eq:s10}
 \E_\Qlaw(f_1f_2)=\frac{\E_{\mu_{s_1}}f_{E_1}^2}{\E_{\mu_{s_1}}f_{E_1}}\cdot\frac{\E_{\mu_{s_2}}f_{E_2}^2}{\E_{\mu_{s_2}}f_{E_2}}\,(1+o(1)).
\end{equation}
\end{proposition}

\begin{proof}
Write $T_\iota=T_{E_\iota}$ and $T_{0\iota}=\Phi_{s_\iota}(E_\iota)$. Grouping the lists according to the pair $(H_1,H_2)=(G_{E_1},G_{E_2})$, which is a pair of edge-disjoint graphs, $H_\iota$ being $s_\iota$-regular,
\[
 \E_\Qlaw(f_1f_2)=\frac{\sum'T_1(H_1)^2T_2(H_2)^2}{T_{01}T_{02}\sum'T_1(H_1)T_2(H_2)},
\]
where $\sum'$ runs over these pairs.

\emph{Denominator.} $\sum'T_1T_2$ is the number of lists of the colours of $E_1\cup E_2$, that is, $\sum_HT_{E_1\cup E_2}(H)$. By Corollary~\ref{st:V.4} for the list of the $m_1+m_2$ colours of $E_1\cup E_2$ (total degree $s\le N^{1/10}$) and for $E_1$ and $E_2$ separately, the double factorials and factorials being the same on both sides,
\begin{align*}
 {\textstyle\sum'}T_1T_2&=\Bigl(\sum_{H_1}T_1\Bigr)\Bigl(\sum_{H_2}T_2\Bigr)\exp\Bigl(-\frac{s^2-m_1-m_2}4+\frac{s_1^2-m_1}4+\frac{s_2^2-m_2}4+o(1)\Bigr)\\
 &=\Bigl(\sum_{H_1}T_1\Bigr)\Bigl(\sum_{H_2}T_2\Bigr)\e^{-s_1s_2/2+o(1)}.
\end{align*}

\emph{Numerator.} Repeat the proof of Proposition~\ref{st:XI.1} with, at each vertex, one permutation of the places of each list, cells as in Section~\ref{ss:bl-profiles}, and two independent Gaussian matrices $X^1,X^2$. A datum is simple exactly when $H_1$ and $H_2$ are simple and edge-disjoint, and each pair $(H_1,H_2)$ with two ordered partitions of each graph has $(\prod_ia^1_i!)^{2N}(\prod_ia^2_i!)^{2N}$ representations. So
\[
 {\textstyle\sum'}T_1^2T_2^2=\frac{A_1A_2}{(\prod_ia^1_i!)^{2N}(\prod_ia^2_i!)^{2N}}\,I_1I_2\,\PP_*(\text{simple}),
\]
with $A_\iota$ as in the proof of Proposition~\ref{st:XI.5} and $\PP_*$ the law of Section~\ref{ss:bl-profiles} for the two lists. On the event $\mathcal T$ of Proposition~\ref{st:XI.5}, Proposition~\ref{st:V.3} applies (degree $s$, $M_\gamma\ge N/(2s)$ for all cells, as $\ell_\gamma\ge1/s$). Its first sum is the sum of the first sums of $A_0^{1}$ and $A_0^{2}$, the values of $A_0$ for the two lists, as there is no cross term. In its second sum, the pairs of cells of one list give the second sums of $A_0^1$ and $A_0^2$, and the pairs of cells of different lists give
\[
 \frac14\cdot2\sum_{\gamma\in E_1,\ \gamma'\in E_2}\frac{(\ell_\gamma\ell_{\gamma'})^2}{\ell_\gamma\ell_{\gamma'}}=\frac12\Bigl(\sum_{\gamma\in[m_1]^2}\ell_\gamma\Bigr)\Bigl(\sum_{\gamma'\in[m_2]^2}\ell_{\gamma'}\Bigr)=\frac{s_1s_2}2,
\]
since $\sum_{\gamma\in[m_\iota]^2}\ell_\gamma=\sum_{i,l}a^\iota_ia^\iota_l/s_\iota=s_\iota$. As in the proof of Proposition~\ref{st:XI.6}, $\PP_*(\text{simple})=\exp(-A_0^1-A_0^2-s_1s_2/2+o(1))$. By \eqref{eq:s13} and the proof of Proposition~\ref{st:XI.6}, $\sum_{H_\iota}T_\iota^2=A_\iota(\prod_ia^\iota_i!)^{-2N}I_\iota\,\e^{-A_0^\iota+o(1)}$; hence $\sum'T_1^2T_2^2=(\sum T_1^2)(\sum T_2^2)\e^{-s_1s_2/2+o(1)}$.

\emph{Quotient.} The factors $\e^{-s_1s_2/2}$ cancel, and
\[
 \E_\Qlaw(f_1f_2)=\frac{\sum T_1^2}{T_{01}\sum T_1}\cdot\frac{\sum T_2^2}{T_{02}\sum T_2}\,\e^{o(1)},\qquad\frac{\sum_HT_\iota(H)^2}{T_{0\iota}\sum_HT_\iota(H)}=\frac{\E_{\mu_{s_\iota}}f_{E_\iota}^2}{\E_{\mu_{s_\iota}}f_{E_\iota}}.\qedhere
\]
\end{proof}

\subsection{Proof of Proposition~\ref{prop:blocks}}\label{ss:bl-proof}

\begin{proof}[Proof of Proposition~\ref{prop:blocks}]
The colours belong to an admissible list, so every $Na_i$ is even. For $N\ge N_0$ we have $b\ge3$.

(1) Let $b\le s_S\le N^{1/100}$. By Proposition~\ref{st:XI.6}, $\log\E_{\mu_{s_S}}f_S^2\in[o(1),\frac1{3(s_S-1)}+o(1)]$, and $s_S-1\ge b-1\to\infty$; hence $\E_{\mu_{s_S}}f_S^2=1+o(1)$, and $\E_{\mu_{s_S}}|f_S-1|=o(1)$ by the last assertion of Proposition~\ref{st:XI.6}. All bounds are uniform.

(2) Let $s_{S_1},s_{S_2}\ge b$ and $s_{S_1}+s_{S_2}\le N^{1/100}$. By Proposition~\ref{st:XI.7} and part (1), together with $\E_{\mu_{s_{S_\iota}}}f_{S_\iota}=1+o(1)$, we get $\E_\Qlaw(f_{S_1}f_{S_2})=(1+o(1))^2(1+o(1))=1+o(1)$, uniformly.
\end{proof}

\section{Set-up for the local estimate}\label{sec:local-setup}

Sections~\ref{sec:local-setup}--\ref{sec:local-proof} prove Theorem~\ref{thm:local}. This section gives an overview of the proof (\S\ref{ssec:loc-overview}) and establishes three tools which involve no saddle point analysis: an exact integral formula for the normalised number of $a$-factors of a $j$-regular graph (\S\ref{ssec:loc-integral}), an exponential concentration bound for normalised pattern counts under $\mu_j$ (\S\ref{ssec:loc-patterns}), and a deterministic rule which removes from a $j$-regular graph a small set of vertices carrying its dense spots (\S\ref{ssec:loc-cleaning}). Only classical facts from Appendix~\ref{sec:classical} are used.

Throughout Sections~\ref{sec:local-setup}--\ref{sec:local-proof}, $\Delta\ge1$ is fixed, and the following constants, which depend neither on $N$ nor on $\Delta$, are fixed once and for all in this order (the constants $\epsilon<\omega$ of Theorem~\ref{thm:local} are among them): $0<\rho<\frac1{500}$; $\tau=\rho^2/10^7$; $0<\zeta<\tau/2$; $L_0$ with $\tau(L_0+1)>2000$; the finite family $\Jf$ of patterns of Section~\ref{sec:coefficients}; $m_0=32+\max_{F\in\Jf}m(F)$ $(=32+L_0$, see Section~\ref{sec:coefficients}$)$, where $m(F)$ is the number of adjacency links of $F$ (Definition~\ref{def:loc-pattern}); $0<\alpha<1/(1000(m_0+1))$; $0<\omega<\min(\alpha/20,1/4)$; $0<\epsilon<\min(\zeta/4,\omega/4)$; and $\lambda=j^{1+\epsilon}$. In this section only $\rho$, $\tau$, $m_0$, $\alpha$ and $\omega$ enter.

\subsection{Overview of the proof of Theorem~\ref{thm:local}}\label{ssec:loc-overview}

Fix $j$ and $a$ with $b\le j\le D$, $1\le a\le\Delta$ and $Na$ even, let $G$ be a $j$-regular graph on $[N]$, and $X=X_{j,a}(G)=Z_a(G)/(B(j,a)\e^{u(a)/N})$. The proof follows the plan of Section~\ref{sec:idea}, in six steps.
\begin{enumerate}
\item \emph{Exact formula} (\S\ref{ssec:loc-integral}): $cX\e^{u(a)/N}=\Lm^{\otimes N}[\prod_{uv\in G}(1+\xi_u\xi_v/j)]$ for an explicit complex measure $\Lm$ of mass $1$ and mean $0$; a Gaussian integral in a real variable $x$ leaves $\psi(x)^N\Wh(1;\Lm_x)$, whose interaction matrix is $\Bm=A/j-\ind\ind^\T/N$.
\item \emph{Cleaning} (\S\ref{ssec:loc-cleaning}): a deterministic rule removes a set $S$ of fewer than $Nj^{-60\rho}$ vertices so that $\|\Bm_C\|_\op\le j^{-\rho}$ on the kept set $C=[N]\setminus S$; it fails with probability at most $\exp(-Nj^{1-70\rho})$.
\item \emph{Pattern counts} (\S\ref{ssec:loc-patterns}): $\E_{\mu_j}\exp(\Gamma j^{1+\omega}\Dev)=O(1)$, where $\Dev$ measures the deviation of finitely many normalised pattern counts from their typical values (Corollary~\ref{st:II.10}).
\item \emph{Zero-free disc} (Section~\ref{sec:zerofree}): $t\mapsto\Wh_C(t;\Lm_x)$ has no zero for $|t|\le j^\tau$, so $\log\Wc_C(1,x)$ equals, up to $O(N^{-5})$, the truncation $\Sp_C(x)$ at order $L_0$ of its expansion in powers of $t$ \eqref{eq:s39}.
\item \emph{Coefficients} (Section~\ref{sec:coefficients}): the first derivatives of $\Sp=\Sp_{[N]}$ at $x=0$ are computed in terms of pattern counts; the terms of order $1/j$ cancel, and those of order $1/N$ give $\log(2I_0/c)=u(a)/N+O(\Dev+j^{-3/2})$ \eqref{eq:s43}, where $I_0$ is the contribution of the central point, defined in \S\ref{ssec:coef-central}.
\item \emph{Assembly} (Section~\ref{sec:local-proof}): the $x$-integral concentrates near $x=0$ and $x=-2\sqrt a$; the edges at $S$ are reinserted, and the outcomes of the cleaning are combined with \eqref{eq:s15} and \eqref{eq:s22}.
\end{enumerate}

\emph{Notation in Sections~\ref{sec:local-setup}--\ref{sec:local-proof}.} Unless stated otherwise, the following letters have these meanings throughout these sections (for instance, $t$ is also a threshold in the proof of Lemma~\ref{st:II.8}(b), and $\nu_v$, $\nu_k$ denote measures in \S\ref{ssec:zf-boundary} and eigenvalues in \S\ref{ss:lp-boundary}).
\begin{center}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.73\textwidth}}
$S$, $n_S=|S|$ & set of removed vertices, and its size (\S\ref{ssec:loc-cleaning})\\
$C=[N]\setminus S$ & kept set; generic constants are also written $C$, $C'$, $C_1,\dots$, but never where a set is meant ($|C|$, $\Bm_C$, $v\in C$)\\
$t$ & complex interpolation parameter of $\Wc_C(t,x)$ and $\Wh_C(t;\cdot)$ only\\
$\Sp_C(x)$, $\Sp_r$ & local polynomial and the derivatives $\Sp_r=\Sp^{(r)}(0)$ of $\Sp=\Sp_{[N]}$ (Section~\ref{sec:coefficients})\\
$\Lm$, $\Lm_x$, $\psi$ & local measure on the circle, its tilt by $x$, and the normalising function (\S\ref{ssec:loc-integral})\\
$\Bm_C$, $\Wc_C$, $\Wh_C$ & interaction matrix, collective integrand and its normalised form\\
$T_F$, $t_F$, $\Dev$ & normalised pattern counts, their typical values, and $\Dev=\sum_{F\in\Jf}|T_F-t_F|$\\
$\mu_j$, $\nu$ & uniform law on $j$-regular graphs, and its tilt (\S\ref{ssec:loc-patterns})\\
\end{tabular}
\end{center}
The letters $\delta$, $K$ and $M$ have several local meanings; each is defined where it is used. $\Xi$ denotes only the functional of Section~\ref{sec:zerofree}.

\subsection{An exact integral representation}\label{ssec:loc-integral}

In this subsection $G$ is a $j$-regular graph on $[N]$ with adjacency matrix $A$, $1\le a\le\Delta$, $Na$ is even and $j\ge4\Delta$ (which holds when $j\ge b$ and $N\ge N_0(\Delta)$). Put
\[
 p=\frac aj\le\frac14,\qquad q=1-p,\qquad \sigma=\sqrt{jpq}=\sqrt{aq},\qquad \theta_0=\PP(\Bin(j,p)=a)=\binom jap^aq^{j-a},
\]
\[
 \xi(z)=\sigma\,\frac{z-1}{q+pz},
\]
and, for a function $f$ continuous on $\xi(\{|z|=1\})$,
\begin{equation}\label{eq:loc-L}
 \Lm[f]=\frac1{2\pi i\,\theta_0}\oint_{|z|=1}(q+pz)^jz^{-a}f(\xi(z))\frac{\dif z}z
 =\frac1{2\pi\theta_0}\int_0^{2\pi}(q+p\e^{i\phi})^j\e^{-ia\phi}f\big(\xi(\e^{i\phi})\big)\dif\phi .
\end{equation}
Since $|q+pz|\ge q-p>0$ on the unit circle, $\xi$ is continuous there. We regard $\Lm$ as the complex measure on the circle with density $(q+p\e^{i\phi})^j\e^{-ia\phi}/(2\pi\theta_0)$ with respect to $\dif\phi$, pushed forward by $\xi$, and write $\|\Lm\|$ for its total variation. For variables $z_v$ indexed by $v\in[N]$ we write $\xi_v=\xi(z_v)$, and $\Lm^{\otimes N}$ is the product measure.

More generally, let $C\subset[N]$, let $r_v=j-\deg_{G[C]}(v)$ for $v\in C$ (the number of neighbours of $v$ outside $C$), and let $h_v$ be integers with $0\le h_v\le j-r_v$. Put $\theta_v=\PP(\Bin(j-r_v,p)=h_v)$ and define $\Lm_v$ as $\Lm$, with $(q+pz)^{j-r_v}z^{-h_v}$ in place of $(q+pz)^jz^{-a}$ and $\theta_v$ in place of $\theta_0$; the parameter $p=a/j$ and the function $\xi$ are unchanged. For $C=[N]$ and $h_v=a$ we recover $\Lm_v=\Lm$.

\begin{lemma}\label{st:XIV.1}
\textup{(a)} We have
\begin{equation}\label{eq:s25}
 \frac{cZ_a(G)}{B(j,a)}=\Lm^{\otimes N}\Big[\prod_{uv\in G}\Big(1+\frac{\xi_u\xi_v}j\Big)\Big].
\end{equation}
\textup{(b)} In the general setting above,
\[
 \bigotimes_{v\in C}\Lm_v\Big[\prod_{uv\in G[C]}\Big(1+\frac{\xi_u\xi_v}j\Big)\Big]
 =\frac1{\prod_{v\in C}\theta_v}\,\Big[\prod_{v\in C}z_v^{h_v}\Big]\prod_{uv\in G[C]}(q+pz_uz_v),
\]
where $[\cdot]$ denotes the coefficient of a monomial. The right-hand side is the probability that, when each edge of $G[C]$ is kept independently with probability $p$, every $v\in C$ lies in exactly $h_v$ kept edges, divided by $\prod_{v\in C}\theta_v$.
\end{lemma}

\begin{proof}
For complex $z,w$, since $\sigma^2/j=pq$,
\begin{equation}\label{eq:loc-key}
 (q+pz)(q+pw)\Big(1+\frac{\xi(z)\xi(w)}j\Big)=(q+pz)(q+pw)+pq(z-1)(w-1)=q+pzw,
\end{equation}
the last equality by expanding both sides and using $p+q=1$. In (b), every $v\in C$ lies in $j-r_v$ edges of $G[C]$, so by \eqref{eq:loc-key}
\[
 \prod_{v\in C}(q+pz_v)^{j-r_v}\prod_{uv\in G[C]}\Big(1+\frac{\xi_u\xi_v}j\Big)=\prod_{uv\in G[C]}(q+pz_uz_v).
\]
The right-hand side is a polynomial, and for a Laurent polynomial $g$ in one variable, $\frac1{2\pi i}\oint_{|z|=1}g(z)z^{-h}\frac{\dif z}z$ is the coefficient of $z^h$ in $g$. Integrating in each variable in turn gives the identity of (b). When the product $\prod_{uv\in G[C]}(q+pz_uz_v)$ is expanded, each edge contributes $q$ if it is not kept and $pz_uz_v$ if it is kept; so the coefficient of $\prod_vz_v^{h_v}$ is the stated probability.

For (a) take $C=[N]$, $r_v=0$, $h_v=a$. Every $a$-factor of $G$ has $Na/2$ of the $Nj/2$ edges, so the coefficient of $\prod_vz_v^a$ in $\prod_{uv\in G}(q+pz_uz_v)$ is $Z_a(G)p^{Na/2}q^{N(j-a)/2}$, while $\theta_0^N=\binom ja^Np^{Na}q^{N(j-a)}$. On the other hand, by the definitions of $B(j,a)$ and $W$,
\[
 \frac{B(j,a)}c=\Big(\frac{j!}{a!\,(j-a)!}\cdot\frac{a^{a/2}(j-a)^{(j-a)/2}}{j^{j/2}}\Big)^N=\Big(\binom jap^{a/2}q^{(j-a)/2}\Big)^N .
\]
Hence the right-hand side of \eqref{eq:s25} equals $Z_a(G)\big(\binom jap^{a/2}q^{(j-a)/2}\big)^{-N}=cZ_a(G)/B(j,a)$.
\end{proof}

\begin{lemma}\label{st:XIV.2}
For $0\le m\le j$, $\Lm[\xi^m]=j^{m/2}\,\E[Y_1\cdots Y_m]$, where $Y_1,\dots,Y_m$ are $m$ draws without replacement from an urn containing $a$ balls labelled $\sqrt{q/p}$ and $j-a$ balls labelled $-\sqrt{p/q}$. Consequently $\Lm[1]=1$, $\Lm[\xi]=0$, and the moments $m_k=\Lm[\xi^k]$ satisfy
\begin{equation}\label{eq:s26}
\begin{gathered}
 m_2=-\frac j{j-1},\qquad m_3=\frac2{\sqrt a}\cdot\frac{q-p}{\sqrt q}\cdot\frac{j^2}{(j-1)(j-2)}=\frac2{\sqrt a}+O\Big(\frac1j\Big),\\
 m_4=\frac{3j^4-6j^4/(aq)+18j^3}{j(j-1)(j-2)(j-3)}=3-\frac6a+O\Big(\frac1j\Big),
\end{gathered}
\end{equation}
the constants in the $O(\cdot)$ depending only on $\Delta$.
\end{lemma}

\begin{proof}
Since $(q+pz)^j\xi(z)^m=\sigma^m(z-1)^m(q+pz)^{j-m}$ is a polynomial, $\Lm[\xi^m]=\theta_0^{-1}\sigma^m\,[z^a](q+pz)^{j-m}(z-1)^m$. Substitute $z=(q/p)w$: then $q+pz=q(1+w)$ and $z-1=\sqrt{q/p}\,\big(\sqrt{q/p}\,w-\sqrt{p/q}\big)$, so that
\[
 [z^a](q+pz)^{j-m}(z-1)^m=\Big(\frac pq\Big)^aq^{j-m}\Big(\frac qp\Big)^{m/2}[w^a]\,(1+w)^{j-m}\big(\sqrt{q/p}\,w-\sqrt{p/q}\big)^m .
\]
Expand the last product of $j$ factors: each of the first $m$ factors contributes $\sqrt{q/p}\,w$ or $-\sqrt{p/q}$, each of the other $j-m$ contributes $w$ or $1$. The coefficient of $w^a$ is therefore the sum, over the sets $T\subset[j]$ of size $a$ (the factors contributing $w$), of $\prod_{i\le m}y_i(T)$, where $y_i(T)=\sqrt{q/p}$ if $i\in T$ and $y_i(T)=-\sqrt{p/q}$ otherwise; this sum is $\binom ja\E[Y_1\cdots Y_m]$. With $\theta_0=\binom jap^aq^{j-a}$ and $\sigma^m=(jpq)^{m/2}$, all factors cancel except $j^{m/2}$.

Let $P_k=a(q/p)^{k/2}+(j-a)(-1)^k(p/q)^{k/2}$ be the power sums of the urn. Using $a=jp$ and $p+q=1$,
\[
 P_1=0,\qquad P_2=j,\qquad P_3=\frac{j(q-p)}{\sqrt{pq}},\qquad P_4=j\Big(\frac1{pq}-3\Big).
\]
The sum of $y_{i_1}\cdots y_{i_m}$ over the ordered $m$-tuples of distinct balls equals $(j)_m\E[Y_1\cdots Y_m]$; by inclusion--exclusion it is $P_1^2-P_2=-j$ for $m=2$, $P_1^3-3P_1P_2+2P_3=2P_3$ for $m=3$, and $P_1^4-6P_1^2P_2+3P_2^2+8P_1P_3-6P_4=3j^2-6P_4$ for $m=4$. Dividing by $(j)_m$, multiplying by $j^{m/2}$ and using $\sqrt{pq}=\sqrt{aq/j}$ gives the exact formulas in \eqref{eq:s26}. The expansions follow from $p=a/j\le\Delta/j$ and $\frac1{aq}-\frac1a=\frac1{jq}$.
\end{proof}

\begin{lemma}\label{st:XIV.3}
\textup{(a)} On $|z|=1$: $\frac12\le q-p\le|q+pz|\le1$ and $|\xi(z)|\le4\sigma\le4\sqrt a$.

\textup{(b)} $\theta_0\ge c_1(\Delta)>0$ and $\|\Lm\|\le1/\theta_0\le C(\Delta)$.

\textup{(c)} There is $c_0=c_0(\Delta)>0$ such that, for complex $x$ with $|x|\le c_0$, the function $\psi(x)=\Lm[\e^{x\xi}]$ satisfies $|\psi(x)-1|\le\frac12$, and the tilted measure $\Lm_x=\e^{x\xi}\Lm/\psi(x)$ (that is, $\Lm_x[f]=\Lm[\e^{x\xi}f]/\psi(x)$) has mass $1$, total variation at most $C(\Delta)$, support in $\{|\xi|\le4\sqrt a\}$, and mean $\Lm_x[\xi]=\psi'(x)/\psi(x)=O(|x|)$, of modulus at most $1$. For every $\kappa>0$,
\[
 \int\e^{\kappa|\xi-\Lm_x[\xi]|^2}\,|\dif\Lm_x|\le\e^{\kappa(4\sqrt\Delta+1)^2}C(\Delta).
\]
In particular $\Lm_x$ satisfies the hypothesis \eqref{eq:s29} of Section~\ref{sec:zerofree} with constants depending only on $\Delta$, and its support and its mean are bounded by $j^{2\tau}$ in modulus when $N\ge N_0(\Delta)$.

\textup{(d)} For real $x$ with $|x|\le c_0$, $\psi(x)\in[\frac12,\frac32]$ and all the moments $\Lm_x[\xi^k]$ are real.
\end{lemma}

\begin{proof}
(a) $|q+pz|\ge q-p=1-2p\ge\frac12$, $|q+pz|\le q+p=1$, $|z-1|\le2$ and $\sigma\le\sqrt a$.

(b) Write $\theta_0=\frac{(j)_a}{j^a}\cdot\frac{a^a}{a!}\cdot q^{j-a}$. Here $(j)_a/j^a\ge(1-\Delta/j)^\Delta\ge(3/4)^\Delta$, $a^a/a!\ge1$, and $q^{j-a}\ge q^j\ge\e^{-j(p+p^2)}=\e^{-a-a^2/j}\ge\e^{-2\Delta}$, by $\log(1-p)\ge-p-p^2$ for $0\le p\le\frac12$. The total variation of $\Lm$ is $\frac1{2\pi\theta_0}\int_0^{2\pi}|q+p\e^{i\phi}|^j\dif\phi\le1/\theta_0$ by (a).

(c) As $\Lm[1]=1$, $|\psi(x)-1|=|\Lm[\e^{x\xi}-1]|\le\|\Lm\|\,4\sqrt a|x|\e^{4\sqrt a|x|}$, which is at most $\frac12$ when $c_0$ is small. Then $\Lm_x$ has mass $\Lm[\e^{x\xi}]/\psi(x)=1$, $\|\Lm_x\|\le2\|\Lm\|\e^{4\sqrt\Delta c_0}$, and its support is that of $\Lm$. The function $\psi$ is entire, with $\psi'(x)=\Lm[\xi\e^{x\xi}]$, $\psi'(0)=\Lm[\xi]=0$ and $|\psi''|\le16\Delta\|\Lm\|\e^{4\sqrt\Delta c_0}$ on $|x|\le c_0$; hence $|\Lm_x[\xi]|=|\psi'(x)/\psi(x)|\le C|x|$, which is at most $1$ after decreasing $c_0$. The exponential moment follows from $|\xi-\Lm_x[\xi]|\le4\sqrt\Delta+1$ on the support. Finally $4\sqrt\Delta+1\le j^{2\tau}$ for $j\ge b$ and $N\ge N_0(\Delta)$.

(d) The density of $\Lm$ at $\e^{-i\phi}$ is the complex conjugate of its density at $\e^{i\phi}$, and $\xi(\bar z)=\overline{\xi(z)}$. Hence $\Lm[g(\xi)]$ is real whenever $g(\bar w)=\overline{g(w)}$, as for $g(w)=w^k\e^{xw}$ with $x$ real. With $|\psi(x)-1|\le\frac12$ this gives $\psi(x)\in[\frac12,\frac32]$.
\end{proof}

\medskip\noindent\emph{Convention on $c_0$.} Lemma~\ref{st:XIV.3} remains true when $c_0$ is replaced by any smaller positive number. Section~\ref{sec:coefficients} takes for its radius $x_0$ half of the value of $c_0$ given by Lemma~\ref{st:XIV.3}; afterwards $c_0$ is decreased a bounded number of times, each time by an amount depending only on $\Delta$: to $c_0\le x_0$ and in Proposition~\ref{st:XVI.2} (Section~\ref{sec:coefficients}), and so that $c_0\le\frac12$ and Lemma~\ref{st:XVII.1}(b) holds (Section~\ref{sec:local-proof}). Every statement of Sections~\ref{sec:local-setup}--\ref{sec:coefficients} involving $c_0$ remains true for every smaller positive value of $c_0$ (with thresholds $N_0$ depending on it). Hence all of them hold with the final value, which depends only on $\Delta$ and is still denoted by $c_0$.

\medskip\noindent\emph{The collective variable.}
Let $C\subset[N]$, and let $(\Lm_v)_{v\in C}$ be measures as above (the argument below only uses that they are complex measures of finite total variation carried by $\{|\xi|\le4\sqrt a\}$). For $t,x\in\C$ put
\begin{equation}\label{eq:s27}
 \Wc_C(t,x;\Lm_v)=\bigotimes_{v\in C}\Lm_v\Big[\exp\Big(x\sum_{v\in C}\xi_v-\frac t{2N}\Big(\sum_{v\in C}\xi_v\Big)^2\Big)\prod_{uv\in G[C]}\Big(1+\frac{t\xi_u\xi_v}j\Big)\Big],
\end{equation}
with $N$, and not $|C|$, in the denominator. When all $\Lm_v$ equal $\Lm$ we write $\Wc_C(t,x)$, and $\Wc(t,x)$ when moreover $C=[N]$. Let
\[
 \Bm_C=\frac{A_{C,C}}j-\frac{\ind_C\ind_C^\T}N ,
\]
and, for complex measures $P_v$ ($v\in C$) of mass $1$ carried by a bounded set, put
\[
 \Wh_C(t;P_v)=\bigotimes_{v\in C}P_v\Big[\e^{t\xi^\T\Bm_C\xi/2}\prod_{uv\in G[C]}(1+y_{uv})\e^{-y_{uv}}\Big],\qquad y_{uv}=\frac{t\xi_u\xi_v}j,
\]
where $\xi=(\xi_v)_{v\in C}$; we write $\Wh_C(t;P)$ when all $P_v$ equal $P$, and drop the index when $C=[N]$.

\begin{lemma}\label{st:XIV.4}
In this setting,
\begin{equation}\label{eq:s28}
 \bigotimes_{v\in C}\Lm_v\Big[\prod_{uv\in G[C]}\Big(1+\frac{\xi_u\xi_v}j\Big)\Big]=\sqrt{\frac N{2\pi}}\int_\R\e^{-Nx^2/2}\,\Wc_C(1,x;\Lm_v)\dif x .
\end{equation}
Moreover, if $\psi_v(x)=\Lm_v[\e^{x\xi}]\ne0$ and $\Lm_{v,x}=\e^{x\xi}\Lm_v/\psi_v(x)$, then
\[
 \Wc_C(t,x;\Lm_v)=\prod_{v\in C}\psi_v(x)\cdot\Wh_C(t;\Lm_{v,x}).
\]
In particular $\Wc_C(t,x)=\psi(x)^{|C|}\,\Wh_C(t;\Lm_x)$ for $|x|\le c_0$.
\end{lemma}

\begin{proof}
For $s\in\C$, $\sqrt{N/(2\pi)}\int_\R\e^{-Nx^2/2+xs}\dif x=\e^{s^2/(2N)}$: both sides are entire functions of $s$ (Lemma~\ref{st:XX.10}) which agree for real $s$ by completing the square, hence everywhere (Lemma~\ref{st:XX.11}). Apply this with $s=\sum_{v\in C}\xi_v$ inside the product measure, after writing $\prod(1+\xi_u\xi_v/j)=\e^{-s^2/(2N)}\prod(1+\xi_u\xi_v/j)\cdot\e^{s^2/(2N)}$. The exchange of the $x$-integral and the product measure is allowed (Lemma~\ref{st:XX.10}), because the measures have finite total variation and are carried by $|\xi_v|\le4\sqrt a$, so that the integrand is bounded by a constant times $\e^{-Nx^2/2+4\sqrt aN|x|}$. This gives \eqref{eq:s28}. For the factorisation, write $\prod(1+y_{uv})=\e^{\sum y_{uv}}\prod(1+y_{uv})\e^{-y_{uv}}$ and note that, $A$ being symmetric with zero diagonal,
\[
 \sum_{uv\in G[C]}y_{uv}-\frac t{2N}\Big(\sum_{v\in C}\xi_v\Big)^2=\frac t2\,\xi^\T\Big(\frac{A_{C,C}}j-\frac{\ind_C\ind_C^\T}N\Big)\xi=\frac t2\,\xi^\T\Bm_C\xi ;
\]
finally $\e^{x\xi_v}\Lm_v=\psi_v(x)\Lm_{v,x}$. The last assertion uses Lemma~\ref{st:XIV.3}(c).
\end{proof}

The point of \eqref{eq:s28} is that the coefficient of $t$ in the exponent of $\Wh_C$ is the quadratic form of $\Bm_C$, which is small in norm once the dense spots are removed (\S\ref{ssec:loc-cleaning}), whereas $A_{C,C}/j$ has norm close to $1$; the direction $\ind_C$ is carried by the separate real variable $x$, and $x=0$ carries the central contribution.

\subsection{Pattern counts under tilted regular laws}\label{ssec:loc-patterns}

In this subsection $N^{1/201}\le j\le D$ (a range which contains $b\le j\le D$ for $N\ge N_0$), $Nj$ is even, and $G$ is a $j$-regular graph on $[N]$ with adjacency matrix $A$. The edge density of $G$ is
\[
 \pi=\frac jD .
\]

\begin{definition}\label{def:loc-pattern}
A \emph{pattern} $F$ is a connected multigraph on a finite vertex set $V(F)$ of size $v$, whose links are of two kinds, $m=m(F)$ \emph{adjacency links} and $l$ \emph{constant links}; loops and repeated links are allowed. Put $e=m+l$ (so $e\ge v-1$), and $z=1$ if $e=v-1$, $z=0$ if $e\ge v$. The normalised count of $F$ in $G$ is
\begin{equation}\label{eq:s11a}
 T_F(G)=\frac1{j^mN^{l+z}}\sum_{\phi}\ \prod_{xy}A_{\phi(x)\phi(y)},
\end{equation}
where $\phi$ runs over the injective maps $V(F)\to[N]$ and the product over the adjacency links $xy$ of $F$, with multiplicity. If $F$ has an adjacency loop, then $T_F=0$, and we put $t_F=0$. Otherwise let $H=H(F)$ be the simple graph on $V(F)$ whose edges are the pairs joined by at least one adjacency link, let $u=|E(H)|\le m$, and let $\iota$ be the number of unordered pairs of distinct edges of $H$ sharing a vertex. The typical value of $T_F$ is
\begin{equation}\label{eq:s11b}
 t_F=\frac{(N)_v\,\pi^u}{j^mN^{l+z}}\Big(1-\iota\Big(\frac1j-\frac1D\Big)\Big).
\end{equation}
A pattern is \emph{admissible} if it has an adjacency loop, or if $u+l+z\ge v$.
\end{definition}

Since $A_{xy}^2=A_{xy}$, the product in \eqref{eq:s11a} is the indicator that $\phi$ maps every edge of $H$ to an edge of $G$. If $F$ is admissible without adjacency loop and $e+z=v$, then $u\ge v-l-z=m$, so $u=m$: \emph{distinct adjacency links join distinct pairs.}

\medskip\noindent\emph{Tilted laws.} Fix a finite family $\mathcal F$ of admissible patterns with $m(F)\le m_0-32$ for all $F\in\mathcal F$, and $\Gamma>0$. For real numbers $(\varkappa_F)_{F\in\mathcal F}$ with $|\varkappa_F|\le\Gamma$ and $0\le s\le j^{1+\omega}$, let
\[
 V=\sum_{F\in\mathcal F}\varkappa_FT_F,\qquad \nu(G)=\nu_s(G)=\frac{\e^{sV(G)}\mu_j(G)}{\E_{\mu_j}\e^{sV}} .
\]
Each $T_F$ is invariant under relabelling of the vertices, hence so is $\nu$. In this subsection the constants $C$ and the thresholds $N_0$ depend only on $\mathcal F$, $\Gamma$, $m_0$, $\alpha$, $\omega$ and on the size of the fixed graphs involved, never on $N$, $j$, $s$ or the $\varkappa_F$.

\medskip\noindent\emph{The sparser of $G$ and its complement.} Put $k=\min(j,D-j)$, $\pi_*=k/D\le\frac12$, $q_*=1-\pi_*$ and $J_0=\ind\ind^\T-I$. Let $A_*=A$ if $j\le D/2$, and $A_*=J_0-A$ (the adjacency matrix of the complement of $G$, which is $k$-regular) if $j>D/2$. Let $Y=A_*-\pi_*J_0$. For a pair $f$ of distinct vertices, $Y_f=\ind_f-\pi_*$, where $\ind_f$ indicates that $f$ is an edge of $A_*$; thus $|Y_f|\le1$. When $k\ge1$, for a fixed graph $H'$ on vertices of $[N]$ with $h$ edges, put
\[
 M(H')=\pi_*^{-h}\,\E_\nu\prod_{f\in E(H')}Y_f .
\]
By invariance $M(H')$ depends only on the isomorphism class of $H'$.

\medskip\noindent\emph{Switchings.} A \emph{switching} on four distinct vertices $x,y,x',y'$ of a graph in which $xy,x'y'$ are edges and $xy',x'y$ are not replaces the edges $xy,x'y'$ by $xy',x'y$. It maps $j$-regular graphs to $j$-regular graphs, and the complement of a switching is a switching (in the complement, $xy',x'y$ are replaced by $xy,x'y'$). In particular a switching of $A_*$ is a switching of $G$, read backwards if $j>D/2$. If $G'$ is the image of $G$ we write $\delta V=V(G')-V(G)$ and $\delta T_F=T_F(G')-T_F(G)$. Finally, for $k\ge1$ let
\[
 \mathcal E=k^{-2+\omega}+N^{-1-\alpha/2}+j^\omega N^{-1}\ind_{\{j=k<N^{1-\alpha}\}} .
\]

\begin{lemma}\label{st:II.6}
Let $F$ be an admissible pattern without adjacency loop, and $N\ge N_0$.

\textup{(a)} For every $j$-regular $G$, $0\le T_F(G)\le Nj^{-(e-v+1)}N^{-z}\le N/j+1$; moreover $0\le t_F\le2^u$. Hence $|V|\le C(N/j+1)$.

\textup{(b)} If $G'$ is obtained from $G$ by a switching, then $|\delta T_F|\le16m\,j^{-1}j^{-(e-v+1)}N^{-z}$. Thus $|\delta T_F|\le Cj^{-2}$ if $e=v$, $|\delta T_F|\le Cj^{-3}$ if $e\ge v+1$, and $|\delta T_F|\le C/(jN)$ if $e=v-1$. Consequently $|\delta V|\le Cj^{-2}$, $s|\delta V|\le Cj^{-1+\omega}$, and $\frac12\le\nu(G')/\nu(G)=\e^{s\delta V}\le2$.
\end{lemma}

\begin{proof}
(a) Choose a spanning tree of the connected multigraph $F$ and root it. Bound the sum over injective $\phi$ by the sum over all maps, chosen along the tree. The root has $N$ images. A vertex joined to its parent by an adjacency link of the tree has at most $j$ images for which the factor $A$ of that link is nonzero, since $G$ is $j$-regular, and this link carries the weight $1/j$; a vertex joined to its parent by a constant link has at most $N$ images, and the link carries the weight $1/N$. Each of the $e-v+1$ links outside the tree contributes at most $1/j$ (as $A\le1$ and $1/N\le1/j$). Hence $T_F\le Nj^{-(e-v+1)}N^{-z}$, which equals $1$ if $e=v-1$ and is at most $N/j$ if $e\ge v$. For $t_F$: as $j\ge N^{1/201}$, $1-\iota(1/j-1/D)\in(0,1]$ for $N\ge N_0$, and $(N)_v\pi^u\le N^v(2j/N)^u$; so $0\le t_F\le2^uN^{v-u-l-z}j^{u-m}\le2^u$, because $u+l+z\ge v$ and $u\le m$.

(b) A switching changes $A$ on four pairs only, so only the maps $\phi$ sending some adjacency link onto one of them contribute to $\delta T_F$, and for each such $\phi$ the difference of the two products is at most their sum. Fix such a link $\ell=ab$ (it is not a loop), one of the four pairs and an orientation ($8m$ choices), and a spanning tree containing $\ell$ (every link which is not a loop lies in some spanning tree), rooted at $a$. The images of $a$ and $b$ are now fixed, $\ell$ carries the weight $1/j$, the other links of the tree cost at most $1$ each as in (a) (in $G$ and in $G'$, both $j$-regular), and the links outside the tree at most $1/j$ each. Summing over the $8m$ choices and over $G,G'$ gives $16m\,j^{-1}j^{-(e-v+1)}N^{-z}$. Finally $|\delta V|\le\Gamma\sum_F|\delta T_F|\le Cj^{-2}$, so $s|\delta V|\le Cj^{-1+\omega}\le\log2$ for $N\ge N_0$, since $j\ge N^{1/201}$; and $\nu(G')/\nu(G)=\e^{s\delta V}$ by definition of $\nu$.
\end{proof}

\begin{lemma}\label{st:II.7}
\textup{(a)} Let $\nu'$ be a probability law on the $j$-regular graphs on $[N]$, and $\kappa\ge1$, such that $\nu'(G)\le\kappa\,\nu'(G')$ whenever $G'$ is obtained from $G$ by a switching. Assume $N\ge32$ and $1\le k\le N/8$. Then for every set $F_0$ of at most $Nk/32$ pairs of vertices,
\[
 \PP_{\nu'}(F_0\subset A_*)\le\Big(\frac{2\kappa k}N\Big)^{|F_0|},
\]
where $F_0\subset A_*$ means that every pair of $F_0$ is an edge of $A_*$.

\textup{(b)} For every fixed graph $H'$ with $h$ edges and $N\ge N_0(h)$,
\begin{equation}\label{eq:s17}
 \PP_\nu(H'\subset A_*)\le8^h\pi_*^h .
\end{equation}
\end{lemma}

\begin{proof}
(a) Induction on $|F_0|$; there is nothing to prove if $F_0=\varnothing$. Let $xy\in F_0$, let $\mathcal S_1$ be the event $\{F_0\subset A_*\}$ and $\mathcal T_1$ the event $\{F_0\setminus\{xy\}\subset A_*,\ xy\notin A_*\}$. Let $G\in\mathcal S_1$. Among the $Nk$ ordered pairs $(x',y')$ with $x'y'\in A_*$, at most $4k$ have an element in $\{x,y\}$, at most $k^2$ have $xy'\in A_*$ (choose $y'$ adjacent to $x$, then $x'$ adjacent to $y'$), at most $k^2$ have $x'y\in A_*$, and at most $2|F_0|$ have $x'y'\in F_0$. Since $k\le N/8$, $N\ge32$ and $|F_0|\le Nk/32$, at least $Nk-Nk/8-Nk/4-Nk/16\ge Nk/2$ ordered pairs remain. For each of them the switching of $A_*$ on $x,y,x',y'$, which is a switching of $G$, produces a graph in $\mathcal T_1$, because it removes only $xy$ and $x'y'\notin F_0$. Conversely the image and $(x',y')$ determine $G$, and in the image $y'$ is adjacent to $x$ and $x'$ to $y$ (in $A_*$); so a given image arises from at most $k^2$ pairs $(G,(x',y'))$. Hence
\[
 \frac{Nk}2\,\nu'(\mathcal S_1)\le\sum_{(G,(x',y'))}\nu'(G)\le\kappa\sum_{(G,(x',y'))}\nu'(G')\le\kappa k^2\,\nu'(\mathcal T_1),
\]
that is, $\PP_{\nu'}(F_0\subset A_*)\le\frac{2\kappa k}N\PP_{\nu'}(F_0\setminus\{xy\}\subset A_*)$, and the induction hypothesis applies.

(b) By Lemma~\ref{st:II.6}(b), $\nu$ satisfies the hypothesis of (a) with $\kappa=2$. If $k=0$ then $A_*=0$ and the probability vanishes for $h\ge1$ (the case $h=0$ is trivial). If $k>N/8$ then $\pi_*>1/8$ and the right-hand side is at least $1$. If $1\le k\le N/8$ and $N\ge32h$, (a) gives the bound $(4k/N)^h\le(4\pi_*)^h$.
\end{proof}

The law $\nu$ is not required to be invariant in Lemma~\ref{st:II.7}, and (b) holds for any fixed number of edges. Expanding $\prod_{f\in E(H')}(\ind_f-\pi_*)$ and applying \eqref{eq:s17} to each sub-product gives, for $k\ge1$,
\begin{equation}\label{eq:loc-Mbound}
 |M(H')|\le\sum_{T\subset E(H')}\pi_*^{-|T|}\,8^{|T|}\pi_*^{|T|}=9^{h}\qquad(N\ge N_0(h)).
\end{equation}

\begin{lemma}\label{st:II.8}
Let $1\le j\le D$, and let $\mathbb G(N,\pi)$ denote the binomial random graph on $[N]$ with edge probability $\pi=j/D$.

\textup{(a)} $\PP_{\mathbb G(N,\pi)}(G\text{ is }j\text{-regular})\ge N^{-N-2}$, and $\mu_j$ is the law of $\mathbb G(N,\pi)$ conditioned on being $j$-regular.

\textup{(b)} For $N\ge N_0$,
\begin{equation}\label{eq:s19}
 \PP_\nu\big(\|A-\pi J_0\|_\op>N^{0.65}\big)\le\exp(-N^{1.3}/10).
\end{equation}
The same bound holds for $\|Y\|_\op$, since $Y=\pm(A-\pi J_0)$.
\end{lemma}

\begin{proof}
For $j=D$, $\mathbb G(N,1)$ is $K_N$ and $A=J_0$, so both claims are trivial; let $j<D$.

(a) The number of edges of $\mathbb G(N,\pi)$ has the binomial law with parameters $\binom N2$ and $\pi$, whose mean $\binom N2\pi=Nj/2$ is an integer; by Lemma~\ref{st:XX.4} it equals $Nj/2$ with probability at least $1/(\binom N2+1)\ge N^{-2}$. Given this, the graph is uniform among the graphs with $Nj/2$ edges, hence uniform on the $j$-regular graphs, which is the second claim. Let $g(\mathbf y)$ be the number of graphs on $[N]$ with degree sequence $\mathbf y=(y_1,\dots,y_N)$; we show that the constant sequence $(j,\dots,j)$ maximises $g$ among the sequences with sum $Nj$. Let $y_1\ge y_2+2$. Fix the status of all pairs other than $\{1,w\},\{2,w\}$ ($w\ge3$), and for every $w\ge3$ the number of its neighbours in $\{1,2\}$. Let $c'$ be the number of $w$ adjacent to both $1$ and $2$, $\varepsilon'=1$ if $12$ is an edge and $0$ otherwise, and $X'$ the set of $w$ with exactly one neighbour in $\{1,2\}$, $x=|X'|$. The degrees of the vertices $w\ge3$ are now determined, and the completions in which $1$ and $2$ have degrees $y_1,y_2$ correspond to the subsets of $X'$ of size $i=y_1-c'-\varepsilon'$ (the vertices joined to $1$), where $x-i=y_2-c'-\varepsilon'$; there are $\binom xi$ of them. Since $i\ge x-i+2$, we have $\binom x{i-1}\ge\binom xi$, and $\binom x{i-1}$ is the number of completions with degrees $y_1-1,y_2+1$ for the same data. Summing over the data, $g(\mathbf y)\le g(\mathbf y')$ with $\mathbf y'=(y_1-1,y_2+1,y_3,\dots,y_N)$. Each such step decreases $\sum_iy_i^2$, and the only sequence with sum $Nj$ whose terms differ pairwise by at most $1$ is the constant one. Hence $g(j,\dots,j)\ge g(\mathbf y)$ for every sequence with sum $Nj$; as there are at most $N^N$ such sequences (with terms in $\{0,\dots,N-1\}$), the graph is $j$-regular with conditional probability at least $N^{-N}$.

(b) \emph{Independent model.} For unit vectors $x,y$, $x^\T(A-\pi J_0)y=\sum_{i<i'}(A_{ii'}-\pi)(x_iy_{i'}+x_{i'}y_i)$ is, under $\mathbb G(N,\pi)$, a sum of independent centred variables with ranges of lengths $c_{ii'}=|x_iy_{i'}+x_{i'}y_i|$, where $\sum c_{ii'}^2\le2\sum_{i\ne i'}x_i^2y_{i'}^2\le2$. By Lemma~\ref{st:XX.1}, $\PP(|x^\T(A-\pi J_0)y|\ge t)\le2\e^{-t^2}$. With the set $\mathcal N$ of Lemma~\ref{st:XX.3} ($|\mathcal N|\le9^N$ and $\|M'\|_\op\le2\max_{x,y\in\mathcal N}|x^\T M'y|$ for every real $N\times N$ matrix $M'$), we get $\PP_{\mathbb G(N,\pi)}(\|A-\pi J_0\|_\op>N^{0.65})\le2\cdot81^N\e^{-N^{1.3}/4}$.

\emph{Conditioning and tilting.} By (a), $\mu_j(\mathcal A)\le N^{N+2}\,\PP_{\mathbb G(N,\pi)}(\mathcal A)$ for every event $\mathcal A$. By Lemma~\ref{st:II.6}(a), $|sV|\le Cj^{1+\omega}(N/j+1)\le2CN^{1+\omega}$, so $\nu(\mathcal A)\le\e^{4CN^{1+\omega}}\mu_j(\mathcal A)$. Altogether the probability in \eqref{eq:s19} is at most $2\cdot81^NN^{N+2}\e^{4CN^{1+\omega}}\e^{-N^{1.3}/4}\le\e^{-N^{1.3}/10}$ for $N\ge N_0$, since $\omega<1/4$. Finally $Y=A-\pi J_0$ if $j\le D/2$, and $Y=J_0-A-(1-\pi)J_0=-(A-\pi J_0)$ if $j>D/2$.
\end{proof}

\begin{lemma}\label{st:II.9}
Assume $k\ge1$. Let $x,y,x',y'$ be distinct vertices, $E_0$ a set of $r$ pairs containing $xy$ and $x'y'$, and $\mathcal K$ the event that $E_0\subset A_*$ and that $xy',x'y$ are not edges of $A_*$ (so that the switching of $A_*$ on $x,y,x',y'$ is defined); let $G'$ be the image of $G$ on $\mathcal K$. Then
\begin{equation}\label{eq:s18}
 \E_\nu\big[\ind_{\mathcal K}\,s|\delta V|\big]\le C_r\,\pi_*^r\,\mathcal E,
\end{equation}
for every fixed $r$ if $k<N^{1-\alpha}$, and for $r\le m_0$ if $k\ge N^{1-\alpha}$.
\end{lemma}

\begin{proof}
Since $|\delta V|\le\Gamma\sum_F|\delta T_F|$, it suffices to bound $\E_\nu[\ind_{\mathcal K}s|\delta T_F|]$ for each $F\in\mathcal F$ without adjacency loop. If $e\ge v+1$, then $s|\delta T_F|\le j^{1+\omega}Cj^{-3}\le Ck^{-2+\omega}$ by Lemma~\ref{st:II.6}(b) and $k\le j$, while $\PP_\nu(\mathcal K)\le\PP_\nu(E_0\subset A_*)\le8^r\pi_*^r$ by \eqref{eq:s17}. It remains to treat the patterns with $e+z=v$, for which $u=m$. Let $Q=\{xy,x'y',xy',x'y\}$ be the four pairs of the switching. The three ranges below cover all $k\ge1$.

\emph{Range 1: $j=k<N^{1-\alpha}$.} Then $A_*=A$ and $\pi_*=\pi$. If $z=1$, $s|\delta T_F|\le Cj^\omega/N$ by Lemma~\ref{st:II.6}(b), and \eqref{eq:s17} gives \eqref{eq:s18}. Let $e=v$. We show $\E_\nu[\ind_{\mathcal K}|\delta T_F|]\le C\pi^r(j^{-3}+(Nj)^{-1})$, which gives \eqref{eq:s18} after multiplication by $s\le j^{1+\omega}$. Call \emph{named} the vertices $x,y,x',y'$ and the elements of the pairs of $E_0$ (at most $4+2r$ vertices). On $\mathcal K$, as in the proof of Lemma~\ref{st:II.6}(b),
\[
 |\delta T_F|\le\frac2{j^mN^l}\sum_{\ell,P}\ \sum_{\phi:\,(\phi(a),\phi(b))=P}\ \prod_{\ell'}A_{\phi(\ell')},
\]
where $\ell=ab$ runs over the adjacency links, $P$ over the eight orientations of the pairs of $Q$, $\phi$ over the injective maps, and the product over the adjacency links $\ell'\ne\ell$ with at least one endpoint mapped to a non-named vertex (the \emph{kept} links). Indeed we bounded the other factors by $1$, and the kept links are not mapped into $Q$, so their factors are the same in $G$ and $G'$. Classify the maps $\phi$ by the set $T$ of vertices of $F$ other than $a,b$ mapped to named vertices, and by $\phi|_T$; there are boundedly many classes, and a class with $|T|=n_0$ contains at most $N^{v-2-n_0}$ maps. Let $f$ be the number of edges of $H$ with both endpoints in $T\cup\{a,b\}$; $f\ge1$ because of $ab$. The images of the $u-f$ kept links are distinct pairs (as $u=m$ and $\phi$ is injective), and they differ from the pairs of $E_0$, which have both elements named. Hence \eqref{eq:s17}, applied to the graph formed by $E_0$ and these images, gives $\E_\nu[\ind_{\{E_0\subset A\}}\prod_{\ell'}A_{\phi(\ell')}]\le C\pi^{r+u-f}$, and the class contributes, after division by $\pi^r$ and with $\pi\le2j/N$,
\[
 O\Big(\frac{N^{v-2-n_0}(j/N)^{u-f}}{j^mN^l}\Big)=O\Big(N^{v-u-l}j^{u-m}\cdot N^{-2-n_0}\Big(\frac Nj\Big)^f\Big)=O\Big(N^{-2-n_0}\Big(\frac Nj\Big)^f\Big),
\]
because $u+l\ge v$ and $u\le m$. The multigraph $F$ is connected with $e=v$, so its cycle space has dimension $e-v+1=1$. The graph formed by the edges of $H$ inside $T\cup\{a,b\}$ is a subgraph of the simple graph underlying $F$, so its cycle space has dimension at most $1$, and $f\le(n_0+2)-1+1=n_0+2$; if $n_0=0$, then $f=1$. Hence the classes with $n_0=0$ contribute $O(1/(Nj))$, and those with $n_0\ge1$ contribute $O(N^{-2-n_0}(N/j)^{n_0+2})=O(j^{-n_0-2})=O(j^{-3})$.

\emph{Range 2: $k=D-j<N^{1-\alpha}$.} Then $j\ge N/3$ and $A=J_0-A_*$. We show that $|\delta T_F|\le C(k+1)N^{-3}$ whenever the switching is defined. Then $s|\delta T_F|\le C(k+1)N^{-2+\omega}\le2CN^{-1-\alpha+\omega}\le2CN^{-1-\alpha/2}$, and \eqref{eq:s17} gives \eqref{eq:s18} for every fixed $r$. Order the adjacency links and telescope the product:
\[
 \delta T_F=\frac1{j^mN^{l+z}}\sum_\ell\ \sum_{\phi:\,\phi(\ell)\in Q}\big(A'_{\phi(\ell)}-A_{\phi(\ell)}\big)\prod_{\ell'<\ell}A'_{\phi(\ell')}\prod_{\ell'>\ell}A_{\phi(\ell')},
\]
where $A'$ is the adjacency matrix of $G'$. The maps $\phi$ sending two distinct adjacency links into $Q$ send at least three vertices of $F$ into $\{x,y,x',y'\}$ (distinct links join distinct pairs), so they number $O(N^{v-3})$, with terms bounded by $1$. For the other maps the mixed product equals $\prod_{\ell'\ne\ell}A_{\phi(\ell')}$. Hence, up to $O(N^{v-3})$, the double sum equals $\sum_\ell\sum_P(A'_P-A_P)\Omega_\ell(P)$, where $P=(w,w')$ runs over the eight orientations of the pairs of $Q$ and
\[
 \Omega_\ell(w,w')=\sum_{\phi:\,\phi(a)=w,\ \phi(b)=w'}\ \prod_{\ell'\ne\ell}A_{\phi(\ell')}.
\]
Expand $\prod_{\ell'\ne\ell}(1-A_{*,\phi(\ell')})$. The term $1$ gives $(N-2)_{v-2}$, independent of $(w,w')$. Every other term contains a factor $A_{*,\phi(\ell')}$; the link $\ell'$ has an endpoint outside $\{a,b\}$, since $\ell'\ne\ell$ and distinct links join distinct pairs, and placing the other vertices first and this endpoint last among the at most $k$ neighbours in $A_*$ of the image of the other endpoint bounds the term by $kN^{v-3}$. Since $\sum_P(A'_P-A_P)=2(-1-1+1+1)=0$, the main terms cancel, and $|\delta T_F|\le C(k+1)N^{v-3}/(j^mN^{l+z})\le C(k+1)N^{-3}$, because $j\ge N/3$ and $m+l+z=e+z=v$.

\emph{Range 3: $k\ge N^{1-\alpha}$.} Bound $\ind_{\{E_0\subset A_*\}}\le1$. Let $\mathcal K'\supset\mathcal K$ be the event that the switching on $x,y,x',y'$ is defined. By invariance of $\nu$ and of the $T_F$, $\E_\nu[\ind_{\mathcal K'}|\delta T_F|]$ does not depend on the ordered quadruple $(x,y,x',y')$ of distinct vertices; it is therefore equal to its average over a uniform such quadruple. The telescoping of Range 2 gives
\[
 |\delta T_F|\le\frac1{j^mN^{l+z}}\Big(\sum_{\ell,P}\big|\Omega_\ell(P)-N^{v-2}\pi^{m-1}\big|+CN^{v-3}\Big),
\]
since $\sum_P(A'_P-A_P)=0$ allows us to subtract the constant $N^{v-2}\pi^{m-1}$ from every $\Omega_\ell(P)$. For a uniform quadruple, each of the eight oriented pairs $P$ is uniform among the ordered pairs of distinct vertices. We show that \emph{on the event of \eqref{eq:s19}},
\begin{equation}\label{eq:loc-range3}
 \frac1{N^2}\sum_{w\ne w'}\big|\Omega_\ell(w,w')-N^{v-2}\pi^{m-1}\big|\le CN^{v-2.35}.
\end{equation}
Let $\varsigma(w,w')$ be the sign of $\Omega_\ell(w,w')-N^{v-2}\pi^{m-1}$, and $\varsigma(w,w)=0$. The sum in \eqref{eq:loc-range3} equals $\sum_\phi\varsigma(\phi(a),\phi(b))\prod_{\ell'\ne\ell}A_{\phi(\ell')}-N^{v-2}\pi^{m-1}\sum_{w,w'}\varsigma(w,w')$. Replacing the injective maps $\phi$ by all maps $V(F)\to[N]$ changes the first sum by $O(N^{v-1})$. Then replace the factors $A_{\phi(\ell')}$, $\ell'=cd\ne\ell$, one at a time by $\pi$. When the images of all vertices other than $c,d$ are fixed, no remaining factor involves both $c$ and $d$ (distinct links join distinct pairs, and $\{c,d\}\ne\{a,b\}$), so the remaining factors, including $\varsigma$, split as $g_1(\phi(c))g_2(\phi(d))$ with $|g_1|,|g_2|\le1$; and $|g_1^\T(A-\pi\ind\ind^\T)g_2|\le(N^{0.65}+1)N$ on the event of \eqref{eq:s19}, since $A-\pi\ind\ind^\T=(A-\pi J_0)-\pi I$. Summing over the images of the other $v-2$ vertices, each replacement costs $O(N^{v-0.35})$. After the $m-1$ replacements, the first sum has become $\pi^{m-1}N^{v-2}\sum_{w,w'}\varsigma(w,w')$, which cancels the second. This proves \eqref{eq:loc-range3}. Hence, on the event of \eqref{eq:s19}, the average of $|\delta T_F|$ over the quadruples is at most $C(N^{v-2.35}+N^{v-3})/(j^mN^{l+z})\le CN^{-2.35+\alpha m}$, because $j\ge k\ge N^{1-\alpha}$ and $m+l+z=v$. Off this event, $|\delta T_F|\le Cj^{-2}$ by Lemma~\ref{st:II.6}(b), and the event has probability at most $\e^{-N^{1.3}/10}$ by Lemma~\ref{st:II.8}. Therefore
\[
 \E_\nu\big[\ind_{\mathcal K}s|\delta T_F|\big]\le CN^{1+\omega}\big(N^{-2.35+\alpha m}+\e^{-N^{1.3}/10}\big).
\]
Since $\pi_*\ge N^{1-\alpha}/D\ge N^{-\alpha}$, we have $1\le N^{\alpha r}\pi_*^r$, and the right-hand side is at most $C\pi_*^rN^{-1.35+\omega+\alpha(m+r)}\le C\pi_*^rN^{-1-\alpha/2}$, because $m,r\le m_0$ and $\alpha(2m_0+1)+\omega\le0.35$ (indeed $\alpha(2m_0+1)<0.002$ and $\omega<\alpha/20$).
\end{proof}

We now turn to the centred moments $M(H')$, assuming $k\ge1$.

\begin{lemma}\label{st:II.1}
For every law on $j$-regular graphs invariant under relabelling of the vertices, in particular for $\nu$: $\E Y_f=0$ and $\E Y_f^2=\pi_*q_*$ for every pair $f$; $\E[Y_fY_{f'}]=-\pi_*q_*/(N-2)$ if the distinct pairs $f,f'$ share a vertex; and $\E[Y_fY_{f'}]=2\pi_*q_*/((N-2)(N-3))$ if they are disjoint. Hence $M(H')=0$ if $H'$ has one edge, and $|M(H')|\le C/k$ if $H'$ has two edges.
\end{lemma}

\begin{proof}
By invariance $\E\ind_f$ is the same for all pairs; as $A_*$ has $Nk/2$ edges, $\E\ind_f=k/(N-1)=\pi_*$, and $\E Y_f^2=\pi_*-\pi_*^2$. Let $c_{\rm inc}$ and $c_{\rm dis}$ be the two covariances, which do not depend on the pairs by invariance. The rows of $Y$ have sum $k-\pi_*(N-1)=0$, so $0=\E[Y_{xy}\sum_{w\ne x}Y_{xw}]=\pi_*q_*+(N-2)c_{\rm inc}$. The sum of $Y_{f'}$ over all pairs $f'$ also vanishes, so $0=\E[Y_f\sum_{f'}Y_{f'}]=\pi_*q_*+2(N-2)c_{\rm inc}+\binom{N-2}2c_{\rm dis}$. For two adjacent edges, $|M|\le\pi_*^{-2}\pi_*q_*/(N-2)\le D/(k(N-2))\le2/k$; for two disjoint edges, $|M|\le\pi_*^{-2}\cdot2\pi_*q_*/((N-2)(N-3))\le C/(kN)$.
\end{proof}

\begin{lemma}\label{st:II.2}
Let $H'$ be a graph with $h\ge1$ edges, $xy\in E(H')$, $x',y'$ two vertices outside $V(H')$, and $H^+=(H'\setminus\{xy\})\cup\{xy',y'x',x'y\}$ (the edge $xy$ replaced by a path of length three through two new vertices). Then
\begin{equation}\label{eq:s20}
 M(H')=-\frac{\pi_*}{q_*}M(H^+)+\sum_i\beta_iM(H_i)+O(\mathcal E),
\end{equation}
where the sum has eight terms, $\beta_i\in\{\pm1,\pm(q_*-\pi_*)/q_*,\pm\pi_*/q_*\}$ (so $|\beta_i|\le1$), and each $H_i$ is a \emph{leaf graph} (a graph with a vertex of degree one) with $h$, $h+1$ or $h+2$ edges. The error term uses \eqref{eq:s18} with $r\le h+1$; if $k\ge N^{1-\alpha}$ we assume $h\le m_0-1$, so that \eqref{eq:s18} applies.
\end{lemma}

\begin{proof}
Let $x_1,x_2,x_3,x_4$ be the entries of $Y$ on the pairs $xy,x'y',xy',x'y$, and $\ind_i=\pi_*+x_i$ the corresponding indicators. The switching on $x,y,x',y'$ is a bijection from the graphs whose $A_*$ has the configuration $(1,1,0,0)$ on these four pairs to those with the configuration $(0,0,1,1)$, and it leaves all other pairs unchanged. Let $f_0=\prod_{f\in E(H')\setminus\{xy\}}Y_f$, which does not involve the four pairs because $x',y'\notin V(H')$. With $\delta V$ the change of $V$ under the switching (Lemma~\ref{st:II.6}), the bijection gives exactly
\[
 \E_\nu\Big[f_0\big(\ind_1\ind_2(1-\ind_3)(1-\ind_4)-\ind_3\ind_4(1-\ind_1)(1-\ind_2)\big)\Big]=\E_\nu\big[f_0\,\ind_1\ind_2(1-\ind_3)(1-\ind_4)\,(1-\e^{s\delta V})\big].
\]
Since $s|\delta V|\le1$, $|1-\e^{s\delta V}|\le2s|\delta V|$. Bound $|f_0|\le\prod_{f\in E(H')\setminus\{xy\}}(\ind_f+\pi_*)$ and expand: for each $T\subset E(H')\setminus\{xy\}$, \eqref{eq:s18} with $E_0=T\cup\{xy,x'y'\}$ (so $r=|T|+2\le h+1$) bounds the contribution by $C\pi_*^{h-1-|T|}\pi_*^{|T|+2}\mathcal E$. So the right-hand side is $O(\pi_*^{h+1}\mathcal E)$. On the left, the polynomial identity
\begin{multline*}
 \ind_1\ind_2(1-\ind_3)(1-\ind_4)-\ind_3\ind_4(1-\ind_1)(1-\ind_2)\\
 =\pi_*q_*(x_1+x_2-x_3-x_4)+(q_*-\pi_*)(x_1x_2-x_3x_4)+(x_1+x_2)x_3x_4-x_1x_2(x_3+x_4)
\end{multline*}
is checked by expanding both sides in the $x_i$. The monomial $\pi_*q_*x_1$ gives $\pi_*q_*\cdot\pi_*^hM(H')$, and $x_2x_3x_4$ gives $\pi_*^{h+2}M(H^+)$. Each of the other eight monomials, multiplied by $f_0$, gives $\pi_*^{h'}M(H_i)$ for a graph $H_i$ with $h'\in\{h,h+1,h+2\}$ edges having a leaf: the monomials containing $x_2$ but not $x_3x_4$ have a leaf at $x'$ or $y'$, those containing $x_3$ but not $x_2$ a leaf at $y'$, and those containing $x_4$ but not $x_2$ a leaf at $x'$. Dividing by $\pi_*^{h+1}q_*$, with $q_*\ge\frac12$, gives \eqref{eq:s20} and the stated values of $\beta_i$.
\end{proof}

\begin{lemma}\label{st:II.3}
If a graph $H'$ with $h\ge2$ edges has a leaf $w$ with neighbour $x$, then
\[
 |M(H')|\le\frac CN\max|M(H'')|+\frac Ck\big(\max|M(H''_1)|+\max|M(H''_2)|\big),
\]
where the maxima run over boundedly many graphs: graphs $H''$ with $h$ edges and fewer vertices than $H'$, and graphs $H''_1$, $H''_2$ with $h-1$ and $h-2$ edges respectively (and $M(\varnothing)=1$).
\end{lemma}

\begin{proof}
By invariance, $M(H')$ does not change if $w$ is replaced by any of the $N-|V(H')|+1$ vertices outside $V(H')\setminus\{w\}$; average over them. As the rows of $Y$ have sum zero, the sum of $Y_{xw'}$ over these vertices $w'$ equals $-\sum_{z'}Y_{xz'}$, over $z'\in V(H')\setminus\{x,w\}$. If $xz'\notin E(H')$, the term is $\pm M$ of a graph with $h$ edges on $V(H')\setminus\{w\}$, with the factor $1/(N-|V(H')|+1)$. If $xz'\in E(H')$, use $Y_{xz'}^2=(1-2\pi_*)Y_{xz'}+\pi_*q_*$ (which follows from $\ind^2=\ind$): this gives moments of graphs with $h-1$ and $h-2$ edges, with factors $\pi_*^{-1}(1-2\pi_*)$ and $\pi_*^{-1}q_*$ in the normalisation of $M$, times $1/(N-|V(H')|+1)$; and $\pi_*^{-1}/(N-O(1))\le C/k$.
\end{proof}

\begin{lemma}\label{st:II.4}
For every graph $H'$ with $3\le h\le m_0-25$ edges, $M(H')=O(k^{-2}+\mathcal E)$. If $k<N^{1-\alpha}$, the condition $h\le m_0-25$ is not needed.
\end{lemma}

\begin{proof}
If $k<N^{1-\alpha}$, \eqref{eq:s17} and \eqref{eq:s18} hold for any fixed number of edges and prescribed pairs, so all the size conditions below are void; they only matter when $k\ge N^{1-\alpha}$, and their bookkeeping is summarised in Table~\ref{tab:loc-prescriptions}.

\emph{Step 0.} By \eqref{eq:loc-Mbound}, $|M(H'')|\le9^{h''}$ for every graph with $h''$ edges. Hence, by Lemmas~\ref{st:II.1} and~\ref{st:II.3}, $|M(L)|\le C/k$ for every leaf graph $L$ with at least two edges.

\emph{Step 1: $M(H'')=O(1/k+\mathcal E)$ for every graph $H''$ with $3\le h''$ edges, where $h''\le m_0-13$ if $k\ge N^{1-\alpha}$.} If $k<N^{1-\alpha}$, apply Lemma~\ref{st:II.2} $n_1=\lceil3/\alpha\rceil+1$ times in succession, each time to an edge of the path just inserted. This gives $M(H'')=(-\pi_*/q_*)^{n_1}M(H^{+n_1})+\sum(\text{leaf terms})+O(n_1\mathcal E)$, where $H^{+n_1}$ has $h''+2n_1$ edges and the leaf terms are boundedly many moments of leaf graphs with at least $h''$ edges, with coefficients of modulus at most $1$. Here $\pi_*/q_*\le3N^{-\alpha}$, so $(\pi_*/q_*)^{n_1}\le CN^{-3}\le Ck^{-2}$; together with Step 0 this gives the claim. If $k\ge N^{1-\alpha}$, apply Lemma~\ref{st:II.2} six times to the same path. The $i$-th application concerns a graph with $h''+2i-2\le h''+10$ edges and uses \eqref{eq:s18} with $r\le h''+11\le m_0$; it produces leaf graphs with at most $h''+12$ edges, which are $O(1/k)$ by Step 0. The final graph $H^{+6}$ has $h''+12$ edges and contains a path $x=w_0,w_1,\dots,w_{12},w_{13}=y$ whose twelve interior vertices do not belong to $V(H'')$. By invariance, $\pi_*^{h''+12}M(H^{+6})$ is the $\nu$-expectation of $\prod_{f\in E(H'')\setminus\{xy\}}Y_f$ times the average of the path product $Y_{w_0w_1}\cdots Y_{w_{12}w_{13}}$ over a uniform injection $(w_1,\dots,w_{12})$ into the set of $N-|V(H'')|$ vertices outside $V(H'')$. Such an injection is obtained exactly by choosing a uniform partition of this set into twelve parts $V_1,\dots,V_{12}$ of sizes differing by at most one and then $w_i$ uniform in $V_i$, independently: the resulting law is invariant under the permutations of the set and carried by the injections. For a fixed partition, the average of the path product over the $w_i$ is $(\prod_i|V_i|)^{-1}(YP_1YP_2\cdots P_{12}Y)_{xy}$, with $P_i$ the diagonal projection on $V_i$, which has modulus at most $CN^{-12}\|Y\|_\op^{13}$ (each part has at least $(N-|V(H'')|)/12-1\ge N/13$ elements for $N$ large, as $|V(H'')|\le2m_0$); the other factors have modulus at most $1$. On the event of \eqref{eq:s19}, $\|Y\|_\op\le N^{0.65}$, and outside that event the path average has modulus at most $1$, since $|Y_f|\le1$; so $\pi_*^{h''+12}|M(H^{+6})|\le CN^{-12+8.45}+\e^{-N^{1.3}/10}$; with $\pi_*\ge N^{-\alpha}$ and $\alpha(h''+12)\le\alpha m_0<10^{-3}$, $|M(H^{+6})|\le CN^{-3.55+10^{-3}}\le CN^{-3}$. This proves the claim.

\emph{Step 2: $M(L)=O(k^{-2}+\mathcal E/k)$ for every leaf graph $L$ with $3\le|E(L)|$ edges, where $|E(L)|\le m_0-13$ if $k\ge N^{1-\alpha}$.} In Lemma~\ref{st:II.3} for $L$, the graphs $H''$, $H''_1$ have at least two edges and at most $|E(L)|$ edges, so their moments are $O(1/k+\mathcal E)$ by Step 0 (leaf graphs), Lemma~\ref{st:II.1} (two edges) or Step 1 (the others); the graphs $H''_2$ have at least one edge, and their moments are $0$ or $O(1/k+\mathcal E)$. Hence $|M(L)|\le\frac CN(\frac1k+\mathcal E)+\frac Ck(\frac1k+\mathcal E)$, which is the claim since $k\le N$.

\emph{Step 3.} Let $3\le h\le m_0-25$. Repeat Step 1 for $H'$. The leaf graphs it produces have between $h$ and $h+12$ edges (between $h$ and $h+2n_1$ if $k<N^{1-\alpha}$), so they are $O(k^{-2}+\mathcal E/k)$ by Step 2, as $h+12\le m_0-13$. The remaining term is $O(N^{-3})\le O(k^{-2})$, and the errors are $O(\mathcal E)$. Hence $M(H')=O(k^{-2}+\mathcal E)$.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Use (range $k\ge N^{1-\alpha}$) & graph & edges & $r$ in \eqref{eq:s18}\\
\midrule
Step 3 on $H'$, $i$-th application of Lemma~\ref{st:II.2} ($i\le6$) & $H^{+(i-1)}$ & $\le h+10$ & $\le h+11$\\
leaf graphs produced in Step 3 & $H_i$ & $\le h+12$ & --\\
Step 2 on these leaf graphs (Lemma~\ref{st:II.3}) & $H'',H''_1,H''_2$ & $\le h+12$ & --\\
Step 1 on these graphs ($h''\le h+12$), $i$-th application & $H''^{+(i-1)}$ & $\le h+22$ & $\le h+23$\\
final terms of Step 1, bounded by \eqref{eq:s19} & $H''^{+6}$ & $\le h+24$ & --\\
Step 0, i.e.\ \eqref{eq:loc-Mbound}, on all graphs above & -- & $\le h+24$ & --\\
\bottomrule
\end{tabular}
\caption{Sizes in the proof of Lemma~\ref{st:II.4} when $k\ge N^{1-\alpha}$. Each use of \eqref{eq:s18} also imposes that the two pairs $xy'$, $x'y$ are absent, the constraint $r\le m_0$ of Lemma~\ref{st:II.9} bears only on the number $r$ of prescribed edges, not on these absent pairs. With $h\le m_0-25$, all values of $r$ are at most $m_0-2\le m_0$, and all exponents $\alpha\cdot(\text{edges})$ are at most $\alpha m_0<10^{-3}$. Bound \eqref{eq:s17} holds for any fixed number of edges.}
\label{tab:loc-prescriptions}
\end{table}

\begin{lemma}\label{st:II.5}
For every simple graph $H$ with $u\le m_0-32$ edges, $\iota$ of its pairs of edges sharing a vertex, placed on fixed vertices of $[N]$,
\[
 \PP_\nu(H\subset A)=\pi^u\Big(1-\iota\Big(\frac1j-\frac1D\Big)+O(j^{-1-2\omega})\Big).
\]
\end{lemma}

\begin{proof}
If $j=D$, then $G=K_N$, $\pi=1$ and $1/j-1/D=0$, so the formula is exact. Let $k\ge1$.

\emph{Case $j\le D/2$.} Then $A_*=A$, $\pi_*=\pi$, and $\prod_{f\in E(H)}(\pi+Y_f)=\sum_{H''\subset H}\pi^{u-|E(H'')|}\prod_{f\in E(H'')}Y_f$. The term $H''=\varnothing$ gives $\pi^u$, and the terms with one edge vanish in expectation. By Lemma~\ref{st:II.1}, a pair of edges sharing a vertex gives $\pi^{u-2}(-\pi q_*/(N-2))$, that is, relative to $\pi^u$, $-q_*/(\pi(N-2))=-(D-j)/(j(N-2))=-(\frac1j-\frac1D)\frac D{N-2}=-(\frac1j-\frac1D)+O(\frac1{jN})$; a disjoint pair gives relatively $2q_*/(\pi(N-2)(N-3))=O(1/(jN))$. The terms with $|E(H'')|\ge3$ give relatively $M(H'')=O(k^{-2}+\mathcal E)$ by Lemma~\ref{st:II.4} (here $|E(H'')|\le m_0-32$).

\emph{Case $j>D/2$.} Then $\ind_f(A)=1-\ind_f(A_*)=1-\pi_*-Y_f=\pi-Y_f$, as $1-\pi_*=1-(D-j)/D=\pi$. The same expansion, with signs $(-1)^{|E(H'')|}$, gives relatively, for a pair of edges sharing a vertex, $-\pi_*q_*/(\pi^2(N-2))=-\pi_*/(\pi(N-2))=-(D-j)/(j(N-2))$, the same value as before; for a disjoint pair $O(\pi_*/(\pi N^2))=O(N^{-2})$; and for $|E(H'')|=h''\ge3$, $(\pi_*/\pi)^{h''}M(H'')=(k/j)^{h''}O(k^{-2}+\mathcal E)$.

\emph{The error terms.} We have $1/(jN)\le j^{-2}$ and $(k/j)^{h''}k^{-2}\le k/j^3\le j^{-2}$. Moreover $(k/j)^3\mathcal E\le Cj^{-1-2\omega}$: indeed $(k/j)^3k^{-2+\omega}\le j^{-2+\omega}\le j^{-1-2\omega}$ (as $3\omega\le1$); $N^{-1-\alpha/2}\le j^{-1-\alpha/2}\le j^{-1-2\omega}$ (as $4\omega\le\alpha$); and if $j=k<N^{1-\alpha}$, then $N\ge j^{1/(1-\alpha)}\ge j^{1+\alpha}$, so $j^\omega/N\le j^{-1-\alpha+\omega}\le j^{-1-2\omega}$ (as $3\omega\le\alpha$). In the case $j\le D/2$ the factor $(k/j)^3$ equals $1$, and the same three bounds apply.
\end{proof}

\begin{corollary}\label{st:II.10}
Let $\mathcal F$ be a finite family of admissible patterns with $m(F)\le m_0-32$ for all $F\in\mathcal F$, and $\Gamma>0$. There are $C$ and $N_0$, depending only on $\mathcal F$, $\Gamma$, $m_0$, $\alpha$ and $\omega$, such that for $N\ge N_0$, uniformly for $N^{1/201}\le j\le D$ with $Nj$ even, $0\le s\le j^{1+\omega}$ and real coefficients $|\varkappa_F|\le\Gamma$,
\begin{equation}\label{eq:s16}
 |\E_\nu T_F-t_F|\le Cj^{-1-2\omega}\qquad(F\in\mathcal F),
\end{equation}
and
\begin{equation}\label{eq:s15}
 \E_{\mu_j}\exp\Big(\Gamma j^{1+\omega}\sum_{F\in\mathcal F}|T_F-t_F|\Big)\le C .
\end{equation}
In particular, for the family $\Jf$ (whose members are admissible, see Section~\ref{sec:coefficients}), $\E_{\mu_j}\exp(\Gamma j^{1+\omega}\Dev)=O_\Gamma(1)$ for every fixed $\Gamma>0$.
\end{corollary}

\begin{proof}
If $F$ has an adjacency loop, $T_F=t_F=0$. Otherwise, by invariance of $\nu$ and since the product in \eqref{eq:s11a} is the indicator that $\phi(H)\subset G$,
\[
 \E_\nu T_F=\frac{(N)_v}{j^mN^{l+z}}\,\PP_\nu(H\subset A),
\]
with $H=H(F)$ placed on any fixed $v$ vertices. Lemma~\ref{st:II.5} applies, since $u\le m\le m_0-32$, and gives
\[
 |\E_\nu T_F-t_F|\le\frac{(N)_v\pi^u}{j^mN^{l+z}}\,Cj^{-1-2\omega}\le C2^uN^{v-u-l-z}j^{u-m}j^{-1-2\omega}\le Cj^{-1-2\omega},
\]
using $\pi\le2j/N$, $u+l+z\ge v$ and $u\le m$. This is \eqref{eq:s16}.

For \eqref{eq:s15}, note that $\e^{\sum_F|y_F|}\le\prod_F(\e^{y_F}+\e^{-y_F})=\sum_\varepsilon\e^{\sum_F\varepsilon_Fy_F}$, the sum running over the $2^{|\mathcal F|}$ sign vectors $\varepsilon\in\{\pm1\}^{\mathcal F}$. Fix $\varepsilon$ and put $\Psi(s)=\log\E_{\mu_j}\exp\big(s\sum_F\Gamma\varepsilon_F(T_F-t_F)\big)$. Then $\Psi(0)=0$ and $\Psi'(s)=\E_{\nu_s}\big[\sum_F\Gamma\varepsilon_F(T_F-t_F)\big]$, where $\nu_s$ is the tilted law with $\varkappa_F=\Gamma\varepsilon_F$. By \eqref{eq:s16}, $|\Psi'(s)|\le C|\mathcal F|\Gamma j^{-1-2\omega}$ for $0\le s\le j^{1+\omega}$, so $\Psi(j^{1+\omega})\le Cj^{-\omega}\le C$. Summing over $\varepsilon$ gives \eqref{eq:s15} with the constant $2^{|\mathcal F|}\e^{C}$.
\end{proof}

\subsection{Cleaning}\label{ssec:loc-cleaning}

The analysis of Sections~\ref{sec:zerofree}--\ref{sec:local-proof} needs a small operator norm of the interaction matrix. As moments of $X$ of order $\lambda=j^{1+\epsilon}$ are needed, it does not suffice that a large norm is unlikely: we remove the dense spots and pay for their size.

In this subsection $0<\rho<\frac1{500}$, $N\ge N_0(\rho)$, $N^{1/201}\le j\le D$, $Nj$ is even, and $G\sim\mu_j$ has adjacency matrix $A$. Let
\[
 \Bm=\frac Aj-\frac{\ind\ind^\T}N,\qquad M=Nj^{-60\rho},
\]
so that $\Bm_C=\Bm_{C,C}$ for $C\subset[N]$, as in \S\ref{ssec:loc-integral}. For $U,V\subset[N]$ put $\Bm(U,V)=\sum_{u\in U,\,v\in V}\Bm_{uv}$ and $e(U,V)=\sum_{u\in U,\,v\in V}A_{uv}$ (a sum over ordered pairs), and let $e(S)$ be the number of edges of $G$ with both ends in $S$. For $S\subset[N]$ we write $n_S=|S|$, $C=[N]\setminus S$, and $r_v=|N_G(v)\cap S|$ for $v\in C$.

\begin{proposition}\label{st:XV}
There are a deterministic rule which assigns to every $j$-regular graph $G$ a set $S\subset[N]$ and a verdict, ``failure'' or ``no failure'', and the event $\Bad$ of failure, such that
\[
 \PP_{\mu_j}(\Bad)\le\exp(-Nj^{1-70\rho}),
\]
and such that, for $G\notin\Bad$, $n_S=|S|<M$ and $C=[N]\setminus S$ satisfies
\begin{equation}\label{eq:s21}
 \|\Bm_C\|_\op\le j^{-\rho},\qquad r_v\le j^{1-6\rho}\quad(v\in C).
\end{equation}
Moreover, with $W=\{v\in C:r_v\ge j^{1-12\rho}\}$, $R=\sum_{v\in W}r_v$ and $L_S={n_S}j^{1-6\rho}+R$,
\begin{equation}\label{eq:s22}
 \E_{\mu_j}\big[\ind_{\{G\notin\Bad,\ n_S>0\}}\,\e^{L_S}\big]\le\e^{-j^{1-7\rho}},
\end{equation}
and, for every $G\notin\Bad$,
\begin{equation}\label{eq:s24}
 \sum_{v\in C}\Big(\frac{r_v}j\Big)^2\le {n_S}j^{-12\rho}+Rj^{-1-6\rho}.
\end{equation}
\end{proposition}

The rule is the algorithm below; Proposition~\ref{st:XV} is proved at the end of the subsection.

\begin{lemma}\label{st:XV.1}
Let $C\subset[N]$ and $\theta>0$. If $|\Bm(U,V)|\le\theta\sqrt{|U||V|}$ for all $U,V\subset C$, then $\|\Bm_C\|_\op\le4\theta(1+\log N)$.
\end{lemma}

\begin{proof}
Let $x\in\R^C$ with $x\ge0$ and $|x|\le1$, with coordinates sorted as $x_1\ge\dots\ge x_n$ ($n=|C|$), and $x_{n+1}=0$. Then
\begin{multline*}
 \int_0^\infty\sqrt{|\{i:x_i\ge\tau\}|}\,\dif\tau=\sum_i(x_i-x_{i+1})\sqrt i=\sum_ix_i\big(\sqrt i-\sqrt{i-1}\big)\\
 \le\Big(\sum_{i\le n}\big(\sqrt i-\sqrt{i-1}\big)^2\Big)^{1/2}\le\Big(\sum_{i\le N}\frac1i\Big)^{1/2}\le(1+\log N)^{1/2},
\end{multline*}
by the Cauchy--Schwarz inequality and $(\sqrt i-\sqrt{i-1})^2=(\sqrt i+\sqrt{i-1})^{-2}\le1/i$. For unit vectors $x,y\in\R^C$ write $x=x^+-x^-$, $y=y^+-y^-$ with nonnegative parts, and $x^+=\int_0^\infty\ind_{U_\tau}\dif\tau$ with $U_\tau=\{i:x^+_i\ge\tau\}$, and similarly $y^+=\int_0^\infty\ind_{V_{\tau'}}\dif\tau'$. Then
\[
 |(x^+)^\T\Bm_Cy^+|=\Big|\int_0^\infty\!\!\int_0^\infty\Bm(U_\tau,V_{\tau'})\,\dif\tau\dif\tau'\Big|\le\theta\int_0^\infty\sqrt{|U_\tau|}\,\dif\tau\int_0^\infty\sqrt{|V_{\tau'}|}\,\dif\tau'\le\theta(1+\log N).
\]
The four terms of $x^\T\Bm_Cy$ give the claim.
\end{proof}

\begin{lemma}\label{st:XV.2}
If $j\le N/8$ and $F_0$ is a set of at most $Nj/32$ pairs of vertices, then $\PP_{\mu_j}(F_0\subset G)\le(2j/N)^{|F_0|}$.
\end{lemma}

\begin{proof}
As $j\le N/8<D/2$, we have $A_*=A$ and $k=j$. The law $\mu_j$ is uniform, so it satisfies the hypothesis of Lemma~\ref{st:II.7}(a) with $\kappa=1$, which gives the claim.
\end{proof}

\medskip\noindent\emph{The algorithm.} Start with $S=\varnothing$. While $n_S<M$, do the following.
\begin{enumerate}
\item[(i)] If some $v\in C$ has $r_v>j^{1-6\rho}$, add the smallest such $v$ to $S$.
\item[(ii)] Otherwise, if $\|\Bm_C\|_\op>j^{-\rho}$, let $(U,V)$ be the first pair, in a fixed order, of subsets of $C$ with
\begin{equation}\label{eq:s23}
 |\Bm(U,V)|>j^{-2\rho}\sqrt{|U||V|} ;
\end{equation}
such a pair exists by Lemma~\ref{st:XV.1}, because $4j^{-2\rho}(1+\log N)<j^{-\rho}$ for $j\ge N^{1/201}$ and $N\ge N_0$. Let $s=|U\cup V|$. If $s\ge M$, stop with a \emph{failure of type 1}; otherwise add $U\cup V$ to $S$.
\item[(iii)] Otherwise stop.
\end{enumerate}
If $n_S\ge M$ after an addition, stop with a \emph{failure of type 2}. Every addition increases $n_S$, so the algorithm stops.

\begin{lemma}\label{st:XV.3}
\textup{(a)} If \eqref{eq:s23} holds for $(U,V)$, then $\min(|U|,|V|)\ge j^{-4\rho}\max(|U|,|V|)/4$ and $\sqrt{|U||V|}\ge j^{-2\rho}s/4$, where $s=|U\cup V|$.

\textup{(b)} If moreover $s<M$, then $\Bm(U,V)>0$ and $e(U\cup V)\ge sj^{1-5\rho}$.

\textup{(c)} At every stage of the algorithm with $S\ne\varnothing$, $e(S)\ge {n_S}j^{1-6\rho}$; at a failure of type 2, $M\le n_S<2M$.

\textup{(d)} If there is no failure, the algorithm stops with $n_S<M$ and \eqref{eq:s21}, and \eqref{eq:s24} holds.
\end{lemma}

\begin{proof}
(a) The sums of the absolute values of the entries of a row or a column of $\Bm$ are at most $\frac jj+\frac NN=2$, so $|\Bm(U,V)|\le2\min(|U|,|V|)$. With \eqref{eq:s23}, $2\min>j^{-2\rho}\sqrt{\min\cdot\max}$, that is, $\min>j^{-4\rho}\max/4$. Then $\sqrt{|U||V|}\ge j^{-2\rho}\max/2\ge j^{-2\rho}s/4$, since $s\le2\max$.

(b) We have $|U||V|/N\le s^2/N<sM/N=sj^{-60\rho}$, while $j^{-2\rho}\sqrt{|U||V|}\ge sj^{-4\rho}/4>sj^{-60\rho}$. As $\Bm(U,V)=e(U,V)/j-|U||V|/N\ge-|U||V|/N$, \eqref{eq:s23} forces $\Bm(U,V)>0$, and then $e(U,V)/j\ge\Bm(U,V)>sj^{-4\rho}/4$. Each edge of $G$ inside $U\cup V$ is counted at most twice in $e(U,V)$, so $e(U\cup V)\ge e(U,V)/2\ge sj^{1-4\rho}/8\ge sj^{1-5\rho}$ for $N\ge N_0$.

(c) An addition of type (i) brings more than $j^{1-6\rho}$ edges between the new vertex and the old $S$. An addition of type (ii) is disjoint from $S$ and brings at least $sj^{1-5\rho}\ge sj^{1-6\rho}$ edges inside the new part, by (b). Induction gives $e(S)\ge {n_S}j^{1-6\rho}$. Before the last addition $n_S<M$, and an addition has fewer than $M$ vertices (one vertex in (i), $s<M$ in (ii)); hence $n_S<2M$ at a failure of type 2.

(d) Without failure the algorithm stops in (iii), with $n_S<M$; then neither (i) nor (ii) applies, which is \eqref{eq:s21}. For \eqref{eq:s24}: for $v\in C\setminus W$, $(r_v/j)^2\le r_vj^{1-12\rho}/j^2=r_vj^{-1-12\rho}$, and $\sum_{v\in C}r_v\le {n_S}j$ (each vertex of $S$ has $j$ neighbours); for $v\in W$, $(r_v/j)^2\le r_vj^{-1-6\rho}$ by \eqref{eq:s21}.
\end{proof}

\begin{lemma}\label{st:XV.4}
For $N\ge N_0$,
\[
 \PP_{\mu_j}\Big(\exists\,U,V\subset[N]:\ |U\cup V|\ge M,\ |\Bm(U,V)|>j^{-2\rho}\sqrt{|U||V|}\Big)\le\exp(-Nj^{1-69\rho}).
\]
\end{lemma}

\begin{proof}
Fix $U,V$ with $s=|U\cup V|\ge M$. Under $\mathbb G(N,\pi)$, $\pi=j/(N-1)$, the variable $e(U,V)=\sum_{\{u,v\}}c_{uv}A_{uv}$ is a sum over unordered pairs of independent terms, with $c_{uv}=\ind_{\{u\in U,v\in V\}}+\ind_{\{v\in U,u\in V\}}\in\{0,1,2\}$. Its mean $\pi(|U||V|-|U\cap V|)$ differs from $j|U||V|/N$ by at most $|U||V|\frac j{N(N-1)}+\pi s\le\frac{2js}{N-1}\le\frac{3js}N$, and its variance is at most $4\pi|U||V|\le4\pi s^2\le8js$. By Lemma~\ref{st:XV.3}(a), the event for $(U,V)$ forces $|e(U,V)-j|U||V|/N|=j|\Bm(U,V)|>j^{1-4\rho}s/4$, hence $|e(U,V)-\E e(U,V)|\ge j^{1-4\rho}s/4-3js/N\ge\lambda_0:=j^{1-4\rho}s/8$, as $24j^{4\rho}\le N$. By Lemma~\ref{st:XX.2} (with summands bounded by $2$ and variance bound $8js$), this has probability at most
\[
 2\exp\Big(-\frac{\lambda_0^2}{16js+4\lambda_0/3}\Big)\le2\exp\big(-c_2\,sj^{1-8\rho}\big)\le2\exp\big(-c_2Nj^{1-68\rho}\big)
\]
for an absolute constant $c_2>0$. There are at most $4^N$ pairs $(U,V)$, and by Lemma~\ref{st:II.8}(a), $\mu_j(\cdot)\le N^{N+2}\PP_{\mathbb G(N,\pi)}(\cdot)$. The total is at most $4^NN^{N+2}\cdot2\e^{-c_2Nj^{1-68\rho}}\le\e^{-Nj^{1-69\rho}}$ for $N\ge N_0$, since $j^{1-68\rho}\ge N^{1/402}$.
\end{proof}

\begin{lemma}\label{st:XV.5}
If $j>N/8$, there is no failure of type 2, and $n_S=0$ for $G\notin\Bad$. If $j\le N/8$, failures of type 2 have probability at most $\exp(-Nj^{1-67\rho})$, and \eqref{eq:s22} holds.
\end{lemma}

\begin{proof}
\emph{Case $j>N/8$.} For $0<n_S<2M$ we have $e(S)\le n_S^2/2<{n_S}j^{1-6\rho}$, because $n_S<2M\le16j^{1-60\rho}$ and $j^{54\rho}>8$. By Lemma~\ref{st:XV.3}(c), no stage with $S\ne\varnothing$ can occur. Since $r_v=0$ for all $v$ when $S=\varnothing$, the first step is either a failure of type 1 or the stop (iii) with $S=\varnothing$. In particular \eqref{eq:s22} holds trivially.

\emph{Case $j\le N/8$.} Fix $n_S\le2M$, a set $S$ with $|S|=n_S$, a set $W'\subset[N]\setminus S$ with $|W'|=w$, and an integer $R'$ with $wj^{1-12\rho}\le R'\le {n_S}j$ ($R'=0$ if $W'=\varnothing$); let $m'=\lceil {n_S}j^{1-6\rho}\rceil$. The event $\{e(S)\ge m',\ e(S,W')\ge R'\}$ requires that $G$ contains one of at most $\binom{n_S^2}{m'}\binom{{n_S}w}{R'}$ sets of $m'+R'$ pairs. Since $m'+R'\le {n_S}j^{1-6\rho}+1+{n_S}j\le4Nj^{1-60\rho}+1\le Nj/32$, Lemma~\ref{st:XV.2} and $\binom n{k'}\le(\e n/k')^{k'}$ bound its probability by
\[
 \binom{n_S^2}{m'}\binom{{n_S}w}{R'}\Big(\frac{2j}N\Big)^{m'+R'}\le\Big(\frac{2\e {n_S}j^{6\rho}}N\Big)^{m'}\Big(\frac{2\e {n_S}j^{12\rho}}N\Big)^{R'}\le\big(4\e j^{-54\rho}\big)^{m'}\big(4\e j^{-48\rho}\big)^{R'},
\]
using $n_S^2/m'\le {n_S}j^{-1+6\rho}$, ${n_S}w/R'\le {n_S}j^{-1+12\rho}$ and $n_S\le2Nj^{-60\rho}$. The choices of $S$ and $W'$ cost at most $N^{n_S+w}$, and, as $\log N\le201\log j$, $n_S\log N\le201m'\log j/j^{1-6\rho}$ and $w\log N\le201R'\log j/j^{1-12\rho}$. Hence, for $N\ge N_0$, the sum over $S$ and $W'$ of these probabilities is at most $\exp(-40\rho(m'+R')\log j)$.

\emph{Type 2.} By Lemma~\ref{st:XV.3}(c), a failure of type 2 requires a set $S$ with $M\le n_S<2M$ and $e(S)\ge m'$; take $W'=\varnothing$. As $m'\ge Mj^{1-6\rho}=Nj^{1-66\rho}$, the probability is at most $2M\e^{-40\rho Nj^{1-66\rho}\log j}\le\e^{-Nj^{1-67\rho}}$.

\emph{Bound \eqref{eq:s22}.} If $G\notin\Bad$ and $n_S>0$, then $n_S<M$, $e(S)\ge m'$ by Lemma~\ref{st:XV.3}(c), and $e(S,W)=R$ with $wj^{1-12\rho}\le R\le {n_S}j$, where $w=|W|$; moreover $L_S\le m'+R$. Splitting according to the values of $n_S$, $w$ and $R$ (at most $N^4$ triples) and of $S$ and $W$,
\[
 \E_{\mu_j}\big[\ind_{\{G\notin\Bad,\ n_S>0\}}\e^{L_S}\big]\le\sum_{n_S,w,R'}\e^{m'+R'}\e^{-40\rho(m'+R')\log j}\le N^4\e^{-30\rho j^{1-6\rho}\log j}\le\e^{-j^{1-7\rho}},
\]
because $m'\ge j^{1-6\rho}$ for $n_S\ge1$ and $40\rho\log j-1\ge30\rho\log j$ for $N\ge N_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{st:XV}]
The rule is the algorithm, and $\Bad$ is the event that it stops with a failure. A failure of type 1 produces a pair $(U,V)$ as in Lemma~\ref{st:XV.4}. By Lemmas~\ref{st:XV.4} and~\ref{st:XV.5}, $\PP_{\mu_j}(\Bad)\le\e^{-Nj^{1-69\rho}}+\e^{-Nj^{1-67\rho}}\le\e^{-Nj^{1-70\rho}}$ for $N\ge N_0$. The properties $n_S<M$, \eqref{eq:s21} and \eqref{eq:s24} are Lemma~\ref{st:XV.3}(d), and \eqref{eq:s22} is Lemma~\ref{st:XV.5}.
\end{proof}

\section{A zero-free disc after separating the constant direction}\label{sec:zerofree}

This section supplies the analytic input of the proof of Theorem~\ref{thm:local} that concerns the kept graph $G[C]$ produced by the cleaning. We study the homogeneous integrand $\Wh_C(t;P_v)$ of Lemma~\ref{st:XIV.4} for general site measures $P_v$. We show that it is a Gaussian integral with a small complex covariance, times explicit factors (identity \eqref{eq:s30}); that the remaining factor is a hard-core polymer gas without zero in the disc $|t|\le j^\tau$; and that its logarithm is an absolutely convergent sum of local terms (Theorem~\ref{thm:zf-disc}). In \S\ref{ssec:zf-boundary} we compare $\Wh_C(1;P_v)$ with $\Wh_C(1;P)$ when the measures $P_v$ differ from a common measure $P$ near the boundary of $C$ (Proposition~\ref{st:VII.4}).

Two facts make the interaction weak. After the constant direction has been separated by the real integral \eqref{eq:s28}, the interaction matrix $\Bm_C=A_{C,C}/j-\ind_C\ind_C^\T/N$ has small norm by \eqref{eq:s21}; and the edge factors $(1+y)\e^{-y}$ differ from $1$ only at second order in $y$. The structure of the argument is that of \cite[Appendix~A]{Mira} and \OF{Section~7}: a holomorphic Gaussian field with a real realisation (Lemma~\ref{st:I.1}), functions of the field which differ from $1$ only at order three (Lemma~\ref{lem:zf-derivatives}), a polymer gas obtained by interpolation of the covariance, and an induction on the number of sites which excludes zeros (Lemma~\ref{st:I.9}). The completion of the square (Lemma~\ref{st:I.10}) extends an identity of \cite[Lemma~3.5]{DW}. What is different is the interaction in the edge factors, the interpolation one site at a time instead of the tree formula of \cite{AR}, and the general site measures. The Gaussian tools (an interpolation identity for complex symmetric covariances, and a cluster expansion) are proved here in full. We use only classical facts from Section~\ref{sec:classical}: Gaussian calculus (Lemma~\ref{st:XX.5}), and basic integration theory and complex analysis (Lemmas~\ref{st:XX.10} and~\ref{st:XX.11}).

\subsection{Setting and statements}\label{ssec:zf-setting}

\emph{Standing assumptions.} Throughout this section $G$ is a $j$-regular graph on $[N]$ with adjacency matrix $A$, where $N^{1/201}\le j\le D$; thus $N\le j^{201}$. We are given $S\subset[N]$; we put $C=[N]\setminus S$, $r_v=|N_G(v)\cap S|$ for $v\in C$, and $\Bm_C=A_{C,C}/j-\ind_C\ind_C^\T/N$, and we assume
\begin{equation}\label{eq:zf-standing}
 \|\Bm_C\|_\op\le j^{-\rho},\qquad r_v\le j^{1-6\rho}\quad(v\in C),\qquad |S|\le Nj^{-60\rho}.
\end{equation}
The first two conditions are \eqref{eq:s21}; all three hold when the cleaning of Proposition~\ref{st:XV} does not fail. Here $0<\rho<\frac1{500}$ and $\tau=\rho^2/10^7$ are the global constants, and we put
\[
 k_0=\lceil 500/\rho\rceil,\qquad\text{so that}\qquad \tau k_0\le\rho/10^4,\qquad (\rho-\tau)k_0\ge499.9 .
\]
The letter $t$ denotes a complex parameter (the interaction strength); the size of $S$ is written $|S|$ or $n_S$.

\emph{Norms and constants.} For $w\in\C^n$, $|w|$ is the Euclidean norm; for $h\in\C^C$ we also use $\|h\|_1$, $\|h\|_2=|h|$ and $\|h\|_\infty$. For a matrix $M$, $\|M\|=\|M\|_\op$ is the operator norm, $\|M\|_{\infty\to\infty}=\max_u\sum_v|M_{uv}|$ and $\|M\|_{1\to1}=\max_v\sum_u|M_{uv}|$; $|M|$ is the matrix of the moduli of the entries, $M\circ M'$ the entrywise product, and inequalities between real matrices are entrywise. Every row of an $n\times n$ matrix has absolute sum at most $\sqrt n\,\|M\|$. All statements hold for $N\ge N_0$ (hence $j\ge j_0$). Unless said otherwise, the constants $C$ (which may change from line to line) and $N_0$ depend only on $\rho$ and on the constants $c_\star,C_\star$ of \eqref{eq:s29}; in \S\ref{ssec:zf-boundary} they may also depend on $\Delta$, $L_0$ and the constants of \eqref{eq:s35}.

\emph{Site families.} A \emph{site family} is a family $(P_v)_{v\in C}$ of complex Borel measures on $\C$ with $P_v[1]=1$, carried by $\{|\xi|\le j^{2\tau}\}$, whose means $m_v=P_v[\xi]$ satisfy $|m_v|\le j^{2\tau}$, and such that
\begin{equation}\label{eq:s29}
 \int\e^{c_\star|\xi-m_v|^2}\,|\dif P_v|(\xi)\le C_\star\qquad(v\in C),
\end{equation}
for constants $0<c_\star\le1\le C_\star$ independent of $N$; $|\dif P_v|$ is the total variation measure. We write $m=(m_v)_{v\in C}$, $V_v=P_v[(\xi-m_v)^2]$ (the algebraic variance) and $V=\operatorname{diag}(V_v)$. By \eqref{eq:s29}, $\int|\dif P_v|\le C_\star$ and, as $y\le\e^{y}$,
\[
 |V_v|\le\int|\xi-m_v|^2\,|\dif P_v|\le C_\star/c_\star=:K_0 .
\]
For instance, if $1\le a\le\Delta$ and $|x|\le c_0$, the constant family $P_v=\Lm_x$ is a site family, with $c_\star=1$ and $C_\star$ depending only on $\Delta$, by Lemma~\ref{st:XIV.3}(c).

\emph{The objects.} For $t\in\C$ with $|t|\le j^\tau$ put
\begin{equation}\label{eq:zf-OmegaSigma}
 \Omega=t\Bm_C,\qquad \Sigma=(I-\Omega V)^{-1}\Omega ;
\end{equation}
since $\|\Omega V\|\le K_0j^{\tau-\rho}\le\frac12$, $I-\Omega V$ is invertible and $\Sigma=\sum_{k\ge1}(\Omega V)^{k-1}\Omega$. The matrix $\Sigma$ is symmetric, because $(I-\Omega V)^{-1}\Omega=\Omega(I-V\Omega)^{-1}$. For $uv\in G[C]$ put $y_{uv}=t\xi_u\xi_v/j$ and $R_{uv}=(1+y_{uv})\e^{-y_{uv}}-1$, and for $v\in C$ and $w\in\C$ put
\[
 U_v(w,\xi)=\exp\big((\xi-m_v)w-V_vw^2/2\big).
\]
Recall (\S\ref{ssec:loc-integral}, before Lemma~\ref{st:XIV.4}) that
\[
 \Wh_C(t;P_v)=\bigotimes_{v\in C}P_v\Big[\e^{t\xi^\T\Bm_C\xi/2}\prod_{uv\in G[C]}(1+R_{uv})\Big];
\]
we use the same formula for complex measures $P_v$ of finite total variation and any mass, carried by $\{|\xi|\le j^{2\tau}\}$. For $h\in\C^C$ let
\begin{equation}\label{eq:zf-Xi}
 \Xi(h)=\E_\Sigma\bigotimes_{v\in C}P_v\Big[\prod_{v\in C}U_v(w_v+h_v,\xi_v)\prod_{uv\in G[C]}(1+R_{uv})\Big],
\end{equation}
where $\E_\Sigma$ is the holomorphic Gaussian expectation with covariance $\Sigma$ in the variables $w=(w_v)_{v\in C}$, defined in \S\ref{ssec:zf-gauss} (Definition~\ref{def:zf-EQ}). $\Xi$ also depends on $t$ and on the family $(P_v)$.

\begin{proposition}[Gaussian representation]\label{st:I.11}
Let $(P_v)$ be a site family and $|t|\le j^\tau$. Then $\Xi(h)$ is well defined for every $h\in\C^C$, analytic in $(t,h)$ for $|t|<j^\tau$, and
\begin{equation}\label{eq:s30}
 \Wh_C(t;P_v)=\det(I-\Omega V)^{-1/2}\,\exp\big(m^\T\Sigma m/2\big)\,\Xi(\Sigma m),
\end{equation}
where $\det(I-\Omega V)^{-1/2}=\exp\big(\frac12\sum_{k\ge1}\frac1k\tr(\Omega V)^k\big)$; this branch equals $1$ at $t=0$.
\end{proposition}

The proof is given in \S\ref{ssec:zf-square}. The covariance $\Sigma$ is small and has small row sums:

\begin{lemma}[norms of $\Sigma$]\label{st:VII.0}
Let $(P_v)$ be a site family.
\begin{enumerate}
\item[(a)] For $|t|\le j^\tau$, with $\delta=2j^{\tau-\rho}$ and $\alpha_R=\e j^{-2+10\tau}$,
\begin{equation}\label{eq:s31}
 \|\Sigma\|\le\delta,\qquad \|\Sigma\|_{\infty\to\infty}\le j^{\rho/1000},\qquad |R_{uv}|\le\alpha_R\quad\text{if }|\xi_u|,|\xi_v|\le j^{2\tau}.
\end{equation}
More precisely, the matrix $\Sigma^*$ with entries $\Sigma^*_{uv}=\sup_{|t|\le j^\tau}|\Sigma_{uv}|$ satisfies $\|\Sigma^*\|_{\infty\to\infty}\le j^{\rho/1000}$.
\item[(b)] For $|t|\le1$, $\|\Sigma\|_{\infty\to\infty}=\|\Sigma\|_{1\to1}\le C_\Sigma$ and
\begin{equation}\label{eq:s32}
 |\Sigma_{uv}|\le C_\Sigma K_{uv},\qquad K=\frac{\ind_C\ind_C^\T}N+\sum_{k=1}^{k_0}\Big(\frac{A_{C,C}}j+\frac{\ind_C\ind_C^\T}N\Big)^k,
\end{equation}
where $C_\Sigma=(2+2K_0)^{k_0+2}$. The matrix $K$ is symmetric and nonnegative, $\|K\|_{\infty\to\infty}\le2^{k_0+1}$, and $K_{uv}\le2^{k_0+1}/j$ for all $u,v$. In particular the matrix of the $\sup_{|t|\le1}|\Sigma_{uv}|$ has row sums at most $2^{k_0+1}C_\Sigma$.
\item[(c)] $\|\Bm_C\ind_C\|_1\le2|S|$ and $\|\Bm_C\ind_C\|_\infty\le j^{-6\rho}+|S|/N$. For $|t|\le1$, $\|\Sigma\ind_C\|_1\le C|S|$ and $\|\Sigma\ind_C\|_\infty\le C$. If $m_v=m$ for all $v\in C$, with $|m|\le M_0$, then $\|\Sigma m\|_\infty\le j^{-5\rho}$ for $|t|\le j^\tau$ and $N\ge N_0(\rho,K_0,M_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The row sums of $A_{C,C}$ are $j-r_v\le j$ and $|C|\le N$, so $\|\Bm_C\|_{\infty\to\infty}\le2$, and $|\Bm_C|\le A_{C,C}/j+\ind_C\ind_C^\T/N$. Split $\Sigma=\Sigma_\le+\Sigma_>$, where $\Sigma_\le=\sum_{k\le k_0}(\Omega V)^{k-1}\Omega$.

(a) As $\|\Omega V\|\le\frac12$, $\|\Sigma\|\le2\|\Omega\|\le2j^{\tau-\rho}$ and $\|\Sigma_>\|\le2(K_0j^{\tau-\rho})^{k_0}j^{\tau-\rho}\le j^{-499}$, uniformly in $|t|\le j^\tau$; so every entry of $\Sigma_>$ is at most $j^{-499}$, and, as $N\le j^{201}$, every row of $|\Sigma_>|$ has sum at most $j^{-298}$. Next, entrywise and uniformly in $|t|\le j^\tau$, $|\Sigma_\le|\le\sum_{k\le k_0}j^{\tau k}K_0^{k-1}|\Bm_C|^k$, a matrix with row sums at most $\sum_{k\le k_0}(2j^\tau)^k\max(1,K_0)^{k-1}\le Cj^{\tau k_0}\le Cj^{\rho/10^4}$. This gives the bounds on $\|\Sigma^*\|_{\infty\to\infty}$ and $\|\Sigma\|_{\infty\to\infty}$. On the supports, $|y_{uv}|\le j^{5\tau-1}\le1$, and $(1+y)\e^{-y}-1=\sum_{l\ge2}\kappa_ly^l$ with $\kappa_l=(-1)^l(1-l)/l!$, $|\kappa_l|\le1/(l-2)!$, so $|R_{uv}|\le\e|y_{uv}|^2\le\alpha_R$.

(b) For $|t|\le1$, $|(\Omega V)^{k-1}\Omega|\le K_0^{k-1}(A_{C,C}/j+\ind_C\ind_C^\T/N)^k$, while every entry of $\Sigma_>$ is at most $\|\Sigma_>\|\le2(K_0j^{-\rho})^{k_0}j^{-\rho}\le j^{-499}\le N^{-2}$. This gives \eqref{eq:s32}, as $\max(1,K_0)^{k_0}+1\le C_\Sigma$; the bound is uniform in $|t|\le1$. The row sums of $|\Sigma|$ are at most $\sum_{k\le k_0}2^k\max(1,K_0)^{k-1}+j^{-298}\le C_\Sigma$, and $\Sigma$ is symmetric. The entries of $A_{C,C}/j+\ind_C\ind_C^\T/N$ are at most $2/j$ and its row sums at most $2$, so the entries of its $k$-th power are at most $2^k/j$; summing over $k\le k_0$ and adding $1/N$ gives $K_{uv}\le2^{k_0+1}/j$, and similarly $\|K\|_{\infty\to\infty}\le1+\sum_{k\le k_0}2^k\le2^{k_0+1}$.

(c) For $v\in C$, $(\Bm_C\ind_C)_v=(j-r_v)/j-|C|/N=-r_v/j+|S|/N$. As $\sum_{v\in C}r_v\le j|S|$, $\|\Bm_C\ind_C\|_1\le2|S|$, and \eqref{eq:zf-standing} gives the bound on $\|\Bm_C\ind_C\|_\infty$. For $|t|\le1$, $(I-\Omega V)^{-1}=\sum_{k\ge0}(\Omega V)^k$ has $\|\cdot\|_{1\to1}$ and $\|\cdot\|_{\infty\to\infty}$ at most $\sum_{k\le k_0}(2K_0)^k+2\sqrt N(K_0j^{-\rho})^{k_0+1}\le C$, and $\Sigma\ind_C=(I-\Omega V)^{-1}t\Bm_C\ind_C$. For the last statement, by \eqref{eq:zf-standing}, $\|\Omega\ind_C\|_\infty\le j^\tau(j^{-6\rho}+j^{-60\rho})\le2j^{\tau-6\rho}$, and $\|\Omega V\|_{\infty\to\infty}\le2K_0j^\tau$. Hence $\|\Sigma_\le m\ind_C\|_\infty\le M_0\sum_{k\le k_0}(2K_0j^\tau)^{k-1}2j^{\tau-6\rho}\le Cj^{\tau k_0-6\rho}\le Cj^{-6\rho+\rho/10^4}$, and $\|\Sigma_>m\ind_C\|_\infty\le M_0j^{-298}$. Both are small compared with $j^{-5\rho}$.
\end{proof}

The main result of this part is the following. The cluster sums and the bound \eqref{eq:zf-clusterbound} are described in Proposition~\ref{st:I.13}.

\begin{theorem}[zero-free disc]\label{thm:zf-disc}
Let $(P_v)$ be a site family.
\begin{enumerate}
\item[(a)] For $|t|\le j^\tau$ and $\|h\|_\infty\le j^{-\rho/2}$, $\Xi(h)\ne0$. There is a logarithm $\log\Xi(h)$, continuous, analytic in $h$ on $\|h\|_\infty<j^{-\rho/2}$ for each such $t$, and analytic in $(t,h)$ for $|t|<j^\tau$, $\|h\|_\infty<j^{-\rho/2}$, which vanishes at $(t,h)=(0,0)$ and satisfies $|\log\Xi(h)|\le|C|/10$. It is the absolutely convergent cluster sum of Proposition~\ref{st:I.13}, whose terms depend on $h$ only through the coordinates $h_v$ with $v$ in their supports, and which satisfies \eqref{eq:zf-clusterbound}.
\item[(b)] The same holds for $|t|\le1$ and $\|h\|_\infty\le c_1$ (analyticity in $h$ on $\|h\|_\infty<c_1$ for each such $t$), where $c_1\in(0,\frac14]$ is the constant of Corollary~\ref{st:I.14}.
\item[(c)] If $P_v=P$ for all $v\in C$ and the mean $m$ of $P$ satisfies $|m|\le M_0$, then $\Wh_C(t;P)\ne0$ for $|t|\le j^\tau$, and the logarithm of $\Wh_C(t;P)$ which vanishes at $t=0$ is analytic for $|t|<j^\tau$ and bounded there by $C(M_0)N$.
\end{enumerate}
\end{theorem}

In (a) nothing is assumed about the means $m_v$. This is why the identity \eqref{eq:s30} separates the factor $\Xi(\Sigma m)$, and why in \S\ref{ssec:zf-boundary} the factor $\Xi(0)$ is compared first. The proof of Theorem~\ref{thm:zf-disc} is completed in \S\ref{ssec:zf-cluster}.

\subsection{Holomorphic Gaussian expectations}\label{ssec:zf-gauss}

Let $I$ be a finite set and $Q$ a complex symmetric $I\times I$ matrix; $Q$ need not be Hermitian. For a polynomial $f$ in the variables $w=(w_u)_{u\in I}$, $\E_Qf$ is defined by \emph{Wick's formula}: for a finite set $H$ and a map $a:H\to I$,
\begin{equation}\label{eq:zf-wick}
 \E_Q\prod_{e\in H}w_{a(e)}=\sum_{\pi}\prod_{\{e,e'\}\in\pi}Q_{a(e)a(e')},
\end{equation}
the sum over the perfect matchings $\pi$ of $H$ (it is $0$ if $|H|$ is odd), extended linearly. We call the elements of $H$ \emph{half-edges}; a pair of $\pi$ whose two half-edges sit at the same site $u$ carries $Q_{uu}$.

\begin{lemma}[real realisation]\label{st:I.1}
Let $\delta>0$ and $\|Q\|\le\delta$. The real symmetric matrix
\[
 K_Q=\delta I_{2|I|}+\frac12\begin{pmatrix}\Re Q&\Im Q\\ \Im Q&-\Re Q\end{pmatrix}
\]
has its spectrum in $[\delta/2,3\delta/2]$. Let $(X,Y)$ be a centred real Gaussian vector on $\R^I\times\R^I$ with covariance $K_Q$, and $\eta=X+\mathrm iY$. Then $\E[\eta_u\eta_v]=Q_{uv}$, $\E f(\eta)=\E_Qf$ for every polynomial $f$, and $\E\e^{\zeta^\T\eta}=\e^{\zeta^\T Q\zeta/2}$ for $\zeta\in\C^I$. The density of $(X,Y)$ is at most $3^{|I|}$ times the density of $2|I|$ independent centred real Gaussian variables of variance $3\delta/2$.
\end{lemma}

We call $\eta$ a \emph{realisation of $Q$ with parameter $\delta$}, and the law of $2|I|$ independent centred Gaussians of variance $3\delta/2$ the \emph{reference law} $\PP_\delta$ (expectation $\E_\delta$).

\begin{proof}
Write $Q=Q_1+\mathrm iQ_2$ with $Q_1,Q_2$ real symmetric. For $v=x+\mathrm iy\in\C^I$, $Q\bar v=(Q_1x+Q_2y)+\mathrm i(Q_2x-Q_1y)$; so the real matrix $\begin{pmatrix}Q_1&Q_2\\Q_2&-Q_1\end{pmatrix}$ represents the $\R$-linear map $v\mapsto Q\bar v$ of $\C^I\simeq\R^{2|I|}$, and its norm is at most $\|Q\|\le\delta$. This gives the spectrum of $K_Q$. Next $\E[\eta\eta^\T]=\E XX^\T-\E YY^\T+\mathrm i(\E XY^\T+\E YX^\T)=Q_1+\mathrm iQ_2$. For $\zeta\in\C^I$, $\zeta^\T\eta=(\zeta,\mathrm i\zeta)\cdot(X,Y)$, and Lemma~\ref{st:XX.5}(a) gives $\E\e^{\zeta^\T\eta}=\exp\big(\frac12(\zeta,\mathrm i\zeta)^\T K_Q(\zeta,\mathrm i\zeta)\big)=\e^{\zeta^\T Q\zeta/2}$. Isserlis' formula (Lemma~\ref{st:XX.5}(b)) for the linear forms $\eta_u$ of $(X,Y)$ gives \eqref{eq:zf-wick} for $\eta$. Finally, by Lemma~\ref{st:XX.5}(c), the density of $(X,Y)$ at $z\in\R^{2|I|}$ is $(2\pi)^{-|I|}(\det K_Q)^{-1/2}\e^{-z^\T K_Q^{-1}z/2}\le(2\pi)^{-|I|}(\delta/2)^{-|I|}\e^{-|z|^2/(3\delta)}=3^{|I|}(3\pi\delta)^{-|I|}\e^{-|z|^2/(3\delta)}$.
\end{proof}

Under $\PP_\delta$, each $|\eta_u|^2$ is a sum of two squares of centred Gaussians of variance $3\delta/2$, so that, by Lemma~\ref{st:XX.5}(d),
\begin{equation}\label{eq:zf-refmoment}
 \E_\delta\e^{\gamma|\eta|^2}=(1-3\gamma\delta)^{-|I|}\qquad(0\le3\gamma\delta<1).
\end{equation}

\begin{lemma}[entire functions of Gaussian growth]\label{lem:zf-entire}
\textup{(a)} Let $f$ be entire on $\C^n$ with $|f(w)|\le C_f\e^{\gamma|w|^2}$, and $f=\sum_\alpha c_\alpha w^\alpha$ its Taylor series. Then $\sum_\alpha|c_\alpha||w^\alpha|\le2^{n/2}C_f\e^{2\e\gamma|w|^2}$. If $n=1$, then $|f^{(r)}(w)|\le r!\,\e^{2\gamma}C_f\,\e^{2\gamma|w|^2}$ for $r\ge0$.

\textup{(b)} Let moreover $\|Q\|\le\delta$, $12\e\gamma\delta<1$, and let $\eta$ be a realisation of $Q$ with a parameter $\delta'\in[\|Q\|,\delta]$. Then $f(\eta)$ is integrable and $\E f(\eta)=\lim_{k\to\infty}\E_Qf_{\le k}$, where $f_{\le k}=\sum_{|\alpha|\le k}c_\alpha w^\alpha$.

\textup{(c)} Let $\Theta\subset\C^p$ be open, $Q(\theta)$ holomorphic on $\Theta$ with $\|Q(\theta)\|\le\delta$, and $f(w;\theta)$ holomorphic on $\C^n\times\Theta$ with $|f(w;\theta)|\le C_{\Theta'}\e^{\gamma|w|^2}$ for $\theta$ in each compact $\Theta'\subset\Theta$, where $12\e\gamma\delta<1$. Then $\theta\mapsto\E f(\eta_\theta;\theta)$, $\eta_\theta$ a realisation of $Q(\theta)$, is holomorphic on $\Theta$.
\end{lemma}

\begin{definition}\label{def:zf-EQ}
In the situation of Lemma~\ref{lem:zf-entire}(b) we put $\E_Qf=\E f(\eta)$. By (b) this does not depend on the realisation, and it agrees with \eqref{eq:zf-wick} for polynomials.
\end{definition}

\begin{proof}[Proof of Lemma~\ref{lem:zf-entire}]
(a) Cauchy's inequality (Lemma~\ref{st:XX.11}(a)) on the polydisc of radii $\varrho_l$ gives $|c_\alpha|\le C_f\e^{\gamma\sum_l\varrho_l^2}\prod_l\varrho_l^{-\alpha_l}$. Taking $\varrho_l=(\alpha_l/2\gamma)^{1/2}$ when $\alpha_l\ge1$, and letting $\varrho_l\to0$ when $\alpha_l=0$, we get $|c_\alpha|\le C_f\prod_{l:\alpha_l\ge1}(2\e\gamma/\alpha_l)^{\alpha_l/2}\le C_f\prod_l(2\e\gamma)^{\alpha_l/2}/\sqrt{\alpha_l!}$, since $k^k\ge k!$. By the Cauchy--Schwarz inequality, for $x\ge0$, $\sum_kx^k/\sqrt{k!}\le(\sum_k2^kx^{2k}/k!)^{1/2}(\sum_k2^{-k})^{1/2}=\sqrt2\,\e^{x^2}$. Hence $\sum_\alpha|c_\alpha||w^\alpha|\le C_f\prod_l\sqrt2\,\e^{2\e\gamma|w_l|^2}$. For $n=1$, Cauchy's inequality on the circle of radius $1$ around $w$ gives $|f^{(r)}(w)|\le r!\,C_f\e^{\gamma(|w|+1)^2}\le r!\,C_f\e^{2\gamma}\e^{2\gamma|w|^2}$.

(b) By (a), $|f_{\le k}|$ and $|f|$ are at most $2^{n/2}C_f\e^{2\e\gamma|w|^2}$, and $f_{\le k}\to f$ pointwise. By Lemma~\ref{st:I.1} and \eqref{eq:zf-refmoment}, $\E\e^{2\e\gamma|\eta|^2}\le3^n\E_{\delta'}\e^{2\e\gamma|\eta|^2}<\infty$, since $6\e\gamma\delta'<1$. Dominated convergence (Lemma~\ref{st:XX.10}(b)) and Lemma~\ref{st:I.1} give $\E f(\eta)=\lim_k\E f_{\le k}(\eta)=\lim_k\E_Qf_{\le k}$.

(c) For each $k$, $\E_{Q(\theta)}f_{\le k}(\cdot;\theta)$ is holomorphic: by \eqref{eq:zf-wick} it is a polynomial in the entries of $Q(\theta)$ and in the Taylor coefficients $c_\alpha(\theta)$, which are holomorphic in $\theta$ by Cauchy's integral formula. On a compact $\Theta'$, the proof of (a) bounds $|c_\alpha(\theta)|$ by $C_{\Theta'}\prod_l(2\e\gamma)^{\alpha_l/2}/\sqrt{\alpha_l!}$, uniformly in $\theta$. Using realisations with parameter $\delta$ and Lemma~\ref{st:I.1},
\[
 \big|\E f(\eta_\theta;\theta)-\E_{Q(\theta)}f_{\le k}(\cdot;\theta)\big|\le3^n\,\E_\delta\Big[\sum_{|\alpha|>k}C_{\Theta'}\prod_l\frac{(2\e\gamma)^{\alpha_l/2}|\eta_l|^{\alpha_l}}{\sqrt{\alpha_l!}}\Big],
\]
which tends to $0$ by dominated convergence, uniformly on $\Theta'$. A locally uniform limit of holomorphic functions is holomorphic (Lemma~\ref{st:XX.11}(b)).
\end{proof}

\subsection{An interpolation identity}\label{ssec:zf-interp}

The only property of the Gaussian expectations $\E_Q$ used to build the polymer gas is the way they depend on $Q$.

\begin{lemma}[Gaussian interpolation]\label{st:zf-interp}
Let $I$ be a finite set and $f_u$ $(u\in I)$ entire functions of one variable with $|f_u(w)|\le C_g\e^{\gamma|w|^2}$. Let $Q_0,Q_1$ be complex symmetric $I\times I$ matrices, $Q_1$ with zero diagonal, such that $\|Q_0+sQ_1\|\le\delta$ for $0\le s\le1$, where $48\e^2\gamma\delta<1$. Then
\[
 \E_{Q_0+Q_1}\prod_{u\in I}f_u(w_u)-\E_{Q_0}\prod_{u\in I}f_u(w_u)
 =\int_0^1\sum_{\{u,v\}\subset I}(Q_1)_{uv}\,\E_{Q_0+sQ_1}\Big[f_u'(w_u)f_v'(w_v)\prod_{y\ne u,v}f_y(w_y)\Big]\dif s .
\]
\end{lemma}

\begin{proof}
Put $Q_s=Q_0+sQ_1$. First let $f_u(w)=w^{n_u}$, and take $n_u$ half-edges at each site $u$. By Wick's formula \eqref{eq:zf-wick}, $\E_{Q_s}\prod_uw_u^{n_u}$ is a sum over perfect matchings of the half-edges of the products of the entries of $Q_s$. Its derivative in $s$ is obtained by choosing one pair of the matching and replacing its factor by the corresponding entry of $Q_1$; that pair joins two distinct sites $u,v$, since $Q_1$ has zero diagonal. There are $n_un_v$ ways to choose such a pair at $\{u,v\}$, and the remaining pairs form an arbitrary perfect matching of the other half-edges. So the derivative is $\sum_{\{u,v\}}(Q_1)_{uv}\,n_un_v\,\E_{Q_s}\big[w_u^{n_u-1}w_v^{n_v-1}\prod_{y\ne u,v}w_y^{n_y}\big]$. This proves the identity for monomials, hence for polynomials, both sides being multilinear in $(f_u)$. In general, apply it to the Taylor truncations $f_{u,\le k}$, whose derivatives are Taylor truncations of $f_u'$. By Lemma~\ref{lem:zf-entire}(a), all the truncations of $f_u$ and $f_u'$ are bounded by $\sqrt2\,\e^{2\gamma}C_g\e^{4\e\gamma|w|^2}$. Let $\eta_s$ be a realisation of $Q_s$ with parameter $\delta$; its density is at most $3^{|I|}$ times that of the reference law $\PP_\delta$ (Lemma~\ref{st:I.1}), under which the products of these bounds are integrable by \eqref{eq:zf-refmoment}, as $12\e\cdot4\e\gamma\delta<1$. So, by dominated convergence, all the expectations for the truncations converge to those for the $f_u$, boundedly in $s$; let $k\to\infty$.
\end{proof}

\subsection{Completing the square}\label{ssec:zf-square}

\begin{lemma}[holomorphic completion of the square]\label{st:I.10}
Let $n\ge1$, $K_1>0$ and $\delta_0>0$ with $\delta_0K_1\le\frac1{100}$, and let
\[
 \mathcal D=\big\{(Q,M,\mu):\ Q\in\mathrm{Sym}_n(\C),\ \|Q\|<\delta_0,\ M\ \text{diagonal},\ |M_{vv}|<K_1,\ \mu\in\C^n\big\}.
\]
Let $F$ be entire on $\C^n$ with $|F(w)|\le C_F\e^{\gamma_F|w|^2}$, where $100\e(\gamma_F+K_1+1)\delta_0<1$. Then on $\mathcal D$, with $\Sigma_Q=(I-QM)^{-1}Q$,
\begin{equation}\label{eq:zf-square}
 \E_Q\big[\e^{w^\T Mw/2+w^\T\mu}F(w)\big]=\det(I-QM)^{-1/2}\,\e^{\mu^\T\Sigma_Q\mu/2}\,\E_{\Sigma_Q}\big[F(w+\Sigma_Q\mu)\big],
\end{equation}
where $\det(I-QM)^{-1/2}=\exp\big(\frac12\sum_{k\ge1}\frac1k\tr(QM)^k\big)$.
\end{lemma}

\begin{proof}
(i) \emph{Both sides are defined and holomorphic on $\mathcal D$.} On the left, the function $w\mapsto\e^{w^\T Mw/2+w^\T\mu}F(w)$ is bounded by $C_F\e^{|\mu|^2}\e^{(K_1/2+\gamma_F+1)|w|^2}$, uniformly on compact subsets of $\mathcal D$, and $12\e(K_1/2+\gamma_F+1)\delta_0<1$; Lemma~\ref{lem:zf-entire}(c) applies. On the right, $\|QM\|\le\frac1{100}$, so $\Sigma_Q=\sum_{k\ge0}(QM)^kQ$ and the determinant factor are holomorphic, and $\|\Sigma_Q\|\le\frac{100}{99}\delta_0$; the function $w\mapsto F(w+\Sigma_Q\mu)$ is bounded by $C_F\e^{2\gamma_F|\Sigma_Q\mu|^2}\e^{2\gamma_F|w|^2}$, and $12\e\cdot2\gamma_F\cdot\frac{100}{99}\delta_0<1$; Lemma~\ref{lem:zf-entire}(c) applies again.

(ii) \emph{Equality for real positive definite $Q$ and real $M,\mu$.} Then the real Gaussian vector $N(0,Q)$ satisfies Wick's formula (Lemma~\ref{st:XX.5}(b)). If $|f(w)|\le C\e^{\gamma|w|^2}$ with $4\e\gamma\|Q\|<1$, the Taylor truncations of $f$ are dominated by $2^{n/2}C\e^{2\e\gamma|w|^2}$, which is integrable under $N(0,Q)$; so the expectation of $f$ under $N(0,Q)$ equals $\lim_k\E_Qf_{\le k}=\E_Qf$ by Lemma~\ref{lem:zf-entire}(b). This applies to both sides of \eqref{eq:zf-square}. Now $Q^{-1}-M=Q^{-1/2}(I-Q^{1/2}MQ^{1/2})Q^{-1/2}$ is positive definite, with inverse $\Sigma_Q$, and $Q^{-1}-M\ge(\delta_0^{-1}-K_1)I$; since $\gamma_F<\frac12(\delta_0^{-1}-K_1)$, all integrals below converge absolutely. Completing the square, $-\frac12w^\T\Sigma_Q^{-1}w+w^\T\mu=-\frac12(w-\Sigma_Q\mu)^\T\Sigma_Q^{-1}(w-\Sigma_Q\mu)+\frac12\mu^\T\Sigma_Q\mu$, and translating $w=w'+\Sigma_Q\mu$, Lemma~\ref{st:XX.5}(c) gives
\begin{multline*}
 \int_{\R^n}\frac{\e^{-w^\T Q^{-1}w/2+w^\T Mw/2+w^\T\mu}}{(2\pi)^{n/2}(\det Q)^{1/2}}F(w)\dif w\\
 =\Big(\frac{\det\Sigma_Q}{\det Q}\Big)^{1/2}\e^{\mu^\T\Sigma_Q\mu/2}\int_{\R^n}\frac{\e^{-w'^\T\Sigma_Q^{-1}w'/2}}{(2\pi)^{n/2}(\det\Sigma_Q)^{1/2}}F(w'+\Sigma_Q\mu)\dif w'.
\end{multline*}
Here $\det\Sigma_Q/\det Q=\det(I-QM)^{-1}$, and $\det(I-QM)=\det(I-Q^{1/2}MQ^{1/2})>0$; for real $QM$ of norm at most $\frac1{100}$ the series defines the positive square root.

(iii) \emph{Continuation.} $\mathcal D$ is connected (a product of convex sets), and the set of (ii) contains a nonempty open subset of the real form $\mathrm{Sym}_n(\R)\times\R^n\times\R^n$ of the parameter space (a neighbourhood of $(\frac{\delta_0}2I,0,0)$). A holomorphic function on a connected open set which vanishes on such a set vanishes identically (Lemma~\ref{st:XX.11}(c)).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{st:I.11}]
Let $\eta$ be a realisation of $\Omega$ with parameter $\delta_0=2j^{\tau-\rho}\ge\|\Omega\|$.

(a) For fixed $\xi\in\C^C$, $\e^{\xi^\T\Omega\xi/2}=\E\e^{\xi^\T\eta}$ by Lemma~\ref{st:I.1}.

(b) The measures $P_v$ have total variation at most $C_\star$ and are carried by $\{|\xi|\le j^{2\tau}\}$, and $|1+R_{uv}|\le2$ there by \eqref{eq:s31}. Hence $|\e^{\xi^\T\eta}\prod(1+R_{uv})|\le2^{|E(G[C])|}\e^{j^{2\tau}\sum_v|\eta_v|}$, which is integrable for the product of $\bigotimes_v|\dif P_v|$ and the law of $\eta$; by Fubini, $\Wh_C(t;P_v)=\E\big[\bigotimes_vP_v[\e^{\xi^\T\eta}\prod(1+R_{uv})]\big]$.

(c) Pointwise, $\e^{\xi^\T\eta}=\e^{\eta^\T m}\e^{\eta^\T V\eta/2}\prod_vU_v(\eta_v,\xi_v)$. Hence $\Wh_C(t;P_v)=\E\big[\e^{\eta^\T V\eta/2+\eta^\T m}F(\eta)\big]$ with
\[
 F(w)=\bigotimes_{v\in C}P_v\Big[\prod_{v\in C}U_v(w_v,\xi_v)\prod_{uv\in G[C]}(1+R_{uv})\Big].
\]
$F$ is entire (Lemma~\ref{st:XX.10}(c)), and as $|U_v(w,\xi)|\le\e^{2j^{2\tau}|w|+K_0|w|^2/2}$ on the supports and $2j^{2\tau}|w_v|\le j^{4\tau}+|w_v|^2$, $|F(w)|\le C_F\e^{(K_0+1)|w|^2}$ with $C_F=C_\star^{|C|}2^{|E(G[C])|}\e^{|C|j^{4\tau}}$. The last expectation is $\E_\Omega[\e^{w^\T Vw/2+w^\T m}F(w)]$ in the sense of Definition~\ref{def:zf-EQ}.

(d) Apply Lemma~\ref{st:I.10} with $n=|C|$, $Q=\Omega$, $M=V$, $\mu=m$, $K_1=K_0+1$, $\gamma_F=K_0+1$ and $\delta_0=2j^{\tau-\rho}$; its conditions hold for $j\ge j_0$, since $\|\Omega\|\le j^{\tau-\rho}<\delta_0$. We get \eqref{eq:s30}, with $\Xi(h)=\E_\Sigma[F(w+h)]$; this is the meaning of \eqref{eq:zf-Xi}. For every $h$, $|F(w+h)|\le C_F\e^{2(K_0+1)|h|^2}\e^{2(K_0+1)|w|^2}$ and $24\e(K_0+1)\delta<1$, so $\Xi(h)$ is well defined, and analytic in $(t,h)$ for $|t|<j^\tau$ by Lemma~\ref{lem:zf-entire}(c) ($\Sigma$ and $R_{uv}$ are holomorphic in $t$, and the bounds are locally uniform).
\end{proof}

\subsection{The polymer gas}\label{ssec:zf-polymers}

\emph{Derivative bounds.} For $v\in C$ put $1+g_v(w)=P_v[U_v(w,\cdot)]$.

\begin{lemma}\label{lem:zf-derivatives}
There is $C_d\ge K_0+1$, depending only on $c_\star,C_\star$, such that for every site family, $v\in C$, $z\in\C$ and $r\ge0$,
\begin{equation}\label{eq:zf-derivatives}
 \int|\partial_w^rU_v(z,\xi)|\,|\dif P_v|(\xi)\le C_d^{r+1}\sqrt{r!}\,\e^{C_d|z|^2},\qquad |g_v^{(r)}(z)|\le C_d^{r+1}\sqrt{r!}\,|z|^{(3-r)_+}\e^{C_d|z|^2}.
\end{equation}
In particular $g_v$ has a zero of order at least $3$ at $0$.
\end{lemma}

\begin{proof}
For $|\zeta|\le\varrho$, $|U_v(\zeta,\xi)|\le\exp(|\xi-m_v||\zeta|+K_0|\zeta|^2/2)\le\exp(c_\star|\xi-m_v|^2+\gamma_0|\zeta|^2)$ with $\gamma_0=1/(4c_\star)+K_0/2$. Cauchy's inequality on the circle of radius $\sqrt{r+1}$ around $z$, \eqref{eq:s29} and $|\zeta|^2\le2|z|^2+2(r+1)$ give $\int|\partial^r_wU_v(z,\xi)||\dif P_v|\le r!(r+1)^{-r/2}C_\star\e^{2\gamma_0(r+1)}\e^{2\gamma_0|z|^2}$, and $r!(r+1)^{-r/2}\le\sqrt{r!}$ because $r!\le(r+1)^r$. Next, $P_v[\e^{(\xi-m_v)w}]=1+V_vw^2/2+O(w^3)$ (mass $1$, mean $m_v$, variance $V_v$), so $1+g_v(w)=\e^{-V_vw^2/2}P_v[\e^{(\xi-m_v)w}]=1+O(w^3)$. For $r\ge1$, $g_v^{(r)}(z)=P_v[\partial_w^rU_v(z,\cdot)]$ obeys the first bound; for $r\le2$ and $|z|\le1$, Taylor's formula gives $|g_v^{(r)}(z)|\le|z|^{3-r}\max_{|\zeta|\le1}|g_v^{(3)}(\zeta)|$; for $|z|\ge1$, $|z|^{(3-r)_+}\ge1$, and $|g_v(z)|\le1+C_\star\e^{2\gamma_0}\e^{2\gamma_0|z|^2}$. All this gives \eqref{eq:zf-derivatives} for a suitable $C_d$.
\end{proof}

\emph{Insertions.} In \S\ref{ssec:zf-boundary} we need a slightly more general gas. Let $J\subset C$ and $z\in\C^J$. For $v\in J$ let $\nu_v$ be a complex measure of finite total variation carried by $\{|\xi|\le j^{2\tau}\}$, and $K_v(w,\xi)$ a continuous function on $\C\times\{|\xi|\le j^{2\tau}\}$, entire in $w$, such that, for some constants $C_{\mathrm{ins}}\ge1$ and $C_K<\infty$ (the latter may depend on $N$ and on all the data),
\begin{equation}\label{eq:zf-insertion}
 \int|\partial_w^rK_v(w,\xi)|\,|\dif\nu_v|(\xi)\le C_{\mathrm{ins}}^{r+1}\sqrt{r!}\,\e^{C_{\mathrm{ins}}|w|^2}\quad(r\ge0,\ w\in\C),\qquad |K_v(w,\xi)|\le C_K\e^{C_{\mathrm{ins}}|w|^2}.
\end{equation}
For $v\in C$ let $\kappa_v(w,\dif\xi)=U_v(w,\xi)P_v(\dif\xi)$ if $v\notin J$, and $\kappa_v(w,\dif\xi)=U_v(w,\xi)P_v(\dif\xi)+z_vK_v(w,\xi)\nu_v(\dif\xi)$ if $v\in J$, and put
\begin{equation}\label{eq:zf-Xiz}
 \Xi_z(h)=\E_\Sigma\int\prod_{v\in C}\kappa_v(w_v+h_v,\dif\xi_v)\prod_{uv\in G[C]}(1+R_{uv}),
\end{equation}
meaning, as in \eqref{eq:zf-Xi}, $\E_\Sigma$ applied to the entire function of $w$ obtained after integration in $\xi$. It is affine in each $z_v$, and $\Xi_z=\Xi$ if $J=\varnothing$ or $z=0$. We put $k_v(w)=\int K_v(w,\xi)\,\nu_v(\dif\xi)$ for $v\in J$.

\emph{The interpolated integrals.} In the rest of this subsection $|t|\le j^\tau$, $\|h\|_\infty\le1$, $J$, $z$ and $(\nu_v,K_v)_{v\in J}$ are as above, $\delta=2j^{\tau-\rho}$ (so that $\|\Sigma\|\le\delta$ by Lemma~\ref{st:VII.0}(a)), and $E$ is the edge set of $G[C]$. Let $Y\subset C$, $n=(n_v)\in\mathbb N^Y$, $Q$ a complex symmetric $C\times C$ matrix with $\|Q\|\le\delta$, $\theta\in[0,1]^E$, and $F$ a set of edges of $G[Y]$. Put
\begin{equation}\label{eq:zf-T}
 T_Y(n,Q,\theta,F)=\E_Q\int\prod_{v\in Y}\partial_w^{n_v}\kappa_v(w_v+h_v,\dif\xi_v)\prod_{e\in F}R_e\prod_{e\in E(G[Y])}(1+\theta_eR_e),
\end{equation}
where $\E_Q$ acts on $(w_v)_{v\in Y}$ with the covariance $Q_{Y\times Y}$, and $Z(Y)=T_Y(0,\Sigma,1,\varnothing)$, $Z(\varnothing)=1$. By definition, $\Xi_z(h)=Z(C)$. For $X\subset C$ and $0\le s\le1$ let $Q^{X,s}$ be obtained from $Q$ by multiplying by $s$ the entries $Q_{uv}$ with exactly one of $u,v$ in $X$, and define $\theta^{X,s}$ in the same way. Then $\|Q^{X,s}\|\le\|Q\|$, because $Q^{X,s}=\frac{1+s}2Q+\frac{1-s}2\mathsf DQ\mathsf D$, where $\mathsf D$ is the diagonal matrix equal to $1$ on $X$ and to $-1$ off $X$.

\emph{Clusters.} For $\varnothing\ne X\subset B\subset C$ we define $\mathsf K_B(X,n,Q,\theta,F)$, where $n$ is supported on $X$ and $F\subset E(G[X])$, by $\mathsf K_X(X,n,Q,\theta,F)=T_X(n,Q,\theta,F)$ and, for $B\ne X$,
\begin{multline}\label{eq:zf-K}
 \mathsf K_B(X,n,Q,\theta,F)=\sum_{u\in X}\sum_{v\in B\setminus X}\int_0^1\Big[Q_{uv}\,\mathsf K_B\big(X\cup\{v\},n+\mathbf e_u+\mathbf e_v,Q^{X,s},\theta^{X,s},F\big)\\
 +\ind_{uv\in E}\,\theta_{uv}\,\mathsf K_B\big(X\cup\{v\},n,Q^{X,s},\theta^{X,s}[uv\to0],F\cup\{uv\}\big)\Big]\dif s ,
\end{multline}
where $\theta[e\to0]$ is $\theta$ with its value at $e$ replaced by $0$. We call $(X,n,Q,\theta,F)$ together with $\lambda\in[0,1]^X$ \emph{admissible data} if $\|Q\|\le\delta$, $Q_{uv}=\Sigma_{uv}$ and $\theta_{uv}=1$ for $u,v\notin X$, and $Q_{uv}=\lambda_u\Sigma_{uv}$ and $\theta_{uv}=\lambda_u$ for $u\in X$, $v\notin X$ (the statements on $\theta$ for $uv\in E$). If the data are admissible, then so are those of both terms of \eqref{eq:zf-K}, with $\lambda$ replaced by $\lambda^{v,s}$, where $\lambda^{v,s}_w=s\lambda_w$ for $w\in X$ and $\lambda^{v,s}_v=1$.

\begin{lemma}[decomposition]\label{st:zf-decomp}
For admissible data and $X\subset Y\subset C$,
\[
 T_Y(n,Q,\theta,F)=\sum_{X\subset B\subset Y}\mathsf K_B(X,n,Q,\theta,F)\,Z(Y\setminus B).
\]
\end{lemma}

\begin{proof}
Induction on $|Y\setminus X|$; for $Y=X$ there is nothing to prove. Put $H(s_1,s_2)=T_Y(n,Q^{X,s_1},\theta^{X,s_2},F)$, so that the left-hand side is $H(1,1)$. At $s_1=s_2=0$ the covariance is block diagonal along $X$ and $Y\setminus X$, so the two groups of Gaussian variables are independent, and the edges between them carry the factor $1$. Hence $H(0,0)=T_X(n,Q,\theta,F)\,Z(Y\setminus X)$. Next, $\frac{\dif}{\dif s}H(s,s)$ is the sum of the two partial derivatives. The derivative in the covariance is given by Lemma~\ref{st:zf-interp}, applied for fixed values of the variables $\xi$ (the hypotheses hold for $j\ge j_0$, by \eqref{eq:zf-derivatives}, \eqref{eq:zf-insertion} and Cauchy's inequality): it is $\sum_{u\in X}\sum_{v\in Y\setminus X}Q_{uv}T_Y(n+\mathbf e_u+\mathbf e_v,Q^{X,s},\theta^{X,s},F)$. The derivative in the edge factors is $\sum\theta_{uv}T_Y(n,Q^{X,s},\theta^{X,s}[uv\to0],F\cup\{uv\})$, over the edges $uv\in E$ with $u\in X$, $v\in Y\setminus X$. In both sums apply the induction hypothesis to $X\cup\{v\}$, integrate over $s\in[0,1]$, and exchange the sums over $v$ and $B$. By \eqref{eq:zf-K} this gives the terms with $B\ne X$, and $H(0,0)$ is the term $B=X$.
\end{proof}

For $a\in B\subset C$ let $w_a(B)=\mathsf K_B(\{a\},0,\Sigma,1,\varnothing)-\ind_{B=\{a\}}$. These are the values of $\mathsf K_B$ on admissible data with $X=\{a\}$ and $\lambda_a=1$.

\begin{lemma}[polymer representation]\label{st:I.7}
Let $|t|\le j^\tau$, $\|h\|_\infty\le1$, and $J$, $z$, $(\nu_v,K_v)_{v\in J}$ as above. Then
\begin{equation}\label{eq:zf-gas}
 \Xi_z(h)=\sum_{\{B_1,\dots,B_k\}}\prod_{i=1}^kw(B_i),
\end{equation}
the sum over all families ($k\ge0$) of pairwise disjoint nonempty subsets of $C$, with no other constraint. The weight $w(B)$ depends on $h$ and $z$ only through $h_v,z_v$ with $v\in B$, and it is analytic in $(t,h,z)$ for $|t|<j^\tau$.
\end{lemma}

\begin{proof}
Lemma~\ref{st:zf-decomp} with $X=\{a\}$ gives, for every $Y\subset C$ and every $a\in Y$,
\begin{equation}\label{eq:zf-rec}
 Z(Y)=Z(Y\setminus\{a\})+\sum_{a\in B\subset Y}w_a(B)\,Z(Y\setminus B).
\end{equation}
By induction on $|Y|$ we show that $w_a(Y)$ does not depend on $a\in Y$ and that $Z(Y)$ is the sum in \eqref{eq:zf-gas} over the families of subsets of $Y$, with $w(B)=w_a(B)$. In \eqref{eq:zf-rec}, by induction, all terms except $w_a(Y)Z(\varnothing)$ add up to the sum over the families of subsets of $Y$ other than the family $\{Y\}$. Hence $w_a(Y)$ is $Z(Y)$ minus this sum, which does not involve $a$. As $Z(C)=\Xi_z(h)$, this is \eqref{eq:zf-gas}. The locality is clear from \eqref{eq:zf-T} and \eqref{eq:zf-K}, and the analyticity follows from Lemma~\ref{lem:zf-entire}(c) and dominated convergence in $(\xi,s)$.
\end{proof}

\begin{lemma}[the bound \eqref{eq:s33}]\label{st:I.8}
There is a constant $C'_1\ge1$, depending only on $c_\star,C_\star,C_{\mathrm{ins}}$, with the following property. Let $\mathcal T$ be a set of values of $t$ with $|t|\le j^\tau$, let $\Sigma^{\mathcal T}_{vw}=\sup_{t\in\mathcal T}|\Sigma_{vw}|$, and let $\tilde u\in(0,1)$, $\Lambda\ge1$, $\bar h\in[0,1]$ satisfy
\[
 \sqrt\delta+\bar h\le\tilde u,\qquad\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le\Lambda,\qquad j\alpha_R\tilde u^{-6}\le1,\qquad C'_1\tilde u\Lambda\le1 .
\]
Consider the weights of Lemma~\ref{st:I.7} for $t\in\mathcal T$, $\|h\|_\infty\le\bar h$ and $|z_v|\le\tilde u^3$. Then, for $N\ge N_0(c_\star,C_\star,C_{\mathrm{ins}})$, there are numbers $|w(B)|_{\mathrm{maj}}\ge\sup|w(B)|$, the supremum being over these parameters, such that for every $x\in C$
\begin{equation}\label{eq:zf-maj}
 \sum_{B\ni x}|w(B)|_{\mathrm{maj}}\,\e^{5|B|}\le C'_1\tilde u^3 .
\end{equation}
In particular, for $J=\varnothing$, $|t|\le j^\tau$ and $\|h\|_\infty\le j^{-\rho/2}$, and $N\ge N_0$,
\begin{equation}\label{eq:s33}
 \sup_{x\in C}\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\,\e^{5|B|}\le\frac1{10}.
\end{equation}
\end{lemma}

\begin{proof}
Let $C_2=\max(C_d,C_{\mathrm{ins}})$ ($C_2=C_d$ if $J=\varnothing$), $\beta=\alpha_R\tilde u^{-6}$, and, for $m\ge0$, $\Phi(m)=M_1C_2^m\sqrt{m!}\,\tilde u^{(3-m)_+}$, where the constant $M_1$ is fixed below.

\emph{Step 1: one set of sites.} Let $(X,n,Q,\theta,F)$ be admissible. Suppose that every $v\in X$ has $n_v\ge1$ or lies on an edge of $F$. Then
\begin{equation}\label{eq:zf-base}
 |T_X(n,Q,\theta,F)|\le\beta^{|F|}\prod_{v\in X}\Phi(n_v),
\end{equation}
and if $X=\{a\}$, $n_a=0$, $F=\varnothing$, then $|T_X-1|\le\Phi(0)$. To prove this, expand $\prod_{e\in E(G[X])}(1+\theta_eR_e)$ into the sum over the sets $F'$ of edges of $\theta^{F'}R^{F'}$, and let $V'$ be the set of the ends of the edges of $F\cup F'$. For $v\notin V'$ the variable $\xi_v$ appears only in $\kappa_v$, and we integrate it first: it gives $\partial_w^{n_v}(g_v+z_vk_v)(w_v+h_v)$, plus $1$ if $n_v=0$, where $k_v(w)=\int K_v(w,\xi)\,\nu_v(\dif\xi)$ (and no term $z_vk_v$ if $v\notin J$). For $v\in V'$ we bound the integral over $\xi_v$ by taking moduli, and $|R_e|\le\alpha_R$ by \eqref{eq:s31}. In the case $X=\{a\}$, $n_a=0$, the term $1$ is the subtracted one. By Lemma~\ref{st:I.1}, the Gaussian expectation of the modulus is at most $3^{|X|}$ times that under the reference law $\PP_\delta$, under which the $\eta_v$ are independent. Put $\zeta_v=\eta_v+h_v$. By \eqref{eq:zf-derivatives}, \eqref{eq:zf-insertion} and $|z_v|\le\tilde u^3<1$, the factor of $v$ is at most $2C_2^{n_v+1}\sqrt{n_v!}\,\e^{C_2|\zeta_v|^2}$ if $v\in V'$, and at most $C_2^{n_v+1}\sqrt{n_v!}\,\big(|\zeta_v|^{(3-n_v)_+}+\tilde u^3\big)\e^{C_2|\zeta_v|^2}$ if $v\notin V'$. Under $\PP_\delta$, for $0\le k\le3$ and $|h_v|\le\bar h\le1$, we have $|\zeta_v|^k\le4(|\eta_v|^k+|h_v|^k)$ and $\e^{C_2|\zeta_v|^2}\le\e^{2C_2}\e^{2C_2|\eta_v|^2}$; by the Cauchy--Schwarz inequality and \eqref{eq:zf-refmoment}, $\E_\delta|\eta_v|^k\e^{2C_2|\eta_v|^2}\le(\E_\delta|\eta_v|^{2k})^{1/2}(\E_\delta\e^{4C_2|\eta_v|^2})^{1/2}\le C\delta^{k/2}$ for $\delta\le1/(24C_2)$. Hence $\E_\delta|\zeta_v|^k\e^{C_2|\zeta_v|^2}\le C_3(\sqrt\delta+|h_v|)^k\le C_3\tilde u^k$, with $C_3$ depending only on $C_2$. So the factor of $v$ has expectation at most $2C_2C_3\,C_2^{n_v}\sqrt{n_v!}$, times $\tilde u^{(3-n_v)_+}$ if $v\notin V'$. As $|V'|\le2(|F|+|F'|)$, the product of the missing factors $\tilde u^{-(3-n_v)_+}$, $v\in V'$, is at most $\tilde u^{-6(|F|+|F'|)}$. Finally $\sum_{F'}\beta^{|F'|}=(1+\beta)^{|E(G[X])|}\le\e^{\beta j|X|/2}\le\e^{|X|/2}$. This proves \eqref{eq:zf-base} with $M_1=6\e^{1/2}C_2C_3$.

\emph{Step 2: a majorant.} Let $A_{uv}$ be the adjacency matrix of $G$. For $X\subset B$, $n\in\mathbb N^X$, $F\subset E(G[X])$, $\lambda\in[0,1]^X$, define $\mathsf M_B(X,n,F,\lambda)$ by $\mathsf M_X=\beta^{|F|}\prod_{v\in X}\Phi(n_v)$ and, for $B\ne X$,
\begin{multline*}
 \mathsf M_B(X,n,F,\lambda)=\sum_{u\in X}\sum_{v\in B\setminus X}\lambda_u\int_0^1\Big[\Sigma^{\mathcal T}_{uv}\,\mathsf M_B(X\cup\{v\},n+\mathbf e_u+\mathbf e_v,F,\lambda^{v,s})\\
 +A_{uv}\,\mathsf M_B(X\cup\{v\},n,F\cup\{uv\},\lambda^{v,s})\Big]\dif s .
\end{multline*}
By induction on $|B\setminus X|$, using \eqref{eq:zf-base}, \eqref{eq:zf-K}, $|Q_{uv}|\le\lambda_u\Sigma^{\mathcal T}_{uv}$ and $\theta_{uv}=\lambda_u$, we get $|\mathsf K_B(X,n,Q,\theta,F)|\le\mathsf M_B(X,n,F,\lambda)$ for admissible data satisfying the assumption of Step 1 (both terms of \eqref{eq:zf-K} satisfy it again). In the same way, with $\mathsf M^a_B=\mathsf M_B(\{a\},0,\varnothing,1)$, we get $|w_a(B)|\le\mathsf M^a_B$, the case $B=\{a\}$ being the bound on $|T_X-1|$.

\emph{Step 3: summation.} Put $c=\e^5$ and suppose that
\begin{equation}\label{eq:zf-cond}
 c\,\big(\e^3\Phi(1)\,C_2\tilde u^{-1}\Lambda+\e\,\beta j\,\Phi(0)\big)\le1 .
\end{equation}
Then, with $L=\sum_{v\in X}(n_v+1)\lambda_v$,
\[
 \sum_{B\supset X}c^{|B\setminus X|}\,\mathsf M_B(X,n,F,\lambda)\le\beta^{|F|}\prod_{v\in X}\Phi(n_v)\,\e^{L}.
\]
We argue by induction on $|C\setminus X|$. The term $B=X$ is $\beta^{|F|}\prod\Phi(n_v)$. In the other terms, insert the recursion, exchange the sums over $v$ and $B$, and apply the induction hypothesis to $X\cup\{v\}$. Note that $\Phi(m+1)\le(m+1)C_2\tilde u^{-1}\Phi(m)$. In the first term the value of $L$ for the new data is $s\sum_{w\in X}(n_w+1)\lambda_w+s\lambda_u+2\le sL+3$, in the second it is at most $sL+1$. Summing over $v$ with $\sum_v\Sigma^{\mathcal T}_{uv}\le\Lambda$ and $\sum_vA_{uv}=j$, we find that the sum over $B\ne X$ is at most
\[
 \beta^{|F|}\prod_{w\in X}\Phi(n_w)\sum_{u\in X}\lambda_u\,c\,\Big((n_u+1)C_2\tilde u^{-1}\Phi(1)\Lambda\,\e^3+\beta j\Phi(0)\,\e\Big)\int_0^1\e^{sL}\dif s .
\]
By \eqref{eq:zf-cond} the sum over $u$ is at most $\sum_u\lambda_u(n_u+1)=L$, and $1+L\int_0^1\e^{sL}\dif s=\e^L$.

\emph{Conclusion.} Since $\Phi(1)=M_1C_2\tilde u^2$, $\Phi(0)=M_1\tilde u^3$, $\beta j\le1$ and $\Lambda\ge1$, the left side of \eqref{eq:zf-cond} is at most $cM_1(\e^3C_2^2+\e)\,\tilde u\Lambda$. Let $C'_1=\max\big(1,cM_1(\e^3C_2^2+\e),\e^6M_1\big)$, so that \eqref{eq:zf-cond} holds. Put $|w(B)|_{\mathrm{maj}}=\min_{a\in B}\mathsf M^a_B$. It is at least $\sup|w(B)|$ by Step 2 and the independence of $w_a(B)$ of $a$. Step 3 with $X=\{x\}$, $L=1$, gives $\sum_{B\ni x}c^{|B|-1}\mathsf M^x_B\le\e\,\Phi(0)$, hence $\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\e^{5|B|}\le\e^6M_1\tilde u^3\le C'_1\tilde u^3$, which is \eqref{eq:zf-maj}.

For \eqref{eq:s33} take $\mathcal T=\{|t|\le j^\tau\}$, $\bar h=j^{-\rho/2}$, $\tilde u=3j^{-\rho/3}$ (so that $\sqrt\delta+\bar h\le\tilde u$, as $\tau<\rho/3$) and $\Lambda=2j^{\rho/1000}$: by Lemma~\ref{st:VII.0}(a), $\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le j^{\rho/1000}$, and $j\alpha_R\tilde u^{-6}=\e3^{-6}j^{-1+10\tau+2\rho}\le1$. Then $C'_1\tilde u\Lambda\le1$ and $C'_1\tilde u^3\le\frac1{10}$ for $j\ge j_0$.
\end{proof}

\subsection{Hard-core gases and the cluster expansion}\label{ssec:zf-cluster}

In this subsection $C$ is any finite set and $w(B)\in\C$, for $\varnothing\ne B\subset C$, are arbitrary weights. For $C'\subset C$ let
\[
 \Xi(C')=\sum_{\{B_1,\dots,B_k\}}\prod_{i=1}^kw(B_i),
\]
the sum over the families ($k\ge0$) of pairwise disjoint nonempty subsets of $C'$; thus $\Xi(\varnothing)=1$, and \eqref{eq:zf-gas} says that $\Xi_z(h)=\Xi(C)$ for the weights of Lemma~\ref{st:I.7}.

\begin{lemma}[no zero]\label{st:I.9}
Assume that $\sum_{B\ni x}|w(B)|\,2^{|B|}\le\frac1{10}$ for every $x\in C$. Then $\Xi(C')\ne0$ for every $C'\subset C$, and for $a\in C'$
\[
 \Big|\frac{\Xi(C')}{\Xi(C'\setminus\{a\})}-1\Big|\le\frac1{20},\qquad\Big|\frac{\Xi(C'\setminus\{a\})}{\Xi(C')}\Big|\le2 .
\]
If the weights depend analytically on parameters in an open set and the hypothesis holds there, then for an enumeration $x_1,\dots,x_{|C|}$ of $C$ and $C_k=\{x_1,\dots,x_k\}$, the function $\sum_{k}\mathrm{Log}\big(\Xi(C_k)/\Xi(C_{k-1})\big)$ (principal branch) is an analytic logarithm of $\Xi(C)$ of modulus at most $|C|/10$.
\end{lemma}

\begin{proof}
Induction on $|C'|$; $\Xi(\varnothing)=1$. The families either avoid $a$ or contain exactly one set $B\ni a$, so
\[
 \Xi(C')=\Xi(C'\setminus\{a\})+\sum_{a\in B\subset C'}w(B)\,\Xi(C'\setminus B).
\]
Removing the points of $B\setminus\{a\}$ one at a time from $C'\setminus\{a\}$ and using the induction hypothesis, $|\Xi(C'\setminus B)|\le2^{|B|-1}|\Xi(C'\setminus\{a\})|$. Hence $|\Xi(C')/\Xi(C'\setminus\{a\})-1|\le\sum_{B\ni a}|w(B)|2^{|B|-1}\le\frac1{20}$, so $\Xi(C')\ne0$ and $|\Xi(C'\setminus\{a\})/\Xi(C')|\le\frac{20}{19}\le2$. Each ratio $\Xi(C_k)/\Xi(C_{k-1})$ is analytic with values in the disc of centre $1$ and radius $\frac1{20}$, where $|\mathrm{Log}(1+y)|\le2|y|$.
\end{proof}

For a list $(B_1,\dots,B_k)$ of nonempty subsets of $C$, let $\mathcal G(B_1,\dots,B_k)$ be the graph on $[k]$ in which $i\ne i'$ are adjacent if $B_i\cap B_{i'}\ne\varnothing$. For a connected graph $\mathcal G$ let $\varphi(\mathcal G)=\sum_\Gamma(-1)^{|E(\Gamma)|}$, the sum over the connected spanning subgraphs $\Gamma$ of $\mathcal G$, and let $\varphi^{\mathrm T}(B_1,\dots,B_k)=\varphi(\mathcal G(B_1,\dots,B_k))$ if this graph is connected and $0$ otherwise.

\begin{lemma}[tree bound]\label{st:I.12}
For every connected finite graph $\mathcal G$, $|\varphi(\mathcal G)|$ is at most the number of spanning trees of $\mathcal G$.
\end{lemma}

\begin{proof}
Number the edges of $\mathcal G$ as $e_1,e_2,\dots$ and give $e_i$ the weight $2^i$; the weight of a set of edges is the sum of the weights of its elements, so different sets of edges have different weights. Every connected spanning subgraph $\Gamma$ thus has a unique spanning tree $T(\Gamma)$ of minimal weight. For a spanning tree $T$ of $\mathcal G$ let $P(T)$ be the set of edges $e\in E(\mathcal G)\setminus E(T)$ which are heavier than every edge of the path of $T$ joining the ends of $e$. Then $T(\Gamma)=T$ if and only if $E(T)\subset E(\Gamma)\subset E(T)\cup P(T)$. Indeed, if $E(\Gamma)$ contains an edge $e\notin E(T)\cup P(T)$, then exchanging with $e$ a heavier edge of the path of $T$ joining the ends of $e$ gives a lighter spanning tree of $\Gamma$. Conversely, assume the two inclusions and suppose that $T'=T(\Gamma)\ne T$. Choose $e\in E(T')\setminus E(T)$; then $e\in P(T)$. Removing $e$ from $T'$ disconnects it, and some edge $f\ne e$ of the cycle closed by $e$ in $T$ reconnects it. Here $f\in E(\Gamma)\setminus E(T')$ and $f$ is lighter than $e$, so $T'-e+f$ is a lighter spanning tree of $\Gamma$, a contradiction. Hence, with $k$ the number of vertices, $\sum_{\Gamma:T(\Gamma)=T}(-1)^{|E(\Gamma)|}=(-1)^{k-1}\sum_{S'\subset P(T)}(-1)^{|S'|}=(-1)^{k-1}\ind[P(T)=\varnothing]$.
\end{proof}

\begin{proposition}[cluster expansion]\label{st:I.13}
Let the weights $w(B)$ depend analytically on parameters $\theta$ in a connected open set $\Theta$, and let $|w(B)|_{\mathrm{maj}}\ge\sup_\Theta|w(B)|$ be numbers such that
\[
 \sup_{x\in C}\sum_{B\ni x}|w(B)|_{\mathrm{maj}}\,\e^{5|B|}\le\frac1{10}.
\]
Then $\Xi(C)\ne0$ on $\Theta$, and
\begin{equation}\label{eq:zf-cluster}
 \log\Xi(C)=\sum_{k\ge1}\frac1{k!}\sum_{(B_1,\dots,B_k)}\varphi^{\mathrm T}(B_1,\dots,B_k)\prod_{i=1}^kw(B_i),
\end{equation}
the sum over lists of nonempty subsets of $C$, is an analytic logarithm of $\Xi(C)$ on $\Theta$; the series converges absolutely and uniformly on $\Theta$, and for every $x\in C$
\begin{equation}\label{eq:zf-clusterbound}
 \sum_{k\ge1}\frac1{k!}\sum_{(B_1,\dots,B_k):\,x\in\bigcup_iB_i}\big|\varphi^{\mathrm T}(B_1,\dots,B_k)\big|\prod_{i=1}^k|w(B_i)|_{\mathrm{maj}}\ \e^{2|\bigcup_iB_i|}\le\frac1{10}.
\end{equation}
The support of the term of $(B_1,\dots,B_k)$ is $\bigcup_iB_i$; if each $w(B)$ depends only on parameters attached to the points of $B$, this term depends only on the parameters attached to its support. This logarithm coincides with the one of Lemma~\ref{st:I.9}, and in particular $|\log\Xi(C)|\le|C|/10$.
\end{proposition}

\begin{proof}
(i) \emph{The bound.} Put $a(B)=|w(B)|_{\mathrm{maj}}\e^{2|B|}$; then $\sum_{B\ni y}a(B)\e^{|B|}=\sum_{B\ni y}|w(B)|_{\mathrm{maj}}\e^{3|B|}\le\frac1{10}$ for all $y$ (the proof below uses only this). By Lemma~\ref{st:I.12} and $\e^{2|\bigcup B_i|}\le\prod_i\e^{2|B_i|}$, the left side of \eqref{eq:zf-clusterbound} is at most $\sum_k\frac1{k!}\sum_{T}\sum\prod_{i=1}^ka(B_i)$, where $T$ runs over the trees on $[k]$ and the last sum over the lists with $x\in\bigcup_iB_i$ such that $B_i\cap B_{i'}\ne\varnothing$ for every edge $ii'$ of $T$. Bounding $\ind[x\in\bigcup B_i]\le\sum_i\ind[x\in B_i]$ and using the symmetry in the labels, this is at most $\sum_{B_0\ni x}a(B_0)\mathcal S(B_0)$, where
\[
 \mathcal S(B_0)=\sum_{k\ge0}\frac1{k!}\sum_{T}\sum_{B_1,\dots,B_k}\prod_{i=1}^ka(B_i),
\]
$T$ running over the trees on $\{0,1,\dots,k\}$ and the $B_i$ being required to meet the set of their neighbour along every edge of $T$. Let $\mathcal S_n$ be the same sum restricted to the trees of depth at most $n$ from $0$. A tree rooted at $0$ is an unordered set of trees rooted at the children of $0$; by the exponential formula for labelled structures,
\[
 \mathcal S_{n+1}(B_0)=\exp\Big(\sum_{B:\,B\cap B_0\ne\varnothing}a(B)\,\mathcal S_n(B)\Big),\qquad\mathcal S_0=1 .
\]
By induction $\mathcal S_n(B)\le\e^{|B|}$: indeed $\mathcal S_{n+1}(B_0)\le\exp\big(\sum_{y\in B_0}\sum_{B\ni y}a(B)\e^{|B|}\big)\le\e^{|B_0|}$. By monotone convergence $\mathcal S(B)\le\e^{|B|}$, and the left side of \eqref{eq:zf-clusterbound} is at most $\sum_{B_0\ni x}|w(B_0)|_{\mathrm{maj}}\e^{3|B_0|}\le\frac1{10}$. Summing over $x\in C$ gives the absolute convergence of \eqref{eq:zf-cluster}, uniformly on $\Theta$; hence its sum is analytic on $\Theta$.

(ii) \emph{The identity.} With $f_{ii'}=-\ind[B_i\cap B_{i'}\ne\varnothing]$, a family of pairwise disjoint nonempty sets consists of distinct sets, so $\Xi(C)=\sum_k\frac1{k!}\sum_{(B_1,\dots,B_k)}\prod_{i<i'}(1+f_{ii'})\prod_iw(B_i)$. Expanding the product over graphs on $[k]$ and applying the exponential formula to their connected components, \eqref{eq:zf-cluster} holds as an identity of formal power series in the finitely many variables $w(B)$, since $\sum_\Gamma\prod_{ii'\in\Gamma}f_{ii'}$ over the connected graphs $\Gamma$ on $[k]$ equals $\varphi^{\mathrm T}(B_1,\dots,B_k)$. Now fix $\theta$ and replace $w$ by $\lambda w$, $\lambda\in\C$. For $|\lambda|<\e^2$, $\sum_{B\ni y}|\lambda w(B)|_{\mathrm{maj}}\e^{3|B|}\le\e^2\sum_{B\ni y}|w(B)|_{\mathrm{maj}}\e^{-2|B|}\e^{5|B|}\le\frac1{10}$, so by (i) the right side $\mathcal K(\lambda)$ of \eqref{eq:zf-cluster} is an analytic function of $\lambda$ on $|\lambda|<\e^2$, whose Taylor series at $0$ is obtained from the formal identity: $\e^{\mathcal K(\lambda)}=\Xi_\lambda(C)$ near $\lambda=0$, where $\Xi_\lambda$ is the polynomial obtained from the weights $\lambda w$. By analytic continuation the equality holds for $|\lambda|<\e^2$, and at $\lambda=1$ it gives $\Xi(C)=\e^{\mathcal K(1)}\ne0$. Finally, the logarithm of Lemma~\ref{st:I.9} for the weights $\lambda w$ (the hypothesis of Lemma~\ref{st:I.9} holds for $0\le\lambda\le1$) and $\mathcal K(\lambda)$ are continuous in $\lambda\in[0,1]$, both vanish at $\lambda=0$, and they differ by an element of $2\pi\mathrm i\mathbb Z$; so they coincide at $\lambda=1$.
\end{proof}

\begin{corollary}\label{st:I.14}
Let $(P_v)$ be a site family, and let $C'_1$ be the constant of Lemma~\ref{st:I.8} for $C_{\mathrm{ins}}=2C_d$. Fix $c_1\in(0,\frac14]$, depending only on $\rho,c_\star,C_\star$, such that $4\e C'_1c_1\Lambda_1\le\frac1{20}$, where $\Lambda_1=2^{k_0+1}C_\Sigma+1$.
\begin{enumerate}
\item[(i)] For $J=\varnothing$, $|t|\le j^\tau$ and $\|h\|_\infty\le j^{-\rho/2}$, the weights of Lemma~\ref{st:I.7} satisfy the hypothesis of Proposition~\ref{st:I.13}, both with $\Theta=\{|t|<j^\tau,\ \|h\|_\infty<j^{-\rho/2}\}$ and, for each fixed $t$ with $|t|\le j^\tau$, with $\Theta=\{\|h\|_\infty<j^{-\rho/2}\}$.
\item[(ii)] For each fixed $t$ with $|t|\le1$, the same holds with $\Theta=\{\|h\|_\infty<c_1\}$, for $J=\varnothing$, and also for insertions satisfying \eqref{eq:zf-insertion} with $C_{\mathrm{ins}}\le2C_d$, with $\Theta=\{\|h\|_\infty<c_1,\ |z_v|<8c_1^3\ (v\in J)\}$.
\end{enumerate}
In all these cases $\log\Xi_z(h)$ is given by \eqref{eq:zf-cluster}, each term depending on $h,z$ only through the coordinates in its support, with the bound \eqref{eq:zf-clusterbound}.
\end{corollary}

\begin{proof}
By Lemma~\ref{st:I.7} the weights depend on $h,z$ only through the coordinates in $B$, and analytically. (i) is \eqref{eq:s33}. For (ii) apply Lemma~\ref{st:I.8} with $\mathcal T=\{|t|\le1\}$, $\bar h=c_1$, $\tilde u=2c_1$ and $\Lambda=\Lambda_1$: for $j\ge j_0$, $\sqrt\delta+c_1\le2c_1$ and $j\alpha_R\tilde u^{-6}\le1$, and $\|\Sigma^{\mathcal T}\|_{\infty\to\infty}\le2^{k_0+1}C_\Sigma$ by Lemma~\ref{st:VII.0}(b); $C'_1$ (which is nondecreasing in $C_{\mathrm{ins}}$ in the proof of Lemma~\ref{st:I.8}) serves in both cases. Finally $C'_1\tilde u\Lambda_1=2C'_1c_1\Lambda_1\le\frac1{10}$, so the right side of \eqref{eq:zf-maj} is at most $C'_1\tilde u^3\le\frac1{10}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zf-disc}]
(a) and (b) follow from Corollary~\ref{st:I.14}, Proposition~\ref{st:I.13} and Lemma~\ref{st:I.7} (with $J=\varnothing$); the bound $|\log\Xi(h)|\le|C|/10$ is obtained by summing \eqref{eq:zf-clusterbound} over $x\in C$. At $t=0$ and $h=0$ we have $\Sigma=0$ and $R_{uv}=0$; for $|B|\ge2$ every term of \eqref{eq:zf-K}, iterated, carries a factor $Q_{uv}$ (a multiple of $\Sigma_{uv}$) or a factor $R_{uv}$, so $w(B)=0$, and $w(\{v\})=g_v(0)=0$. Hence all the terms of \eqref{eq:zf-cluster} vanish there.

(c) By Lemma~\ref{st:VII.0}(c), $\|\Sigma m\|_\infty\le j^{-5\rho}\le j^{-\rho/2}$ for $|t|\le j^\tau$, so by (a) $\Xi(\Sigma m)\ne0$ and $L_\Xi(t)=\log\Xi(\Sigma m)$ is analytic in $|t|<j^\tau$, vanishes at $t=0$, and $|L_\Xi|\le N/10$. By \eqref{eq:s30}, $\Wh_C(t;P)=\exp(L(t))$ with
\[
 L(t)=\frac12\sum_{k\ge1}\frac1k\tr(\Omega V)^k+\frac{m^2}2\ind_C^\T\Sigma\ind_C+L_\Xi(t).
\]
Here $|\tr(\Omega V)^k|\le|C|\,\|\Omega V\|^k$ and $\|\Omega V\|\le K_0j^{\tau-\rho}\le\frac12$, so the first term is at most $|C|\,\|\Omega V\|\le N$; the second is at most $\frac12M_0^2|C|\,\|\Sigma\|\le N$. Thus $L$ is analytic on $|t|<j^\tau$, $L(0)=0$ and $|L|\le CN$; the same bounds show that $\Wh_C(t;P)\ne0$ for $|t|\le j^\tau$. Two analytic logarithms on a disc that agree at one point coincide, so $L$ is the logarithm of the statement.
\end{proof}

\subsection{Perturbations on the boundary}\label{ssec:zf-boundary}

In this subsection $t=1$: $\Omega=\Bm_C$, and $\Sigma$, $\Xi$, $\Xi_z$ are taken at $t=1$ unless a dependence on $t$ is indicated. $K$ is the matrix of \eqref{eq:s32}, and $L_0$ is the global truncation order, with $\tau(L_0+1)>2000$. A \emph{reference measure} is a complex measure $P$ such that the constant family $P_v=P$ is a site family and the mean $m$ of $P$ satisfies $|m|\le M_0$, where $M_0$ is a fixed constant; we write $V_0$ for its variance and $U_0(w,\xi)=\exp((\xi-m)w-V_0w^2/2)$. The constants $C$ may depend on $M_0$.

\emph{Comparison at the boundary.} Fix $1\le a\le\Delta$. We say that a site family $(P_v)$, a reference measure $P$ (with parameters $m,V_0,U_0$) and numbers $d_v\ge0$ ($v\in C$) satisfy \eqref{eq:s35} if all these measures are carried by $\{|\xi|\le C_5\sqrt a\}$, $|m_v|\le C_5\sqrt a$, and
\begin{equation}\label{eq:s35}
\begin{gathered}
 |m_v-m|\le\frac{C_5d_v}{\sqrt a},\qquad d_v\le C_5a,\qquad\sum_{v\in C}d_v\le C_5a|S|,\qquad|V_v-V_0|\le C_5d_v,\\
 \big|P_v[\xi^l\partial_w^rU_v(0,\xi)]-P[\xi^l\partial_w^rU_0(0,\xi)]\big|\le C_5a^{l/2}d_v\qquad(0\le l\le L_0,\ 0\le r\le2L_0+1),
\end{gathered}
\end{equation}
for all $v\in C$, where $C_5$ is a constant.

\begin{proposition}[comparison at the boundary]\label{st:VII.4}
Assume \eqref{eq:s35}, and let $d=(d_v)_{v\in C}$ and $K'=K+K^2$. Then
\begin{equation}\label{eq:s36}
 \log\frac{|\Wh_C(1;P_v)|}{|\Wh_C(1;P)|}\le C\Big(\frac{a^3|S|}j+\sqrt a\,|S|\,|m|+\frac{d^\T K'd}a\Big)+O(N^{-4}).
\end{equation}
The left side may be $-\infty$. The matrix $K'$ is symmetric and nonnegative, $\|K'\|\le\|K'\|_{\infty\to\infty}\le C$, and $K'_{uv}\le C/j$ for all $u,v$.
\end{proposition}

The properties of $K'$ follow from Lemma~\ref{st:VII.0}(b): $(K^2)_{uv}\le\max_wK_{uw}\cdot\sum_wK_{wv}$. They are used to average over the choices of the endpoints at the boundary rather than to bound each choice separately (Section~\ref{sec:local-proof}). The proof of Proposition~\ref{st:VII.4} rests on the next two lemmas.

\begin{lemma}[the factor without shift]\label{st:VII.2}
Assume \eqref{eq:s35}. For $|t|<j^\tau$ let $F_\bullet(t)=\frac12\sum_{k\ge1}\frac1k\tr(t\Bm_CV)^k+\log\Xi_\bullet(0)$ for the family $(P_v)$, where $\log\Xi_\bullet(0)$ is the logarithm of Theorem~\ref{thm:zf-disc}(a) (a function of $t$), and let $F_P(t)$ be defined in the same way for the constant family $P$. Then
\[
 |F_\bullet(1)-F_P(1)|\le C\Big(\frac{a^2}j\sum_{v\in C}d_v+N^{-5}\Big).
\]
Moreover, for every site family carried by $\{|\xi|\le C_5\sqrt a\}$ (in particular for $(P_v)$ and for $P$), at $t=1$ and for every $v\in C$,
\begin{equation}\label{eq:s37}
 \big|\partial_{h_v}\log\Xi(h)\big|_{h=0}\big|\le C\frac{a^2}j .
\end{equation}
\end{lemma}

Since $a\le\Delta$, the powers of $a$ in this lemma and in Proposition~\ref{st:VII.4} could be absorbed into $C$; we keep them to show where they arise. In the proof we only use that the local quantities are bounded by constants depending on $\Delta$.

\begin{proof}
(i) \emph{Reduction to a fixed order.} For $|t|<j^\tau$, $F=F_\bullet$ or $F_P$ is analytic, $F(0)=0$ and $|F(t)|\le N+N/10\le2N$, by Theorem~\ref{thm:zf-disc}(a) and $|\tr(t\Bm_CV)^k|\le|C|(K_0j^{\tau-\rho})^k$. Cauchy's inequalities give $|[t^k]F|\le2Nj^{-\tau k}$, so
\[
 \Big|F(1)-\sum_{k\le L_0}[t^k]F\Big|\le4Nj^{-\tau(L_0+1)}\le4j^{201-2000}\le N^{-5},
\]
because $N\le j^{201}$. Similarly, $G_v(t)=\partial_{h_v}\log\Xi(h)|_{h=0}$ is analytic in $|t|<j^\tau$, and $|G_v(t)|\le Nj^{\rho/2}/10$ by Cauchy's inequality in $h_v$ on circles of radius close to $j^{-\rho/2}$ (Theorem~\ref{thm:zf-disc}(a)); its Taylor series at $t=0$ truncated at order $L_0$ approximates $G_v(1)$ within $N^{-5}$. It therefore suffices to show, for $1\le k\le L_0$,
\begin{equation}\label{eq:zf-coef}
 \big|[t^k]F_\bullet-[t^k]F_P\big|\le C\sum_{v\in C}\frac{d_v}j,\qquad\big|[t^k]G_v\big|\le\frac Cj .
\end{equation}

(ii) \emph{Formal expansion.} All functions involved are analytic near $t=0$, so their Taylor coefficients are obtained by formal expansion. We use \emph{link variables}: for every unordered pair $\{u,w\}\subset C$ ($u=w$ allowed) a variable $x_{uw}$, standing for $t(\Bm_C)_{uw}$; and for every edge $uw\in G[C]$ and every $l\ge2$ a variable $y^{(l)}_{uw}$, standing for $\kappa_l(t/j)^l$, so that $R_{uw}=\sum_{l\ge2}y^{(l)}_{uw}\xi_u^l\xi_w^l$ ($\kappa_l$ as in the proof of Lemma~\ref{st:VII.0}). The variables $y^{(l)}$ with $l>L_0$ do not contribute to the coefficients of order at most $L_0$ in $t$ and are set to $0$; thus there are finitely many variables, and all the functions below are analytic in them near $0$ (Lemma~\ref{lem:zf-entire}(c)), the actual functions of $t$ being obtained by substituting $x_{uw}=t(\Bm_C)_{uw}$ and $y^{(l)}_{uw}=\kappa_l(t/j)^l$. Then $\Sigma_{uw}$ is the sum over the walks $u=w_0,w_1,\dots,w_k=w$ ($k\ge1$) in $C$ of $\prod_{i<k}x_{w_iw_{i+1}}\prod_{0<i<k}V_{w_i}$, and $\frac12\sum_k\frac1k\tr(\Omega V)^k$ is the sum over the closed walks $(w_0,\dots,w_k=w_0)$ of $\frac1{2k}\prod_{i<k}x_{w_iw_{i+1}}\prod_{i=1}^kV_{w_i}$. Let $\varepsilon$ be a further variable and consider $Z=\Xi(\varepsilon\mathbf e_v)$, $\mathbf e_v$ the unit vector at $v$; then $\log\Xi(0)$ is $\log Z$ at $\varepsilon=0$, and $G_v$ is the coefficient of $\varepsilon$ in $\log Z$. Expand $\prod(1+R_{uw})$ in the variables $y$; expand $U_u(w_u+\varepsilon\delta_{uv},\xi_u)$ by Taylor's formula at $w_u=0$; apply Wick's formula \eqref{eq:zf-wick} to the powers of the $w_u$ (Lemma~\ref{lem:zf-entire}(b)), expand each $\Sigma_{uw}$ into walks, and integrate the $\xi_u$. Then $Z$ is a formal power series in the variables $x,y,\varepsilon$, whose coefficients are finite sums of products of rational constants, of factors $V_w$ (one for each interior visit of a walk at $w$), and of \emph{local factors}
\[
 \phi_u(l,r)=P_u\big[\xi^l\partial_w^rU_u(0,\xi)\big],
\]
one at each vertex $u$, where $l$ is the sum of the orders of the variables $y$ at $u$ and $r$ is the number of ends of walks at $u$, plus the power of $\varepsilon$ if $u=v$.

(iii) \emph{Connected supports.} The \emph{support graph} of a monomial is the multigraph on $C$ with one edge $uw$ for each factor $x_{uw}$ (a loop if $u=w$) and $l$ parallel edges $uw$ for each factor $y^{(l)}_{uw}$. Suppose that all variables are set to $0$ except those carried by two sets $E_1,E_2$ of pairs with disjoint vertex sets $W_1,W_2$, and $\varepsilon$. Then $\Sigma$ is block diagonal (a walk cannot leave $W_i$), and every vertex $u\notin W_1\cup W_2$ carries the factor $P_u[U_u(0,\cdot)]=1$, or $P_v[U_v(\varepsilon,\cdot)]=1+g_v(\varepsilon)=1+O(\varepsilon^3)$ if $u=v$. Hence $Z$ factorises as $Z_1Z_2$ (times $1+O(\varepsilon^3)$), and $\log Z$ restricted to these variables has no monomial containing variables of both $E_1$ and $E_2$, and no monomial linear in $\varepsilon$ unless $v\in W_1\cup W_2$. Since the coefficient of a monomial of $\log Z$ depends only on the restriction of $Z$ to the variables occurring in it, every monomial of $\log Z$ with nonzero coefficient has a connected support graph, which contains $v$ if the monomial is linear in $\varepsilon$. The closed walks of the determinant term have connected support graphs as well.

(iv) \emph{Degrees.} In every monomial of $Z$, and in every closed walk, each vertex of the support graph has degree at least $2$ (loops counted twice, parallel edges with multiplicity), and so does $v$ in the monomials linear in $\varepsilon$. Indeed, an interior visit of a walk contributes $2$ to the degree, and a variable $y^{(l)}$ contributes $l\ge2$ at both ends. A vertex $u$ which is neither visited in the interior of a walk nor an end of a variable $y$ has $l=0$ and local factor $\phi_u(0,r)=P_u[\partial^r_wU_u(0,\cdot)]$; since $\partial_wU_u(0,\xi)=\xi-m_u$ and $\partial^2_wU_u(0,\xi)=(\xi-m_u)^2-V_u$ have integral $0$, the term vanishes unless $r=0$ or $r\ge3$. If $r=0$ and $u$ is not marked by $\varepsilon$, $u$ is not in the support; otherwise $u$ is the end of at least $3$ walks, or, if $u=v$ is marked, of at least $2$. These vanishing identities hold for every site family, so we discard the vanishing terms once and for all. Degrees add when monomials are multiplied, and the coefficient of a monomial of $\log Z$ is a finite combination of products of coefficients of monomials of $Z$ whose product is the given monomial. So every monomial of $F$ or of $G_v$ with nonzero coefficient has a connected support graph in which every vertex has degree at least $2$, and which contains $v$ in the case of $G_v$.

(v) \emph{Summation.} A monomial of order $k$ in $t$ has exactly $k$ edges in its support graph. If $k\le L_0$ and the support graph is connected with all degrees at least $2$, it has $n\le k$ vertices; up to the names of the vertices there are at most $C(L_0)$ such shapes, and the orders $l\le L_0$, $r\le2L_0+1$ occur in the local factors. The coefficient of each monomial is a combination, with at most $C(L_0)$ terms and coefficients bounded by $C(L_0)$, of products of at most $C(L_0)$ factors $V_w$ and local factors; by \eqref{eq:s35} and Lemma~\ref{lem:zf-derivatives}, $|\phi_u(l,r)|\le(C_5\sqrt a)^lC_d^{r+1}\sqrt{r!}\le C$, and $|V_w|\le K_0$. At $t=1$ the variables take the values $|x_{uw}|=|(\Bm_C)_{uw}|\le A_{uw}/j+1/N$ and $|y^{(l)}_{uw}|\le j^{-l}$, the latter only for $uw\in G$. Fix a shape, one of its vertices and a spanning tree of the shape; place the chosen vertex at a given $u\in C$ and sum over the images of the other vertices along the tree, from the root outwards, dropping injectivity. An edge of the tree costs at most $\max_{u'}\sum_w(A_{u'w}/j+1/N)\le2$ if it comes from a variable $x$, and at most $\max_{u'}\sum_wA_{u'w}/j\le1$ if it is one of the parallel edges of a variable $y$; every edge outside the tree costs at most $2/j$. As $k\ge n$, there is at least one edge outside the tree. Hence the sum, over the monomials of order $k\le L_0$ whose support contains a given vertex $u$, of the modulus of the coefficient times the modulus of the value, is at most $C/j$ (and at most $Ca^2/j$ since $a\ge1$). For $G_v$ take $u=v$: this is the second bound in \eqref{eq:zf-coef}. For $F_\bullet-F_P$, the monomials and the rational constants are the same for the two families, and only the local factors and the factors $V_w$ differ. Telescoping vertex by vertex, $|\prod_i\alpha_i-\prod_i\beta_i|\le\sum_i|\alpha_i-\beta_i|\prod_{i'\ne i}\max(|\alpha_{i'}|,|\beta_{i'}|)$, and at a vertex $u$ the factors of the two families differ by at most $C_5a^{L_0/2}d_u$, by \eqref{eq:s35}. Summing first over the monomials whose support contains $u$ and then over $u$ gives the first bound in \eqref{eq:zf-coef}.
\end{proof}

\begin{lemma}[the Gaussian shift]\label{st:VII.3}
Let $(P_v)$ be a site family carried by $\{|\xi|\le C_5\sqrt a\}$. At $t=1$, for every $h\in\C^C$,
\begin{equation}\label{eq:s38}
 \log|\Xi(h)|-\log|\Xi(0)|\le C\Big(\frac{a^2}j\|h\|_1+\|h\|_2^2\Big).
\end{equation}
If moreover $\|h\|_\infty\le c_1/2$, then $\big|\log|\Xi(h)|-\log|\Xi(0)|\big|$ obeys the same bound.
\end{lemma}

\begin{proof}
\emph{Small shift.} By Corollary~\ref{st:I.14}(ii) with $J=\varnothing$, on $\{\|h\|_\infty<c_1\}$ we have $\log\Xi(h)=\sum_X\Phi_X(h)$, where $\Phi_X$ is the sum of the terms of \eqref{eq:zf-cluster} with support $X$; $\Phi_X$ depends only on $(h_u)_{u\in X}$, and $|\Phi_X|\le|\Phi_X|_{\mathrm{maj}}$, the sum of the corresponding majorants, with $\sum_{X\ni x}|\Phi_X|_{\mathrm{maj}}\e^{2|X|}\le\frac1{10}$ by \eqref{eq:zf-clusterbound}. Let $\|h\|_\infty\le c_1/2$ and $u,w\in C$. Cauchy's inequality on the polydisc of radius $c_1/3$ around $h$ in the coordinates $h_u,h_w$ gives $|\partial_u\partial_w\Phi_X(h)|\le18c_1^{-2}|\Phi_X|_{\mathrm{maj}}$, and $\partial_u\partial_w\Phi_X=0$ unless $u,w\in X$. Hence the Hessian $H(h)$ of $\log\Xi$ satisfies
\[
 \sum_{w}|H_{uw}(h)|\le18c_1^{-2}\sum_{X\ni u}|X|\,|\Phi_X|_{\mathrm{maj}}\le18c_1^{-2}\sum_{X\ni u}\e^{2|X|}|\Phi_X|_{\mathrm{maj}}\le2c_1^{-2}.
\]
Taylor's formula along the segment $[0,h]$, \eqref{eq:s37}, and $|h^\T Hh|\le\max_u\sum_w|H_{uw}|\cdot\|h\|_2^2$ for symmetric $H$ (as $|h_uh_w|\le(|h_u|^2+|h_w|^2)/2$) give
\[
 |\log\Xi(h)-\log\Xi(0)|\le C\frac{a^2}j\|h\|_1+c_1^{-2}\|h\|_2^2 .
\]
Since $|\Xi|=\e^{\Re\log\Xi}$, this proves the statement for $\|h\|_\infty\le c_1/2$.

\emph{Large shift.} Let $h$ be arbitrary, $J=\{v:|h_v|>c_1/2\}$, and $h'$ equal to $h$ off $J$ and to $0$ on $J$; we may assume $\Xi(h)\ne0$. For $v\in J$ put $\nu_v=P_v$ and $K_v(w,\xi)=U_v(w+h_v,\xi)\e^{-2C_d|h_v|^2}$. By \eqref{eq:zf-derivatives} and $|w+h_v|^2\le2|w|^2+2|h_v|^2$, these satisfy \eqref{eq:zf-insertion} with $C_{\mathrm{ins}}=2C_d$ (and some finite $C_K$). In \eqref{eq:zf-Xiz} with the shift $h'$, $\Xi_0(h')=\Xi(h')$, and the coefficient of $z^J$ is $\Xi(h)\prod_{v\in J}\e^{-2C_d|h_v|^2}$. By Corollary~\ref{st:I.14}(ii), $\log\Xi_z(h')$ and $\log\Xi_0(h')$ are cluster sums for $|z_v|<8c_1^3$. The weights of the sets disjoint from $J$ do not involve $z$, so the terms whose support does not meet $J$ are the same in both sums, and by \eqref{eq:zf-clusterbound}, applied at each $x\in J$, the other terms have total modulus at most $|J|/10$ in each sum. Hence $|\Xi_z(h')|\le|\Xi(h')|\e^{|J|/5}$, and Cauchy's inequality on the polydisc of radius $4c_1^3$ gives
\[
 |\Xi(h)|\le|\Xi(h')|\prod_{v\in J}\Big(\frac{\e^{1/5}}{4c_1^3}\e^{2C_d|h_v|^2}\Big)\le|\Xi(h')|\exp\Big(C\sum_{v\in J}|h_v|^2\Big),
\]
since $1\le4c_1^{-2}|h_v|^2$ on $J$. The small shift applied to $h'$, with $\|h'\|_1\le\|h\|_1$ and $\|h'\|_2\le\|h\|_2$, gives \eqref{eq:s38}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{st:VII.4}]
Write $\Sigma_\bullet,\Sigma_P$ for the matrices $\Sigma$ at $t=1$ of the two families, $m_\bullet=(m_v)_{v\in C}$, $h_\bullet=\Sigma_\bullet m_\bullet$ and $h_P=m\Sigma_P\ind_C$. By Proposition~\ref{st:I.11} for both families, and since $\Xi_\bullet(0)\ne0\ne\Xi_P(0)$ (Theorem~\ref{thm:zf-disc}(a)),
\begin{multline*}
 \log\frac{|\Wh_C(1;P_v)|}{|\Wh_C(1;P)|}=\Re\big(F_\bullet(1)-F_P(1)\big)+\frac12\Re\big(m_\bullet^\T\Sigma_\bullet m_\bullet-m^2\ind_C^\T\Sigma_P\ind_C\big)\\
 +\Big[\log\frac{|\Xi_\bullet(h_\bullet)|}{|\Xi_\bullet(0)|}\Big]-\Big[\log\frac{|\Xi_P(h_P)|}{|\Xi_P(0)|}\Big],
\end{multline*}
with $F_\bullet,F_P$ as in Lemma~\ref{st:VII.2}. Write $m_\bullet=m\ind_C+\chi$; by \eqref{eq:s35}, $|\chi_v|\le C_5d_v/\sqrt a$ and $\|\chi\|_1\le C\sqrt a\,|S|$.

(1) By Lemma~\ref{st:VII.2} and $\sum_vd_v\le C_5a|S|$, $|F_\bullet(1)-F_P(1)|\le C(a^3|S|/j+N^{-5})$.

(2) By Lemma~\ref{st:VII.0}(b),(c) for both families: $|\ind_C^\T\Sigma\ind_C|\le\|\Sigma\ind_C\|_1\le C|S|$; $|\ind_C^\T\Sigma_\bullet\chi|\le\|\Sigma_\bullet\ind_C\|_\infty\|\chi\|_1\le C\sqrt a\,|S|$ ($\Sigma_\bullet$ is symmetric); and $|\chi^\T\Sigma_\bullet\chi|\le C_\Sigma\sum_{u,w}K_{uw}|\chi_u||\chi_w|\le C\,d^\T Kd/a$. So the second term is at most $C(|m|^2|S|+|m|\sqrt a\,|S|+d^\T Kd/a)$.

(3) By Lemma~\ref{st:VII.3} for $(P_v)$: $\|h_\bullet\|_1\le|m|\,\|\Sigma_\bullet\ind_C\|_1+\|\Sigma_\bullet\|_{1\to1}\|\chi\|_1\le C(|S|+\sqrt a\,|S|)$, so $\frac{a^2}j\|h_\bullet\|_1\le Ca^3|S|/j$; and $\|h_\bullet\|_2^2\le2m^2\|\Sigma_\bullet\ind_C\|_\infty\|\Sigma_\bullet\ind_C\|_1+2\|\Sigma_\bullet\chi\|_2^2$, where $\|\Sigma_\bullet\chi\|_2^2\le C_\Sigma^2\sum_u\big(\sum_wK_{uw}|\chi_w|\big)^2=C_\Sigma^2|\chi|^\T K^2|\chi|\le C\,d^\T K^2d/a$. So the third term is at most $C(a^3|S|/j+|m|^2|S|+d^\T K^2d/a)$.

(4) For $P$, $\|h_P\|_\infty\le j^{-5\rho}\le c_1/2$ by Lemma~\ref{st:VII.0}(c), and Lemma~\ref{st:VII.3} in absolute value bounds minus the last term by $C(\frac{a^2}j\|h_P\|_1+\|h_P\|_2^2)\le C(a^2|S|/j+|m|^2|S|)$, as $\|h_P\|_1\le|m|\,\|\Sigma_P\ind_C\|_1$ and $\|h_P\|_2^2\le m^2\|\Sigma_P\ind_C\|_\infty\|\Sigma_P\ind_C\|_1$.

Adding (1)--(4) and using $|m|^2|S|\le M_0\sqrt a\,|S|\,|m|$ gives \eqref{eq:s36}, with the error $O(N^{-5})$.
\end{proof}

\section{The local polynomial and its coefficients}\label{sec:coefficients}

\providecommand{\cum}{\operatorname{cum}}

This section evaluates the contribution of the central point $x=0$ to the integral \eqref{eq:s28}. In \S\ref{ssec:coef-poly} we define the local polynomial $\Sp _C(x)$, the truncation at order $L_0$ in $t$ of $\log\Wc_C(t,x)$, and show that it approximates $\log\Wc_C(1,x)$ up to $O(N^{-5})$ when $C$ is the kept set of a successful cleaning (Lemma~\ref{st:XVII.2}); this is where the zero-free disc of Section~\ref{sec:zerofree} is used. In \S\ref{ssec:coef-forms} the derivatives $\Sp _r=\Sp ^{(r)}(0)$ of $\Sp =\Sp _{[N]}$ are written as finite combinations of normalised pattern counts, and in \S\ref{ssec:coef-values} they are computed for $r\le4$ (Proposition~\ref{prop:coef-40}): all terms of order $1/j$ cancel in $\Sp _0$ and $\Sp _2/N$, and the terms of order $1/N$ are given by the explicit constants \eqref{eq:s40a}. In \S\ref{ssec:coef-central} the central integral $I_0$ is evaluated (Proposition~\ref{st:XVI.2}); this produces the constant $u(a)=-\frac14+\frac1{12a}$. The section ends with an independent check of the constants on the complete graph, which is not part of the proof. We use Lemmas~\ref{st:XIV.2}--\ref{st:XIV.4}, the definitions and bounds of \S\ref{ssec:loc-patterns}, the results of Section~\ref{sec:zerofree} (only in Lemma~\ref{st:XVII.2}), and classical facts from Appendix~\ref{sec:classical}. Except for Lemma~\ref{st:XVII.2} and its corollary, all statements hold for every $j$-regular graph, without any condition on the norm of $\Bm$.

\medskip\noindent\emph{Standing assumptions.} Throughout this section $\Delta\ge1$ is fixed, $1\le a\le\Delta$, $b\le j\le D$, $N\ge N_0$, and $G$ is a $j$-regular graph on $[N]$ with adjacency matrix $A$; for $N\ge N_0(\Delta)$ this gives $j\ge4\Delta$ and $j\ge N^{1/201}$, so that the results of Section~\ref{sec:local-setup} apply. The constants $\rho$, $\tau$, $L_0$ are those of Section~\ref{sec:local-setup}. Constants $C,C_2,C_5,C_{\rm loc}$ and thresholds $N_0$ depend only on $\Delta$ and on these constants, never on $N$, $j$, $a$, $G$ or $x$; $C_F$ denotes a constant depending only on a form $F$ and on $\Delta$. The letters $A_0$, $C_0$, $C_1$ are reserved for the explicit constants \eqref{eq:s40a}. We write $m_q=\Lm[\xi^q]$ for $q\ge1$ (the letter $m_0$ is reserved for the constant of Section~\ref{sec:local-setup}; the moment of order $0$ is $\Lm[1]=1$), so that $m_1=0$ and, by \eqref{eq:s26},
\begin{equation}\label{eq:coef-moments}
 1+m_2=-\frac1{j-1},\qquad m_3=\frac2{\sqrt a}+O\Big(\frac1j\Big),\qquad m_3^2=\frac4a+O\Big(\frac1j\Big),\qquad m_4=3-\frac6a+O\Big(\frac1j\Big).
\end{equation}

\medskip\noindent\emph{Radii.} Let $x_0=x_0(\Delta)>0$ be such that the conclusions of Lemma~\ref{st:XIV.3}(c),(d) hold for $|x|\le2x_0$ (half of the value of $c_0$ given by that lemma will do; see the convention on $c_0$ after Lemma~\ref{st:XIV.3}). For $|x|\le2x_0$ we put $m_q(x)=\Lm_x[\xi^q]$; these functions are analytic on $|x|<2x_0$, satisfy $|m_q(x)|\le\|\Lm_x\|(4\sqrt\Delta)^q\le C(4\sqrt\Delta)^q$, are real for real $x$, and $m_q(0)=m_q$. The half-width $c_0$ of the central window is the constant of Lemma~\ref{st:XIV.3}, decreased so that $0<c_0\le x_0$; it is decreased once more, by an amount depending only on $\Delta$, in the proof of Proposition~\ref{st:XVI.2}, and once more in Section~\ref{sec:local-proof}. (The statements of Section~\ref{sec:local-setup} and of this section remain true when $c_0$ is decreased.)

\subsection{The local polynomial}\label{ssec:coef-poly}

Let $C\subset[N]$ and $|x|\le2x_0$. The function $t\mapsto\Wh_C(t;\Lm_x)$ is entire (it is the integral, against a product of finitely many complex measures of finite total variation carried by $|\xi|\le4\sqrt a$, of an entire function of $t$; Lemma~\ref{st:XX.10}(c)), and it equals $1$ at $t=0$ because $\Lm_x$ has mass $1$. Hence $\log\Wh_C(t;\Lm_x)$ is a well-defined power series in $t$; we write $[t^n]$ for the coefficient of $t^n$. Put
\begin{equation}\label{eq:coef-SC}
 \Sp _C(x)=|C|\log\psi(x)+\sum_{n=1}^{L_0}[t^n]\log\Wh_C(t;\Lm_x),\qquad \Sp (x)=\Sp _{[N]}(x),\qquad \Sp _r=\Sp ^{(r)}(0),
\end{equation}
with the principal branch of $\log\psi(x)$ (recall $|\psi(x)-1|\le\frac12$). By Lemma~\ref{st:XIV.4}, $\Wc_C(t,x)=\psi(x)^{|C|}\Wh_C(t;\Lm_x)$, so $\Sp _C(x)$ is the truncation at order $L_0$ in $t$, evaluated at $t=1$, of $\log\Wc_C(t,x)$. Each coefficient $[t^n]\log\Wh_C(t;\Lm_x)$ is a polynomial, with coefficients depending on $G[C]$, in finitely many moments $m_q(x)$ (expand the exponential and the product in \eqref{eq:s27} and take the logarithm of the resulting power series). Therefore $\Sp _C$ is analytic on $|x|<2x_0$, continuous on $|x|\le2x_0$, and real for real $x$. The polynomial $S$ is defined for every $G$, whatever the norm of $\Bm$.

\begin{lemma}\label{st:XVII.2}
Let $C\subset[N]$ satisfy \eqref{eq:s21} and $|[N]\setminus C|\le Nj^{-60\rho}$ \textup{(}this holds for the kept set of the cleaning when $G\notin\Bad$, Proposition~\ref{st:XV}\textup{)}. For complex $x$ with $|x|\le c_0$, the function $t\mapsto\Wh_C(t;\Lm_x)$ has no zero in the disc $|t|\le j^\tau$; let $F_x$ be its logarithm on this disc with $F_x(0)=0$, and put $\log\Wc_C(1,x)=|C|\log\psi(x)+F_x(1)$. Then
\begin{equation}\label{eq:s39}
 \log\Wc_C(1,x)=\Sp _C(x)+O(N^{-5}).
\end{equation}
For real $x$ with $|x|\le c_0$, $\Sp _C(x)$ is real and $\Wc_C(1,x)=\e^{\Sp _C(x)}\big(1+O(N^{-5})\big)$; in particular $\Wc_C(1,x)>0$.
\end{lemma}

\begin{proof}
Fix $x$ with $|x|\le c_0$, and take $P_v=\Lm_x$ for all $v\in C$. By Lemma~\ref{st:XIV.3}(c) these measures satisfy \eqref{eq:s29} with constants depending only on $\Delta$, and their supports and their common mean $\Lm_x[\xi]$ are bounded by $j^{2\tau}$ in modulus; moreover $|\Lm_x[\xi]|\le1$. Together with \eqref{eq:s21}, $|[N]\setminus C|\le Nj^{-60\rho}$ and $N\le j^{201}$, these are the hypotheses of Section~\ref{sec:zerofree} (the standing assumptions \eqref{eq:zf-standing}, with $S=[N]\setminus C$, and a site family). For $|t|\le j^\tau$, Proposition~\ref{st:I.11} gives the representation \eqref{eq:s30}, which in the notation of Section~\ref{sec:zerofree} reads
\[
 \Wh_C(t;\Lm_x)=\det(I-\Omega V)^{-1/2}\,\e^{\mathbf m^\T\Sigma\mathbf m/2}\,\Xi(h),\qquad \Omega=t\Bm_C,\quad \Sigma=(I-\Omega V)^{-1}\Omega,\quad h=\Sigma\mathbf m ,
\]
where $V$ is the diagonal matrix of the variances of the $P_v$ and $\mathbf m=\Lm_x[\xi]\,\ind_C$. By the bound stated after \eqref{eq:zf-OmegaSigma} and by \eqref{eq:s31}, $\|\Omega V\|_\op\le Cj^{\tau-\rho}\le\frac12$ and $\|\Sigma\|_\op\le Cj^{\tau-\rho}$. Each factor is analytic in $t$ and has no zero on $|t|\le j^\tau$. For the determinant this follows from $\|\Omega V\|_\op\le\frac12$, and $\log\det(I-\Omega V)=\tr\log(I-\Omega V)$ has modulus at most $|C|\sum_{k\ge1}\|\Omega V\|_\op^k/k\le CN$. Next, $|\mathbf m^\T\Sigma\mathbf m|\le|C|\,\|\Sigma\|_\op\le CN$. Finally, part (c) of Lemma~\ref{st:VII.0} gives $\|h\|_\infty\le j^{-5\rho}\le j^{-\rho/2}$, so that Corollary~\ref{st:I.14} and Lemma~\ref{st:I.9} apply: $\Xi(h)\ne0$, and $\log\Xi(h)$ has an analytic branch in $t$ of modulus at most a constant times $|C|$. The sum of the three logarithms is an analytic logarithm of $\Wh_C(t;\Lm_x)$ on the disc, of modulus at most $CN$. Hence $\Wh_C(\cdot\,;\Lm_x)$ has no zero there, and $F_x$, which differs from this sum by the constant $2\pi ik$ equal to its value at $0$, is analytic on the disc with $|F_x|\le2CN$ (Lemma~\ref{st:XX.11}(d)).

The Taylor coefficients of $F_x$ at $0$ are the coefficients $[t^n]\log\Wh_C(t;\Lm_x)$ of the formal logarithm, and $F_x(0)=0$. By Cauchy's inequalities on the circle $|t|=j^\tau$ (Lemma~\ref{st:XX.11}(a)), $|[t^n]\log\Wh_C(t;\Lm_x)|\le2CNj^{-\tau n}$. Since $j^{-\tau}\le\frac12$ for $N\ge N_0$, $N\le j^{201}$ and $\tau(L_0+1)>2000$,
\[
 \Big|F_x(1)-\sum_{n=1}^{L_0}[t^n]\log\Wh_C(t;\Lm_x)\Big|\le\sum_{n>L_0}2CNj^{-\tau n}\le4CNj^{-\tau(L_0+1)}\le4Cj^{201-2000}\le N^{-5},
\]
the last step because $j\ge N^{1/201}$ and $1799/201>5$, for $N\ge N_0$. Adding $|C|\log\psi(x)$ gives \eqref{eq:s39}.

Let $x$ be real. Then $\psi(x)\in[\frac12,\frac32]$ and the moments of $\Lm_x$ are real (Lemma~\ref{st:XIV.3}(d)); the coefficients $[t^n]\log\Wh_C(t;\Lm_x)$ are polynomials with real coefficients in these moments and in the entries of $\Bm_C$, so $\Sp _C(x)$ is real. The integrand in \eqref{eq:s27} at $t=1$ is a function $g(\xi)$ with $g(\bar\xi)=\overline{g(\xi)}$, so $\Wc_C(1,x)$ is real by the argument of Lemma~\ref{st:XIV.3}(d). By \eqref{eq:s39}, $\Wc_C(1,x)=\e^{\Sp _C(x)}\e^{\delta}$ with $|\delta|\le N^{-5}$; as $\e^\delta$ is then real, $\e^\delta=1+O(N^{-5})>0$.
\end{proof}

The difference $\log\Wc_C(1,x)-\Sp _C(x)=\sum_{n>L_0}[t^n]\log\Wh_C(t;\Lm_x)$ is a uniform limit of analytic functions of $x$ on $|x|<c_0$, bounded by $N^{-5}$; by Lemma~\ref{st:XX.11}(a),(b) its derivatives of any fixed order are $O(N^{-5})$ on $|x|\le c_0/2$.

\subsection{Forms}\label{ssec:coef-forms}

\emph{Two expansions.} For a formal variable $t$ put
\begin{equation}\label{eq:s41}
 F_t(\xi)=\prod_{i<l}\Big(1+\frac{tA_{il}}j\,\xi_i\xi_l\Big)\prod_{i<l}\e^{-t\xi_i\xi_l/N}\prod_i\e^{-t\xi_i^2/(2N)} .
\end{equation}
Since $(\sum_i\xi_i)^2=2\sum_{i<l}\xi_i\xi_l+\sum_i\xi_i^2$, the identity in the proof of Lemma~\ref{st:XIV.4} gives $\e^{t\xi^\T\Bm\xi/2}\prod_{uv\in G}(1+y_{uv})\e^{-y_{uv}}=F_t(\xi)$. Hence $\Wh(t;\Lm_x)=\Lm_x^{\otimes N}[F_t]$ and $\psi(x)^N\Wh(t;\Lm_x)=\Lm^{\otimes N}[\e^{x\sum_i\xi_i}F_t]$, so that
\begin{equation}\label{eq:coef-S}
 \Sp (x)=N\log\psi(x)+\sum_{n=1}^{L_0}[t^n]\log\Lm_x^{\otimes N}[F_t]=\sum_{n=0}^{L_0}[t^n]\log\Lm^{\otimes N}\Big[\e^{x\sum_i\xi_i}F_t\Big].
\end{equation}
To keep track of supports we give each factor of \eqref{eq:s41} its own variable in place of $t$: an \emph{adjacency variable} $\chi^{\rm a}_{il}$ for each edge $il$ of $G$, a \emph{constant variable} $\chi^{\rm c}_{il}$ for each pair $i<l$, and a \emph{loop variable} $\chi^\circ_i$ for each vertex $i$. Let $F(\chi)$ be \eqref{eq:s41} after this substitution, and let $x_1,\dots,x_N$ be \emph{mark variables}. The functions
\[
 \Phi(x_1,\dots,x_N;\chi)=\log\Lm^{\otimes N}\Big[\e^{\sum_ix_i\xi_i}F(\chi)\Big],\qquad \Phi_x(\chi)=\log\Lm_x^{\otimes N}[F(\chi)]\quad(|x|\le2x_0)
\]
are analytic near the origin, as logarithms of entire functions equal to $1$ there (Lemma~\ref{st:XX.10}(c)). We call their Taylor expansions the \emph{marked expansion} and the \emph{link expansion}, and write $[M]\Phi$ for the coefficient of a monomial $M$. The link variables of $M$, counted with multiplicity, are its \emph{links} (adjacency links, constant links, loops), and its mark variables are its \emph{marks}. Setting all link variables equal to $t$ and all $x_i$ equal to $x$ in \eqref{eq:coef-S}, and using that the $r$-th derivative at $0$ of $x\mapsto f(x,\dots,x)$ is $r!$ times the sum of the Taylor coefficients of $f$ of total degree $r$, we get
\begin{equation}\label{eq:coef-Sr}
 \Sp _r=r!\sum_M[M]\Phi\qquad\text{and}\qquad \Sp (x)=N\log\psi(x)+\sum_{M'}[M']\Phi_x ,
\end{equation}
where $M$ runs over the monomials with $r$ marks and at most $L_0$ links, and $M'$ over the monomials in the link variables with between $1$ and $L_0$ links. Since $\e^{x\xi}\Lm=\psi(x)\Lm_x$, we have $\Phi(x,\dots,x;\chi)=N\log\psi(x)+\Phi_x(\chi)$; comparing Taylor coefficients, for every monomial $M'\ne1$ in the link variables and every $r\ge0$,
\begin{equation}\label{eq:coef-rel}
 \frac{\dif^r}{\dif x^r}[M']\Phi_x\Big|_{x=0}=r!\sum_{|\beta|=r}[M'x^\beta]\Phi ,
\end{equation}
where $x^\beta=\prod_ix_i^{\beta_i}$.

\medskip\noindent\emph{Supports and forms.} The \emph{support} of a monomial is the multigraph whose vertices are the vertices touched by its variables ($x_i$ and $\chi^\circ_i$ touch $i$; $\chi^{\rm a}_{il}$ and $\chi^{\rm c}_{il}$ touch $i$ and $l$) and whose links are its links. A \emph{form} is an isomorphism class of a connected pattern in the sense of Definition~\ref{def:loc-pattern}, all of whose loops are constant links, together with a number of marks at each vertex. A monomial with connected support has a form, and for a form $F$ we use the notation $v,e=m+l,u,\iota,z$ of Definition~\ref{def:loc-pattern}; $r$ is its number of marks, and $T_F$, $t_F$ are those of the underlying pattern. The \emph{surplus} of a form or monomial is $2e+r-2v$.

\begin{lemma}\label{lem:coef-forms}
\textup{(a)} In both expansions, only monomials with connected support have a non-zero coefficient.

\textup{(b)} For every form $F$ there is a number $\gamma_F$, a polynomial with rational coefficients depending only on $F$ in the moments $m_2,\dots,m_{2e+r}$, such that the monomials of form $F$ satisfy $r!\sum_M[M]\Phi=\gamma_FN^zT_F$. For every form $F$ without marks there is a function $\gamma_F(x)$, a polynomial of the same kind in the moments $m_q(x)$, $q\le2e$, such that $\sum_M[M]\Phi_x=\gamma_F(x)N^zT_F$; it is analytic on $|x|<2x_0$, bounded by $C_F$ on $|x|\le2x_0$, and real for real $x$. Consequently, with finite sums,
\[
 \Sp _r=\sum_{F:\ r\text{ marks},\ e\le L_0}\gamma_FN^zT_F,\qquad \Sp (x)=N\log\psi(x)+\sum_{F:\ \text{no mark},\ 1\le e\le L_0}\gamma_F(x)N^zT_F .
\]
\end{lemma}

\begin{proof}
(a) The coefficient of $M$ does not change if all variables not occurring in $M$ are set to $0$. If the support of $M$ is the union of two non-empty parts $V_1,V_2$ with no common vertex and no link between them, the integrand then becomes the product of a function of $(\xi_v)_{v\in V_1}$ and a function of $(\xi_v)_{v\in V_2}$ (the other vertices carry the constant $1$ and integrate to $1$). The expectation under the product measure factorises (Lemma~\ref{st:XX.10}(a)), so its logarithm is the sum of a series in the variables touching $V_1$ and a series in those touching $V_2$, without mixed monomials.

(b) After setting the other variables to $0$, the coefficient of a monomial $M$ of form $F$ is obtained by expanding $\prod_{v}\e^{x_v\xi_v}$ and the factors of \eqref{eq:s41} attached to the support, integrating vertex by vertex, and taking the logarithm. Each adjacency link carries the weight $1/j$, each constant link $-1/N$, each loop $-1/(2N)$, and the exponentials contribute factorials. Hence $[M]\Phi=j^{-m}N^{-l}\kappa_F$, where $\kappa_F$ depends only on $F$ and is a polynomial with rational coefficients in the moments of $\Lm$ of order at most $2e+r$, the total number of powers of $\xi$ carried by $M$. The graph $G$ enters only through the existence of the adjacency variables. The monomials of form $F$ correspond to the injective maps $\phi:V(F)\to[N]$ sending every adjacency link of $F$ onto an edge of $G$, each monomial to $|\mathrm{Aut}(F)|$ maps. Summing gives $\frac{r!\kappa_F}{|\mathrm{Aut}(F)|}j^{-m}N^{-l}\sum_\phi\prod A_{\phi(a)\phi(b)}=\gamma_FN^zT_F$ with $\gamma_F=r!\kappa_F/|\mathrm{Aut}(F)|$, by \eqref{eq:s11a}. The same computation under $\Lm_x$ gives $\gamma_F(x)$, with the stated properties by the bounds on $m_q(x)$ and Lemma~\ref{st:XIV.3}(d). A connected support with $e$ links has at most $e+1$ vertices, so there are finitely many forms with at most $L_0$ links and $r$ marks; the formulas for $\Sp _r$ and $\Sp (x)$ follow from \eqref{eq:coef-Sr} and (a).
\end{proof}

\medskip\noindent\emph{Factors.} Let $E(x_1,\dots,x_N;\chi)=\Lm^{\otimes N}[\e^{\sum_ix_i\xi_i}F(\chi)]$. Expanding $\log E=\sum_{k\ge1}\frac{(-1)^{k-1}}k(E-1)^k$,
\begin{equation}\label{eq:coef-factors}
 [M]\Phi=\sum_{k\ge1}\frac{(-1)^{k-1}}k\sum_{M=M_1\cdots M_k}\ \prod_{i=1}^k[M_i]E ,
\end{equation}
where the inner sum runs over the ordered factorisations of $M$ into non-constant monomials, the \emph{factors}. For each factor, $[M_i]E$ is a product of weights and factorials times $\prod_v\Lm[\xi^{q_v(M_i)}]$, where $q_v(M_i)$ is the number of powers of $\xi_v$ carried by $M_i$: one for each link of $M_i$ with an end at $v$ that is not a loop, two for each loop at $v$, one for each mark at $v$. A vertex $v$ \emph{lies in} $M_i$ if $q_v(M_i)\ge1$, and $f_v$ is the number of factors in which $v$ lies.

\begin{lemma}\label{lem:coef-rules}
Let $M$ be a monomial of the marked expansion with connected support, $v$ vertices, $e$ links and $r$ marks.

\textup{(R1)} In every non-zero term of \eqref{eq:coef-factors}, every vertex of a factor carries at least two powers of $\xi$ in that factor, and $2e+r-2v\ge2\sum_v(f_v-1)\ge0$. In particular $[M]\Phi=0$ if the surplus is negative, and if the surplus is $0$ or $1$, every non-zero term has a single factor $M_1=M$.

\textup{(R2)} If an adjacency variable occurs in $M$ with power at least $2$, then $[M]\Phi=0$ unless the surplus is at least $4$.

\textup{(R3)} If $r\le2$, $e\ge v$ and $[M]\Phi\ne0$, then $u+l\ge v$.
\end{lemma}

\begin{proof}
(R1) A factor with $q_v(M_i)=1$ contains $\Lm[\xi]=m_1=0$. The $2e+r$ powers of $\xi$ carried by $M$ are distributed among the factors, and a vertex lying in $f_v$ factors uses at least $2f_v$ of them; hence $2e+r\ge2\sum_vf_v$. If the surplus is at most $1$, then $f_v=1$ for every $v$. Several factors would then have pairwise disjoint sets of vertices, and since every link lies in one factor, the support would be disconnected.

(R2) $F(\chi)$ is affine in each adjacency variable, so a factor contains each adjacency variable at most once. If $\chi^{\rm a}_{il}$ occurs at least twice in $M$, it occurs in two factors, both containing $i$ and $l$; thus $f_i,f_l\ge2$ and the surplus is at least $4$ by (R1).

(R3) Merge the repeated occurrences of each adjacency link; the resulting connected multigraph $H'$ on the $v$ vertices has $u+l$ links. If $H'$ contains a cycle (a loop and a double link count as cycles), then $u+l\ge v$. Otherwise $H'$ is a tree, $u+l=v-1<e$, and some adjacency link occurs at least twice in $M$, hence in two distinct factors of a non-zero term. The links of a factor form a subforest of $H'$ (a factor contains each adjacency at most once, and $H'$ has no multiple links). A leaf of the forest of a factor carries one power of $\xi$ from the links of that factor, so by (R1) it carries a mark in that factor; a non-empty forest has at least two leaves. Two factors containing a link therefore use at least four marks, which contradicts $r\le2$.
\end{proof}

\medskip\noindent\emph{The family $\Jf$.} Let $\Jf$ be the family of all admissible patterns (Definition~\ref{def:loc-pattern}) without adjacency loop and with at most $L_0$ links, up to isomorphism; it is finite, $\max_{F\in\Jf}m(F)=L_0$ (a path of $L_0$ adjacency links is admissible), and
\[
 \Dev=\sum_{F\in\Jf}|T_F-t_F| .
\]
Every pattern whose count is replaced by its typical value below belongs to $\Jf$. For the forms with $r\le2$ and $\gamma_F\ne0$ this is (R3) when $e\ge v$; when $e=v-1$ the support is a tree, its links are distinct, and $u+l+z=(v-1)+1=v$. The only other patterns used, in the proof of Proposition~\ref{st:VIII.3}, are checked to be admissible there. In particular Corollary~\ref{st:II.10} applies to $\Jf$: $\E_{\mu_j}\exp(\Gamma j^{1+\omega}\Dev)=O_\Gamma(1)$ for every fixed $\Gamma>0$.

\begin{lemma}\label{st:VIII.1}
\textup{(a)} Let $F$ be a connected pattern. For every $j$-regular $G$, $0\le N^zT_F\le Nj^{-(e-v+1)}$. If moreover a vertex $a\in V(F)$ and a set $U\subset[N]$ with $|U|=s$ are given, the part of the sum \eqref{eq:s11a} over the maps $\phi$ with $\phi(a)\in U$, multiplied by $N^z$, is at most $sj^{-(e-v+1)}$.

\textup{(b)} If $F$ is admissible without adjacency loop, then $0\le t_F\le2^uN^{-\delta_1}j^{-\delta_2}$, where $\delta_1=u+l+z-v\ge0$, $\delta_2=m-u\ge0$ and $\delta_1+\delta_2=e+z-v$. In particular $t_F\le2^uj^{-(e+z-v)}$.
\end{lemma}

\begin{proof}
(a) This is the argument of Lemma~\ref{st:II.6}(a), which does not use admissibility: choose a spanning tree of $F$, rooted at $a$ in the second case; the root has $N$ (or $s$) images, each link of the tree costs at most $1$ and each of the $e-v+1$ other links at most $1/j$. (b) The proof of Lemma~\ref{st:II.6}(a) gives $t_F\le2^uN^{v-u-l-z}j^{u-m}$; use $j\le N$.
\end{proof}

For a form with $\gamma_F(x)$ bounded, part (a) gives in particular: the monomials of form $F$ whose support meets a set $U$ of $s$ vertices contribute at most $C_Fvs\,j^{-(e-v+1)}$.

\begin{lemma}\label{lem:coef-trees}
Let $\widetilde\Bm=\Bm+N^{-1}I$, that is, $\widetilde\Bm_{il}=A_{il}/j-1/N$ for $i\ne l$ and $\widetilde\Bm_{ii}=0$. For every tree $T$ with $v\ge2$ vertices,
\[
 \Big|\sum_{\phi}\ \prod_{ab\in E(T)}\widetilde\Bm_{\phi(a)\phi(b)}-N^{2-v}\Big|\le v^22^v\,\frac Nj ,
\]
the sum running over the injective maps $\phi:V(T)\to[N]$.
\end{lemma}

\begin{proof}
The matrix $\widetilde\Bm$ is symmetric with zero diagonal, $\widetilde\Bm\ind=N^{-1}\ind$ (row sums $j/j-(N-1)/N$), $\sum_l|\widetilde\Bm_{il}|\le2$ and $|\widetilde\Bm_{il}|\le1/j$. Over all maps $\phi$, summing out a leaf gives the factor $\sum_y\widetilde\Bm_{\phi(\mathrm{parent}),y}=1/N$; by induction the sum over all maps equals $N\cdot N^{-(v-1)}=N^{2-v}$. A non-injective map satisfies $\phi(a)=\phi(b)$ for some $a\ne b$. For fixed $a,b$, the sum of $\prod|\widetilde\Bm_{\phi(\cdot)\phi(\cdot)}|$ over these maps is a sum over all maps of the quotient multigraph $T/\{a=b\}$, which is connected with $v-1$ vertices and $v-1$ links. If $ab\in E(T)$ the quotient has a loop and the sum vanishes; otherwise a spanning tree of the quotient gives the bound $N\,2^{v-2}/j$. Summing over the at most $v^2/2$ pairs gives the claim.
\end{proof}

\subsection{The coefficients}\label{ssec:coef-values}

\begin{proposition}\label{prop:coef-40}
For every $j$-regular graph $G$ on $[N]$,
\begin{equation}\label{eq:s40}
\begin{aligned}
 \Sp _0&=\frac14+\frac{A_0+A_1/a}N+O\big(\Dev+j^{-2}\big), & \Sp _1&=\frac{B_1}{\sqrt a}+O\big(\Dev+j^{-1}\big),\\
 \frac{\Sp _2}N&=-1+\frac{C_0+C_1/a}N+O\big(\Dev+j^{-2}\big), & \frac{\Sp _3}N&=\frac2{\sqrt a}+O\big(j^{-1}\big),\qquad \frac{\Sp _4}N=-\frac6a+O\big(j^{-1}\big),
\end{aligned}
\end{equation}
with
\begin{equation}\label{eq:s40a}
 A_0=-\frac14,\qquad A_1=\frac23,\qquad B_1=0,\qquad C_0=0,\qquad C_1=-2 .
\end{equation}
The constants in the $O(\cdot)$ depend only on $\Delta$. In particular the errors for $\Sp _0$ and $\Sp _2/N$ are $O(\Dev+j^{-3/2})$.
\end{proposition}

The proposition follows from Propositions~\ref{st:XIX.3} ($\Sp _0$), \ref{st:VIII.3} ($\Sp _1$), \ref{st:XIX.4} ($\Sp _2$) and \ref{st:VIII.4} ($\Sp _3,\Sp _4$) below. Table~\ref{tab:coef-forms} lists the families of forms and their contributions. Where indicated, the third column uses the substituted model of Lemmas~\ref{st:XIX.1} and~\ref{st:XIX.2}, with one variable $\chi_{il}$ per pair and the loop variables $\chi^\circ_i$.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}l c >{\raggedright\arraybackslash}p{4.3cm} l l@{}}
\toprule
family & surplus & forms with non-zero coefficient & contribution & where\\
\midrule
$\Sp _0$, $e=v$ & $0$ & cycles: loop, double link, length $d\ge3$ & $\frac14-\frac1{4N}+O(\Dev+j^{-2})$ & Prop.~\ref{st:XIX.3}\\
$\Sp _0$, $e=v+1$ & $2$ & $(\chi^\circ_i)^2$, $\chi_{il}^3$, $\chi_{il}^2\chi^\circ_i$, $\chi_{ic}^2\chi_{cl}^2$ (substituted model) & $\frac1N\big(\frac2{3a}+O(\frac1j)\big)+O(\Dev)$ & Prop.~\ref{st:XIX.3}\\
$\Sp _0$, $e\ge v+2$ & $\ge4$ & --- & $O(\Dev+j^{-2})$ & Prop.~\ref{st:VIII.2}\\
$\Sp _1$, $e=v$ & $1$ & marked cycles, tadpoles & $O(\Dev+j^{-1})$ & Prop.~\ref{st:VIII.3}\\
$\Sp _1$, $e\ge v+1$ & $\ge3$ & --- & $O(\Dev+j^{-1})$ & Prop.~\ref{st:VIII.3}\\
$\Sp _2$, $e=v-1$ & $0$ & vertex with two marks; paths marked at both ends & $N\big(-1+O(\Dev+j^{-2})\big)$ & Prop.~\ref{st:XIX.4}\\
$\Sp _2$, $e=v$ & $2$ & $\chi^\circ_i$, $\chi_{il}^2$ (substituted model, under $\Lm_x$) & $-\frac2a+O(\Dev+j^{-1})$ & Prop.~\ref{st:XIX.4}\\
$\Sp _2$, $e\ge v+1$ & $\ge4$ & --- & $O(Nj^{-2})$ & Prop.~\ref{st:XIX.4}\\
$\Sp _3$, $\Sp _4$ & --- & no link; all others & $Nm_3$, $N(m_4-3m_2^2)$; $O(N/j)$ & Prop.~\ref{st:VIII.4}\\
\bottomrule
\end{tabular}
\caption{The forms contributing to $\Sp _0,\dots,\Sp _4$.}\label{tab:coef-forms}
\end{table}

\begin{proposition}\label{st:VIII.2}
The forms with $r=0$ and $e\ge v+2$ contribute $O(\Dev+j^{-2})$ to $\Sp _0$.
\end{proposition}

\begin{proof}
There are finitely many such forms with at most $L_0$ links. Each has $\gamma_F$ bounded, and its pattern is admissible by (R3), hence belongs to $\Jf$. So $\gamma_FT_F=\gamma_Ft_F+O(|T_F-t_F|)$, and $t_F\le2^uj^{-2}$ by Lemma~\ref{st:VIII.1}(b).
\end{proof}

\medskip\noindent\emph{The substituted model.} Let
\[
 F^{\rm sub}(\chi)=\prod_{i<l}\Big(1+\chi^{\rm a}_{il}\frac{\xi_i\xi_l}N\Big)\e^{-\chi^{\rm c}_{il}\xi_i\xi_l/N}\prod_i\e^{-\chi^\circ_i\xi_i^2/(2N)},
\]
with an adjacency variable on every pair; this is $F(\chi)$ with every $A_{il}/j$ replaced by $1/N$. The \emph{contribution} of a form in this model is defined as in Lemma~\ref{lem:coef-forms}(b), from the marked expansion of $\log\Lm^{\otimes N}[\e^{\sum_ix_i\xi_i}F^{\rm sub}(\chi)]$. When the two variables of a pair are merged, the factor of that pair becomes $(1+y)\e^{-y}$, with
\begin{equation}\label{eq:s40b}
 (1+y)\e^{-y}=1-\frac{y^2}2+\frac{y^3}3+O(y^4).
\end{equation}

\begin{lemma}\label{st:XIX.1}
Let $\mathcal F$ be a set of forms with $r\le2$, $v\le e\le L_0$, surplus at most $2$ and $\gamma_F\ne0$. For $F\in\mathcal F$ we have $m=u$ and $N^zt_F=(N)_vN^{-e}(1+\eta_F)$ with $|\eta_F|\le C_F/j$. Consequently
\[
 \sum_{F\in\mathcal F}\gamma_FN^zT_F=\sum_{F\in\mathcal F}\gamma_F(N)_vN^{-e}+O\Big(\Dev+\frac1j\sum_{F\in\mathcal F}|\gamma_F|(N)_vN^{-e}\Big),
\]
and $\sum_{F\in\mathcal F}\gamma_F(N)_vN^{-e}$ is the total contribution of the forms of $\mathcal F$ in the substituted model.
\end{lemma}

\begin{proof}
By (R2), no adjacency link is repeated, so $m=u$; and $z=0$ as $e\ge v$. By \eqref{eq:s11b}, with $\pi/j=1/D$,
\[
 t_F=\frac{(N)_v\pi^u}{j^uN^l}\Big(1-\iota\Big(\frac1j-\frac1D\Big)\Big)=(N)_vN^{-e}\Big(\frac ND\Big)^u\Big(1-\iota\Big(\frac1j-\frac1D\Big)\Big),
\]
and $(N/D)^u=1+O(1/N)$, $\iota\le C_F$. The patterns of $\mathcal F$ lie in $\Jf$ by (R3), so $|T_F-t_F|\le\Dev$; this gives the displayed formula. In the substituted model the coefficient of a monomial of form $F$ is $\kappa_FN^{-m}N^{-l}$, with the same $\kappa_F$ as in the proof of Lemma~\ref{lem:coef-forms}(b), since the local computation is the same with the weight $1/N$ in place of $1/j$. Every injective map $V(F)\to[N]$ now gives a monomial, so the contribution of $F$ is $\gamma_F(N)_vN^{-e}$.
\end{proof}

In the substituted model, (R1) and (R2) hold with the same proofs; so the forms with $r\le2$, $e\ge v$ and surplus at most $2$ that have a non-zero coefficient have no repeated adjacency link, in either model.

\begin{lemma}\label{st:XIX.2}
In $F^{\rm sub}$ set $\chi^{\rm a}_{il}=\chi^{\rm c}_{il}=\chi_{il}$ for every pair; then, with $y_{il}=\xi_i\xi_l/N$,
\[
 F^{\rm sub}=\prod_{i<l}(1+\chi_{il}y_{il})\e^{-\chi_{il}y_{il}}\prod_i\e^{-\chi^\circ_i\xi_i^2/(2N)} .
\]
For every $|x|\le2x_0$, every monomial in which some $\chi_{il}$ occurs with power exactly $1$ has coefficient $0$ in $\log\Lm_x^{\otimes N}[F^{\rm sub}]$. Hence a monomial with non-zero coefficient and connected support on $v$ vertices has at least $2(v-1)$ pair links. The monomials with $e=v$ and non-zero coefficient are the $\chi^\circ_i$ and the $\chi_{il}^2$. Those with $e=v+1$ are the $(\chi^\circ_i)^2$, $\chi_{il}^3$, $\chi_{il}^2\chi^\circ_i$ and $\chi_{ic}^2\chi_{cl}^2$ \textup{(}$i,c,l$ distinct\textup{)}.
\end{lemma}

\begin{proof}
$\partial_\chi[(1+\chi y)\e^{-\chi y}]=-\chi y^2\e^{-\chi y}$ vanishes at $\chi=0$, identically in the other variables. So $\partial_{\chi_{il}}\Lm_x^{\otimes N}[F^{\rm sub}]$ and $\partial_{\chi_{il}}\log\Lm_x^{\otimes N}[F^{\rm sub}]$ vanish at $\chi_{il}=0$ identically in the other variables, which is the first claim. A connected support on $v$ vertices contains at least $v-1$ pairs, each with power at least $2$. If $e=v$, then $2(v-1)\le v$, so $v\le2$. If $e=v+1$, then $v\le3$: for $v=1$ only $(\chi^\circ_i)^2$; for $v=2$, $\chi_{il}^3$ or $\chi_{il}^2\chi^\circ_i$; for $v=3$, two pairs with power $2$ sharing a vertex (a triangle would need $6$ links).
\end{proof}

Merging $\chi^{\rm a}_{il}$ and $\chi^{\rm c}_{il}$ adds up the coefficients of monomials with the same vertices, the same number of links and the same marks. So by Lemma~\ref{st:XIX.1}, the total contribution of a family of surplus-$2$ forms in the original model is, up to the error of Lemma~\ref{st:XIX.1}, the sum of the coefficients of the corresponding monomials of Lemma~\ref{st:XIX.2}.

\medskip\noindent\emph{Local values.} At $x=0$, under $\Lm$, with $\E$ the expectation under $\Lm^{\otimes N}$ and the coefficients of $\log\E[F^{\rm sub}]$ computed from \eqref{eq:s40b} and $\log(1+X)=X-X^2/2+\dots$:
\begin{equation}\label{eq:coef-local}
\begin{aligned}
 &(\chi^\circ_i)^2:\ \frac{m_4}{8N^2}-\frac12\Big(\frac{m_2}{2N}\Big)^2=\frac{m_4-m_2^2}{8N^2},\qquad
 \chi_{il}^3:\ \frac13\E[y_{il}^3]=\frac{m_3^2}{3N^3},\\
 &\chi_{il}^2\chi^\circ_i:\ \E\Big[\frac{y_{il}^2}2\cdot\frac{\xi_i^2}{2N}\Big]-\E\Big[\frac{y_{il}^2}2\Big]\E\Big[\frac{\xi_i^2}{2N}\Big]=\frac{m_2(m_4-m_2^2)}{4N^3},\\
 &\chi_{ic}^2\chi_{cl}^2:\ \frac14\big(\E[y_{ic}^2y_{cl}^2]-\E[y_{ic}^2]\E[y_{cl}^2]\big)=\frac{m_2^2(m_4-m_2^2)}{4N^4}.
\end{aligned}
\end{equation}
For the last two, $\log\E[F^{\rm sub}]$ restricted to the variables of the support is $\log(1+X)$, where $X$ has no term of degree $1$ in any pair variable $\chi_{il}$; the coefficient of $\chi^2\chi'$ (or $\chi^2\chi'^2$) is the coefficient in $X$ minus the product of the coefficients of $\chi^2$ and $\chi'$ (or $\chi'^2$). Under $\Lm_x$, for $|x|\le2x_0$, the same computation gives the coefficients $-m_2(x)/(2N)$ of $\chi^\circ_i$ and $-\frac12\E_x[y_{il}^2]=-m_2(x)^2/(2N^2)$ of $\chi_{il}^2$.

\begin{proposition}\label{st:XIX.3}
$\Sp _0=\frac14+\frac1N\big(-\frac14+\frac2{3a}\big)+O(\Dev+j^{-2})$; that is, $A_0=-\frac14$ and $A_1=\frac23$.
\end{proposition}

\begin{proof}
Here $r=0$. The term without link is $N\log\psi(0)=0$, and forms with $e\le v-1$ vanish by (R1).

\emph{Forms with $e=v$} (surplus $0$). By (R1) each non-zero term has a single factor in which every vertex carries exactly two powers, so the support is a connected $2$-regular multigraph: a loop, a double link, or a cycle of length $d\ge3$. We compute exactly in the original model. A loop gives $N\cdot\Lm[-\xi^2/(2N)]=-m_2/2$. On a pair $\{i,l\}$, the monomials $\chi^{\rm a}_{il}\chi^{\rm c}_{il}$ and $(\chi^{\rm c}_{il})^2$ have the coefficients $-\frac{A_{il}}{jN}m_2^2$ and $\frac1{2N^2}m_2^2$; there is no $(\chi^{\rm a}_{il})^2$ by (R2). Since $\sum_{i<l}A_{il}=Nj/2$, the double links give
\[
 m_2^2\sum_{i<l}\Big(\frac1{2N^2}-\frac{A_{il}}{jN}\Big)=m_2^2\Big(\frac{N-1}{4N}-\frac12\Big)=m_2^2\Big(-\frac14-\frac1{4N}\Big).
\]
A cycle of length $d\ge3$ is a monomial in which every variable has power $1$; its coefficient is the product of the link weights times $m_2^d$. Each cycle corresponds to $2d$ injective sequences $(i_1,\dots,i_d)$, and summing over the two types of each link gives the weight $\widetilde\Bm_{il}$ of Lemma~\ref{lem:coef-trees}. The cycles of length $d$ therefore contribute
\[
 \frac{m_2^d}{2d}\sum_{(i_1,\dots,i_d)}\prod_{k=1}^d\widetilde\Bm_{i_ki_{k+1}}=\frac{m_2^d}{2d}\sum_{\mathbf x\in\{0,1\}^d}\Big(\prod_{k=1}^d(-1)^{1-x_k}\Big)T_{F_{\mathbf x}}\qquad(i_{d+1}=i_1),
\]
where $F_{\mathbf x}$ is the $d$-cycle whose $k$-th link is an adjacency link if $x_k=1$ and a constant link if $x_k=0$. These patterns are admissible ($u+l=d=v$). Replacing each $T_{F_{\mathbf x}}$ by $t_{F_{\mathbf x}}$ costs $O(\Dev)$. By \eqref{eq:s11b}, with $|\mathbf x|=u$,
\[
 t_{F_{\mathbf x}}=\frac{(N)_d}{N^d}\Big(1+\frac1D\Big)^{|\mathbf x|}\Big(1-\iota(\mathbf x)\Big(\frac1j-\frac1D\Big)\Big),\qquad \iota(\mathbf x)=\sum_{k=1}^dx_kx_{k+1}\quad(x_{d+1}=x_1),
\]
because two adjacency links of a cycle of length $d\ge3$ share a vertex exactly when they are consecutive. On $\{0,1\}^d$, $(1+\frac1D)^{|\mathbf x|}=\sum_{k=0}^d e_k(\mathbf x)D^{-k}$ with $e_k$ the elementary symmetric polynomials, so $t_{F_{\mathbf x}}$ is a polynomial in $\mathbf x$; reducing with $x_k^2=x_k$, it is multilinear. The alternating sum $\sum_{\mathbf x}\prod_k(-1)^{1-x_k}P(\mathbf x)$ kills every multilinear monomial that misses some $x_k$ (sum over $x_k$ first) and equals the coefficient of $x_1\cdots x_d$. This coefficient comes from $e_dD^{-d}$ and from the products $e_k(\mathbf x)x_kx_{k+1}$ with $k\ge d-2$:
\begin{equation}\label{eq:coef-altsum}
 \frac{(N)_d}{N^d}\Big[D^{-d}-d\Big(\frac1j-\frac1D\Big)\big(D^{-(d-2)}+2D^{-(d-1)}+D^{-d}\big)\Big]=O\Big(\frac1{Nj}\Big)\qquad(d\ge3).
\end{equation}
As $d\le L_0$, the cycles contribute $O(\Dev+1/(Nj))=O(\Dev+j^{-2})$. With $m_2=-1-\eps$, $\eps=\frac1{j-1}$,
\[
 -\frac{m_2}2-\frac{m_2^2}4=\frac{(1+\eps)(1-\eps)}4=\frac14-\frac{\eps^2}4,\qquad -\frac{m_2^2}{4N}=-\frac1{4N}+O\Big(\frac1{jN}\Big).
\]
So the forms with $e=v$ give $\frac14-\frac1{4N}+O(\Dev+j^{-2})$: the terms of order $1/j$ of the loop and of the double links cancel exactly.

\emph{Forms with $e=v+1$} (surplus $2$). By Lemma~\ref{st:XIX.1} (with $(N)_vN^{-e}\le1/N$), their total is that of the substituted model up to $O(\Dev+1/(jN))$. By Lemma~\ref{st:XIX.2} and \eqref{eq:coef-local}, counting the supports ($N$ loops; $\binom N2$ pairs; $N(N-1)$ ordered pairs (vertex of the loop, other vertex); $N\binom{N-1}2$ choices of a centre and an unordered pair), this total is
\begin{align*}
 &\frac{N(m_4-m_2^2)}{8N^2}+\binom N2\frac{m_3^2}{3N^3}+N(N-1)\frac{m_2(m_4-m_2^2)}{4N^3}+N\binom{N-1}2\frac{m_2^2(m_4-m_2^2)}{4N^4}\\
 &\qquad=\frac1N\Big[\frac{(1+m_2)^2}8(m_4-m_2^2)+\frac{m_3^2}6\Big]+O\Big(\frac1{N^2}\Big).
\end{align*}
By \eqref{eq:coef-moments}, $(1+m_2)^2=O(j^{-2})$, $m_4-m_2^2=O(1)$ and $m_3^2=\frac4a+O(\frac1j)$, so this is $\frac1N\big(\frac2{3a}+O(\frac1j)\big)$.

\emph{Forms with $e\ge v+2$}: $O(\Dev+j^{-2})$ by Proposition~\ref{st:VIII.2}. Adding up, and using $\frac1{jN}+\frac1{N^2}\le\frac2{j^2}$, gives the claim.
\end{proof}

\begin{proposition}\label{st:VIII.3}
$\Sp _1=O(\Dev+j^{-1})$; that is, $B_1=0$.
\end{proposition}

\begin{proof}
The term without link is $N(\log\psi)'(0)=N\Lm[\xi]=0$. For $r=1$ the surplus $2e+1-2v$ is non-negative only if $e\ge v$.

\emph{Forms with $e\ge v+1$.} Their patterns lie in $\Jf$ by (R3), so $\gamma_FT_F=\gamma_Ft_F+O(\Dev)$, and $t_F\le2^uj^{-1}$ by Lemma~\ref{st:VIII.1}(b).

\emph{Forms with $e=v$} (surplus $1$). By (R1) and (R2) there is a single factor and no repeated adjacency link; one vertex carries three powers of $\xi$ and every other vertex two (the marked vertex in case (A) below, the vertex where the path meets the cycle in case (B)). In the support (a loop counting $2$ in the degree) the degrees add up to $2v$. Either (A) the support is a cycle (loop, double link or cycle of length $d\ge3$) with the mark at one of its vertices; or (B) it is a \emph{tadpole}: a cycle with a pendant path of length at least $1$, whose end vertex $v_0$ (a leaf) carries the mark.

\emph{Case (A), $d\ge3$.} As in the proof of Proposition~\ref{st:XIX.3} (each marked cycle now corresponds to two injective sequences starting at the marked vertex), the contribution is
\[
 \frac{m_3m_2^{d-1}}2\sum_{\mathbf x\in\{0,1\}^d}\Big(\prod_{k=1}^d(-1)^{1-x_k}\Big)T_{F_{\mathbf x}}=O\Big(\Dev+\frac1{Nj}\Big)
\]
by \eqref{eq:coef-altsum}.

\emph{Case (A), $d\le2$.} A loop with a mark at its vertex has the coefficient $-m_3/(2N)$, so the loops give $-m_3/2$. A double link on $\{i,l\}$ with a mark at $i$ has the coefficient $m_2m_3\big(\frac1{2N^2}-\frac{A_{il}}{jN}\big)$; summing over the pairs and the two possible marked ends gives $2m_2m_3\big(-\frac14-\frac1{4N}\big)$. The total is
\[
 -\frac{m_3}2(1+m_2)-\frac{m_2m_3}{2N}=\frac{m_3}{2(j-1)}+O\Big(\frac1N\Big)=O\Big(\frac1j\Big),
\]
since $1+m_2=-\frac1{j-1}$ and $m_3=O(1)$.

\emph{Case (B).} A tadpole monomial is determined by the monomial $M'$ obtained by deleting the leaf $v_0$, its mark and its link, together with the neighbour $v_1\in V(M')$ of $v_0$, the vertex $v_0\notin V(M')$ and the type of the deleted link. Its coefficient is $c(M',v_1)\,m_2\,w$, where $w\in\{A_{v_1v_0}/j,\,-1/N\}$ is the weight of the deleted link, $m_2=\Lm[\xi_{v_0}^2]$ comes from the leaf, and $c(M',v_1)$, the coefficient of $M'$ with one extra power of $\xi$ at $v_1$, does not depend on $v_0$ or on the type. Summing over the types and over $v_0\notin V(M')$ gives, as $\widetilde\Bm\ind=N^{-1}\ind$,
\[
 c(M',v_1)\,m_2\sum_{v_0\notin V(M')}\widetilde\Bm_{v_1v_0}=c(M',v_1)\,m_2\Big(\frac1N-\sum_{y\in V(M')\setminus\{v_1\}}\widetilde\Bm_{v_1y}\Big).
\]
We sum over the finitely many shapes of $(M',v_1)$ and over their placements. The support of $M'$ is connected and unicyclic, with $e'=v'$. By Lemma~\ref{st:VIII.1}(a) the term $\frac1N$ gives $\frac{|m_2|}N\cdot C\,Nj^{-1}=O(1/j)$. For the second term fix a shape and a vertex $y\neq v_1$ of it. Summing $c(M',v_1)\widetilde\Bm_{v_1y}$ over the placements gives a bounded multiple of $T_{F''_{\rm a}}-T_{F''_{\rm c}}$, where $F''_{\rm a}$ (resp.\ $F''_{\rm c}$) is the pattern of $M'$ with an adjacency (resp.\ constant) link added between $v_1$ and $y$. These patterns have $v''=v'$ vertices and $e''=v'+1\le L_0$ links. The pattern of $M'$ has no repeated adjacency link (if $c(M',v_1)\ne0$, the tadpole has a nonzero coefficient and (R2) applies to it; otherwise the term vanishes), so $u'+l'=e'=v'$; the added link either adds a new adjacency pair or a constant link, or repeats an adjacency pair, so $u''+l''\ge v''$ in all cases. Thus $F''_{\rm a},F''_{\rm c}\in\Jf$, and $T_{F''}=t_{F''}+O(\Dev)=O(\Dev+1/j)$ by Lemma~\ref{st:VIII.1}(b) (here $e''+z''-v''=1$). Hence case (B) contributes $O(\Dev+1/j)$, and the proposition follows.
\end{proof}

\begin{proposition}\label{st:XIX.4}
$\frac{\Sp _2}N=-1-\frac2{aN}+O(\Dev+j^{-2})$; that is, $C_0=0$ and $C_1=-2$.
\end{proposition}

\begin{proof}
Here $r=2$ and the surplus is $2e+2-2v$.

\emph{Trees} ($e=v-1$, surplus $0$). By (R1) there is a single factor in which each vertex carries exactly two powers; a leaf carries one power from its link, hence a mark. So the support is a single vertex with two marks, or a path of length $d\ge1$ with one mark at each end. The vertices give $N(\log\psi)''(0)=Nm_2$. A path $(i_0,\dots,i_d)$ marked at both ends is a monomial with all powers $1$ and coefficient $m_2^{d+1}$ times the link weights; the factor $2!$ in \eqref{eq:coef-Sr} and the two orientations of each path combine into a sum over injective sequences. Summing over the types of the links, the paths of length $d$ contribute $m_2^{d+1}\sum_{(i_0,\dots,i_d)}\prod_{k=1}^d\widetilde\Bm_{i_{k-1}i_k}$ to $\Sp _2$. For $d=1$, $\sum_{i\ne l}\widetilde\Bm_{il}=N\cdot\frac1N=1$. For $d=2$, using $\sum_l\widetilde\Bm_{il}=\frac1N$ and $\sum_{l}\widetilde\Bm_{il}^2=\frac1j-\frac2N+\frac{N-1}{N^2}$,
\[
 \frac1N\sum_{(i_0,i_1,i_2)}\widetilde\Bm_{i_0i_1}\widetilde\Bm_{i_1i_2}=\frac1{N^2}-\Big(\frac1j-\frac2N+\frac{N-1}{N^2}\Big)=-\frac1j+\frac1N+\frac2{N^2},
\]
exactly. For $3\le d\le L_0$, $\frac1N\sum_{(i_0,\dots,i_d)}\prod_k\widetilde\Bm_{i_{k-1}i_k}=\sum_{\mathbf x\in\{0,1\}^d}\prod_k(-1)^{1-x_k}\,T_{F_{\mathbf x}}$, where $F_{\mathbf x}$ is now the typed path ($z=1$, $u+l+z=v$, admissible). By \eqref{eq:s11b}, $t_{F_{\mathbf x}}=\frac{(N)_{d+1}}{N^{d+1}}(1+\frac1D)^{|\mathbf x|}\big(1-\iota(\mathbf x)(\frac1j-\frac1D)\big)$ with $\iota(\mathbf x)=\sum_{k<d}x_kx_{k+1}$. The alternating sum is computed as in \eqref{eq:coef-altsum}, with $d-1$ in place of $d$ in front of the bracket, and is $O(1/(Nj))$; so these paths contribute $O(\Dev+1/(Nj))$ to $\Sp _2/N$. With $m_2=-1-\eps$, $\eps=\frac1{j-1}$, the trees give to $\Sp _2/N$
\[
 m_2+\frac{m_2^2}N+m_2^3\Big(-\frac1j+\frac1N+\frac2{N^2}\Big)+O\Big(\Dev+\frac1{Nj}\Big)
 =-1-\eps+\frac1j+O\Big(\Dev+\frac1{j^2}\Big)=-1+O\big(\Dev+j^{-2}\big),
\]
using $\frac{m_2^2(1+m_2)}N=O(\frac1{jN})$, $-\frac{m_2^3}j=\frac1j+O(\frac1{j^2})$ and $\eps-\frac1j=\frac1{j(j-1)}$.

\emph{Forms with $e=v$} (surplus $2$). By Lemma~\ref{st:XIX.1} (with $(N)_vN^{-e}\le1$), their total in $\Sp _2$ is that of the substituted model up to $O(\Dev+1/j)$. By \eqref{eq:coef-rel} applied in the substituted model, this total is the second derivative at $x=0$ of the sum of the coefficients of the monomials with $e=v$ of $\log\Lm_x^{\otimes N}[F^{\rm sub}]$; marks do not change $v$ or $e$. By Lemma~\ref{st:XIX.2} and the local values under $\Lm_x$, this sum is
\[
 N\Big(-\frac{m_2(x)}{2N}\Big)+\binom N2\Big(-\frac{m_2(x)^2}{2N^2}\Big)=-\frac{m_2(x)}2-\frac{N-1}{4N}\,m_2(x)^2 .
\]
With $\ell=\log\psi$ we have $m_2(x)=\psi''(x)/\psi(x)=\ell''+\ell'^2$, and since $\ell'(0)=0$: $m_2(0)=m_2$, $m_2'(0)=\ell'''(0)=m_3$, $m_2''(0)=\ell''''(0)+2\ell''(0)^2=(m_4-3m_2^2)+2m_2^2=m_4-m_2^2$. The second derivative at $0$ is therefore
\[
 -\frac{m_4-m_2^2}2-\frac{N-1}{2N}\big(m_3^2+m_2(m_4-m_2^2)\big)=-\frac{(1+m_2)(m_4-m_2^2)}2-\frac{m_3^2}2+O\Big(\frac1N\Big)=-\frac2a+O\Big(\frac1j\Big),
\]
by \eqref{eq:coef-moments}. After division by $N$ these forms give $-\frac2{aN}+O(\Dev+j^{-2})$.

\emph{Forms with $e\ge v+1$}: by Lemma~\ref{st:VIII.1}(a) each is $O(Nj^{-2})$, hence $O(j^{-2})$ in $\Sp _2/N$.
\end{proof}

\begin{proposition}\label{st:VIII.4}
$\frac{\Sp _3}N=m_3+O(j^{-1})=\frac2{\sqrt a}+O(j^{-1})$ and $\frac{\Sp _4}N=m_4-3m_2^2+O(j^{-1})=-\frac6a+O(j^{-1})$.
\end{proposition}

\begin{proof}
We use the link expansion: by Lemma~\ref{lem:coef-forms}(b), $\Sp ^{(r)}(0)=N(\log\psi)^{(r)}(0)+\sum_F\gamma_F^{(r)}(0)N^zT_F$, the sum over the forms without marks with $1\le e\le L_0$. Each $\gamma_F$ is analytic and bounded on $|x|\le2x_0$, so $|\gamma_F^{(r)}(0)|\le C_F$ by Cauchy's inequalities. The forms with $e\ge v$ contribute $O(N/j)$ by Lemma~\ref{st:VIII.1}(a). Let now the support be a tree $T$ with $v\ge2$ vertices. Its links are distinct, and each variable occurs with power $1$; the coefficient of such a monomial in $\Phi_x$ is the joint cumulant, under $\Lm_x^{\otimes N}$, of the terms linear in the variables. These terms are $w_k\xi_{a_k}\xi_{b_k}$ with $w_k\in\{A_{a_kb_k}/j,\,-1/N\}$, so the coefficient is
\[
 \prod_kw_k\cdot\cum_x\big(\xi_{a_1}\xi_{b_1},\dots,\xi_{a_e}\xi_{b_e}\big),
\]
where the joint cumulant $\cum_x$ is defined by the usual formula from the joint moments under $\Lm_x^{\otimes N}$ and depends only on the shape $T$. Summing over the types of the links replaces $\prod_kw_k$ by $\prod_k\widetilde\Bm_{a_kb_k}$, and summing over the placements gives $\frac{\cum_x(T)}{|\mathrm{Aut}(T)|}\sum_\phi\prod_{ab\in E(T)}\widetilde\Bm_{\phi(a)\phi(b)}$. By Lemma~\ref{lem:coef-trees} this sum is $N^{2-v}+O(N/j)=O(1+N/j)$, and the $r$-th derivative of $\cum_x(T)$ at $0$ is bounded. So the trees contribute $O(1+N/j)=O(N/j)$. Finally $(\log\psi)^{(r)}(0)$ is the $r$-th cumulant of $\Lm$: $m_3$ for $r=3$ and $m_4-3m_2^2$ for $r=4$, since $m_1=0$. Conclude with \eqref{eq:coef-moments} and $m_2^2=1+O(1/j)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coef-40}]
Combine Propositions~\ref{st:XIX.3}, \ref{st:VIII.3}, \ref{st:XIX.4} and \ref{st:VIII.4}.
\end{proof}

\begin{remark}\label{rem:coef-indep}
The constants \eqref{eq:s40a} do not depend on the ratio $j/N$. In the computations above $j$ enters in three ways only: through $m_2,m_3,m_4$, whose deviations from their limits are $O(1/j)$; through the exact identities $\sum_{i<l}A_{il}=Nj/2$ and $\sum_lA_{il}=j$; and through the factors $(1+\frac1D)^u(1-\iota(\frac1j-\frac1D))$ of $t_F$. The parts of order $1/N$ of these factors are either killed by the alternating sums (cycles and paths) or multiplied by forms whose contribution is already of order $1/N$ (the forms with $e=v+1$ in $\Sp _0$ and $e=v$ in $\Sp _2/N$), where they cost $O(1/(jN))$. No other input enters the constants.
\end{remark}

\begin{proposition}\label{st:VIII.5}
For every $C\subset[N]$, with $s=N-|C|$, and every complex $x$ with $|x|\le x_0$,
\begin{equation}\label{eq:s42}
 |\Sp _C(x)-\Sp (x)|\le C_{\rm loc}\,s\,\big(j^{-1}+|x|^2\big).
\end{equation}
If moreover $C$ satisfies the hypotheses of Lemma~\ref{st:XVII.2} and $|x|\le c_0$, then $\log\Wc_C(1,x)=\Sp (x)+O\big(s(j^{-1}+|x|^2)\big)+O(N^{-5})$.
\end{proposition}

\begin{proof}
Setting to $0$ the variables that touch $[N]\setminus C$ turns $F(\chi)$ into the integrand of $\Wh_C(\,\cdot\,;\Lm_x)$ written with the same variables (with $N$ in the denominators, as in \eqref{eq:s27}), and the vertices outside $C$ integrate to $1$. Hence a monomial whose support lies in $C$ has the same coefficient in $\log\Wh_C$ as in $\Phi_x$. Therefore $f=\Sp _C-\Sp $ equals $-s\log\psi(x)$ minus the sum of the coefficients of the monomials with $1\le e\le L_0$ whose support meets $[N]\setminus C$. On $|x|\le2x_0$, $|\log\psi|\le1$, and by Lemma~\ref{st:VIII.1}(a) and the remark after it each form contributes at most $C_Fs$, since $e\ge v-1$; so $|f|\le C_2s$ there, with $C_2$ depending only on $\Delta$. At $x=0$, by \eqref{eq:coef-rel}, $f(0)$ and $f'(0)$ are sums of coefficients of the marked expansion with $r=0$ and $r=1$ marks and support meeting $[N]\setminus C$, plus $-s\log\psi(0)=0$ and $-s(\log\psi)'(0)=0$. By (R1) these monomials have $e\ge v$, so $|f(0)|+|f'(0)|\le C_3s/j$. By Cauchy's inequalities on discs of radius $x_0$, $|f''|\le2C_2s/x_0^2$ on $|x|\le x_0$, and Taylor's formula (Lemma~\ref{st:XX.11}(e)) gives $|f(x)-f(0)-xf'(0)|\le C_2s|x|^2/x_0^2$. This proves \eqref{eq:s42}. The last assertion follows from \eqref{eq:s39}.
\end{proof}

\subsection{The central point}\label{ssec:coef-central}

Let
\[
 \varphi(x)=-\frac{Nx^2}2+\Sp (x),\qquad I_0=\sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{\varphi(x)}\dif x .
\]
Both are real for real $x$, and $I_0>0$. In this subsection $G$ is any $j$-regular graph on $[N]$.

\begin{lemma}\label{st:XVI.1}
For every $G$: $S$ is analytic on $|x|<2x_0$, real on the real axis, and $|\Sp (x)|\le C_4N$ for $|x|\le2x_0$; moreover $|\Sp (0)|+|\Sp '(0)|\le C_4N/j$ and $\Sp ''(0)=-N+O(N/j)$.
\end{lemma}

\begin{proof}
Analyticity and reality were noted after \eqref{eq:coef-SC}. By Lemma~\ref{lem:coef-forms}(b), $\Sp (x)=N\log\psi(x)+\sum_F\gamma_F(x)N^zT_F$ is a finite sum, with $|N\log\psi|\le N$, $|\gamma_F(x)|\le C_F$ and $N^zT_F\le N$ (Lemma~\ref{st:VIII.1}(a), $e\ge v-1$). The forms contributing to $\Sp _0$ and $\Sp _1$ in the marked expansion have $e\ge v$ by (R1), hence contribute $O(N/j)$, and $\log\psi(0)=(\log\psi)'(0)=0$. For $\Sp _2$, the term without link is $Nm_2=-N-\frac N{j-1}$; the forms with $e\ge v$ contribute $O(N/j)$, and in the link expansion the trees contribute $O(1+N/j)$, as in the proof of Proposition~\ref{st:VIII.4}. Since $N/j\ge1$, $\Sp _2=-N+O(N/j)$.
\end{proof}

\begin{proposition}\label{st:XVI.2}
Decreasing $c_0$ if necessary, depending only on $\Delta$, we have for every $j$-regular $G$
\begin{equation}\label{eq:s43}
 \log\frac{2I_0}c=\frac{u(a)}N+O\big(\Dev+j^{-3/2}\big),\qquad u(a)=-\frac14+\frac1{12a}.
\end{equation}
More precisely, with $E_0$ the expectation with respect to the density $\pi^{-1/2}\e^{-w^2}$ on $\R$ and $c_a=C_0+C_1/a$,
\begin{equation}\label{eq:s44}
 \log\frac{2I_0}c=\frac1N\Big[A_0+\frac{A_1}a+E_0\Big(\frac{c_aw^2}2-\frac{6w^4}{24a}+\frac12\Big(\frac{2w^3}{6\sqrt a}\Big)^2\Big)\Big]+O\big(\Dev+j^{-3/2}\big),
\end{equation}
and the constants \eqref{eq:s40a} turn the bracket into $-\frac14+\frac1a\big(\frac23-\frac12-\frac3{16}+\frac5{48}\big)=u(a)$. (Terms containing $B_1$ would add $\frac12E_0\big((\frac{B_1}{\sqrt a}w)^2+2\frac{B_1}{\sqrt a}w\cdot\frac{2w^3}{6\sqrt a}\big)$ inside the bracket; they are absent since $B_1=0$.)
\end{proposition}

\begin{proof}
\emph{Preliminaries.} (i) By Lemma~\ref{st:XVI.1} and Cauchy's inequalities, $|\Sp '''|,|\Sp ^{(5)}|\le C_5N$ on $|x|\le x_0$. Hence $\varphi''(x)=-N+\Sp ''(0)+O(N|x|)=-2N+O(N/j+N|x|)$, which lies in $[-3N,-N]$ for $|x|\le c_0$ once $c_0$ is small enough (depending on $C_5$, hence on $\Delta$) and $N\ge N_0$. (ii) By Lemma~\ref{st:II.6}(a), $0\le T_F\le N/j+1$ and $0\le t_F\le2^u$ for $F\in\Jf$, so $\Dev\le C_6N/j$ deterministically. (iii) By Proposition~\ref{prop:coef-40}, $\Sp _1=O(\Dev+1/j)$; with (ii), $\frac{\Sp _1^2}N\le C\frac{\Dev^2+j^{-2}}N\le C\big(\frac{\Dev}j+\frac1{j^2N}\big)=O(\Dev+j^{-3})$. (iv) Since $\varphi''\le-N$ and $\varphi''\ge-3N$ on $[-c_0,c_0]$, for $|x|\le c_0$
\[
 \Sp _0+\Sp _1x-\frac{3Nx^2}2\le\varphi(x)\le \Sp _0+\Sp _1x-\frac{Nx^2}2 .
\]
On the half-window of length $N^{-1/2}$ on the side where $\Sp _1x\ge0$ we get $\varphi\ge \Sp _0-\frac32$; hence $I_0\ge(2\pi)^{-1/2}\e^{\Sp _0-3/2}$. Recall $\log\frac2c=\frac12\log2-\frac14$.

\emph{Case $|\Sp _1|>\sqrt N$.} Then $\Dev\ge c_1\sqrt N$ by the second line of \eqref{eq:s40}, for $N\ge N_0$. By (iv), $\varphi\le \Sp _0+\Sp _1^2/(2N)$ on $[-c_0,c_0]$, so $\log I_0\le \Sp _0+\frac{\Sp _1^2}{2N}+\frac12\log N$; and $\log I_0\ge \Sp _0-C$. With (iii) and $|\Sp _0-\frac14|\le C(1+\Dev)$,
\[
 \Big|\log\frac{2I_0}c-\frac{u(a)}N\Big|\le C(1+\Dev)+\frac12\log N\le C'\Dev .
\]

\emph{Case $|\Sp _1|\le\sqrt N$. The tail.} For $N^{-9/20}\le|x|\le c_0$ we have $|\Sp _1x|\le\sqrt N|x|\le Nx^2/4$ (for $N\ge N_0$), so $\varphi(x)\le \Sp _0-Nx^2/4\le \Sp _0-N^{1/10}/4$. With the lower bound in (iv), the tail is a relative error $O(\sqrt N\e^{-N^{1/10}/4})=O(\e^{-N^{1/20}})$.

\emph{The window.} For $|x|\le N^{-9/20}$ put $w=\sqrt Nx$, so $|w|\le N^{1/20}$. By Taylor's formula and (i),
\[
 \varphi=\Sp _0+\beta w-gw^2+Q_3+Q_4+O\big(|w|^5N^{-3/2}\big),
\]
where
\[
 \beta=\frac{\Sp _1}{\sqrt N},\qquad g=\frac{N-\Sp _2}{2N},\qquad Q_3=\frac{\Sp _3}{6N}\frac{w^3}{\sqrt N},\qquad Q_4=\frac{\Sp _4}{24N}\frac{w^4}N ,
\]
with $|\beta|\le1$, $g=1+O(1/j)$ (Lemma~\ref{st:XVI.1}), $Q_3=O(|w|^3N^{-1/2})$ and $Q_4=O(w^4N^{-1})$. Since the exponent $Q_3+Q_4+O(|w|^5N^{-3/2})$ is $O(N^{-7/20})$ on the window,
\[
 \e^{\varphi-\Sp _0-\beta w+gw^2}=1+Q_3+Q_4+\tfrac12Q_3^2+O\big((1+|w|)^9N^{-3/2}\big).
\]
We integrate against $\e^{\beta w-gw^2}$, keeping the linear term exactly: $\int_\R\e^{\beta w-gw^2}\dif w=\sqrt{\pi/g}\,\e^{\beta^2/(4g)}$, and the normalised density is Gaussian with mean $\beta/(2g)$ and variance $1/(2g)$. Its mass outside the window, even with a polynomial weight of degree at most $9$, is $O(\e^{-N^{1/10}/4})$, so the integrals may be extended to $\R$. Its moments satisfy $\E w^3=O(|\beta|)$, $\E w^4=\frac3{4g^2}+O(|\beta|)$, $\E w^6=\frac{15}{8g^3}+O(|\beta|)$ and $\E(1+|w|)^9=O(1)$. As $\dif x=N^{-1/2}\dif w$, $I_0=(2\pi)^{-1/2}\int\e^\varphi\dif w$, and $|\beta|/\sqrt N=|\Sp _1|/N$, we obtain
\begin{equation}\label{eq:coef-laplace}
 \log I_0=\Sp _0-\tfrac12\log2-\tfrac12\log g+\frac{\Sp _1^2}{4gN}+\frac1N\Big[\frac{15}{16}\Big(\frac{\Sp _3}{6N}\Big)^2+\frac34\cdot\frac{\Sp _4}{24N}\Big]\Big(1+O\Big(\frac1j\Big)\Big)+O\Big(\frac{|\Sp _1|}N\Big)+O(N^{-3/2}).
\end{equation}

\emph{Values.} Since $1+\Sp _2/N=O(1/j)$ by Lemma~\ref{st:XVI.1}, $-\frac12\log g=\frac14\big(1+\frac{\Sp _2}N\big)+O(j^{-2})=\frac{c_a}{4N}+O(\Dev+j^{-2})$ by \eqref{eq:s40}; and $\frac{c_a}4=E_0\big(\frac{c_aw^2}2\big)$, as $E_0w^2=\frac12$. By (iii), $\frac{\Sp _1^2}{4gN}$ and $\frac{|\Sp _1|}N$ are $O(\Dev+j^{-2})$. By \eqref{eq:s40}, $\frac{\Sp _3}{6N}=\frac1{3\sqrt a}+O(\frac1j)$ and $\frac{\Sp _4}{24N}=-\frac1{4a}+O(\frac1j)$; with $E_0w^4=\frac34$ and $E_0w^6=\frac{15}8$, the bracket in \eqref{eq:coef-laplace} equals $E_0\big(-\frac{6w^4}{24a}+\frac12(\frac{2w^3}{6\sqrt a})^2\big)+O(\frac1j)$, that is,
\[
 \frac{15}{16}\cdot\frac1{9a}+\frac34\Big(-\frac1{4a}\Big)=\frac5{48a}-\frac3{16a}.
\]
Inserting $\Sp _0=\frac14+\frac{A_0+A_1/a}N+O(\Dev+j^{-2})$ and $\log\frac{2I_0}c=\log I_0+\frac12\log2-\frac14$ gives \eqref{eq:s44}; the errors $O(\frac1{jN})$, $O(\frac1{N^2})$ and $O(N^{-3/2})$ are $O(j^{-3/2})$ as $j\le N$. With \eqref{eq:s40a} the bracket is
\[
 -\frac14+\frac1a\Big(\frac23-\frac12+\frac5{48}-\frac3{16}\Big)=-\frac14+\frac1a\cdot\frac{32-24+5-9}{48}=-\frac14+\frac1{12a}=u(a),
\]
which is \eqref{eq:s43}.
\end{proof}

The proof uses only the deterministic bound $\Dev\le C_6N/j$. The quantity $\Dev$ itself is not bounded deterministically: for a disjoint union of cliques of size $j+1$ the count of a cycle is of order $N/j$. This is why two cases are needed.

\begin{proposition}\label{st:XVI.3}
Let $C'>0$ be fixed. For every $j$-regular $G$ and every real $0\le s\le Nj^{-60\rho}$,
\[
 \sqrt{\frac N{2\pi}}\int_{-c_0}^{c_0}\e^{\varphi(x)+C's(j^{-1}+\sqrt a|x|+x^2)}\dif x\le I_0\exp\big(O(sj^{-12\rho})+O(N^{-5})\big),
\]
the constants in the $O(\cdot)$ depending on $\Delta$, $\rho$ and $C'$. Moreover $I_0\ge(2\pi)^{-1/2}\e^{\varphi(0)-3/2}\ge\exp\big(-O(N/j+1)\big)$.
\end{proposition}

\begin{proof}
The lower bound is (iv) in the proof of Proposition~\ref{st:XVI.2}, with $\varphi(0)=\Sp _0\ge-C_4N/j$ (Lemma~\ref{st:XVI.1}). On $|x|\le j^{-12\rho}$ the added exponent is at most $C's(j^{-1}+\sqrt\Delta j^{-12\rho}+j^{-24\rho})=O(sj^{-12\rho})$, and the integrand of $I_0$ is positive; this part is at most $I_0\e^{O(sj^{-12\rho})}$. On $j^{-12\rho}<|x|\le c_0$, for $N\ge N_0$: $C'sx^2\le Nx^2/8$ since $s\le Nj^{-60\rho}$; $C's\sqrt a|x|\le C'\sqrt\Delta Nj^{-60\rho}|x|\le Nx^2/8$ since $|x|\ge j^{-12\rho}$; $|\varphi'(0)x|=|\Sp _1x|\le C_4N|x|/j\le Nx^2/8$; and $C's/j\le C'Nj^{-1-60\rho}$. Since $\varphi''\le-N$, $\varphi(x)\le\varphi(0)+\varphi'(0)x-Nx^2/2$, so the exponent is at most
\[
 \varphi(0)-\frac{Nx^2}8+C'Nj^{-1-60\rho}\le\varphi(0)-\frac{Nj^{-24\rho}}{16}.
\]
This part of the integral is at most $2c_0\sqrt N\e^{\varphi(0)-Nj^{-24\rho}/16}\le CN^{1/2}\e^{-N^{1-24\rho}/16}I_0\le N^{-5}I_0$ by the lower bound, as $Nj^{-24\rho}\ge N^{1-24\rho}$.
\end{proof}

\begin{remark}[An independent check of the constants]\label{rem:coef-KN}
For $G=K_N$, so that $j=D=N-1$, the values \eqref{eq:s40a} and \eqref{eq:s43} can be recovered without forms. This is a consistency check and is not used in the proof. For $K_N$ we have $\pi=1$ and $T_F=t_F$ for every pattern, so $\Dev=0$. Both $\prod_{u<v}(1+\xi_u\xi_v/j)=\exp\big(\sum_{k\ge1}(-1)^{k+1}\frac{p_k^2-p_{2k}}{2kj^k}\big)$ and $\e^{-p_1^2/(2N)}$ are functions of the power sums $p_k=\sum_v\xi_v^k$. Under $\Lm_x^{\otimes N}$ write $p_k=Nm_k(x)+Y_k$, where $Y_k$ is a sum of $N$ independent centred terms. In the exponent the terms with $k\ge4$ are $O(N^{-2})$, and $Y_1,Y_2$ enter through $a_1Y_1+a_2Y_2+\frac{Y_1^2}{2Nj}-\frac{Y_2^2}{4j^2}$, with $a_1=m_1(x)/j$ and $a_2=-(1+Nm_2(x)/j)/(2j)$. Expanding the logarithm of the expectation in cumulants, formally in powers of $1/N$, only the deterministic part and the cumulants of order at most $2$ of $Y_1,Y_2$ contribute at relative order $1/N$. Expanding $\Sp (x)=N\log\psi(x)+\log\Lm_x^{\otimes N}[\cdots]$ to order $x^4$, with $m_2,m_3,m_4$ kept as symbols, one finds
\begin{gather*}
 \Sp _0=-\frac{m_2}2-\frac{m_2^2}4+\frac1N\Big[\frac{(1+m_2)^2(m_4-m_2^2)}8-\frac{m_2^2}4+\frac{m_3^2}6\Big],\\
 \frac{\Sp _2}N=m_2+\frac{m_2^3+3m_2^2-m_2m_4-m_4-m_3^2}{2N},
\end{gather*}
up to $O(N^{-2})$. These are exactly the polynomials given by the forms at $j=N-1$ (Propositions~\ref{st:XIX.3} and~\ref{st:XIX.4}). The term $m_3^2/6$ of the four surplus-$2$ forms appears here as $N^2m_3^2/(6j^3)$, from the term $k=3$; the term $(1+m_2)^2(m_4-m_2^2)/8$ appears as $\frac N2a_2^2\Var_{\Lm}(\xi^2)$, the square of the linear coefficient of $p_2$. With $m_2=-j/(j-1)$, $m_3^2=4/a$ and $m_4=3-6/a$ this gives $\Sp _0=\frac14+\frac1N\big(-\frac14+\frac2{3a}\big)$, $\Sp _1=O(1/N)$, $\frac{\Sp _2}N=-1-\frac2{aN}$, $\frac{\Sp _3}N\to\frac2{\sqrt a}$, $\frac{\Sp _4}N\to-\frac6a$, and the computation of Proposition~\ref{st:XVI.2} then gives $\log\frac{2I_0}c=\frac{u(a)}N$. Two limitations: the expansion is formal ($\Lm_x$ is a complex measure, and the remainders are not controlled); and at $j=D$ the terms in $1/j$ and in $1/N$ cannot be told apart. So this checks the sums of the constants, not their independence of $j$, which is the content of Propositions~\ref{st:XIX.3}, \ref{st:XIX.4} and Remark~\ref{rem:coef-indep}.
\end{remark}

\providecommand{\Xfar}{\mathcal{X}_{\mathrm{far}}}

\section{Small demand, reinsertion of the boundary, and proof of the local estimate}\label{sec:local-proof}

This section completes the proof of Theorem~\ref{thm:local}. Its main estimate is Proposition~\ref{st:XVII}: for an outcome of the cleaning which is not a failure, the normalised probability that every vertex $v$ of the kept set $C$ lies in a prescribed number $h_v\le a$ of selected edges is at most $2I_0$ times a small factor, and it equals $2I_0(1+O(N^{-4}))$ when nothing has been removed. The proof (\S\ref{ss:lp-zones}) splits the $x$-integral \eqref{eq:s28} into three parts: the zone near $x=0$, which is compared with $I_0$ by the results of Sections~\ref{sec:zerofree} and~\ref{sec:coefficients}; the zone near $x=-2\sqrt a$, which has the same value because of the symmetry $z\mapsto-z$; and the rest, where a uniform cancellation at every site makes the integrand exponentially small. Since $a\le\Delta$, the whole unit circle is used and no contour is deformed. In \S\ref{ss:lp-boundary} the selected edges at the removed set $S$ are reinserted: a Gaussian representation of the pairings inside $S$ and a domination by capped Poisson variables give the upper bound \eqref{eq:s50} for every outcome which is not a failure, and the same computation gives the crude bound \eqref{eq:s56} for every graph. Theorem~\ref{thm:local} is proved in \S\ref{ss:proof-local}.

We use the integral representation of \S\ref{ssec:loc-integral}, the pattern bound \eqref{eq:s15}, the cleaning (Proposition~\ref{st:XV}), the kernel \eqref{eq:s32} and the perturbation bound \eqref{eq:s36} of Section~\ref{sec:zerofree}, the formulas \eqref{eq:s39}, \eqref{eq:s42}, \eqref{eq:s43} and Proposition~\ref{st:XVI.3} of Section~\ref{sec:coefficients}, and the classical facts of Lemmas~\ref{st:XX.5}, \ref{st:XX.8}, \ref{st:XX.10} and~\ref{st:XX.11}.

\subsection{Setting and the main estimate}\label{ss:lp-setting}

\emph{Ranges and constants.} Throughout this section $1\le a\le\Delta$, $N\ge N_0$, $b\le j\le D$, and $Nj$ and $Na$ are even. For $N\ge N_0(\Delta)$ this implies $j\ge\max(4\Delta,N^{1/201})$, so that Sections~\ref{sec:local-setup}--\ref{sec:coefficients} apply, and $j\ge j_0$ for any threshold $j_0=j_0(\Delta)$ fixed in advance; we use this without further mention. We assume $\Delta\ge2$. This is no loss of generality: for $\Delta=1$ the hypotheses of Theorem~\ref{thm:local} imply those for $\Delta=2$, and the convention makes sure that the demand $a=2$, which is used in Section~\ref{sec:small}, is always covered; the arguments below do not use $\Delta\ge2$ otherwise. The constants $C,C',\dots$, $\kappa_0,\kappa_2,\kappa_3>0$ and the thresholds $N_0,j_0$ depend only on $\Delta$ and on the constants fixed in Section~\ref{sec:local-setup}; the value of $C$ may change from line to line.

The notation $p=a/j\le\frac14$, $q=1-p$, $\sigma=\sqrt{aq}$, $\xi$, $\theta_0$, $\Lm$, $\psi$, $\Lm_x$ is that of \S\ref{ssec:loc-integral}; recall that $|\xi|\le4\sqrt a$ on the unit circle, $\theta_0\ge c_1(\Delta)$ and $\|\Lm\|\le C$ (Lemma~\ref{st:XIV.3}). As there, $\Lm$ and the measures $\Lm_v$ below are complex measures on the unit circle, given by their densities with respect to $\dif\phi$; we integrate against them functions of the variables $z_v$, and write $\xi_v=\xi(z_v)$. The constant $c_0=c_0(\Delta)$ of Lemma~\ref{st:XIV.3}, as decreased in Section~\ref{sec:coefficients}, is also the half-width of the interval which defines $I_0$ there. We decrease it once more, depending only on $\Delta$, so that $c_0\le\frac12$ and $c_0$ is small enough for Lemma~\ref{st:XVII.1}(b) below; by the convention on $c_0$ stated after Lemma~\ref{st:XIV.3}, the statements of Sections~\ref{sec:local-setup}--\ref{sec:coefficients} involving $c_0$ hold for this smaller value.

\emph{The cleaning.} Let $G$ be a $j$-regular graph on $[N]$ with $G\notin\Bad$, and let $S$ be the set which Proposition~\ref{st:XV} assigns to $G$; we call $(G,S)$ a \emph{non-failure outcome}. As in \S\ref{ssec:loc-cleaning}, $n_S=|S|$, $C=[N]\setminus S$ and $r_v=|N_G(v)\cap S|$ for $v\in C$; we also put $w_v=r_v/j$ and let $e(S)$ be the number of edges of $G[S]$. Thus $n_S<Nj^{-60\rho}$ (and $S=\varnothing$ is allowed), and by \eqref{eq:s21}
\begin{equation}\label{eq:lp-cleaning}
 \|\Bm_C\|_\op\le j^{-\rho},\qquad w_v\le j^{-6\rho}\quad(v\in C),\qquad \sum_{v\in C}w_v\le n_S,
\end{equation}
the last inequality because each vertex of $S$ has $j$ neighbours.

\emph{The kernel.} Let $K$ be the matrix on $C$ of \eqref{eq:s32}: it is symmetric, with nonnegative entries, bounded row sums and entries $O(1/j)$. Put
\[
 K'=K+K^2 .
\]
Then $K'$ is symmetric, with nonnegative entries and bounded row sums; hence $\|K'\|_\op\le C$, since the operator norm of a symmetric matrix with nonnegative entries is at most its largest row sum. Its entries are $O(1/j)$, because $(K^2)_{uv}\le\max_wK_{uw}\sum_wK_{wv}$; in particular $K'_{vv}\le C/j$. This is the matrix $K'$ of Proposition~\ref{st:VII.4}, where these properties are also stated: \eqref{eq:s36} is written with $K'$, for vectors $d$ with nonnegative entries.

\emph{Modified demands.} Let $l=(l_v)_{v\in C}$ be integers with
\begin{equation}\label{eq:lp-demands}
 0\le l_v\le a,\qquad \sum_{v\in C}l_v\le a{n_S},\qquad \sum_{v\in C}(a-l_v)\ \text{even},
\end{equation}
and put $h_v=a-l_v$. As $0\le h_v\le a\le j-r_v$, \S\ref{ssec:loc-integral} defines $\theta_v=\PP(\Bin(j-r_v,p)=h_v)$ and the measure $\Lm_v$, of density $(q+p\e^{i\phi})^{j-r_v}\e^{-ih_v\phi}/(2\pi\theta_v)$. It has mass $1$, since $\frac1{2\pi i}\oint_{|z|=1}(q+pz)^{j-r_v}z^{-h_v}\frac{\dif z}z=[z^{h_v}](q+pz)^{j-r_v}=\theta_v$. Put
\[
 \delta_v=l_v+aw_v\quad(v\in C),\qquad \delta=(\delta_v)_{v\in C},
\]
so that $0\le\delta_v\le2a$ and $\sum_v\delta_v\le2a{n_S}$ by \eqref{eq:lp-demands} and \eqref{eq:lp-cleaning}, and
\[
 J_C(l)=\bigotimes_{v\in C}\Lm_v\big[\Pi_C\big],\qquad \Pi_C=\prod_{uv\in G[C]}\Big(1+\frac{\xi_u\xi_v}j\Big).
\]
By Lemma~\ref{st:XIV.1}(b), $J_C(l)\prod_{v\in C}\theta_v$ is the probability that, when each edge of $G[C]$ is kept independently with probability $p$, every $v\in C$ lies in exactly $h_v$ kept edges; in particular $J_C(l)\ge0$. If $S=\varnothing$, then $l=0$, $\Lm_v=\Lm$, and $J_{[N]}(0)=cZ_a(G)/B(j,a)$ by \eqref{eq:s25}. For $l$ fixed and an interval $I\subset\R$ put
\begin{equation}\label{eq:lp-JI}
 J_C(I)=\sqrt{\frac N{2\pi}}\int_I\e^{-Nx^2/2}\,\Wc_C(1,x;\Lm_v)\dif x ;\qquad\text{then}\quad J_C(\R)=J_C(l)
\end{equation}
by \eqref{eq:s28}. Finally, for $0\le l_v\le\min(a,r_v)$, expanding the binomial coefficients gives $\binom{j-r_v}{a-l_v}\big/\binom ja=(a)_{l_v}(j-a)_{r_v-l_v}/(j)_{r_v}$, where $(y)_k=y(y-1)\cdots(y-k+1)$; hence
\begin{equation}\label{eq:s49}
 \frac{\theta_v}{\theta_0}=\frac{(a)_{l_v}\,(j-a)_{r_v-l_v}}{(j)_{r_v}}\;p^{-l_v}q^{-(r_v-l_v)} .
\end{equation}

\begin{proposition}\label{st:XVII}
For every non-failure outcome and every $l$ satisfying \eqref{eq:lp-demands},
\begin{equation}\label{eq:s45}
 J_C(l)\le2I_0\exp\Big(C\Big({n_S}j^{-10\rho}+\frac{\delta^\T K'\delta}a+N^{-4}\Big)\Big);
 \qquad\text{if }S=\varnothing:\quad \frac{cZ_a(G)}{B(j,a)}=2I_0\big(1+O(N^{-4})\big).
\end{equation}
\end{proposition}

The proof is given in \S\ref{ss:lp-zones}. We first compare the measures $\Lm_v$ with $\Lm$.

\begin{lemma}\label{st:XVII.1}
Let $(G,S)$ be a non-failure outcome and let $l$ satisfy \eqref{eq:lp-demands}.
\begin{enumerate}
\item[(a)] $\theta_v\ge c(\Delta)>0$ and $\|\Lm_v\|\le C$. Moreover $\Lm_v=g_v\Lm$ as measures on the circle, where
\[
 g_v(z)=\frac{\theta_0}{\theta_v}\,z^{l_v}(q+pz)^{-r_v},\qquad \sup_{|z|=1}|g_v(z)-1|\le C\delta_v .
\]
\item[(b)] For complex $x$ with $|x|\le c_0$, the function $\psi_v(x)=\Lm_v[\e^{x\xi}]$ satisfies $|\psi_v(x)-\psi(x)|\le C|x|\delta_v\le\frac14$, and, with the principal branch,
\begin{equation}\label{eq:s46}
 \Big|\log\frac{\psi_v(x)}{\psi(x)}\Big|\le C|x|\,\delta_v .
\end{equation}
\item[(c)] For real $x$ with $|x|\le c_0$, the measures $\Lm_{v,x}=\e^{x\xi}\Lm_v/\psi_v(x)$ $(v\in C)$, with the reference measure $\Lm_x$, satisfy \eqref{eq:s29}; their supports lie in $\{|\xi|\le4\sqrt a\}$ and their means have modulus at most $C\sqrt a$ (both bounded by $j^{2\tau}$); and they satisfy \eqref{eq:s35} with $d_v=\delta_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $n=j-r_v$ and $h=h_v\le a$. By \eqref{eq:lp-cleaning}, $j/2\le n\le j$, so $(n-h)p\ge(j/2-a)a/j\ge a/4$, and $q^n\ge q^j\ge\e^{-2a}$ as in Lemma~\ref{st:XIV.3}(b). Hence $\theta_v=\binom nhp^hq^{n-h}\ge\frac{((n-h)p)^h}{h!}q^n\ge\frac{(a/4)^h}{h!}\e^{-2a}\ge c(\Delta)$, and $\|\Lm_v\|\le1/\theta_v$ because the density has modulus at most $1/(2\pi\theta_v)$. The identity $\Lm_v=g_v\Lm$ is the quotient of the two densities. On $|z|=1$ we have $|p(z-1)|\le2p\le\frac12$, so $|\log(q+pz)|=|\log(1+p(z-1))|\le4p$; hence $|(q+pz)^{-r_v}|\le\e^{4ar_v/j}\le\e$ and $|(q+pz)^{-r_v}-1|\le4\e\,ar_v/j$, as $4ar_v/j\le4\Delta j^{-6\rho}\le1$. If $l_v=0$, \eqref{eq:s49} gives
\[
 \frac{\theta_v}{\theta_0}=\prod_{i<r_v}\frac{1-a/(j-i)}{1-a/j}=\prod_{i<r_v}\Big(1-\frac{ai}{(j-i)(j-a)}\Big)\in\big[\e^{-Car_v^2/j^2},1\big],
\]
since $(j-i)(j-a)\ge j^2/2$ and $1-y\ge\e^{-2y}$ for $0\le y\le\frac12$; so $|\theta_0/\theta_v-1|\le Car_v/j$ and $|g_v-1|\le|\theta_0/\theta_v-1|\,\e+|(q+pz)^{-r_v}-1|\le Car_v/j=C\delta_v$. If $l_v\ge1$, then $|g_v|\le\e/\theta_v\le C$, so $|g_v-1|\le C+1\le(C+1)\delta_v$, because $\delta_v\ge l_v\ge1$.

(b) As $\Lm[g_v]=\Lm_v[1]=1=\Lm[1]$, we have $\psi_v(x)-\psi(x)=\Lm[(g_v-1)(\e^{x\xi}-1)]$, of modulus at most $\|\Lm\|\,C\delta_v\cdot4\sqrt a|x|\e^{4\sqrt a|x|}\le C|x|\delta_v$. Since $\delta_v\le2\Delta$, this is at most $\frac14$ once $c_0$ is small enough; we assume this. Then, as $|\psi(x)|\ge\frac12$ (Lemma~\ref{st:XIV.3}(c)), $|\psi_v(x)/\psi(x)-1|\le2C|x|\delta_v\le\frac12$, and $|\log(1+y)|\le2|y|$ for $|y|\le\frac12$ gives \eqref{eq:s46}.

(c) By (b), $|\psi_v(x)|\ge\frac14$ and $|1/\psi_v(x)-1/\psi(x)|\le8C|x|\delta_v$. For a function $f$ bounded on the support of $\Lm$,
\[
 \big|\Lm_{v,x}[f]-\Lm_x[f]\big|\le\frac{|\Lm[(g_v-1)\e^{x\xi}f]|}{|\psi_v(x)|}+\big|\Lm[\e^{x\xi}f]\big|\,\Big|\frac1{\psi_v(x)}-\frac1{\psi(x)}\Big|\le C\delta_v\sup|f| .
\]
The measures $\Lm_{v,x}$ have mass $1$, total variation at most $4\e^{4\sqrt\Delta c_0}\|\Lm_v\|\le C$, support in $\{|\xi|\le4\sqrt a\}$ and therefore means $m_v$ of modulus at most $C\sqrt a$; \eqref{eq:s29} follows as in Lemma~\ref{st:XIV.3}(c), and $C\sqrt a\le j^{2\tau}$. The conditions of \eqref{eq:s35} compare, with errors $C\delta_v$ (up to powers of $a\le\Delta$), the means, the variances $V_v=\Lm_{v,x}[(\xi-m_v)^2]$ and the finitely many quantities $\Lm_{v,x}[\xi^k\partial_w^rU_v(0,\xi)]$, where $U_v(w,\xi)=\exp((\xi-m_v)w-V_vw^2/2)$, with those of $\Lm_x$. After differentiation, $\xi^k\partial_w^rU_v(0,\xi)$ is a polynomial in $\xi$, $m_v$ and $V_v$; so all these quantities are polynomials in finitely many moments of $\Lm_{v,x}$, all bounded, and the displayed inequality applied to $f=\xi^k$ ($k$ bounded) gives the required bounds. Finally $0\le\delta_v\le2a$ and $\sum_v\delta_v\le2a{n_S}=2a|S|$, which are the conditions on the $d_v$ in \eqref{eq:s35}.
\end{proof}

\subsection{The two zones}\label{ss:lp-zones}

Throughout this subsection $(G,S)$ is a non-failure outcome and $l$ satisfies \eqref{eq:lp-demands}.

\begin{proposition}[central zone]\label{st:XVII.3}
For real $x$ with $|x|\le c_0$,
\begin{equation}\label{eq:lp-central}
 |\Wc_C(1,x;\Lm_v)|\le\e^{\Sp (x)}\exp\Big(C\Big[n_S\big(j^{-1}+x^2+|x|\big)+\frac{\delta^\T K'\delta}a\Big]+CN^{-4}\Big),
\end{equation}
and $Z_0=J_C([-c_0,c_0])$ satisfies $|Z_0|\le I_0\exp\big(C({n_S}j^{-10\rho}+\delta^\T K'\delta/a+N^{-4})\big)$. If $S=\varnothing$, then $Z_0=I_0(1+O(N^{-5}))$.
\end{proposition}

\begin{proof}
By Lemma~\ref{st:XIV.4}, $\Wc_C(1,x;\Lm_v)=\prod_{v\in C}\psi_v(x)\cdot\Wh_C(1;\Lm_{v,x})$, the $\psi_v(x)$ being nonzero by Lemma~\ref{st:XVII.1}(b). As $\psi(x)>0$ (Lemma~\ref{st:XIV.3}(d)), \eqref{eq:s46} gives $|\prod_v\psi_v(x)|\le\psi(x)^{|C|}\e^{C|x|\sum_v\delta_v}\le\psi(x)^{|C|}\e^{2Ca n_S|x|}$. The standing assumptions \eqref{eq:zf-standing} of Section~\ref{sec:zerofree} hold, by \eqref{eq:s21} and $|S|=n_S<Nj^{-60\rho}$. By Lemma~\ref{st:XVII.1}(c), Proposition~\ref{st:VII.4} applies to the measures $\Lm_{v,x}$ with $d_v=\delta_v$ and the reference measure $\Lm_x$, whose mean $m=\psi'(x)/\psi(x)$ satisfies $|m|\le C|x|\le1$ (Lemma~\ref{st:XIV.3}(c)), so that $M_0=1$; since $a\le\Delta$ and $|S|=n_S$, \eqref{eq:s36} gives
\[
 |\Wh_C(1;\Lm_{v,x})|\le|\Wh_C(1;\Lm_x)|\exp\Big(C\Big[\frac {n_S}j+n_S|x|+\frac{\delta^\T K'\delta}a\Big]+CN^{-4}\Big).
\]
Next, $\psi(x)^{|C|}\Wh_C(1;\Lm_x)=\Wc_C(1,x)$ (Lemma~\ref{st:XIV.4}), and by \eqref{eq:s39} (Lemma~\ref{st:XVII.2}, whose hypotheses \eqref{eq:s21} and $|[N]\setminus C|=n_S\le Nj^{-60\rho}$ hold) and \eqref{eq:s42} (Proposition~\ref{st:VIII.5}, with $s=N-|C|=n_S$ and $|x|\le c_0\le x_0$),
\[
 |\Wc_C(1,x)|\le\e^{\Sp _C(x)}\big(1+O(N^{-5})\big)\le\e^{\Sp (x)+C{n_S}(j^{-1}+x^2)+O(N^{-5})} .
\]
The three displays give \eqref{eq:lp-central}. Integrating it, and using Proposition~\ref{st:XVI.3} (with $s=n_S<Nj^{-60\rho}$ and $|x|\le\sqrt a|x|$), we get $|Z_0|\le I_0\exp(C{n_S}j^{-12\rho}+C\delta^\T K'\delta/a+CN^{-4})$, and $j^{-12\rho}\le j^{-10\rho}$. If $S=\varnothing$, then $C=[N]$, $\Lm_v=\Lm$ and $\Wc_{[N]}(1,x;\Lm)=\Wc(1,x)=\e^{\Sp (x)}(1+O(N^{-5}))$ by \eqref{eq:s39}, since $\Sp _{[N]}(x)=\Sp (x)$; as $\e^{-Nx^2/2+\Sp (x)}>0$, integration gives $Z_0=I_0(1+O(N^{-5}))$.
\end{proof}

Away from $x=0$ we use the cancellation at each site. Fix a constant $\bar x=\bar x(\Delta)\ge2\sqrt\Delta+1$, chosen in the proof of Proposition~\ref{st:XVII} below, and put
\[
 \Xfar=\big\{x\in\R:\ c_0/2\le|x|\le\bar x,\ |x+2\sqrt a|\ge c_0/2\big\},\qquad Q_{v,x}=\e^{-x^2/2+x\xi}\,\Lm_v\quad(x\in\R),
\]
a complex measure on the circle. In the next three statements the constants depend on $\Delta$, $c_0$ and $\bar x$, that is, on $\Delta$ only.

\begin{lemma}\label{st:XVII.4}
There are $\kappa_0\in(0,\frac16]$ and $C_Q\ge1$ such that $\|Q_{v,x}\|\le C_Q$ for every real $x$, and
\[
 |Q_{v,x}[1]|\le(1-2\kappa_0)\,\e^{C\delta_v}\qquad(x\in\Xfar,\ v\in C).
\]
\end{lemma}

\begin{proof}
\emph{Variation.} On the circle $|\e^{-x^2/2+x\xi}|\le\e^{-x^2/2+4\sqrt a|x|}\le\e^{8a}$, and $\|\Lm_v\|\le C$ by Lemma~\ref{st:XVII.1}(a).

\emph{The homogeneous measure.} We have $\psi(x)=\theta_0^{-1}[z^a]f_j(z)$, where $f_j(z)=(q+pz)^j\e^{x\xi(z)}$ is analytic on $|z|<q/p$ (the pole of $\xi$ is at $-q/p$, and $q/p\ge3$). Put $f_\infty(z)=\e^{(a+x\sqrt a)(z-1)}$ and $\theta_\infty=\e^{-a}a^a/a!=[z^a]\e^{a(z-1)}\ge c(\Delta)$. On $|z|=1$, since $|p(z-1)|\le\frac12$, $j\log(1+p(z-1))=a(z-1)+O(a^2/j)$ and $|\e^{a(z-1)}|\le1$, so $(q+pz)^j=\e^{a(z-1)}+O(a^2/j)$; also $\sigma=\sqrt a(1+O(p))$ and $(q+pz)^{-1}=1+O(p)$, so $\xi(z)=\sqrt a(z-1)+O(a^{3/2}/j)$, while $|\e^{x\sqrt a(z-1)}|\le\e^{2\sqrt a|x|}$. Hence, for $|x|\le\bar x$,
\begin{equation}\label{eq:s47}
 \sup_{|z|=1}|f_j(z)-f_\infty(z)|\le\frac Cj .
\end{equation}
Extracting the coefficient of $z^a$ by an integral over the unit circle, $|[z^a]f_j-[z^a]f_\infty|\le C/j$, and in particular (at $x=0$) $|\theta_0-\theta_\infty|\le C/j$. As $[z^a]f_\infty=\e^{-a-x\sqrt a}(a+x\sqrt a)^a/a!$, we obtain
\begin{equation}\label{eq:s48}
 \big|\e^{-x^2/2}\psi(x)-Q_\infty(x)\big|\le\frac Cj,\qquad Q_\infty(x)=\e^{-x^2/2-x\sqrt a}\Big(1+\frac x{\sqrt a}\Big)^a\qquad(|x|\le\bar x).
\end{equation}

\emph{The limit.} Put $w=1+x/\sqrt a$. Then $-x^2/2-x\sqrt a=-\frac a2(w^2-1)$, so $|Q_\infty(x)|=\exp\big(a[\log|w|-\frac{w^2-1}2]\big)$ (and $Q_\infty=0$ if $w=0$). For $u>0$, $\log u-\frac{u^2-1}2+\frac{(u-1)^2}2=\log u-(u-1)\le0$; with $u=|w|$ this gives $|Q_\infty(x)|\le\exp(-\frac12(\sqrt a\,||w|-1|)^2)$. Now $\sqrt a\,||w|-1|$ equals $x$ if $x\ge0$, $\min(|x|,|x+2\sqrt a|)$ if $-2\sqrt a\le x<0$, and $|x+2\sqrt a|$ if $x<-2\sqrt a$; on $\Xfar$ it is at least $c_0/2$. Define $\kappa_0$ by $6\kappa_0=1-\e^{-c_0^2/8}$. Then $|Q_\infty|\le1-6\kappa_0$ on $\Xfar$, and by \eqref{eq:s48}, $|\e^{-x^2/2}\psi(x)|\le1-3\kappa_0$ there, for $j\ge j_0$.

\emph{Modified measures.} If $l_v=0$, Lemma~\ref{st:XVII.1}(a) gives $|Q_{v,x}[1]-\e^{-x^2/2}\psi(x)|=\e^{-x^2/2}|\Lm[(g_v-1)\e^{x\xi}]|\le C'\delta_v$, and $1-3\kappa_0+C'\delta_v\le(1-2\kappa_0)\e^{2C'\delta_v}$ because $1-2\kappa_0\ge\frac23$. If $l_v\ge1$, then $\delta_v\ge1$ and $|Q_{v,x}[1]|\le C_Q\le(1-2\kappa_0)\e^{C\delta_v}$ as soon as $\e^C\ge C_Q/(1-2\kappa_0)$.
\end{proof}

\begin{proposition}\label{st:XVII.5}
There is $\kappa_2>0$ with the following property. Let $x\in\Xfar$, $0\le s\le1$, and let $f$ be a measurable function on the unit circle with $|f|\le1$ and $v_0\in C$. Put $\zeta_v=\xi_v-s\chi(z_v)$, where
\begin{equation}\label{eq:lp-chi}
 \chi(z)=\xi(z)+\xi(-z)+2\sqrt a .
\end{equation}
Then, for $N\ge N_0$,
\[
 \e^{-Nx^2/2}\,\Big|\bigotimes_{v\in C}\Lm_v\Big[\Pi_C\,f(z_{v_0})\exp\Big(x\sum_{v\in C}\zeta_v-\frac1{2N}\Big(\sum_{v\in C}\zeta_v\Big)^2\Big)\Big]\Big|\le\e^{-\kappa_2N}.
\]
\end{proposition}

For $s=0$ and $f=1$ the left-hand side is $\e^{-Nx^2/2}|\Wc_C(1,x;\Lm_v)|$.

\begin{proof}
(i) \emph{The function $\chi$.} Putting the two fractions $\xi(\pm z)$ over the common denominator $(q+pz)(q-pz)$ gives $\chi(z)=2\sqrt a-2\sigma(q+pz^2)/(q^2-p^2z^2)$. On $|z|=1$, $\sigma=\sqrt a(1+O(p))$ and $(q+pz^2)/(q^2-p^2z^2)=1+O(p)$, so $|\chi|\le Ca^{3/2}/j$.

(ii) Since $N=|C|+n_S$, $\e^{-Nx^2/2}\e^{x\sum_C\zeta_v}=\e^{-{n_S}x^2/2}\prod_{v\in C}\e^{-x^2/2+x\zeta_v}$, with $\e^{-{n_S}x^2/2}\le1$, and $\e^{-x^2/2+x\zeta_v}=\e^{-x^2/2+x\xi_v}\,\e^{\varphi(z_v)}$, where $\varphi=-sx\chi$ satisfies $|\varphi|\le C/j$. Moreover $\sum_{uv\in G[C]}\zeta_u\zeta_v/j-(\sum_C\zeta_v)^2/(2N)=\zeta^\T\Bm_C\zeta/2$. Hence the left-hand side is at most
\[
 \Big|\bigotimes_{v\in C}Q_{v,x}\Big[f(z_{v_0})\,\e^{\zeta^\T\Bm_C\zeta/2}\prod_{e\in E(G[C])}(1+\gamma_e)\,\e^{\sum_v\varphi(z_v)}\Big]\Big|,
 \qquad 1+\gamma_{uv}=\Big(1+\frac{\xi_u\xi_v}j\Big)\e^{-\zeta_u\zeta_v/j}.
\]
As $\zeta_u\zeta_v=\xi_u\xi_v+O(a^2/j)$ and $(1+y)\e^{-y}=1+O(y^2)$ for bounded $y$, we have $\|\gamma_e\|_\infty\le C/j^2$. There are factors $\gamma_e$ only on the edges of $G[C]$, so $\sum_e\|\gamma_e\|_\infty\le CN/j$.

(iii) \emph{Gaussian representation.} Put $\varkappa=j^{-\rho}$, so that $\|\Bm_C\|_\op\le\varkappa$ by \eqref{eq:lp-cleaning}. Let $\eta'$, $\eta''$ be independent centred real Gaussian vectors on $\R^C$ with covariance matrices $(2\varkappa I+\Bm_C)/2$ and $(2\varkappa I-\Bm_C)/2$; these are positive semidefinite, with norms at most $\frac32\varkappa$. Put $\eta=\eta'+i\eta''$. By Lemma~\ref{st:XX.5}(a) and independence, for every $\zeta\in\C^C$,
\[
 \E\,\e^{\eta^\T\zeta}=\e^{\zeta^\T(2\varkappa I+\Bm_C)\zeta/4}\,\e^{-\zeta^\T(2\varkappa I-\Bm_C)\zeta/4}=\e^{\zeta^\T\Bm_C\zeta/2}.
\]
We apply this inside the product measure; the exchange of $\E$ and $\bigotimes_vQ_{v,x}$ is allowed (Lemma~\ref{st:XX.10}), the integrand being bounded by a constant times $\e^{5\sqrt a\sum_v|\eta_v|}$.

(iv) \emph{Expansion.} Expand $\prod_e(1+\gamma_e)=\sum_{E'}\prod_{e\in E'}\gamma_e$ over the sets $E'$ of edges of $G[C]$, and fix $\eta$ and $E'$. By (i), $|\zeta_v|\le5\sqrt a$ for $j\ge j_0$. Put $u_v=5\sqrt a|\eta_v|+\|\varphi\|_\infty$, so that $|\e^{\eta_v\zeta_v+\varphi(z_v)}|\le\e^{u_v}$. A site $v\ne v_0$ which is not an end of an edge of $E'$ contributes exactly $Q_{v,x}[\e^{\eta_v\zeta_v+\varphi(z_v)}]$, and by Lemma~\ref{st:XVII.4}
\[
 \big|Q_{v,x}[\e^{\eta_v\zeta_v+\varphi}]\big|\le|Q_{v,x}[1]|+C_Q(\e^{u_v}-1)\le\e^{C\delta_v}\big(1-2\kappa_0+C_Qu_v\e^{u_v}\big)\le(1-\kappa_0)\,\e^{C\delta_v+C''u_v},
\]
where the last inequality holds for $C''\ge\max(\e C_Q/(1-\kappa_0),4C_Q+2)$. Indeed, if $C''u_v\le1$, then $C_Qu_v\e^{u_v}\le\e C_Qu_v\le(1-\kappa_0)C''u_v$, and $(1-\kappa_0)\e^{C''u_v}\ge1-\kappa_0+(1-\kappa_0)C''u_v$. If $y=C''u_v\ge1$, then $C_Qu_v\e^{u_v}\le\frac y4\e^{y/2}\le\frac1{2\e}\e^y$ (as $y\e^{-y/2}\le2/\e$), so that $1-2\kappa_0+C_Qu_v\e^{u_v}\le1+\frac1{2\e}\e^y\le\frac3{2\e}\e^y\le\frac56\e^y\le(1-\kappa_0)\e^y$. The other sites, namely $v_0$ and the ends of the edges of $E'$, at most $2|E'|+1$ in all, are bounded with the total variation: each contributes at most $C_Q\e^{u_v}\le\frac{C_Q}{1-\kappa_0}(1-\kappa_0)\e^{C\delta_v+C''u_v}$, and we have the factor $\prod_{e\in E'}\|\gamma_e\|_\infty$. Summing over $E'$ gives, with $C_2=(C_Q/(1-\kappa_0))^2$,
\begin{multline*}
 \Big|\bigotimes_{v\in C}Q_{v,x}\Big[f(z_{v_0})\,\e^{\eta^\T\zeta}\prod_e(1+\gamma_e)\,\e^{\sum_v\varphi(z_v)}\Big]\Big|\\
 \le C_2(1-\kappa_0)^{|C|}\exp\Big(C\sum_v\delta_v+C''\sum_vu_v\Big)\prod_e\big(1+C_2\|\gamma_e\|_\infty\big).
\end{multline*}

(v) \emph{Gaussian average.} Let $\lambda'>0$ and $\mu=\lambda'/\sqrt{3\varkappa}$. Since $\lambda'|\eta'_v|\le\frac{\lambda'^2}{2\mu}+\frac\mu2\eta_v'^2$, and, by Lemma~\ref{st:XX.5}(d) in an eigenbasis of the covariance (eigenvalues $s_k\le\frac32\varkappa$, so $\mu s_k\le\frac12$ when $\lambda'$ is bounded and $j\ge j_0$), $\E\,\e^{\mu|\eta'|^2/2}=\prod_k(1-\mu s_k)^{-1/2}\le\e^{\mu\sum_ks_k}\le\e^{3\mu N\varkappa/2}$ (using $-\frac12\log(1-y)\le y$ on $[0,\frac12]$), we get $\E\,\e^{\lambda'\sum_v|\eta'_v|}\le\e^{N\lambda'^2/(2\mu)+3\mu N\varkappa/2}=\e^{\lambda'N\sqrt{3\varkappa}}$. The same holds for $\eta''$; by independence and $|\eta_v|\le|\eta'_v|+|\eta''_v|$, with $\lambda'=5C''\sqrt a$,
\[
 \E\exp\Big(5C''\sqrt a\sum_{v\in C}|\eta_v|\Big)\le\e^{CNj^{-\rho/2}} .
\]

(vi) \emph{Total.} By (ii)--(v), $1+C_2\|\gamma_e\|_\infty\le\e^{C_2\|\gamma_e\|_\infty}$, $\sum_v\delta_v\le2a{n_S}$, $\sum_v\|\varphi\|_\infty\le CN/j$ and $N-n_S\le|C|$, the left-hand side is at most
\[
 C_2(1-\kappa_0)^{N-n_S}\exp\Big(Ca{n_S}+\frac{CN}j+CNj^{-\rho/2}\Big).
\]
As $n_S<Nj^{-60\rho}$, $j\ge b$ and $(1-\kappa_0)^{N-n_S}\le\e^{-\kappa_0(N-n_S)}$, this is at most $\e^{-\kappa_0N/2}$ for $N\ge N_0$; take $\kappa_2=\kappa_0/2$.
\end{proof}

\begin{proposition}\label{st:XVII.6}
Let $I_c=[-c_0,c_0]$ and $I_-=[-2\sqrt a-c_0,-2\sqrt a+c_0]$. Then, for $N\ge N_0$, $|J_C(I_-)-J_C(I_c)|\le\e^{-\kappa_2N/2}$.
\end{proposition}

\begin{proof}
(i) \emph{Form on the circles.} Put $\bar\xi=\frac1N\sum_{v\in C}\xi_v$ and, for an interval $I$, $\Gamma_I(m)=\sqrt{N/(2\pi)}\int_I\e^{-N(x-m)^2/2}\dif x$, an entire function of $m$. Since $-Nx^2/2+x\sum_C\xi_v-(\sum_C\xi_v)^2/(2N)=-N(x-\bar\xi)^2/2$, Fubini's theorem (Lemma~\ref{st:XX.10}) gives $J_C(I)=\bigotimes_v\Lm_v[\Pi_C\,\Gamma_I(\bar\xi)]$. As in the proof of Lemma~\ref{st:XIV.1}, $\prod_{v\in C}(q+pz_v)^{j-r_v}\,\Pi_C=\prod_{uv\in G[C]}(q+pz_uz_v)$, so
\[
 J_C(I)=\frac1{\prod_v\theta_v}\oint\cdots\oint\prod_{uv\in G[C]}(q+pz_uz_v)\prod_{v\in C}z_v^{-h_v}\,\Gamma_I\big(\bar\xi(z)\big)\prod_{v\in C}\frac{\dif z_v}{2\pi iz_v}.
\]

(ii) \emph{Symmetry.} The change of variables $z_v\mapsto-z_v$ for all $v$ (a rotation by $\pi$ of each circle) preserves $\prod(q+pz_uz_v)$ and $\prod\dif z_v/z_v$, and it preserves $\prod_vz_v^{-h_v}$ because $\sum_vh_v$ is even by \eqref{eq:lp-demands}. Reading (i) backwards, $J_C(I)=\bigotimes_v\Lm_v[\Pi_C\,\Gamma_I(\bar\xi^-)]$ with $\bar\xi^-(z)=\frac1N\sum_{v\in C}\xi(-z_v)$.

(iii) With $x=-2\sqrt a-y$ we get $\Gamma_{I_-}(m)=\Gamma_{I_c}(-2\sqrt a-m)$, hence, by (ii), $J_C(I_-)=\bigotimes_v\Lm_v[\Pi_C\,\Gamma_{I_c}(\bar\xi+\Upsilon)]$, where, with $\chi$ as in \eqref{eq:lp-chi} and $k_S=2\sqrt a\,n_S$,
\[
 \Upsilon=-2\sqrt a-\bar\xi^--\bar\xi=-\frac{k_S}N-\frac1N\sum_{v\in C}\chi(z_v).
\]

(iv) \emph{Interpolation.} Let $F(s)=\bigotimes_v\Lm_v[\Pi_C\,\Gamma_{I_c}(\bar\xi+s\Upsilon)]$ for $s\in[0,1]$, so that $J_C(I_-)-J_C(I_c)=F(1)-F(0)=\int_0^1F'(s)\dif s$, the derivative being taken under the integral sign (Lemma~\ref{st:XX.10}). Since $\Gamma'_{I_c}(m)=\sqrt{N/(2\pi)}\big(\e^{-N(c_0+m)^2/2}-\e^{-N(c_0-m)^2/2}\big)$, $F'(s)$ is the sum of two terms $\pm\sqrt{N/(2\pi)}\bigotimes_v\Lm_v\big[\Pi_C\,\Upsilon\,\e^{-N(y_0-\bar\xi-s\Upsilon)^2/2}\big]$, with $y_0=-c_0$ and $y_0=c_0$. Now, with $\zeta_v=\xi_v-s\chi(z_v)$ as in Proposition~\ref{st:XVII.5},
\[
 y_0-\bar\xi-s\Upsilon=x'-\frac1N\sum_{v\in C}\zeta_v,\qquad x'=y_0+\frac{sk_S}N .
\]
So $\e^{-N(y_0-\bar\xi-s\Upsilon)^2/2}=\e^{-Nx'^2/2}\exp\big(x'\sum_C\zeta_v-(\sum_C\zeta_v)^2/(2N)\big)$. For $N\ge N_0$ we have $0\le k_S/N\le2\sqrt a\,j^{-60\rho}\le c_0/2$, hence $x'\in\Xfar$, since $c_0\le\frac12$ and $a\ge1$. Finally $\Upsilon$ is the sum of the constant $-k_S/N$ and of the $|C|\le N$ functions of one site $-\chi(z_{v_0})/N$, where $|\chi|\le Ca^{3/2}/j\le1$. Applying Proposition~\ref{st:XVII.5} at the point $x'$, with $f=1$ for the constant and $f=\chi$ for the term of $v_0$, we get $|F'(s)|\le2\sqrt N\,(2\sqrt a\,n_S/N+1)\,\e^{-\kappa_2N}\le\e^{-\kappa_2N/2}$ for $N\ge N_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{st:XVII}]
Since $\|\Lm_v\|\le C$, $|\xi|\le4\sqrt a$, $|(\sum_C\xi_v)^2/(2N)|\le8aN$ and $|\Pi_C|\le(1+16a/j)^{Nj/2}\le\e^{8aN}$, we have $|\Wc_C(1,x;\Lm_v)|\le\e^{N(C_T+4\sqrt a|x|)}$ for all real $x$, with $C_T=C_T(\Delta)$. Choose $\bar x\ge2\sqrt\Delta+1$ such that $x^2/4\ge C_T+4\sqrt\Delta|x|$ for $|x|\ge\bar x$.
Let $X_1=\{x:\ c_0\le|x|\le\bar x,\ |x+2\sqrt a|\ge c_0\}$, a subset of $\Xfar$. Then
\[
 \R=I_c\cup I_-\cup X_1\cup\{|x|>\bar x\},
\]
the four sets overlapping only at finitely many points: $I_c\cap I_-=\varnothing$ since $2\sqrt a>2c_0$, and $I_-\subset[-\bar x,\bar x]$. By \eqref{eq:lp-JI}, $J_C(l)$ is the sum of the four integrals $J_C(\cdot)$ over these sets. On $X_1$, Proposition~\ref{st:XVII.5} with $s=0$ and $f=1$ gives $|J_C(X_1)|\le2\bar x\sqrt N\e^{-\kappa_2N}$. On the tails, the integrand is at most $\sqrt{N/(2\pi)}\,\e^{-Nx^2/4}$, so $|J_C(\{|x|>\bar x\})|\le\e^{-N\bar x^2/8}$ for $N\ge N_0$. With Proposition~\ref{st:XVII.6},
\[
 J_C(l)=2Z_0+E_0,\qquad |E_0|\le\e^{-\kappa_3N},
\]
where $Z_0=J_C(I_c)$ is as in Proposition~\ref{st:XVII.3} and $\kappa_3=\kappa_2/4$. By Proposition~\ref{st:XVI.3}, $I_0\ge\exp(-C(N/j+1))$; as $N/j\le N/b$, this gives $|E_0|\le\e^{-\kappa_3N/2}I_0\le N^{-5}I_0$ for $N\ge N_0$. Since $J_C(l)\ge0$, Proposition~\ref{st:XVII.3} gives in general $J_C(l)\le2I_0\exp(C({n_S}j^{-10\rho}+\delta^\T K'\delta/a+N^{-4}))+N^{-5}I_0$, which is the first claim after increasing $C$. If $S=\varnothing$, then $J_{[N]}(0)=cZ_a(G)/B(j,a)$, and Proposition~\ref{st:XVII.3} gives $J_{[N]}(0)=2I_0(1+O(N^{-5}))+O(N^{-5}I_0)=2I_0(1+O(N^{-4}))$.
\end{proof}

\subsection{Reinsertion of the boundary}\label{ss:lp-boundary}

When $S\ne\varnothing$, Proposition~\ref{st:XVII} controls the selections inside $G[C]$ only. We now sum over the selected edges which meet $S$. Their number at a given vertex of $C$ is not bounded by the cleaning, so the choices cannot be paid for by a constant per vertex; instead, the pairings inside $S$ are represented by a Gaussian field, which recovers the main exponential term $\e^{-ae(S)/j}$ exactly, and the demands $l_v$ sent to $C$ are dominated by capped Poisson variables. In this subsection $(G,S)$ is a non-failure outcome, and all vectors are indexed by $C$.

Give every vertex of $S$ a set of $a$ numbered \emph{half-edges}, $a{n_S}$ in all. A \emph{relaxed configuration} assigns to each half-edge of $S$ either a partner, which is a half-edge at a vertex of $S$ adjacent to its own (the partner relation being a partial matching of the half-edges), or a target, which is a neighbour in $C$ of its own vertex. Let $\mathcal M$ be the positive measure on relaxed configurations which gives the weight $1/(aj)$ to each matched pair and $1/j$ to each target, multiplicatively; for a configuration, $l_v$ is the number of half-edges with target $v$, and $\{l\le a\}$ means $l_v\le a$ for all $v\in C$.

\begin{lemma}\label{st:IX.1}
\textup{(a)} For $0\le l_v\le\min(a,r_v)$,
\[
 \frac{\theta_v}{\theta_0}\le(1-w_v)^{-l_v}\le\e^{2l_vw_v}.
\]
\textup{(b)} We have
\[
 \frac{cZ_a(G)}{B(j,a)}\le\e^{ae(S)/j+Ca^2n_S/j}\cdot2I_0\,\e^{C({n_S}j^{-10\rho}+N^{-4})}\int_{\{l\le a\}}\e^{\mathcal Q(l)}\dif\mathcal M(l),
\]
where
\begin{equation}\label{eq:s52}
 \mathcal Q(l)=C\Big[\sum_{v\in C}l_vw_v+\frac{(l+aw)^\T K'(l+aw)}a\Big].
\end{equation}
\end{lemma}

\begin{proof}
(a) In \eqref{eq:s49}, $(a)_{l_v}p^{-l_v}\le j^{l_v}$; $(j-a)_{r_v-l_v}q^{-(r_v-l_v)}=j^{r_v-l_v}\prod_{i<r_v-l_v}(1-\frac i{j-a})\le j^{r_v-l_v}\prod_{i<r_v-l_v}(1-\frac ij)$; and $(j)_{r_v}=j^{r_v}\prod_{i<r_v}(1-\frac ij)$. Hence $\theta_v/\theta_0\le\prod_{i=r_v-l_v}^{r_v-1}(1-\frac ij)^{-1}\le(1-w_v)^{-l_v}$, and $w_v\le j^{-6\rho}\le\frac12$.

(b) By \eqref{eq:s25} and Lemma~\ref{st:XIV.1}(b) with $C=[N]$, $cZ_a(G)/B(j,a)=\theta_0^{-N}\mathcal P$, where $\mathcal P$ is the probability that, when each edge of $G$ is kept independently with probability $p$, every vertex lies in exactly $a$ kept edges. Condition on the set $\sigma$ of kept edges among the $j{n_S}-e(S)$ edges which meet $S$. On the event in question, $\sigma$ gives degree $a$ to every vertex of $S$; let $k$ be the number of its edges inside $S$ and $l_v$ the number of its edges to $v\in C$. Then $2k+\sum_vl_v=a{n_S}$, $l_v\le r_v$, and $l_v\le a$ (otherwise $v$ would lie in more than $a$ kept edges). The set $\sigma$ has probability $p^{a{n_S}-k}q^{j{n_S}-e(S)-a{n_S}+k}$, and, given $\sigma$, the remaining requirement (every $v\in C$ lies in exactly $a-l_v$ kept edges of $G[C]$) has probability $J_C(l)\prod_{v\in C}\theta_v$ by Lemma~\ref{st:XIV.1}(b). The vector $l$ satisfies \eqref{eq:lp-demands}: $\sum_vl_v\le a{n_S}$, and $\sum_{v\in C}(a-l_v)=aN-2a{n_S}+2k$ is even since $Na$ is even. Dividing by $\theta_0^N=\theta_0^{n_S}\theta_0^{|C|}$ and using $\theta_0^{n_S}=\binom ja^{n_S}p^{a{n_S}}q^{(j-a)n_S}$,
\[
 \frac{cZ_a(G)}{B(j,a)}=\sum_\sigma\binom ja^{-n_S}q^{-e(S)}\Big(\frac qp\Big)^k\prod_{v\in C}\frac{\theta_v}{\theta_0}\,J_C(l),
\]
the sum running over the sets $\sigma$ as above. Number the half-edges: each $\sigma$ has $(a!)^{n_S}$ numbered versions, given by bijections between the $a$ half-edges of each $u\in S$ and the $a$ edges of $\sigma$ at $u$; in a numbered version, the edges of $\sigma$ inside $S$ match half-edges at adjacent vertices, and the edges from $u\in S$ to $v\in C$ give half-edges of $u$ the target $v$. As $\binom ja^{n_S}(a!)^{n_S}=(j)_a^{n_S}$ and $(q/p)^k=(qj/a)^k$, the weight of each numbered version is
\begin{equation}\label{eq:s51}
 \frac{q^{-e(S)}}{(j)_a^{n_S}}\Big(\frac qp\Big)^k=\frac{j^{a{n_S}}q^{-e(S)}}{(j)_a^{n_S}}\Big(\frac q{aj}\Big)^k\Big(\frac1j\Big)^{\sum_vl_v},
\end{equation}
times $\prod_v(\theta_v/\theta_0)J_C(l)$. The outer factor satisfies $j^{a{n_S}}/(j)_a^{n_S}=\prod_{i<a}(1-\frac ij)^{-n_S}\le\e^{2a^2n_S/j}$ and, as $-\log(1-p)\le p+p^2$ and $e(S)\le j{n_S}/2$, $q^{-e(S)}\le\e^{ae(S)/j+a^2n_S/(2j)}$. By (a) and Proposition~\ref{st:XVII}, $\prod_v(\theta_v/\theta_0)J_C(l)\le2I_0\exp(C({n_S}j^{-10\rho}+N^{-4}))\e^{\mathcal Q(l)}$, a bound which depends on the numbered version only through $l$. Finally bound $q\le1$ in $(q/(aj))^k$: every numbered version is then a relaxed configuration with $l\le a$, with the same weight under $\mathcal M$, and distinct numbered versions are distinct relaxed configurations. Adding the nonnegative weights of the other relaxed configurations with $l\le a$ gives the claim.
\end{proof}

\begin{lemma}\label{st:IX.2}
Let $\mathsf M$ be the symmetric $a{n_S}\times a{n_S}$ matrix indexed by the half-edges of $S$, with $\mathsf M_{ik}=1/(aj)$ if $i$ and $k$ belong to two adjacent vertices of $S$ and $\mathsf M_{ik}=0$ otherwise, and let $\varpi=\ind-\mathsf M\ind$. Then $\mathcal M(\text{all configurations})\le\mathcal H$, and for $m$ distinct half-edges of $S$, each with a prescribed target in $C$, the $\mathcal M$-mass of the configurations which give these half-edges their targets is at most
\begin{equation}\label{eq:s54}
 \mathcal H\Big(\frac\e j\Big)^m,\qquad \mathcal H=\exp\Big(-\frac{a\,e(S)}j+C\,a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}\Big).
\end{equation}
\end{lemma}

\begin{proof}
(i) The entries of $\mathsf M$ are nonnegative and the row of a half-edge at $u\in S$ has sum $a\deg_{G[S]}(u)/(aj)\le1$; hence $\|\mathsf M\|_\op\le1$. Each row has at most $aj$ nonzero entries, so $\tr\mathsf M^2\le a{n_S}\cdot aj\cdot(aj)^{-2}=n_S/j$. The external mass of a half-edge $i$ at $u$, that is, the total weight of its possible targets, is $(j-\deg_{G[S]}(u))/j=\varpi_i\ge0$.

(ii) \emph{Gaussian representation.} Write $\mathsf M=O\,\mathrm{diag}(\nu_k)\,O^\T$ with $O$ real orthogonal, put $\mathsf R=O\,\mathrm{diag}(\iota_k|\nu_k|^{1/2})$ with $\iota_k=1$ if $\nu_k\ge0$ and $\iota_k=i$ if $\nu_k<0$, and let $f=\mathsf Rg$, where $g$ is a standard Gaussian vector in $\R^{a{n_S}}$. Then $\mathsf R\mathsf R^\T=\mathsf M$ (transpose, not adjoint), so by Lemma~\ref{st:XX.5}(b) for $g$ and multilinearity, $\E\prod_{i\in T}f_i=\sum_\pi\prod_{\{i,k\}\in\pi}\mathsf M_{ik}$ for every set $T$ of half-edges, the sum running over the perfect matchings $\pi$ of $T$. Moreover $\sum_i|f_i|^2=g^\T\mathsf R^*\mathsf Rg=\sum_k|\nu_k|g_k^2$.

(iii) \emph{The identity.} A relaxed configuration is a partial matching $\pi$ of the half-edges (pairs at nonadjacent vertices having weight $\mathsf M_{ik}=0$) together with a target for every unmatched half-edge. Summing over the targets and using (ii),
\[
 \mathcal M(\text{all})=\sum_\pi\prod_{\{i,k\}\in\pi}\mathsf M_{ik}\prod_{i\notin\pi}\varpi_i=\E\prod_i(\varpi_i+f_i).
\]
Put $y=\mathsf R^\T\ind\in\C^{a{n_S}}$, so that $\mathsf M\ind=\mathsf Ry$ and $\varpi_i+f_i=1+(\mathsf R(g-y))_i$. By Lemma~\ref{st:XX.5}(e) (with $\Sigma=I$, $c=-y$, extended to complex $y$ for the polynomial $\prod_i(1+(\mathsf R\,\cdot)_i)$), $\E\prod_i(1+(\mathsf R(g-y))_i)=\E\big[\prod_i(1+f_i)\e^{-y^\T g-y^\T y/2}\big]$. Since $y^\T g=\ind^\T f$ and $y^\T y=\ind^\T\mathsf M\ind$,
\begin{equation}\label{eq:s53}
 \E\prod_i(\varpi_i+f_i)=\e^{-\ind^\T\mathsf M\ind/2}\,\E\prod_i(1+f_i)\e^{-f_i},\qquad \frac12\ind^\T\mathsf M\ind=\frac12\cdot\frac{2e(S)\,a^2}{aj}=\frac{a\,e(S)}j .
\end{equation}

(iv) \emph{The bound.} For $0<\gamma<\frac12$ and $z\in\C$, $|(1+z)\e^{-z}|\le\exp((1-\gamma)|z|^2/2+C\gamma)$. Indeed $\log|(1+z)\e^{-z}|=\frac12\log|1+z|^2-\Re z\le\frac12|z|^2$ by $\log y\le y-1$, which gives the claim on $|z|\le R$ if $C\ge R^2/2$; and for $|z|\ge R$, $R$ a large absolute constant, $\log(1+|z|)+|z|\le|z|^2/4\le(1-\gamma)|z|^2/2$. Take $\gamma=(aj)^{-1/2}$. By (ii) and Lemma~\ref{st:XX.5}(d),
\[
 \Big|\E\prod_i(1+f_i)\e^{-f_i}\Big|\le\e^{C\gamma a{n_S}}\prod_k\big(1-(1-\gamma)|\nu_k|\big)^{-1/2}.
\]
As $y\mapsto-\log(1-(1-\gamma)y)$ is convex on $[0,1]$, vanishes at $0$ and equals $\log(1/\gamma)$ at $1$, and $|\nu_k|\le1$, the logarithm of the product is at most $\frac12\log\frac1\gamma\sum_k|\nu_k|\le\frac12\log\frac1\gamma\sqrt{a{n_S}\tr\mathsf M^2}\le\frac12\log(aj)^{1/2}\cdot\frac{a{n_S}}{\sqrt{aj}}\le\frac{a{n_S}\log(2j)}{2\sqrt{aj}}$ by Cauchy--Schwarz. Also $C\gamma a{n_S}\le Ca{n_S}\log(2j)/\sqrt{aj}$. With (iii), $\mathcal M(\text{all})\le\mathcal H$.

(v) \emph{Prescriptions.} The configurations which give $m$ distinct half-edges their prescribed targets are obtained by choosing a relaxed configuration on the other half-edges, with the matrix $\mathsf M'$ (the principal submatrix of $\mathsf M$) and the external masses $\varpi_i$; the $m$ prescribed targets contribute $j^{-m}$. Increasing the external masses to $\varpi'=\ind-\mathsf M'\ind\ge\varpi$ only increases the (nonnegative) sum. Steps (iii)--(iv) apply to $\mathsf M'$, since $\|\mathsf M'\|_\op\le1$, $\tr\mathsf M'^2\le\tr\mathsf M^2$ and the dimension is at most $a{n_S}$; and $\ind^\T\mathsf M'\ind\ge\ind^\T\mathsf M\ind-2m$, because the $m$ removed rows and columns have sums at most $1$. This gives the bound $j^{-m}\e^m\mathcal H$.
\end{proof}

\begin{lemma}\label{st:IX.3}
Let $P_v$ $(v\in C)$ be independent Poisson variables with means $\vartheta_v=2\e\,aw_v$, and $\bar P_v=\min(P_v,a)$. Then
\begin{equation}\label{eq:s55}
 \int_{\{l\le a\}}\e^{\mathcal Q(l)}\dif\mathcal M(l)\le\mathcal H\,\E\,\e^{\mathcal Q(\bar P)},\qquad
 \E\,\e^{\mathcal Q(\bar P)}\le\exp\Big(C\Big(a\sum_{v\in C}w_v^2+\frac {n_S}j\Big)\Big).
\end{equation}
\end{lemma}

\begin{proof}
(i) \emph{Factorial moments.} For a vector $\mathbf n=(n_v)$ of nonnegative integers, $\int\prod_v(l_v)_{n_v}\dif\mathcal M$ is the sum, over the families consisting of an ordered list of $n_v$ distinct half-edges for each $v$, of the $\mathcal M$-mass of the configurations in which every half-edge of the list of $v$ has target $v$. Each entry of the list of $v$ is a half-edge of one of the $r_v$ neighbours of $v$ in $S$, so it has at most $ar_v$ possible values; a family in which a half-edge appears twice has mass $0$, and the others have mass at most $\mathcal H(\e/j)^{\sum_vn_v}$ by Lemma~\ref{st:IX.2}. Hence
\[
 \int\prod_v(l_v)_{n_v}\dif\mathcal M\le\mathcal H\prod_v(\e aw_v)^{n_v}.
\]

(ii) \emph{Capped Poisson moments.} For $1\le n\le a$, $\E(\bar P_v)_n\ge\PP(P_v=n)\,n!=\e^{-\vartheta_v}\vartheta_v^n\ge(\e aw_v)^n$, because $(\bar P_v)_n\ge0$ and $\e^{-\vartheta_v}2^n\ge1$, as $\vartheta_v\le2\e\Delta j^{-6\rho}\le\log2$ by \eqref{eq:lp-cleaning}.

(iii) \emph{Domination.} $\mathcal Q$ is a polynomial of degree $2$ in $l$ with nonnegative coefficients, since $K'\ge0$ and $w\ge0$. Expanding $\e^{\mathcal Q(l)}=\sum_n\mathcal Q(l)^n/n!$, then each monomial $\prod_vl_v^{k_v}$ in the basis of falling factorials, $l_v^{k}=\sum_iS(k,i)(l_v)_i$ with $S(k,i)\ge0$ (Lemma~\ref{st:XX.8}), and rearranging the nonnegative series, we get $\e^{\mathcal Q(l)}=\sum_{\mathbf n}c_{\mathbf n}\prod_v(l_v)_{n_v}$ with $c_{\mathbf n}\ge0$, for all integer vectors $l\ge0$. On $\{l\le a\}$, and for $l=\bar P$, the terms with some $n_v>a$ vanish. Hence, by (i), (ii) and independence,
\begin{align*}
 \int_{\{l\le a\}}\e^{\mathcal Q}\dif\mathcal M&\le\sum_{\mathbf n\le a}c_{\mathbf n}\int\prod_v(l_v)_{n_v}\dif\mathcal M\le\mathcal H\sum_{\mathbf n\le a}c_{\mathbf n}\prod_v(\e aw_v)^{n_v}\\
 &\le\mathcal H\sum_{\mathbf n\le a}c_{\mathbf n}\,\E\prod_v(\bar P_v)_{n_v}=\mathcal H\,\E\,\e^{\mathcal Q(\bar P)} .
\end{align*}

(iv) \emph{The Poisson average.} Replace the means $\vartheta_v$ by $s\vartheta_v$, $s\in[0,1]$, write $\E_s$ for the corresponding expectation, and put $\phi(s)=\log\E_s\e^{\mathcal Q(\bar P)}$. Then $\phi(0)=\mathcal Q(0)=Ca\,w^\T K'w\le Ca\sum_vw_v^2$, as $\|K'\|_\op\le C$. Let $\nabla_v\mathcal Q(l)=\mathcal Q(l+\mathbf e_v)-\mathcal Q(l)=C\big[w_v+2(K'w)_v+(2(K'l)_v+K'_{vv})/a\big]$. Adding $1$ to $P_v$ changes $\bar P$ by $0$ or $\mathbf e_v$, hence changes $\mathcal Q(\bar P)$ by an amount in $[0,\nabla_v\mathcal Q(\bar P)]$, and $\nabla_v\mathcal Q(\bar P)\le C'$ because $w_v\le1$, $\bar P\le a$ and $K'$ has bounded row sums. By Lemma~\ref{st:XX.8}, $\frac{\dif}{\dif s}\E_sh(P)=\sum_v\vartheta_v\E_s[h(P+\mathbf e_v)-h(P)]$; with $\e^y-1\le\e^{C'}y$ for $0\le y\le C'$ this gives
\[
 \phi'(s)\le\e^{C'}\sum_v\vartheta_v\,\tilde\E_s\big[\nabla_v\mathcal Q(\bar P)\big],
\]
where $\tilde\E_s$ is the expectation under the law of $P$ tilted by $\e^{\mathcal Q(\bar P)}$. By the identity $\E_s[P_uh(P)]=s\vartheta_u\E_s[h(P+\mathbf e_u)]$ of Lemma~\ref{st:XX.8}, $\tilde\E_s\bar P_u\le\tilde\E_sP_u\le\e^{C'}s\vartheta_u\le\e^{C'}\vartheta_u$. Therefore
\[
 \phi'(s)\le C\Big(\sum_v\vartheta_vw_v+\vartheta^\T K'w+\frac{\vartheta^\T K'\vartheta}a+\sum_v\frac{\vartheta_vK'_{vv}}a\Big)\le C\Big(a\sum_vw_v^2+\frac {n_S}j\Big),
\]
using $\vartheta=2\e aw$, $\|K'\|_\op\le C$, $K'_{vv}\le C/j$ and $\sum_vw_v\le n_S$. Integrating over $s\in[0,1]$ gives the second inequality of \eqref{eq:s55}.
\end{proof}

\begin{proposition}\label{st:IX.4}
\textup{(a)} For every non-failure outcome,
\begin{equation}\label{eq:s50}
 \frac{cZ_a(G)}{B(j,a)}\le2I_0\exp\Big(C\Big(N^{-4}+{n_S}j^{-10\rho}+a\sum_{v\in C}w_v^2+a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}\Big)\Big).
\end{equation}
\textup{(b)} For every $j$-regular graph $G$ on $[N]$,
\begin{equation}\label{eq:s56}
 \frac{cZ_a(G)}{B(j,a)}\le\exp\Big(C\Big(\frac{Na^2}j+Na\,\frac{\log(2j)}{\sqrt{aj}}\Big)\Big).
\end{equation}
\textup{(c)} For every non-failure outcome with $n_S>0$, with $L_S={n_S}j^{1-6\rho}+R$ as in Proposition~\ref{st:XV},
\begin{equation}\label{eq:s57}
 \lambda\Big({n_S}j^{-10\rho}+a\sum_{v\in C}w_v^2+a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}\Big)\le Cj^{-3\rho}L_S,\qquad\lambda=j^{1+\epsilon}.
\end{equation}
\end{proposition}

\begin{proof}
(a) Combine Lemma~\ref{st:IX.1}(b) and \eqref{eq:s55}: the factor $\e^{ae(S)/j}$ cancels with the factor $\e^{-ae(S)/j}$ of $\mathcal H$, and the remaining terms $a^2n_S/j+n_S/j$ are at most $2{n_S}j^{-10\rho}$, because $a\le\Delta$.

(b) Repeat the computation of Lemma~\ref{st:IX.1}(b) with $S=[N]$ instead of the outcome of the cleaning, without using \eqref{eq:s21} or Proposition~\ref{st:XVII}. Then $C=\varnothing$, the factor $J_C$ is $1$, every vertex has all its neighbours in $S$, so $\varpi=0$, $e(S)=Nj/2$, and the relaxed configurations are the perfect matchings of the $aN$ half-edges, weighted by $\mathsf M$. Lemma~\ref{st:IX.1}(b) gives $cZ_a(G)/B(j,a)\le\e^{aN/2+Ca^2N/j}\,\E\prod_if_i$, and steps (iii)--(iv) of the proof of Lemma~\ref{st:IX.2} give $\E\prod_if_i\le\e^{-aN/2}\e^{CNa\log(2j)/\sqrt{aj}}$.

(c) By \eqref{eq:s24}, $\sum_vw_v^2\le {n_S}j^{-12\rho}+Rj^{-1-6\rho}$. Since $\epsilon<\rho$, $a\le\Delta$ and $\rho<\frac1{500}$, the three terms satisfy
\begin{gather*}
 \lambda {n_S}j^{-10\rho}={n_S}j^{1-6\rho}\,j^{\epsilon-4\rho},\qquad
 \lambda a\sum_vw_v^2\le a\,{n_S}j^{1-6\rho}j^{\epsilon-6\rho}+a\,Rj^{\epsilon-6\rho},\\
 \lambda a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}={n_S}j^{1-6\rho}\cdot\sqrt a\,j^{-1/2+6\rho+\epsilon}\log(2j),
\end{gather*}
and each factor $j^{\epsilon-4\rho}$, $aj^{\epsilon-6\rho}$, $\sqrt a\,j^{-1/2+6\rho+\epsilon}\log(2j)$ is at most $Cj^{-3\rho}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:local}}\label{ss:proof-local}

The constants were fixed in Section~\ref{sec:local-setup} in this order: $\rho$, $\tau=\rho^2/10^7$, $\zeta<\tau/2$, $L_0$ with $\tau(L_0+1)>2000$, the family $\Jf$ of patterns of order at most $L_0$, then $m_0$, $\alpha$, $\omega<\min(\alpha/20,\frac14)$ and $\epsilon<\min(\zeta/4,\omega/4)$; and $\lambda=j^{1+\epsilon}$. None depends on $N$, $j$, $a$ or $\Delta$. For $j\ge b$ and $N\ge N_0(\Delta)$ every demand $a\le\Delta$ satisfies $a\le j^\zeta$ and $a\le j/2$, so the estimate is proved in a single regime of demands.

Let $N\ge N_0$, $b\le j\le D$ and $1\le a\le\Delta$ with $Nj$ and $Na$ even, let $G\sim\mu_j$ and $X=X_{j,a}(G)$. Apply the cleaning of Proposition~\ref{st:XV} to $G$, and let $\mathcal G$ be the event that there is no failure and $S=\varnothing$. Put
\[
 Y=C_Y\big(\Dev+j^{-3/2}\big),\qquad \Dev=\sum_{F\in\Jf}|T_F-t_F|,
\]
with a constant $C_Y=C_Y(\Delta)$ large enough for steps (ii) and (iv). The proof uses: \eqref{eq:s15} (Corollary~\ref{st:II.10}); \eqref{eq:s21}, \eqref{eq:s22}, \eqref{eq:s24} and $\PP(\Bad)\le\exp(-Nj^{1-70\rho})$ (Proposition~\ref{st:XV}); \eqref{eq:s43} (Proposition~\ref{st:XVI.2}), which holds for every $j$-regular graph and contains the constant $u(a)$, computed from \eqref{eq:s40} and \eqref{eq:s40a}; \eqref{eq:s45} (Proposition~\ref{st:XVII}); and \eqref{eq:s50}, \eqref{eq:s56}, \eqref{eq:s57} (Proposition~\ref{st:IX.4}).

\emph{(i) Central point.} For every $j$-regular graph, \eqref{eq:s43} gives $2I_0=c\,\e^{u(a)/N}\e^{O(\Dev+j^{-3/2})}$.

\emph{(ii) No removal.} On $\mathcal G$ we have $C=[N]$, and by \eqref{eq:s45}, $cZ_a(G)/B(j,a)=2I_0(1+O(N^{-4}))$. With (i), $X=Z_a/(B(j,a)\e^{u(a)/N})=\e^{O(\Dev+j^{-3/2})}(1+O(N^{-4}))$, and $N^{-4}\le j^{-3/2}$. Hence, as $C_Y$ is large enough,
\begin{equation}\label{eq:s61}
 |\log X|\le Y\qquad\text{on }\mathcal G .
\end{equation}

\emph{(iii) The moment bound.} By \eqref{eq:s15} with $\Gamma=2C_Y$, $\E\,\e^{2j^{1+\omega}Y}\le\e^{2C_Yj^{-1/2+\omega}}\E\,\e^{2C_Yj^{1+\omega}\Dev}\le C$, since $\omega<\frac12$. Let $0\le\lambda'\le j^{1+\omega}$. Since $\e^{\lambda'Y}-1\le\lambda'Y\e^{\lambda'Y}$ and $Y\le j^{-1-\omega}\e^{j^{1+\omega}Y}$,
\begin{equation}\label{eq:s62}
 \E\big(\e^{\lambda'Y}-1\big)\le\lambda'j^{-1-\omega}\,\E\,\e^{2j^{1+\omega}Y}\le C\lambda'j^{-1-\omega}\qquad(0\le\lambda'\le j^{1+\omega}).
\end{equation}
This applies to $\lambda'=\lambda$ and to $\lambda'=2\lambda$, as $2j^{1+\epsilon}\le j^{1+\omega}$ for $j\ge j_0$ ($\epsilon<\omega$). By \eqref{eq:s61}, $X^\lambda\le\e^{\lambda Y}$ on $\mathcal G$, and, since $|\e^y-1|\le|y|\e^{|y|}$, $\E[|X-1|;\mathcal G]\le\E[Y\e^Y]\le j^{-1-\omega}\E\,\e^{2j^{1+\omega}Y}\le Cj^{-1-\omega}$.

\emph{(iv) No failure, $n_S>0$.} On this event, \eqref{eq:s50} and (i) give, with the convention $\log0=-\infty$,
\[
 \log X=\log\frac{cZ_a(G)}{B(j,a)}-\log c-\frac{u(a)}N\le Y+C\Big({n_S}j^{-10\rho}+a\sum_vw_v^2+a{n_S}\,\frac{\log(2j)}{\sqrt{aj}}\Big),
\]
the terms $O(\Dev+j^{-3/2})$ of (i) and $CN^{-4}\le Cj^{-3/2}$ of \eqref{eq:s50} being absorbed in $Y$ as $C_Y$ is large enough. By \eqref{eq:s57},
\begin{equation}\label{eq:s63}
 \log X\le Y+\frac{Cj^{-3\rho}L_S}\lambda\le Y+\frac{L_S}{2\lambda}\qquad\text{on }\{G\notin\Bad,\ n_S>0\},
\end{equation}
for $j\ge j_0$. By the Cauchy--Schwarz inequality, \eqref{eq:s62} with $2\lambda$, and \eqref{eq:s22},
\[
 \E\big[X^\lambda;\ G\notin\Bad,\ n_S>0\big]\le\big(\E\,\e^{2\lambda Y}\big)^{1/2}\big(\E\big[\e^{L_S};\ G\notin\Bad,\ n_S>0\big]\big)^{1/2}\le C\e^{-j^{1-7\rho}/2},
\]
as $\lambda j^{-1-\omega}=j^{\epsilon-\omega}\le1$.

\emph{(v) Failure.} By \eqref{eq:s56}, for every $j$-regular graph, $\log X\le C(1+N/j+N\log(2j)/\sqrt j)$, so that
\[
 \lambda\log^+X\le C\big(j^{1+\epsilon}+Nj^\epsilon+Nj^{1/2+\epsilon}\log(2j)\big)\le3CNj^{1/2+\epsilon}\log(2j)\le\tfrac12Nj^{1-70\rho}
\]
for $j\ge j_0$, because $j\le N$ and $\frac12+\epsilon<1-70\rho$ (indeed $70\rho<0.14$ and $\epsilon<10^{-3}$). With $\PP(\Bad)\le\exp(-Nj^{1-70\rho})$,
\[
 \E\big[X^\lambda;\ \Bad\big]\le\exp\big(\tfrac12Nj^{1-70\rho}\big)\PP(\Bad)\le\exp\big(-\tfrac12Nj^{1-70\rho}\big)\le N^{-10}.
\]

\emph{(vi) Conclusion.} The events $\mathcal G$, $\{G\notin\Bad,\ n_S>0\}$ and $\Bad$ partition the probability space. By (iii)--(v) and \eqref{eq:s62},
\[
 \E\,X^\lambda\le\E\,\e^{\lambda Y}+C\e^{-j^{1-7\rho}/2}+N^{-10}\le1+C\lambda j^{-1-\omega},
\]
because $\lambda j^{-1-\omega}=j^{\epsilon-\omega}\ge j^{-1}\ge N^{-1}$ and $\e^{-j^{1-7\rho}/2}\le j^{-1}$ for $j\ge j_0$. For the first moment, on $\mathcal G^c$ we use $|X-1|\le1+X\le2+X^\lambda$, and $\PP(\mathcal G^c)\le\PP(\Bad)+\E[\e^{L_S};\ G\notin\Bad,\ n_S>0]\le2\e^{-j^{1-7\rho}}$ by \eqref{eq:s22}, since $L_S\ge0$. With (iii)--(v),
\[
 \E|X-1|\le Cj^{-1-\omega}+4\e^{-j^{1-7\rho}}+C\e^{-j^{1-7\rho}/2}+N^{-10}\le C'j^{-1-\omega}.
\]
These are the two bounds of \eqref{eq:s2}; the last assertion of Theorem~\ref{thm:local} follows from $\log(1+y)\le y$. The constants depend only on $\Delta$ (and on the absolute constants of Section~\ref{sec:local-setup}). \qed

\begin{remark}
The proof covers all $b\le j\le D$, including $j=D$ and $j$ close to $D$ (for $j>N/8$ the cleaning removes no vertex unless it fails, by Lemma~\ref{st:XV.5}), although the reduction of Section~\ref{sec:reduction} only uses Theorem~\ref{thm:local} at degrees $j$ with $j\ge b$ and $D-j\ge b$. The exponent bookkeeping in steps (iv) and (v) only uses that $a$ is bounded; the conditions $\epsilon<\rho$ and $\frac12+\epsilon<1-70\rho$ which it needs follow from the choice of the constants.
\end{remark}

\section{Numerical checks}\label{sec:numerics}

We compare Theorem~\ref{thm:main} with exact values of $R(\dd)$ for small $N$. For an admissible list $\dd$ put
\begin{equation}\label{eq:nu-delta}
 \varepsilon_{\mathrm{num}}(\dd)=\log\frac{R(\dd)}{\Phi(\dd)\exp\bigl(\frac1N\sum_iu(d_i)\bigr)}=\log\frac{R(\dd)}{\Phi(\dd)}-\frac1N\sum_{i=1}^ru(d_i),
\end{equation}
so that Theorem~\ref{thm:main} states that $\varepsilon_{\mathrm{num}}(\dd)\to0$, uniformly over the lists of its conditions~(i) and~(ii), for instance over the lists with $d_i\le\Delta$ (Corollary~\ref{cor:bounded}) and over those in which at most two degrees exceed $\Delta$. Since $R(\dd)$ does not depend on the order of the colours, a list is written as a multiset; for instance $1^3,2$ denotes $(1,1,1,2)$.

\emph{How the values were obtained.} The exact values were computed by elimination of the vertices one at a time: when a vertex is eliminated, the colours of its edges to the remaining vertices are chosen, and the state of the computation is the multiset, over the remaining vertices, of the vectors giving the number of edges of each colour already received; this multiset is reduced modulo the permutations of the colours of equal degree. An implementation in exact integer arithmetic was checked against brute-force enumeration for $N\le7$; a second implementation in extended-precision floating point, in which all terms are positive so that no cancellation occurs, agrees with it on all common cases (for instance $R(2^5)=1\,418\,392\,210\,929\,750\,000$ for $N=11$). The row $(2,8)$ at $N=11$ uses $R(2,8)=3\,026\,655$, the number of $2$-factors of $K_{11}$, given in \TF{Section~1.2} with $R(2^5)$. The rows $(1^3,2)$ at $N=6$ and $(3,4)$ at $N=8$ were obtained with an independent program, which removes the factors one at a time and counts the $d$-factors of a graph exactly by dynamic programming; on the lists computed by both methods the values of $\varepsilon_{\mathrm{num}}$ agree to within $10^{-4}$.

All the exact values of Tables~\ref{tab:nu-exact} and~\ref{tab:nu-large} were recomputed with a third program, \texttt{count\_\allowbreak factorizations}, which uses the same elimination of vertices in exact $128$-bit integer arithmetic, with two refinements: the colours of equal degree are put in a canonical order by an invariant signature, and the vertex eliminated at each step is the one whose residual demand is the most concentrated. Each value takes less than a minute on a personal computer with eight threads (the longest, $R(1,4^3)$ at $N=14$, takes $55$ seconds). It reproduces every value of these two tables obtained by the other implementations, in particular $R(2^5)$ and $R(2,8)$ at $N=11$ quoted above. The values of Table~\ref{tab:nu-large}, except $1^6,7$, $1^5,8$ and $1^2,2^2,7$ at $N=14$, were also computed by a separate implementation in Python, which agrees with brute-force enumeration on eight lists with $N\le8$. The values of Table~\ref{tab:nu-two} were computed with \texttt{count\_\allowbreak factorizations} only (at most $4$ minutes each). These programs, the program used for Table~\ref{tab:nu-est}, and their outputs are distributed with the article, in the directory \texttt{program}.

For larger lists the same factor-counting program gives an unbiased estimator: let $G_0=K_N$, choose a uniformly random $d_i$-factor $F_i$ of $G_{i-1}$ and put $G_i=G_{i-1}\setminus F_i$, for $i=1,\dots,r-1$; then $Y=\prod_{i=1}^{r-1}Z_{d_i}(G_{i-1})$ satisfies $\E Y=R(\dd)$, because a list $(F_1,\dots,F_r)$ is produced with probability $\prod_{i<r}Z_{d_i}(G_{i-1})^{-1}$ (the last factor is forced). The mean of $Y$ over independent runs estimates $R(\dd)$, and the standard error of its logarithm is estimated by the delta method (the empirical standard deviation of $Y$ divided by the square root of the number of runs and by the empirical mean). On the fifteen lists for which both an estimate and an exact value are available (including $(2,8)$ at $N=11$ and $(1,2^5)$ at $N=12$, estimated with $2000$ runs each), the difference is always less than two standard errors, or less than $10^{-4}$; the largest ratio, $1.7$, occurs for $(3^3)$ at $N=10$.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrr}
\hline
$N$ & $\dd$ & $\frac1N\sum_iu(d_i)$ & $\log(R/\Phi)$ & $\varepsilon_{\mathrm{num}}$ & $N\varepsilon_{\mathrm{num}}$\\
\hline
5 & $2^2$ & $-0.0833$ & $-0.1390$ & $-0.0557$ & $-0.278$\\
6 & $1^5$ & $-0.1389$ & $-0.3904$ & $-0.2515$ & $-1.509$\\
6 & $1^3,2$ & $-0.1181$ & $-0.1993$ & $-0.0813$ & $-0.488$\\
6 & $1,2^2$ & $-0.0972$ & $-0.0727$ & $+0.0245$ & $+0.147$\\
7 & $2^3$ & $-0.0893$ & $-0.0777$ & $+0.0116$ & $+0.081$\\
8 & $1^7$ & $-0.1458$ & $-0.0314$ & $+0.1145$ & $+0.916$\\
8 & $1^3,2^2$ & $-0.1146$ & $-0.1059$ & $+0.0087$ & $+0.070$\\
8 & $1^3,4$ & $-0.0911$ & $-0.0667$ & $+0.0245$ & $+0.196$\\
8 & $1,2^3$ & $-0.0990$ & $-0.1045$ & $-0.0055$ & $-0.044$\\
8 & $1,3^2$ & $-0.0764$ & $-0.0720$ & $+0.0044$ & $+0.035$\\
8 & $2^2,3$ & $-0.0799$ & $-0.0762$ & $+0.0037$ & $+0.030$\\
8 & $3,4$ & $-0.0564$ & $-0.0472$ & $+0.0092$ & $+0.074$\\
9 & $2^4$ & $-0.0926$ & $-0.0973$ & $-0.0047$ & $-0.043$\\
9 & $2^2,4$ & $-0.0718$ & $-0.0666$ & $+0.0052$ & $+0.046$\\
9 & $2,6$ & $-0.0494$ & $-0.0329$ & $+0.0165$ & $+0.149$\\
9 & $4^2$ & $-0.0509$ & $-0.0401$ & $+0.0108$ & $+0.097$\\
10 & $1^5,2^2$ & $-0.1250$ & $-0.1381$ & $-0.0131$ & $-0.131$\\
10 & $1^3,2^3$ & $-0.1125$ & $-0.1187$ & $-0.0062$ & $-0.062$\\
10 & $1^3,3^2$ & $-0.0944$ & $-0.0952$ & $-0.0008$ & $-0.008$\\
10 & $1,2^4$ & $-0.1000$ & $-0.1028$ & $-0.0028$ & $-0.028$\\
10 & $1,2,3^2$ & $-0.0819$ & $-0.0793$ & $+0.0026$ & $+0.026$\\
10 & $1,4^2$ & $-0.0625$ & $-0.0538$ & $+0.0087$ & $+0.087$\\
10 & $2^3,3$ & $-0.0847$ & $-0.0842$ & $+0.0005$ & $+0.005$\\
10 & $2,3,4$ & $-0.0660$ & $-0.0595$ & $+0.0065$ & $+0.065$\\
10 & $3^3$ & $-0.0667$ & $-0.0608$ & $+0.0058$ & $+0.058$\\
11 & $2^5$ & $-0.0947$ & $-0.0966$ & $-0.0019$ & $-0.021$\\
11 & $2^3,4$ & $-0.0777$ & $-0.0746$ & $+0.0030$ & $+0.033$\\
11 & $2^2,6$ & $-0.0593$ & $-0.0499$ & $+0.0094$ & $+0.104$\\
11 & $2,4^2$ & $-0.0606$ & $-0.0533$ & $+0.0073$ & $+0.081$\\
11 & $2,8$ & $-0.0407$ & $-0.0248$ & $+0.0160$ & $+0.176$\\
12 & $1^2,3^3$ & $-0.0833$ & $-0.0810$ & $+0.0023$ & $+0.028$\\
12 & $1,2^5$ & $-0.1007$ & $-0.1031$ & $-0.0024$ & $-0.029$\\
12 & $1,2,4^2$ & $-0.0694$ & $-0.0640$ & $+0.0055$ & $+0.066$\\
12 & $2^4,3$ & $-0.0880$ & $-0.0881$ & $-0.0001$ & $-0.001$\\
12 & $2,3^3$ & $-0.0729$ & $-0.0698$ & $+0.0031$ & $+0.038$\\
12 & $3,4^2$ & $-0.0567$ & $-0.0495$ & $+0.0072$ & $+0.087$\\
13 & $2^2,4^2$ & $-0.0673$ & $-0.0626$ & $+0.0047$ & $+0.061$\\
13 & $4^3$ & $-0.0529$ & $-0.0454$ & $+0.0075$ & $+0.098$\\
14 & $1,4^3$ & $-0.0610$ & $-0.0550$ & $+0.0060$ & $+0.084$\\
\hline
\end{tabular}
\caption{Exact values. The quantity $\varepsilon_{\mathrm{num}}$ is defined in \eqref{eq:nu-delta}; the entries are rounded.}\label{tab:nu-exact}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrrr}
\hline
$N$ & $\dd$ & runs & $\frac1N\sum_iu(d_i)$ & $\log(R/\Phi)$ & $\varepsilon_{\mathrm{num}}$ & standard error\\
\hline
12 & $1^5,2^3$ & 2000 & $-0.1215$ & $-0.1277$ & $-0.0062$ & $0.0019$\\
12 & $1^7,4$ & 1000 & $-0.1163$ & $-0.1174$ & $-0.0010$ & $0.0015$\\
13 & $2^6$ & 1000 & $-0.0962$ & $-0.0966$ & $-0.0005$ & $0.0027$\\
14 & $1,2^6$ & 1500 & $-0.1012$ & $-0.1011$ & $+0.0001$ & $0.0024$\\
14 & $1^7,2^3$ & 1500 & $-0.1280$ & $-0.1327$ & $-0.0047$ & $0.0025$\\
\hline
\end{tabular}
\caption{Estimates, for lists whose exact value was not computed. The columns $\log(R/\Phi)$ and $\varepsilon_{\mathrm{num}}$ are estimates; the last column is the estimated standard error of the estimate of $\log R$, hence also of $\varepsilon_{\mathrm{num}}$.}\label{tab:nu-est}
\end{table}

\emph{What the tables show.} (i) For $N\ge10$ the exact values give $|\varepsilon_{\mathrm{num}}|\le0.016$, and the estimates $|\varepsilon_{\mathrm{num}}|\le0.007$, while the correction $\frac1N\sum_iu(d_i)$ lies between $-0.13$ and $-0.04$. So the correction accounts for most of $\log(R/\Phi)$, for lists with up to three distinct degrees, with degrees occurring in comparable numbers or with one rare degree, and for odd and even $N$; this supports the constant $c^{\,r-1}$ in $\Phi$ and the function $u$. (ii) For lists with one rare degree, $\varepsilon_{\mathrm{num}}$ is small: $(2^k,3)$ gives $+0.0037$, $+0.0005$, $-0.0001$ at $N=8,10,12$; $(2^k,4)$ gives $+0.0052$, $+0.0030$ at $N=9,11$; $(1,2^k)$ gives $+0.0245$, $-0.0055$, $-0.0028$, $-0.0024$ at $N=6,8,10,12$, and the estimate $+0.0001\pm0.0024$ at $N=14$. (iii) For $N\ge8$ the largest value of $|\varepsilon_{\mathrm{num}}|$ is that of $(1^7)$ at $N=8$ (see (iv)). For $N\ge9$ the largest values occur for lists with a degree which is a sizeable fraction of $N$, as $(2,6)$ at $N=9$ and $(2,8)$ at $N=11$, or with many perfect matchings, as $(1^5,2^2)$ at $N=10$, whose value exceeds that of $(2^2,6)$ at $N=11$. This is compatible with error terms of order $\Delta^{O(1)}/N$, but at these sizes $N\varepsilon_{\mathrm{num}}$ does not decrease visibly. (iv) For the lists of perfect matchings, $\varepsilon_{\mathrm{num}}(1^5)=-0.25$ at $N=6$ and $\varepsilon_{\mathrm{num}}(1^7)=+0.11$ at $N=8$: here $N$ is too small for the asymptotic formula to be accurate.

\emph{One large factor.} Table~\ref{tab:nu-large} gives exact values for lists in which one degree is larger than the others, a situation of condition~(i) of Theorem~\ref{thm:main}; Table~\ref{tab:nu-exact} already contains a few such lists ($1^3,4$ at $N=8$, $2,6$ at $N=9$, $2^2,6$ and $2,8$ at $N=11$). The first lines are numbers of partial one-factorizations $F(N,k)$, in the notation of Section~\ref{sec:intro}. The values were computed with the method described above, applied to the small colours only (the large factor is the complement of their union), by the two programs described above.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrr}
\hline
$N$ & $\dd$ & $\frac1N\sum_iu(d_i)$ & $\log(R/\Phi)$ & $\varepsilon_{\mathrm{num}}$ & $N\varepsilon_{\mathrm{num}}$\\
\hline
10 & $1^4,5$ & $-0.0900$ & $-0.0875$ & $+0.0025$ & $+0.025$\\
10 & $1^3,6$ & $-0.0736$ & $-0.0639$ & $+0.0098$ & $+0.098$\\
10 & $1^2,7$ & $-0.0571$ & $-0.0414$ & $+0.0157$ & $+0.157$\\
12 & $1^5,6$ & $-0.0891$ & $-0.0832$ & $+0.0059$ & $+0.071$\\
12 & $1^4,7$ & $-0.0754$ & $-0.0662$ & $+0.0092$ & $+0.110$\\
12 & $1^3,8$ & $-0.0616$ & $-0.0494$ & $+0.0123$ & $+0.147$\\
12 & $1^2,2^2,5$ & $-0.0819$ & $-0.0780$ & $+0.0040$ & $+0.048$\\
12 & $1,2,3,5$ & $-0.0692$ & $-0.0634$ & $+0.0059$ & $+0.070$\\
12 & $2^2,7$ & $-0.0546$ & $-0.0445$ & $+0.0101$ & $+0.121$\\
12 & $1,2,8$ & $-0.0512$ & $-0.0387$ & $+0.0126$ & $+0.151$\\
13 & $2^3,6$ & $-0.0662$ & $-0.0603$ & $+0.0059$ & $+0.077$\\
13 & $2,4,6$ & $-0.0518$ & $-0.0432$ & $+0.0087$ & $+0.113$\\
13 & $2^2,8$ & $-0.0505$ & $-0.0402$ & $+0.0103$ & $+0.134$\\
14 & $1^6,7$ & $-0.0884$ & $-0.0836$ & $+0.0049$ & $+0.068$\\
14 & $1^5,8$ & $-0.0766$ & $-0.0694$ & $+0.0073$ & $+0.102$\\
14 & $1^4,9$ & $-0.0648$ & $-0.0552$ & $+0.0096$ & $+0.134$\\
14 & $1^2,2^2,7$ & $-0.0706$ & $-0.0644$ & $+0.0062$ & $+0.086$\\
\hline
\end{tabular}
\caption{Exact values for lists with one large degree. The quantity $\varepsilon_{\mathrm{num}}$ is defined in \eqref{eq:nu-delta}; the entries are rounded.}\label{tab:nu-large}
\end{table}

In Table~\ref{tab:nu-large}, $0<\varepsilon_{\mathrm{num}}\le0.016$, while the correction $\frac1N\sum_iu(d_i)$ lies between $-0.09$ and $-0.05$. For a fixed $N$, $\varepsilon_{\mathrm{num}}$ increases with the large degree, and $N\varepsilon_{\mathrm{num}}$ lies between $0.02$ and $0.16$ throughout, which is consistent with an error of order $1/N$; no rate is claimed. The term $u(d_r)/N$ of the large factor, which is $O(1/N)$ and could be dropped from Theorem~\ref{thm:main} for such lists, improves the agreement at these sizes: for $1^5,6$ at $N=12$, $\log(F(12,5)/\Phi)=-0.0832$, while $-k/(6N)=-0.0694$ and $\frac1N\sum_iu(d_i)=-0.0891$.

\emph{Two large factors.} Table~\ref{tab:nu-two} gives exact values for lists with two degrees larger than the others, the other situation of condition~(i). Here $|\varepsilon_{\mathrm{num}}|\le0.0065$, while the correction lies between $-0.11$ and $-0.06$. At these sizes $\varepsilon_{\mathrm{num}}$ does not decrease: from $1^3,4^2$ at $N=12$ to $1^3,5^2$ at $N=14$ it goes from $0.0048$ to $0.0064$.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrrrr}
\hline
$N$ & $\dd$ & $\frac1N\sum_iu(d_i)$ & $\log(R/\Phi)$ & $\varepsilon_{\mathrm{num}}$ & $N\varepsilon_{\mathrm{num}}$\\
\hline
12 & $1^3,4^2$ & $-0.0799$ & $-0.0751$ & $+0.0048$ & $+0.058$\\
12 & $1^5,3^2$ & $-0.1065$ & $-0.1072$ & $-0.0007$ & $-0.009$\\
12 & $1^3,3,5$ & $-0.0796$ & $-0.0744$ & $+0.0052$ & $+0.062$\\
14 & $1^3,5^2$ & $-0.0690$ & $-0.0627$ & $+0.0064$ & $+0.089$\\
14 & $1^3,4,6$ & $-0.0689$ & $-0.0625$ & $+0.0065$ & $+0.091$\\
14 & $1^4,4,5$ & $-0.0807$ & $-0.0763$ & $+0.0043$ & $+0.060$\\
\hline
\end{tabular}
\caption{Exact values for lists with two large degrees; the entries are rounded.}\label{tab:nu-two}
\end{table}

\emph{Limits.} These checks concern $N\le14$ and maximal degree at most $9$. At these sizes $b=\lfloor N^{1/200}\rfloor=1$ (indeed $b=1$ for all $N<2^{200}$), so the constructions of the proof, which use lists of factors of total degree between $b$ and $N^{1/100}$ and the range $b\le j\le D$ of Theorem~\ref{thm:local}, give no information there. The tables therefore test the statement of Theorem~\ref{thm:main}, that is, the conventions (ordered colours, the definition of $\Phi$) and the constants $c$ and $u$; they test neither the proof, nor the rate of convergence, which the theorem does not quantify, nor the uniformity in the list of degrees. No counterexample to the predicted behaviour was found.

\appendix
\section{Classical facts}\label{sec:classical}

We state the classical facts used in the proof in the exact form in which they are used. Textbook facts are stated without proof: the inequalities of Hoeffding and Bernstein (Lemmas~\ref{st:XX.1} and~\ref{st:XX.2}), nets of the sphere (Lemma~\ref{st:XX.3}), the maximal coupling (Lemma~\ref{st:XX.7}), the elementary identities of entropy (Lemma~\ref{st:XX.9}), and Lemmas~\ref{st:XX.10}--\ref{st:XX.12} (the foundations of Lebesgue integration, Cauchy's integral formula and Stirling's formula). The other facts are given with a short proof, because they are used in a form which is less standard; the consequences of Cauchy's formula listed in Lemma~\ref{st:XX.11} are derived from it as indicated. Stirling's formula is used only in the introduction; the asymptotic formula for double factorials used in Sections~\ref{sec:small} and~\ref{sec:blocks} is proved in Lemma~\ref{lem:cl-dfact} without it.

\begin{lemma}[Hoeffding's inequality]\label{st:XX.1}
Let $X_1,\dots,X_n$ be independent real random variables with $X_i\in[a_i,a_i+c_i]$ almost surely, and $S=\sum_i(X_i-\E X_i)$. Then for $t\ge0$,
\[
 \PP(|S|\ge t)\le2\exp\Bigl(-\frac{2t^2}{\sum_ic_i^2}\Bigr).
\]
\end{lemma}

Lemma~\ref{st:XX.1} is used in Sections~\ref{sec:blocks} and~\ref{sec:local-setup}.

\begin{lemma}[Bernstein's inequality]\label{st:XX.2}
Let $Y_1,\dots,Y_n$ be independent centred real random variables with $|Y_i|\le M$, and let $V\ge\sum_i\E Y_i^2$, $V>0$. Then for $t\ge0$,
\[
 \PP\Bigl(\Bigl|\sum_iY_i\Bigr|\ge t\Bigr)\le2\exp\Bigl(-\frac{t^2}{2V+2Mt/3}\Bigr).
\]
\end{lemma}

Lemma~\ref{st:XX.2} is used in Section~\ref{sec:local-setup}.

\begin{lemma}[nets]\label{st:XX.3}
The unit sphere $\mathbb S$ of $\R^N$ contains a set $\mathcal N$ of at most $9^N$ points such that every point of $\mathbb S$ is at distance at most $\frac14$ from $\mathcal N$. For every real $N\times N$ matrix $A$, $\|A\|_\op\le2\max_{x,y\in\mathcal N}|x^\T Ay|$.
\end{lemma}

\begin{lemma}[mode of the binomial law]\label{st:XX.4}
If $B$ has the binomial law with parameters $n$ and $p\in(0,1)$ and $m=np$ is an integer, then $\PP(B=m)\ge\frac1{n+1}$.
\end{lemma}

\begin{proof}
For $0\le k<n$, $\frac{\PP(B=k+1)}{\PP(B=k)}=\frac{(n-k)p}{(k+1)(1-p)}\ge1$ if and only if $k\le(n+1)p-1=m-(1-p)$, that is, $k\le m-1$ for integer $k$. So $\PP(B=k)$ increases up to $k=m$ and then decreases: $m$ is a mode, and the largest of the $n+1$ probabilities is at least $\frac1{n+1}$.
\end{proof}

Lemmas~\ref{st:XX.3} and~\ref{st:XX.4} are used in Section~\ref{sec:local-setup}.

\begin{lemma}[Gaussian vectors]\label{st:XX.5}
Let $\Sigma$ be a real symmetric positive semidefinite $n\times n$ matrix and $X=\Sigma^{1/2}Z$, where $Z$ consists of $n$ independent standard Gaussian variables; we write $X\sim N(0,\Sigma)$.
\begin{enumerate}
\item[(a)] $\E\e^{\xi^\T X}=\e^{\xi^\T\Sigma\xi/2}$ for every $\xi\in\C^n$.
\item[(b)] (Isserlis' formula.) For sites $a(h)\in[n]$, $h\in H$, $H$ a finite set,
\[
 \E\prod_{h\in H}X_{a(h)}=\sum_\pi\prod_{\{h,h'\}\in\pi}\Sigma_{a(h)a(h')},
\]
the sum running over the perfect matchings $\pi$ of $H$ (it is $0$ if $|H|$ is odd). In particular $\E g^M=(M-1)!!$ for a standard Gaussian $g$.
\item[(c)] If $\Sigma$ is positive definite, $X$ has the density $(2\pi)^{-n/2}(\det\Sigma)^{-1/2}\e^{-x^\T\Sigma^{-1}x/2}$. For a real symmetric positive definite $A$, $\int_{\R^n}\e^{-x^\T Ax/2}\dif x=(2\pi)^{n/2}(\det A)^{-1/2}$.
\item[(d)] For a standard Gaussian $g$ and real $\mu<1$, $\E\e^{\mu g^2/2}=(1-\mu)^{-1/2}$.
\item[(e)] (Cameron--Martin.) Let $\Sigma$ be positive definite, $c\in\R^n$, and $F$ measurable with $\E|F(X+\Sigma c)|<\infty$. Then $\E F(X+\Sigma c)=\E\bigl[F(X)\e^{c^\T X-c^\T\Sigma c/2}\bigr]$. If $F$ is an entire function on $\C^n$ with $|F(w)|\le C_F\e^{\kappa|w|^2}$ and $4\kappa\|\Sigma\|_\op<1$, the identity holds for every $c\in\C^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(d), and (a) for $n=1$ and real $\xi$: completing the square, $\int\e^{-x^2/2+\xi x}\frac{\dif x}{\sqrt{2\pi}}=\e^{\xi^2/2}\int\e^{-(x-\xi)^2/2}\frac{\dif x}{\sqrt{2\pi}}=\e^{\xi^2/2}$, by the translation invariance of Lebesgue measure and $\int\e^{-x^2/2}\dif x=\sqrt{2\pi}$ (polar coordinates in $\R^2$); similarly $\int\e^{-(1-\mu)x^2/2}\dif x=\sqrt{2\pi/(1-\mu)}$ by a change of scale, which is (d). (a) for real $\xi$: $\xi^\T X=(\Sigma^{1/2}\xi)^\T Z$, and independence gives $\prod_k\e^{(\Sigma^{1/2}\xi)_k^2/2}=\e^{\xi^\T\Sigma\xi/2}$. (a) for complex $\xi$: $|\e^{\xi^\T X}|=\e^{(\Re\xi)^\T X}$ is integrable, uniformly for $\xi$ in compact sets, so $\xi\mapsto\E\e^{\xi^\T X}$ is entire (Lemma~\ref{st:XX.10}(c)), like $\e^{\xi^\T\Sigma\xi/2}$; the two functions agree on $\R^n$, hence everywhere (Lemma~\ref{st:XX.11}(c)).

(b) The vector $(X_{a(h)})_{h\in H}$ is Gaussian with covariance $(\Sigma_{a(h)a(h')})$. By (a) with $\xi=(t_h)_{h\in H}$ real, and differentiation under the expectation (justified by domination by $\e^{|t||X|}$), $\E\prod_hX_{a(h)}$ is the mixed derivative $\partial_{t_H}=\prod_{h\in H}\partial_{t_h}$ at $t=0$ of $\exp\bigl(\frac12\sum_{h,h'}t_ht_{h'}\Sigma_{a(h)a(h')}\bigr)$. In the expansion of the exponential, only the term of degree $|H|$ in $t$ contributes, namely $\frac1{(|H|/2)!}(\frac12\sum_{h,h'}t_ht_{h'}\Sigma_{a(h)a(h')})^{|H|/2}$ when $|H|$ is even; its mixed derivative counts each perfect matching of $H$ exactly $(|H|/2)!\,2^{|H|/2}$ times. For $\E g^M$ take $n=1$ and all sites equal: there are $(M-1)!!$ perfect matchings.

(c) The linear change of variables $x=\Sigma^{1/2}z$, of Jacobian $\det\Sigma^{1/2}$, in the product density of $Z$; the second formula follows by diagonalising $A$ in an orthonormal basis.

(e) With $\varphi$ the density of (c), $\E F(X+\Sigma c)=\int F(y)\varphi(y-\Sigma c)\dif y$ and $\varphi(y-\Sigma c)=\varphi(y)\e^{c^\T y-c^\T\Sigma c/2}$. For complex $c$, both sides are entire functions of $c$ (Lemma~\ref{st:XX.10}(c)): the left integrand is bounded by $C_F\e^{2\kappa|X|^2}\e^{2\kappa\|\Sigma\|_\op^2|c|^2}$, the right one by $C_F\e^{\kappa|X|^2+|c||X|}\e^{\|\Sigma\|_\op|c|^2/2}$, and these bounds are integrable uniformly for $c$ in compact sets because $|X|^2\le\|\Sigma\|_\op|Z|^2$ and $4\kappa\|\Sigma\|_\op<1$. They agree on $\R^n$, hence on $\C^n$ (Lemma~\ref{st:XX.11}(c)).
\end{proof}

Lemma~\ref{st:XX.5} is used in Sections~\ref{sec:blocks}, \ref{sec:zerofree} and~\ref{sec:local-proof}.

\begin{lemma}[maximal coupling]\label{st:XX.7}
For two probability laws $P,Q$ on a finite set $\Omega$ there is a pair $(X,Y)$ of random variables with laws $P$ and $Q$ such that $\PP(X\ne Y)=\TV(P,Q)=\frac12\sum_\omega|P(\omega)-Q(\omega)|$.
\end{lemma}

Lemma~\ref{st:XX.7} is used in Section~\ref{sec:reduction}.

\begin{lemma}[Poisson laws and Stirling numbers]\label{st:XX.8}
Let $P=(P_v)_{v\in V}$, $V$ finite, have independent Poisson coordinates with means $\vartheta_v\ge0$, and let $h:\mathbb N^V\to\R$ satisfy $|h(l)|\le A\e^{B\sum_vl_v}$ for some constants $A,B$. Then for every $u\in V$,
\[
 \E[P_uh(P)]=\vartheta_u\,\E h(P+\mathbf e_u),\qquad\frac{\partial}{\partial\vartheta_u}\E h(P)=\E\bigl[h(P+\mathbf e_u)-h(P)\bigr],
\]
where $\mathbf e_u$ is the unit vector at $u$ (the derivative is one-sided if $\vartheta_u=0$). For every integer $n\ge0$, $x^n=\sum_kS(n,k)(x)_k$ as polynomials, where $(x)_k=x(x-1)\cdots(x-k+1)$ and $S(n,k)\ge0$ is the number of partitions of $[n]$ into $k$ blocks.
\end{lemma}

\begin{proof}
Let $p_k(\vartheta)=\e^{-\vartheta}\vartheta^k/k!$ for $k\ge0$ and $p_{-1}=0$, so that $\E h(P)=\sum_{l\in\mathbb N^V}h(l)\prod_vp_{l_v}(\vartheta_v)$. Since $\sum_k\e^{Bk}p_k(\vartheta)=\e^{\vartheta(\e^B-1)}$, this series converges absolutely, and so does the series of its termwise derivatives in $\vartheta_u$, uniformly for $\vartheta$ in compact sets; hence termwise differentiation is allowed. Now $kp_k=\vartheta p_{k-1}$ and $\frac{\dif}{\dif\vartheta}p_k=p_{k-1}-p_k$. The first identity gives $\E[P_uh(P)]=\vartheta_u\sum_lh(l+\mathbf e_u)\prod_vp_{l_v}(\vartheta_v)$, after the change of index $l_u\mapsto l_u+1$; the second gives, by the same change of index, $\frac{\partial}{\partial\vartheta_u}\E h(P)=\sum_l\bigl(h(l+\mathbf e_u)-h(l)\bigr)\prod_vp_{l_v}(\vartheta_v)$. For $x\in\mathbb N$, the maps $[n]\to[x]$ are classified by the partition of $[n]$ into their nonempty fibres; for a given partition into $k$ blocks there are $(x)_k$ of them. Hence the identity holds for all $x\in\mathbb N$, and therefore as an identity of polynomials.
\end{proof}

Lemma~\ref{st:XX.8} is used in Section~\ref{sec:local-proof}.

\begin{lemma}[entropy]\label{st:XX.9}
For random variables with finitely many values, $\Ent(X,Y)=\Ent(X)+\Ent(Y\mid X)$, and $\Ent(Y\mid X)\le\E\log|\mathrm{supp}(Y\mid X)|$, where $\mathrm{supp}(Y\mid X)$ is the support of the conditional law of $Y$ given $X$. If $\mu$ is the uniform law on a finite set $\Omega$ and $P$ is a law on $\Omega$, then $\Ent(P)=\log|\Omega|-\KL(P\Vert\mu)$.
\end{lemma}
The inequality $\E_P\log g\le\KL(P\Vert Q)+\log\E_Qg$ is proved in Lemma~\ref{st:XII.2}.

Lemma~\ref{st:XX.9} is used in Section~\ref{sec:reduction}.

\begin{lemma}[integration]\label{st:XX.10}
The following standard facts of Lebesgue integration are used without proof.
\begin{enumerate}
\item[(a)] (Fubini--Tonelli.) For $\sigma$-finite measures, the integral of a measurable function which is nonnegative, or integrable for the product measure, can be computed by iterated integrals in either order.
\item[(b)] (Dominated convergence.) If $f_k\to f$ almost everywhere and $|f_k|\le g$ with $g$ integrable, then $\int f_k\to\int f$.
\item[(c)] (Holomorphy under the integral sign.) Let $U\subset\C^d$ be open. If $\theta\mapsto f(\theta,\omega)$ is holomorphic on $U$ for every $\omega$, $f(\theta,\cdot)$ is measurable, and $|f(\theta,\omega)|\le g(\omega)$ with $g$ integrable, uniformly for $\theta$ in each compact subset of $U$, then $\theta\mapsto\int f(\theta,\omega)\,\dif\sigma(\omega)$ is holomorphic on $U$, and its derivatives are obtained by differentiating under the integral sign. (This follows from (b) and Lemma~\ref{st:XX.11}(a).)
\end{enumerate}
\end{lemma}

\begin{lemma}[complex analysis]\label{st:XX.11}
Cauchy's integral formula is used without proof. The following consequences are used.
\begin{enumerate}
\item[(a)] (Cauchy's inequalities.) If $f$ is holomorphic in a neighbourhood of the closed polydisc $\prod_l\{|z_l-z_l^0|\le r_l\}$ and $|f|\le M$ on its distinguished boundary $\prod_l\{|z_l-z_l^0|=r_l\}$, then $|\partial^\alpha f(z^0)|\le\alpha!\,M\,r^{-\alpha}$ for every multi-index $\alpha$. This follows from the iterated Cauchy formula by bounding the integrand.
\item[(b)] (Uniform limits.) A limit, uniform on compact sets, of holomorphic functions is holomorphic (pass to the limit in Cauchy's formula).
\item[(c)] (Analytic continuation.) A function holomorphic on a connected open set $U\subset\C^d$ which vanishes on a nonempty open subset of $U$, or on a nonempty relatively open subset of $U\cap\R^d$, vanishes identically. Indeed, the set of points where all derivatives vanish is open (power series expansion), closed (continuity) and nonempty; in the real case, at an interior real point all complex derivatives can be computed along real directions, since $\partial_{z_l}=\partial_{x_l}$ for holomorphic functions.
\item[(d)] (Logarithms.) If $f$ is holomorphic without zeros on a disc, or on a convex open set $D$, there is a holomorphic $g$ on $D$ with $\e^g=f$: take $g(z)=\log f(z_0)+\int_{[z_0,z]}f'/f$ (a primitive exists on a convex set by the Cauchy--Goursat theorem); then $(f\e^{-g})'=0$.
\item[(e)] (Taylor's formula.) Taylor's formula with integral remainder holds for real functions of class $C^k$ on an interval and for holomorphic functions along a segment.
\end{enumerate}
\end{lemma}

Lemmas~\ref{st:XX.10} and~\ref{st:XX.11} are used in Sections~\ref{sec:blocks}--\ref{sec:local-proof}.

\begin{lemma}[Stirling's formula]\label{st:XX.12}
$\log m!=m\log m-m+\frac12\log(2\pi m)+\frac1{12m}+O(m^{-3})$ as $m\to\infty$.
\end{lemma}

This standard formula is used without proof, and only in the introduction, to compare Corollary~\ref{cor:bounded} for degree $2$ with \TF{Theorem~A}. The proof of Theorem~\ref{thm:main} uses instead the following elementary estimate, in which the value of the constant $\sqrt{2\pi}$ plays no role.

\begin{lemma}[double factorials]\label{lem:cl-dfact}
There are a constant $\kappa_0>0$ and numbers $\theta_m\in[0,1]$ such that, for every integer $m\ge1$,
\[
 m!=\kappa_0\sqrt m\,\Bigl(\frac m\e\Bigr)^m\e^{\theta_m/(12m)}.
\]
Consequently, for every even $M\ge2$,
\[
 (M-1)!!=\sqrt2\,\Bigl(\frac M\e\Bigr)^{M/2}\e^{\eta_M/M},\qquad \eta_M\in\bigl[-\tfrac16,\tfrac1{12}\bigr].
\]
\end{lemma}

\begin{proof}
Let $a_m=\log m!-(m+\frac12)\log m+m$. Then $a_m-a_{m+1}=(m+\frac12)\log(1+\frac1m)-1$. With $t=1/(2m+1)$ we have $1+\frac1m=\frac{1+t}{1-t}$ and $m+\frac12=\frac1{2t}$, so
\[
 a_m-a_{m+1}=\frac1{2t}\log\frac{1+t}{1-t}-1=\sum_{j\ge1}\frac{t^{2j}}{2j+1}\in\Bigl[0,\frac{t^2}{3(1-t^2)}\Bigr]=\Bigl[0,\frac1{12m(m+1)}\Bigr].
\]
Since $\frac1{12m(m+1)}=\frac1{12m}-\frac1{12(m+1)}$, the sequence $(a_m)$ is nonincreasing and $(a_m-\frac1{12m})$ is nondecreasing; both converge to a common limit $a$, and $a\le a_m\le a+\frac1{12m}$. This is the first claim, with $\kappa_0=\e^a$. For $M=2n$, $(M-1)!!=(2n)!/(2^nn!)$, the denominator being the product of the even numbers up to $2n$. By the first claim,
\[
 \frac{(2n)!}{2^nn!}=\frac{\kappa_0\sqrt{2n}\,(2n/\e)^{2n}}{2^n\kappa_0\sqrt n\,(n/\e)^n}\,\e^{\theta_{2n}/(24n)-\theta_n/(12n)}=\sqrt2\,\Bigl(\frac{2n}\e\Bigr)^n\e^{\theta_{2n}/(24n)-\theta_n/(12n)},
\]
and $\theta_{2n}/(24n)-\theta_n/(12n)\in[-\frac1{12n},\frac1{24n}]=[-\frac1{6M},\frac1{12M}]$.
\end{proof}

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The first notes on which the proof is based were produced with Astra~6.3. The proof was completed and reviewed, and this article was written, with Claude (Anthropic; the models Opus~5.5, Opus~5.6 and Sonnet~5.6, used through Claude Code). Theorem~\ref{thm:main} and Corollaries~\ref{cor:bounded}, \ref{cor:HM} and~\ref{cor:three} have been verified in Lean~4 with Mathlib, without any hypothesis, with the help of the same AI systems; the numerical tables have not. The formal development has been checked by a separate AI agent, which also prepared the public version of the code, and by no human expert. The author directed the work. No independent expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}